\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,breaklinks=true,hypertexnames=false]{hyperref}
\usepackage{xurl,accsupp}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{pointmajor}{Theorem A}
\newtheorem*{matrixmajor}{Theorem B}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\aff}{aff}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Lie}{Lie}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\frg}{\mathfrak g}
\newcommand{\frh}{\mathfrak h}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}
\newcommand{\cU}{\mathcal U}

\newcommand{\St}{\mathrm{St}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\copyeq}[2]{\BeginAccSupp{method=escape,ActualText={\detokenize{#1}}}#2\EndAccSupp{}}
\setlist{itemsep=2pt,topsep=4pt}
\title{Spherical Configurations in Sets of Positive Density}
\author{Akihiro Koide\\[2pt]\small
\href{https://orcid.org/0009-0002-8391-3480}{ORCID: 0009-0002-8391-3480}}
\date{}
\hypersetup{bookmarksdepth=2,pdftitle={Spherical Configurations in Sets of Positive Density},pdfauthor={Akihiro Koide}}

\begin{document}
\maketitle

\begin{abstract}
Let $P$ be a finite configuration of at least two distinct
points of affine dimension $d$. We prove that sphericity is
necessary and sufficient for every measurable set of positive
upper Banach density in $\R^n$ to contain a rotated translate
of $tP$ for every sufficiently large real $t$, in every
$n\ge\max(2,d)$. This dimension is least possible. In particular,
every finite subset of a circle occurs in the plane, with either
orientation specified. For $d$ by $p$ matrices with all pairwise
differences of column rank $p$, the corresponding criterion in
$n\ge\max(d,2p+1)$ rows is equality of the Gram matrices after
a common translation. One rotation acts on all columns. The proof
transfers polynomial identities between tangent and finite
displacements and compares averages on nested translation cubes.
The resulting lower bound for the density of copies depends only
on the number of vertices and the density of the set. We also
characterize the compact families for which a single threshold
works. In the plane the relevant relations are complex affine
relations. In sufficiently high dimension depending on the
configuration and the density, we obtain a separate theorem
at every prescribed scale, also for matrix triples and for
matrices whose rank-deficient pairs form a forest.
\end{abstract}

\tableofcontents

\section{The density problem}\label{sec:intro}

Let $P=(p_1,\ldots,p_k)$ consist of $k\ge2$ distinct points spanning
$\R^d$ affinely. It is \emph{spherical} if some point is equidistant
from all the $p_i$. An isometric copy of $tP$ in $\R^n$ has the form
$(x+tUp_i)_i$, where $U\in\St(n,d)$ is a linear isometry from $\R^d$
to $\R^n$. On each space of frames we use the rotation-invariant
probability. Let
\[
 d^*(A)=\limsup_{L\to\infty}\sup_{z\in\R^n}
             L^{-n}|A\cap(z+[0,L]^n)|
\]
for a Lebesgue measurable set $A$. For a cube $B$ write
\[
 M_B(A;t,P)=\frac{1}{|B|}\int_B\E_U\prod_{i=1}^k
                      \one_A(x+tUp_i)\dd x .
\]
Changing a set on a null set leaves each average unchanged. In
particular we may use Borel representatives, including when we
restrict by random isometries. Whenever the average is positive the
original set itself contains the required copy.

Pad the points by zeros in $\R^n$. Use $M_B^+$ for the same
integral with $U$ obtained from a Haar rotation in $\SO(n)$.
When $n>d$ this is the original average. For $n=d$ it selects
one orientation.

\begin{pointmajor}[The least ambient dimension]
Fix $\copyeq{n >= max(2,d)}{n\ge\max(2,d)}$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P$ is spherical.
\item Every Lebesgue measurable $A\subset\R^n$ with $\copyeq{d^*(A)>0}{d^*(A)>0}$
contains the points $x+tRp_i$, $\copyeq{1<=i<=k}{1\le i\le k}$, for some
$\copyeq{x in R^n}{x\in\R^n}$ and $\copyeq{R in SO(n)}{R\in\SO(n)}$ at each sufficiently large
real scale $t$.
\end{enumerate}
In case \textup{(i)}, for any cubes $B_j$ of side lengths tending
to infinity on which the densities tend to $\copyeq{delta>0}{\delta>0}$,
\begin{equation*}
 \copyeq{n>=max(2,d), liminf_(t to infinity) limsup_j M^+_(B_j)(A;t,P) >= c(k,delta)>0}{
 \liminf_{t\to\infty}\limsup_{j\to\infty} M_{B_j}^+(A;t,P)
                 \ge c(k,\delta)>0,}
\end{equation*}
with \eqref{eq:constant} below. The least possible dimension for
a spherical $P$ is $\max(2,d)$.
\end{pointmajor}

The threshold can depend on $A$ and $P$. Applying the assertion
also to a reflected list gives both orientations for all
sufficiently large scales. Thus, for example, one can prescribe
any finite list of angles on a circle in the plane. In higher
dimension the vertices may span the whole ambient space.
The proof is given together with the matrix extension in
Sections~\ref{sec:sharpstart}--\ref{sec:sharpfinish}.

\subsection{Bounds uniform over shapes}

We retain the following dimension parameter for the simultaneous
and quantitative statements.

For $b$ a positive integer put
\begin{equation}\label{eq:dimension}
 \copyeq{e_b=max over nonempty J of (card J - 1 - b dim aff J), n_*(P)=d+min over b>=1 of (2b-1+e_b)}{
 \begin{aligned}
 e_b&=\max_{\varnothing\ne J\subseteq P}
            (|J|-1-b\dim\aff J),\\
 n_*(P)&=d+\min_{b\ge1}(2b-1+e_b).
 \end{aligned}}
\end{equation}
Singletons give $e_b\ge0$. Adding one point never decreases
$|J|-1-\dim\aff J$, so $e_1=k-1-d$ and
$d+1\le n_*(P)\le k$. This larger bound permits a second
proof and the comparison of different shapes below.

\begin{theorem}[All large dilates]\label{thm:large}
Let $P$ be spherical. In every dimension
$\copyeq{n>=n_*(P)}{n\ge n_*(P)}$, every measurable set of positive
upper Banach density contains a congruent copy of $tP$ for every
sufficiently large real $t$. More precisely, if cubes $B_j$ have side
lengths tending to infinity and the densities of $A$ in them tend to
a positive number $\delta$, then
\begin{equation}\label{eq:large}
 \copyeq{liminf as t goes to infinity of limsup_j M_{B_j}(A;t,P) >= c(k,delta)>0}{
 \liminf_{t\to\infty}\limsup_{j\to\infty}
                 M_{B_j}(A;t,P)\ \ge\ c(k,\delta)>0 .}
\end{equation}
The lower bound is independent of the geometry of $P$.
\end{theorem}

The statement holds simultaneously for many configurations.
Translate $p_1$ to zero and define
\begin{equation}\label{eq:shape}
 \copyeq{L(P)={a in R^k: sum_i a_i=0, sum_i a_i p_i=0}, Sigma(P)={Q=Q^T>0: sum_i a_i p_i^T Q p_i=0 for every a in L(P)}}{
 \begin{aligned}
 L(P)&=\{a\in\R^k:\ \textstyle\sum_i a_i=0,\ \sum_i a_ip_i=0\},\\
 \Sigma(P)&=\{Q=Q^\top>0:\ \textstyle\sum_i a_i p_i^\top Q p_i=0
                                         \text{ for every }a\in L(P)\}.
 \end{aligned}
 }
\end{equation}
Thus $P_Q=(Q^{1/2}p_i)_i$ is spherical exactly when $Q\in\Sigma(P)$.
Indeed, its squared norms must be the restriction of an affine
function, and completing the square recovers the sphere. The cone
is relatively open and convex. This parametrizes all spherical
configurations with the same labelled affine relations, up to
isometries. All have the same bound \eqref{eq:dimension}.

\begin{theorem}[Simultaneous shapes]\label{thm:shapes}
In Theorem~\ref{thm:large}, for every nonempty compact subset
$\cK$ of $\Sigma(P)$ one has
\begin{equation}\label{eq:compact}
 \copyeq{liminf as t goes to infinity of limsup_j inf over Q in K of M_{B_j}(A;t,P_Q) >= c(k,delta)}{
 \liminf_{t\to\infty}\limsup_{j\to\infty}\inf_{Q\in\cK}
                  M_{B_j}(A;t,P_Q)\ \ge\ c(k,\delta).}
\end{equation}
There is a single subsequence of the cubes, independent of $\cK$,
on which the inner $\limsup$ can be replaced by a limit.

Write $\copyeq{c=c(k,delta)}{c=c(k,\delta)}$ as in
\eqref{eq:constant}. For a nonempty finite $\cF\subset\cK$ and
$\copyeq{0 < tau < c/delta}{0<\tau<c/\delta}$, let $V_t$ consist
of the $\copyeq{x in A}{x\in A}$ for which each
$\copyeq{Q in F}{Q\in\cF}$ satisfies
\[
 \copyeq{Pr_U[all x+t U Q^(1/2) p_i belong to A] >= tau}{
 \PP_U\{x+tUQ^{1/2}p_i\in A\ \text{for all }i\}\ge\tau.}
\]
Then
\begin{equation}\label{eq:pindensity}
 \copyeq{liminf as t goes to infinity of d^*(V_t) >= (c-tau delta)/(1-tau) > 0}{
 \liminf_{t\to\infty}d^*(V_t)\ \ge\
                   \frac{c-\tau\delta}{1-\tau}>0 .}
\end{equation}
This estimate is uniform for lists of bounded length in $\cK$.
\end{theorem}

The first vertex is shared at a given scale, but the frames may
differ and the vertices may change with the scale. One may include
a compact interval of additional scale factors in the family of
shapes. The density bound concerns finite lists. For a Lebesgue
measurable $A$ the probabilities defining $V_t$ are taken off an
exceptional null set of vertices, by Fubini for each fixed $t,\cF$.

\subsection{Necessity and examples}
For completeness we give the obstruction for nonspherical $P$
of Graham~\cite{Graham}. Choose $a\in L(P)$ with
$\sum_i a_i|p_i|^2=1$. For $\eps<1/(2k)$ take
\[
 A=\{x:\ \operatorname{dist}(a_i|x|^2,\Z)<\eps\quad(1\le i\le k)\}.
\]
This has positive upper Banach density. In fact, the distribution of
$(a_i|x|^2)_i$ modulo one on expanding centred cubes tends to Haar
measure on the closure of the line $\R a$ modulo one. For a character
indexed by $m\in\Z^k$ the integral is one if $m\cdot a=0$ and tends to
zero otherwise, by the one-variable quadratic integral in any one
coordinate. The defining neighbourhood of zero has positive Haar
measure there. But $\sum_i a_i|x+tUp_i|^2=t^2$, so every scale with
$t^2\in\Z+1/2$ is missing. Thus sphericity characterizes the
configurations with the all-large-dilates property in some ambient
dimension.

For a simplex the bound is $d+1$. If every set of at most $d+1$
points is affinely independent then
$e_b=\max(0,k-1-bd)$. For example, Theorem~\ref{thm:shapes}
covers $2d+1$ such points in dimension $d+3$, and an arbitrary
cyclic $k$-gon in dimension $k$. Section~\ref{sec:angles} gives
a further saving for a class of configurations. For one fixed
shape Theorem~A removes the dependence on $k$.

\subsection{A prescribed dilate}

A threshold depending on $A$ gives no information at a given
scale. There is a different tradeoff if the ambient dimension is
allowed to depend on the density. A flat torus below has an arbitrary
full lattice and Haar probability.

\begin{theorem}[Prescribed scale]\label{thm:specified}
For spherical $P$ and $\copyeq{0 < delta <= 1}{0<\delta\le1}$ there exist $n_0$ and $\copyeq{c > 0}{c>0}$,
depending only on $P,\delta$, with the following property.
For every $\copyeq{n >= n_0}{n\ge n_0}$, every flat torus $Z$ of dimension $n$, and
every measurable $\copyeq{f: Z -> [0,1]}{f:Z\to[0,1]}$ with $\copyeq{integral_Z f >= delta}{\int_Z f\ge\delta}$,
\begin{equation}\label{eq:specified}
 \copyeq{inf over t>0 of E_(x,U) product_i f(x+t U p_i) >= c(P,delta)>0}{
       \inf_{t>0}\ \E_{x\in Z,U}\prod_{i=1}^k f(x+tUp_i)
                      \ \ge\ c(P,\delta)>0 .}
\end{equation}
The constants can be chosen uniformly for $P_Q$ with $Q$ in any
fixed compact subset of $\Sigma(P)$.
\end{theorem}

\begin{corollary}[Measurable colourings]\label{cor:colours}
In sufficiently high dimension depending only on $P$ and $r$,
every Lebesgue measurable $r$-colouring of Euclidean space has
\emph{one} colour containing a positive measure of copies at
\emph{each} positive scale. More generally, if
$\liminf_j |A\cap B_j|/|B_j|\ge\delta>0$ along cubes whose side
lengths tend to infinity, then in every dimension
$n\ge n_0(P,\delta/2)$,
\begin{equation}\label{eq:euclid}
 \copyeq{inf over t>0 of liminf_j M_(B_j)(A;t,P) >= c(P,delta/2)}{
       \inf_{t>0}\liminf_j M_{B_j}(A;t,P)\ge c(P,\delta/2).}
\end{equation}
More generally, for any nonempty compact $\cK\subset\Sigma(P)$
there are $n_0,c>0$ depending on $P,\cK,\delta$ such that for
$n\ge n_0$ and $t_j>0$ with $t_j=o(\operatorname{side}(B_j))$,
\begin{equation}\label{eq:sublinear}
 \copyeq{liminf_j inf over Q in K of M_(B_j)(A;t_j,P_Q) >= c}{
 \liminf_{j\to\infty}\inf_{Q\in\cK} M_{B_j}(A;t_j,P_Q)\ge c .}
\end{equation}
\end{corollary}

\begin{proof}
Periodize on each cube. For each fixed $t$ the relative volume of
the boundary layer of width $t\max_i |p_i|$ tends to zero. This gives
\eqref{eq:euclid} by Theorem~\ref{thm:specified}. The same argument
uses width $t_j\max_{Q\in\cK,i}|Q^{1/2}p_i|$ for the uniform assertion,
since the torus estimate holds at every scale. For a colouring,
choose the same colour of density at least $1/r$ on a subsequence
of expanding cubes. No intersection of scale-dependent sets of
full measure is used.
\end{proof}

For a finite list of prescribed spherical patterns one can even
place them at a common vertex, allowing the dimension to depend on
the list. Identify their first vertices at zero in mutually
orthogonal summands. The sum of their circumcentres is equidistant
from the union. Apply the corollary to that union. In the opposite
direction the quadratic obstruction above also gives finite
measurable colourings excluding a prescribed nonspherical pattern:
divide each coordinate modulo one into intervals of length less
than $1/(2k)$, using as coordinates $a_i |x|^2/(2t^2)$.
For a monochromatic copy the diagonal sum of the coordinates would
be within $1/2$ of an integer, since their sum at any one vertex
is an integer. Its value modulo one is $1/2$.

\subsection{One rotation acting on several columns}

A stronger question asks for several configurations at once, with
the same rotation in every column. Fix $k\ge2$, $p\ge1$ and
distinct matrices $P_1,\ldots,P_k\in\R^{d\times p}$.
Consider the copies
$X+tUP_i$, with $X\in\R^{n\times p}$ and $U\in\St(n,d)$.
Call the following the \emph{common Gram condition}:
\begin{equation}\label{eq:gramcenter}
 \copyeq{there is C such that (P_i-C)^T (P_i-C) is independent of i}{
      \exists\,C\in\R^{d\times p}\quad
        (P_i-C)^\top(P_i-C)\ \text{is independent of }i.}
\end{equation}
For $p=1$ this is sphericity. For $p>1$ equality of the squared
Frobenius norms after centring no longer suffices.

\begin{matrixmajor}[A common rotation]
Suppose $\copyeq{rank(P_i-P_j) = p}{\rank(P_i-P_j)=p}$ whenever
$\copyeq{i != j}{i\ne j}$, and
$\copyeq{n>=max(d,2p+1)}{n\ge\max(d,2p+1)}$.
Condition \eqref{eq:gramcenter} is equivalent to the following
property. For every measurable $A\subset\R^{n\times p}$ of
positive upper Banach density, all sufficiently large real $t$
admit $\copyeq{X in R^(n times p)}{X\in\R^{n\times p}}$ and $\copyeq{R in SO(n)}{R\in\SO(n)}$ with
\[
   \copyeq{X+t R P_i in A for 1<=i<=k}{X+tRP_i\in A\qquad(1\le i\le k)}
\]
after padding by zero rows. When \eqref{eq:gramcenter} holds,
the lower bound of Theorem~A holds with the same $c(k,\delta)$
for cubes in $\R^{np}$ with side lengths tending to infinity
on which the densities tend to
$\copyeq{delta>0}{\delta>0}$, using a common Haar rotation
on the left.
\end{matrixmajor}

The row dimension $d$ can first be reduced to the dimension of
the span of the columns of all the differences, after a common
translation. When that span has dimension at least $2p+1$, no
extra rows are required. We make no general assertion of
sharpness for smaller spans. In particular a rotation of
$\R^{np}$ that mixes columns is not allowed. The conclusion
about a fixed list has an exact extension to varying shapes. By
Theorem~\ref{thm:sharpfamily}, a nonempty compact family of
lists as in Theorem~B, each satisfying \eqref{eq:gramcenter},
admits a common threshold for every such $A$ exactly when the
relations among the columns of the differences from the first
vertex are locally constant. For points in the plane one must
use complex affine relations. For example, every fixed nondegenerate triangle
occurs at all large scales, but a single set can miss a different
triangle at each large scale even in a small family near an
equilateral triangle. This criterion concerns simultaneous
occurrence. It does not require the first vertex to be shared,
as in the additional conclusion \eqref{eq:pindensity}.

We turn to the different question of a prescribed scale.

\begin{theorem}[Simultaneous rotation]\label{thm:matrix}
Suppose that $\copyeq{rank(P_i-P_j) = p}{\rank(P_i-P_j)=p}$ whenever $\copyeq{i != j}{i\ne j}$.
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Condition \eqref{eq:gramcenter} holds.
\item For every $\copyeq{0 < delta <= 1}{0<\delta\le1}$ there exist $\copyeq{n_0,c > 0}{n_0,c>0}$ such that
for every $\copyeq{n >= n_0}{n\ge n_0}$, every flat torus modelled on
$\R^{n\times p}$ and every measurable $\copyeq{0 <= f <= 1}{0\le f\le1}$ of mean at
least $\delta$ there,
\begin{equation}\label{eq:matrixcount}
   \copyeq{inf over t>0 of E_(X,U) product_i f(X+t U P_i) >= c}{
       \inf_{t>0}\E_{X,U}\prod_i f(X+tUP_i)\ge c.}
\end{equation}
\item For each finite number of colours, in all sufficiently large
row dimensions every Lebesgue measurable colouring of
$\R^{n\times p}$ with that many colours has a monochromatic
copy at scale one.
\end{enumerate}
The equivalence holds without the rank assumption for $k\le3$.
For arbitrary $k$, (ii) implies (iii) and (iii) implies (i)
without that assumption.
\end{theorem}

In (ii) only the pattern and the density enter the two constants.
The argument of Corollary~\ref{cor:colours} again gives a single
colour at all scales. Section~\ref{sec:matrices} gives a large-scale
result with an explicit row bound. Sections~\ref{sec:frames}--\ref{sec:joining}
prove Theorem~\ref{thm:matrix}. They use the proof for one column
and give the additional arguments for dependence between columns.
Two extensions concern the graph whose edges are the pairs
$i,j$ with $\rank(P_i-P_j)<p$. Theorem~\ref{thm:forest} gives
all large dilates when this graph is a forest.
Theorem~\ref{thm:edgetree} gives the full prescribed-scale
equivalence for the same class. The extra dimension needed for
a prescribed scale is not estimated.

\subsection{Relation to earlier results}
The distinction between an exact copy and a copy up to small errors
is fundamental in this problem. Furstenberg, Katznelson and
Weiss~\cite{FKW} treated distances and approximate configurations.
Bourgain~\cite{Bourgain} proved the large-scale theorem for
nondegenerate simplices in dimension at least one more than their
affine dimension. Ziegler~\cite[Theorem 1.3]{Ziegler} proved a
large-scale theorem for arbitrary finite configurations in every
positive neighbourhood of the set. The threshold there works for
arbitrarily small neighbourhoods. Passing to a limit of copies
need not give a copy in the original measurable set. Morris
\cite[Theorem 1.5]{Morris} gave a general criterion for properties
at all large scales in terms of weak-star open sets of functions.

Lyall and Magyar~\cite[Section 1.1]{LM} asked whether sphericity
suffices for exact copies at all large scales in some dimension.
Theorem~\ref{thm:large} answers this question. Their
Theorem~1.2 deals with products of simplices and allows the factors
to be placed in specified orthogonal coordinate spaces. Our
argument averages over the full space of isometries and does not
impose this additional requirement. The bound $n_*(P)$ need not
be optimal. In particular, for a noncollinear triangle it gives
three, whereas the planar result in~\cite[Theorem 1.1]{Triangles}
gives two.

Theorem~\ref{thm:large} and the simultaneous-shape and
prescribed-scale results appeared in the first version
\cite{KoideFirst}. The proof here for shared columns restricts
the error sum to incidences in \eqref{eq:incidencerestrict}.
Magyar and Sun~\cite[Theorem 1.1]{MS} also state the density
result in sufficiently high dimension, with the required
dimension depending on the affine dimension and the number
of points. Their use of local uniformity and geometric
differences motivates the comparison below. Theorems~A and~B
use a separate argument which does not assume their estimates.
In particular the new proof works in the affine span for
every spherical point configuration of dimension at least two.
It also uses the separated scales and the finite-dimensional
treatment of functional identities in~\cite{Triangles}, here
with arbitrary finite lists and auxiliary nilmanifold variables.

At a fixed scale the class of colourings matters. P\'alv\"olgyi
\cite[Theorem 1]{Heptagon} constructed a cyclic heptagon that fails
to be Ramsey for unrestricted colourings. The classification
in~\cite[Theorem 1.1]{Classification} gives an algebraic criterion
for that problem. For sets already Ramsey in this sense, the
radius theorem in~\cite[Theorem 1.1]{Radius} gives copies on spheres
of prescribed larger radius. Corollary~\ref{cor:colours} instead
applies to every finite spherical set, including the heptagon,
under Lebesgue measurability. It gives both the existence and
positive-measure assertions M1 and M1w of Strinz
\cite[SR-C5]{Strinz}. Indeed the projection of Haar measure on
$O(n)$ to the first $d$ columns is the frame probability used
in $M_B$. The same colour works for all scales, without a common
choice of translation or rotation. It does not address the category assertion
M1cat there. Disjoint open sets can have dense union of arbitrarily
small measure.

On a high-dimensional sphere Guruswami and Li
\cite[Theorem 1.2]{GL} prove sharp lower bounds for different
inputs at linearly independent vectors and also treat certain
dependent tuples by coupling. Our final spherical limit allows
arbitrary dependence, with a single input and a uniform condition
on its high harmonics. The main work at a prescribed scale is to
obtain this condition starting with arbitrary measurable inputs
in Euclidean space. A related issue of counting with a single
input for a particular singular complex Gaussian law appears in
Bhangale, Khot, Liu and Minzer~\cite[Conjecture 6.1]{BKLM} and
Manuja~\cite{Manuja}. Our diagonal argument concerns real Gaussian
fields indexed by the tensor powers of the points.

\subsection{Outline of the proofs}
For Theorems~\ref{thm:large} and~\ref{thm:shapes} one can stop
at Section~\ref{sec:rec}. The prescribed-scale proof uses
Sections~\ref{sec:setup}--\ref{sec:descent} and
Sections~\ref{sec:records}--\ref{sec:gaussian}. In particular, it
does not assume that a positive count at a large scale can be
rescaled into one at a specified scale. The two proofs have
different sources of positivity. The following example illustrates the
local issue. For the four vertices of a parallelogram the
alternating sum of the squared norms is twice the inner product
of its sides, up to sign. Quadratic phases of arbitrarily high
frequency can therefore detect an arbitrarily small departure
from a rectangle. For larger configurations one must control
all polynomial obstructions, even if only the scale is varied.

\begin{enumerate}
\item \emph{Continuity.}
Sections~\ref{sec:setup}--\ref{sec:boxes} bound rotated averages
by uniformity norms in the sense of a vanishing implication.
Section~\ref{sec:poly} identifies all polynomial identities
on the orbit of a spherical configuration. A radial square in
the polynomial costs only one degree on the configuration.
This explains why the obstructions are the same for all shapes
in $\Sigma(P)$. Sections~\ref{sec:nil}--\ref{sec:descent} use an
inverse theorem and equidistribution to transfer that identity
of obstructions to uniform continuity of the averages.
\item \emph{Large scales.}
In Section~\ref{sec:rec} we connect two metrics by a linear pencil
of frames. Two-parameter ergodic averages and continuity show that
the pinned counts for the two metrics approach one another in the
large-scale limit. The density Hales--Jewett theorem supplies a
positive count at one of finitely many multiples. The comparison
returns it to the requested scale. Sections~\ref{sec:angles}
and~\ref{sec:variation} give improvements for particular dimensions
and a bound on exceptional intervals. Appendix~\ref{app:power}
gives power estimates for several dependent configurations.
\item \emph{Prescribed scales.}
A vanishing count in increasing dimensions would persist in
random sections. Sections~\ref{sec:records}--\ref{sec:flags} take
limits on fixed sections and compare the resulting functions on
their intersections. The functions carry extra nilmanifold
variables. Changing a section can translate those variables by
an unbounded polynomial. Sections~\ref{sec:great}--\ref{sec:restore}
construct compatible changes of coordinates that keep the count
small and control the dependence on direction. In
Section~\ref{sec:gaussian} the resulting functions have a joint
Gaussian limit. Placing the configuration on a noncentral
latitude forces the support of each Gaussian law to contain the
diagonal, which gives positivity.
\end{enumerate}

For several columns the comparison of local polynomials takes place
on spaces of frames. The translation variable supplies a common
left inverse of the frames used in the final Gaussian limit.
This permits singular joint covariance at that step, while the
two-frame inequality of \cite[Proposition C.2]{GL} is used for
transverse spans only. With shared columns one must retain the
same conditional variable at both endpoints of an edge.
Sections~\ref{sec:forest}--\ref{sec:forestend} treat this
dependence. The steps are a fixed order of uniformity for all
edges, a comparison of their conditional second moments, and
a simultaneous choice of compatible marginals. For the last
step we prove a sharp conditional comparison for arbitrary
functions of the labels incident to each vertex
(Proposition~\ref{prop:stars}). For the resulting finite tables,
Proposition~\ref{prop:treemass} gives the best lower bound in
terms of the edge marginal discrepancies alone.

For Theorems~A and~B one can instead read the box notation
in Section~\ref{sec:boxes}, Sections~\ref{sec:nil}--\ref{sec:descent},
the word count in Section~\ref{sec:rec}, the obstruction in
Section~\ref{sec:matrices} and
Sections~\ref{sec:sharpstart}--\ref{sec:sharpfinish}. The
proof in the given dimension does not require a prescribed-scale
theorem. It uses uniformity for smaller configurations to prove
continuity in the scale for the next configuration. The main
point is to compare a fixed scale and a shrinking interval of
scales with the same vertex functions. Section~\ref{sec:sharpfamilies}
then explains which parts of this argument are uniform in the list.

None of the existence arguments requires the numerical examples
in Appendix~\ref{app:checks}. The thresholds for a given set and
the dimension in Theorem~\ref{thm:specified} are not effective.

\section{Configuration averages and the role of shape}\label{sec:setup}

A flat torus $Z=\R^n/\Lambda$ always has normalized Haar measure.
Use complex functions of modulus at most one, called 1-bounded
functions. With $p_1=0$, set
\begin{equation}\label{eq:count}
 \copyeq{C_Z(Q;f)=E_(x,U) product_(i=1 to k) f_i(x+U Q^(1/2) p_i), g_(Z,Q)(x)=E_U product_(i=2 to k) f_i(x+U Q^(1/2) p_i)}{
 \begin{aligned}
 C_Z(Q;\mathbf f)&=\E_{x\in Z,U}\prod_{i=1}^k
                          f_i(x+UQ^{1/2}p_i),\\
 g_{Z,Q}(x)&=\E_U\prod_{i=2}^k f_i(x+UQ^{1/2}p_i).
 \end{aligned}
 }
\end{equation}
A factor $t$ on lengths is a factor $t^2$ on $Q$. We suppress the
torus and the functions when unambiguous. Recentring all $p_i$ leaves
the first average unchanged. We write $C_Z(Q;f)$ for the diagonal
case $f_i=f$.

\begin{theorem}[Uniform continuity]\label{thm:continuity}
For spherical $P$ and compact $\cK\subset\Sigma(P)$, the quantity
\begin{equation}\label{eq:uniform}
 \copyeq{sup over n>=n_*,Z,t>0,f of abs(C_Z(t^2 Q;f)-C_Z(t^2 H;f)) tends to 0 as Q-H tends to 0}{
 \sup_{n\ge n_*(P),\,Z,\,t>0,\,\mathbf f}
 \big|C_Z(t^2Q;\mathbf f)-C_Z(t^2H;\mathbf f)\big|}
\end{equation}
tends to zero as $Q,H$ in $\cK$ approach each other. Here the
supremum includes all measurable 1-bounded inputs. The same holds
for the $L^2(Z)$ distance between the two functions $g$.
\end{theorem}

The assertion for $g$ follows by taking the supremum over $f_1$ for
the $L^1$ distance and using $\|g-g'\|_2^2\le2\|g-g'\|_1$.
For an arbitrary distinguished point first relabel and translate.
The independence from $t$ is pertinent even on one fixed torus.

\subsection{Two obstructions}
For a labelled tuple $P$ in $\R^n$ let the average in
\eqref{eq:count} instead use a uniform element of $O(n)$ applied to
that tuple. If spherical $P^{(j)}$ tend to spherical $P$, at fixed
$n\ge n_*(P)$ the convergence of these averages is uniform over all
tori and all inputs if and only if their affine relation spaces
eventually coincide. In fact, equality of the spaces gives an affine
map between the tuples. Its linear part on the span of differences
has Gram matrix tending to the identity, as is seen on an affine
basis. Theorem~\ref{thm:continuity} applies.

Conversely, if the spaces differ, take a real relation $a$ valid on
just one tuple and write $v$ for the nonzero weighted vector sum on
the other. On a large fundamental cube use
$f_i(y)=\exp(\mathrm i a_i y_1/|v|)$. The exponential product is one
on the first tuple, while its integral on the second tends to
$\E_{\omega\in S^{n-1}}\cos(\omega_1)<1$. Only a boundary layer is
lost, independently of the size of the frequencies. If the relations
agree but a tuple is nonspherical, take an affine relation with
nonzero weighted sum $w$ of squared lengths on that tuple. The tests
$\exp(\mathrm i\pi a_i|y|^2/w)$ separate the two products as $1$ and
$-1$ away from the boundary. The same argument separates two distinct
positive scales of a nonspherical configuration by taking $w$ to be
the difference of their weighted sums. These are obstructions for
labelled inputs. They impose no assertion of discontinuity for a
single fixed indicator.

\subsection{How the proof is organized}
For the positive assertion we first bound the average when a single
input is uniform in a Gowers norm. The main issue is that a rotation
has very few independent variables compared with the number of
points. We allow each point except the distinguished one to miss
just one angular variable, and concatenate the resulting boxes
after rotation. The structured inputs then live on nilmanifolds.
An identity for ordinary polynomials will let us factor their joint
maps for all the admissible shapes at once. The last step uses
recurrence only after the modulus of continuity has become independent
of the functions and the torus. In particular, regularizing the
original set at a fixed spatial resolution would not suffice.

\section{Rotations and uniformity norms}\label{sec:boxes}

\subsection{Fitting the angular variables}
Fix a distinguished point of $P_Q$, translate it to the origin,
and write $z_i$ for the remaining $k-1$ points. We first construct
the isometries that will allow repeated Cauchy--Schwarz.

\begin{lemma}\label{lem:cover}
There are affine functions $\ell_h(z)=1+a_h^\top z$ and positive
numbers $r_h$ such that every $z_i$ is a zero of some $\ell_h$ and
\begin{equation}\label{eq:cover}
 \copyeq{H=I-sum_h r_h^2 a_h a_h^T is positive semidefinite, 2m+rank H <= n_*(P)}{
 H=I-\sum_{h=1}^m r_h^2a_ha_h^\top\succeq0,\qquad
             2m+\rank H\le n_*(P).}
\end{equation}
Over a compact set of shapes the radii can be kept in one compact
subinterval of the positive axis.
\end{lemma}

\begin{proof}
Take a minimizing $b$ in \eqref{eq:dimension}, let $E$ index the
remaining points and put
\[
 e=\max_{S\subset E}\big(|S|-b\dim\Span\{z_i:i\in S\}\big)\le e_b.
\]
Here and below a subset in a maximum may be the whole set. The
inequality follows by adjoining the origin. We need the following
linear case of matroid partition~\cite{Edmonds}. The points can
be partitioned into at most $b$ independent sets and $e$ unused
vectors. To see this, in $(\R^d)^{\oplus b}\oplus\R^e$ consider
$V_i=(\R z_i)^{\oplus b}\oplus\R^e$. The sum for any set of indices
has dimension at least its cardinality. Thus we can select
independent representatives, one from each $V_i$. Indeed, induct
on the number of indices. If a nonempty proper subfamily has equality,
select there first, then divide out its sum. Otherwise divide by a
line generated by any nonzero representative for the first index.
In both cases the remaining dimension inequalities hold in the
quotient, and the one-index case is immediate. Expand the nonzero
exterior product of the representatives in the indicated summands.
A nonzero term gives the desired independent sets and at most $e$
unused vectors. Fewer are impossible by the definition of $e$.

Write $D_1,\ldots,D_l$ for the nonempty independent sets. There is
at least one, since $b\ge1$ and all the vectors are nonzero.
Any two of the $z_i$ are independent, as the sphere through zero
cannot contain three collinear points. Any independent set has a
unique normal in its span taking value $-1$ on every member.
If $e$ is even, pair the unused points, and take the normals of
the $D_i$ and of these pairs. For $S=\sum_h a_ha_h^\top$ set
$r_h^2=1/\lambda_{\max}(S)$. The rank in \eqref{eq:cover} is at
most $d-1$, so the dimension used is at most $d+2l+e-1$.

If $e$ is odd, pairing all but one unused vector and using one
more circle would cost one dimension too many with a single
rank drop. We arrange a second rank drop. Reserve one unused
vector $z$. By minimality of $e$
it is in the span of $D_1$. We may arrange, exchanging it with a
member of $D_1$ if necessary, that it is not parallel to the normal
of $D_1$. Indeed the unique minimal dependence in $D_1\cup\{z\}$
has support $I$ of size at least three, and any member of $I$
can be the reserved vector. If all choices failed, each member
would have the same nonzero inner product with every other member.
By symmetry these products are a single number $c\ne0$. Write
$\sum_{i\in I}\gamma_i z_i=0$ with every $\gamma_i\ne0$. On the
sphere through zero, $|z_i|^2$ is a linear function of $z_i$, so
$\sum\gamma_i|z_i|^2=0$. Taking inner products gives
\[
 \gamma_i(|z_i|^2-c)=-c\sum_{j\in I}\gamma_j.
\]
Summation gives $\sum\gamma_i=0$, then $|z_i|^2=c$ for all $i$,
which makes all the points equal.

Pair the other unused vectors. Give the normal of $D_1$ weight
one and the other normals, including those for pairs, a sufficiently
small common positive weight. For their weighted sum $S$ of outer
products the top eigenvalue is simple and its eigenline does not
contain $z$. Divide the weights by that eigenvalue to obtain $r_h^2$.
Thus $H_1=I-S/\lambda_{\max}(S)$ has rank $d-1$ and
$w=z^\top H_1z>0$. Use the last normal $-H_1z/w$ with squared
radius $w$. This subtracts $H_1zz^\top H_1/w$ from $H_1$, a
rank-one orthogonal projection between the two factors $H_1^{1/2}$.
The new rank is $d-2$ and the dimension used is again $d+2l+e-1$.

All independences persist under invertible affine deformation,
as do the underlying linear relations based at the distinguished
point. The strict conditions on the eigenline and on $w$ persist
locally. The same choices of groups and weights before normalization
therefore work locally with continuous positive radii. A finite
cover proves the last assertion.
\end{proof}

\subsection{From missing variables to boxes}
For probability measures $\mu_h$ on a torus let $\nu_h$ denote the
law of the difference of two independent samples from $\mu_h$.
Set
\begin{equation}\label{eq:box}
 \copyeq{norm(f,box(mu_1,...,mu_m))^(2^m)=integral E_x product_(omega in {0,1}^m) conj^(weight omega) f(x+sum_h omega_h u_h) product_h d nu_h(u_h)}{
 \|f\|_{\square(\mu_1,\ldots,\mu_m)}^{2^m}
 =\int \E_x\prod_{\omega\in\{0,1\}^m}
   \cC^{|\omega|} f\Big(x+\sum_h\omega_h u_h\Big)
                  \prod_h\dd\nu_h(u_h),
 }
\end{equation}
where $\cC$ is complex conjugation. Integration in one of the
directions and in $x$ gives an average of absolute squares.
When the $\mu_h$ are Haar, this is the $2^m$-th power of the
Gowers norm $U^m(Z)$ (a seminorm for $m=1$).

Write $H=B^\top B$ with $\rank H$ rows in $B$. For independent
uniform vectors $v_h\in S^1$, the affine map
\[
        z\longmapsto Bz\oplus\bigoplus_{h=1}^m r_h v_h\ell_h(z)
                       =:F_v(z)
\]
preserves distances by \eqref{eq:cover}. Pad by zeros up to dimension
$n$. For each $v$, using $x+RF_v(z)$ with $R$ uniform on $O(n)$
gives the desired integral, since $RF_v(0)$ is absorbed in $x$.
Average in $v$ as well. Before absorbing this translation, each
factor other than the distinguished one misses one variable $v_h$.
Assign it to such an $h$. At fixed $x,R$, apply Cauchy--Schwarz in
all variables except $v_1$, removing the product assigned to $1$
and doubling $v_1$. For each successive $h$, all copies of the
factors assigned to $h$ still miss $v_h$. After $m$ applications
only the distinguished function $f$ remains. Jensen in $x,R$ and
translation by the first sample now give
\begin{equation}\label{eq:boxbound}
 \copyeq{abs(C_Z(Q;f))^(2^m) <= E_R norm(f,box(mu_(R,1),...,mu_(R,m)))^(2^m)}{
 |C_Z(Q;\mathbf f)|^{2^m}
 \le \E_R\|f\|_{\square(\mu_{R,1},\ldots,\mu_{R,m})}^{2^m},
 }
\end{equation}
where $\mu_{R,h}$ is uniform on the rotated circle of radius $r_h$
in the $h$-th plane, projected to $Z$.

The difference of two samples in a plane has area density
\[
    \frac{\one_{0<|u|<2r}}{\pi^2|u|\sqrt{4r^2-|u|^2}} .
\]
This follows from the length $2r|\sin(\theta/2)|$ with $\theta$
uniform and the uniform direction. For $m=1$, averaging over $R$
therefore gives an $L^1$ density in $\R^n$, and a compact family
in $L^1$ as $r$ ranges in a compact interval away from zero. This
remains true after periodization. The Fourier coefficients tend
uniformly to zero off finite sets. Parseval and
$\sup_\xi|\widehat f(\xi)|\le\|f\|_{U^2}$ show that the right side
of \eqref{eq:boxbound} tends uniformly to zero on a fixed torus
as $\|f\|_{U^2}\to0$.

For $m\ge2$, replace each circle law in the box by uniform measure
on a sufficiently large fixed square in the same rotated plane.
Write $\sigma_{R,h}$ for the new measure. Its difference density is
bounded below on the support of the old difference law before
projection. By uniform integrability the old law is bounded above
by a constant times the new one plus a positive measure of
arbitrarily small mass. To apply this comparison, fix just one
$u_h$ and integrate in the other differences and $x$. The result
is a nonnegative box power of
$f\,\overline{f(\,\cdot+u_h)}$ of order $m-1$, at most one.
Thus we can replace one law at a time, choosing each error small
after the preceding constants are known. In particular,
\begin{equation}\label{eq:squarebound}
 \copyeq{abs(C_Z(Q;f))^(2^m) <= eps + C_eps E_R norm(f,box(sigma_(R,1),...,sigma_(R,m)))^(2^m)}{
 |C_Z(Q;\mathbf f)|^{2^m}\le
 \eps+C_\eps\,\E_R\|f\|_{\square(\sigma_{R,1},\ldots,\sigma_{R,m})}^{2^m}.
 }
\end{equation}
The integrand before the other directions are integrated need not
be nonnegative.

\subsection{Concatenation}
Here is the precise qualitative bound we need.

\begin{lemma}\label{lem:uniform}
For fixed $Z$ of dimension at least $n_*(P)$ and a compact set of
shapes as above, some integer $s\ge2$ has the following property.
If one input tends to zero in $U^s(Z)$ and all inputs are 1-bounded,
then $C_Z$ tends to zero uniformly in the shapes and the other
inputs. In all dimensions at least $2d+2m_0$ one may use the same order
\begin{equation}\label{eq:order}
 \copyeq{m_0=max(2,k-1), s=m_0^(2^ceil(log_2(2m_0)))}{
    m_0=\max(2,k-1),\qquad s=m_0^{\,2^{\lceil\log_2(2m_0)\rceil}} .}
\end{equation}
Only the order in this last assertion is uniform in the dimension.
\end{lemma}

\begin{proof}
A box direction $D$ will mean the push-forward of uniform measure
on $[-1,1]^r$ by a linear map followed by projection to $Z$.
A sum of directions means convolution, and $\tau D$ uses the
parameter interval $[-\tau,\tau]$. For continuous families indexed
by a compact probability space, the qualitative Bessel inequality
of Tao and Ziegler~\cite[Theorem 1.24]{TZ} gives, with independent
indices $\alpha,\beta$,
\begin{equation}\label{eq:tz}
 \copyeq{E_(alpha,beta) norm(f,box(tau D_(alpha,i)+tau D_(beta,j): i,j=1,...,u)) < tau implies E_alpha norm(f,box(D_(alpha,i): i=1,...,u)) <= c_(r,u)(tau) -> 0 as tau -> 0+}{
 \begin{aligned}
 &\E_{\alpha,\beta}
  \|f\|_{\square(\tau D_{\alpha,i}+\tau D_{\beta,j})_{1\le i,j\le u}}
       <\tau\\
 &\hspace{22mm}\Longrightarrow\quad
 \E_\alpha\|f\|_{\square(D_{\alpha,i})_{1\le i\le u}}
     \le c_{r,u}(\tau),\qquad c_{r,u}(\tau)\longrightarrow0
                  \quad(\tau\downarrow0).
 \end{aligned}
 }
\end{equation}
Here the parameter ranks are at most $r$. To pass from the finite
form in that theorem, approximate the index law by equal-weight
finite samples and each interval by $l/N$, $|l|\le N$, with
$|l|\le\tau N$ for its contraction. These are coset progressions
with the trivial subgroup, with multiplicities retained. At each
finite stage the translations generate a countable abelian group
acting on $Z$. For fixed $f$ the integral in $x$ of any translated
product is continuous in all the translations by $L^1$ continuity.
This proves convergence on both sides, including the roots.
Strict inequality on the left allows the approximation to depend
on $f$.

Start with the squares in \eqref{eq:squarebound}. At each step
replace a list by all pair sums in \eqref{eq:tz}, with two
independent lists and a fixed positive contraction. After $a$
steps the list has $m^{2^a}$ directions. Each is a sum from
$2^a$ independent rotations, one plane for each rotation.
As soon as $2\cdot2^a\ge n$ every resulting parameter map has
full rank almost surely. This follows successively from the
almost sure transversality of a random plane to a fixed subspace.
The directions need not be independent of one another.

For any such sample each terminal law, hence its difference law,
has bounded density on $Z$. Indeed, condition on all but $n$
independent columns of the parameter map, use the linear change
of variables and periodize a bounded set. Comparing one direction
at a time with Haar by the positivity used in
\eqref{eq:squarebound} bounds the terminal box power by a
sample-dependent constant times $\|f\|_{U^{m^{2^a}}}^{2^{m^{2^a}}}$.
Thus the terminal mean of norms tends to zero by bounded
convergence, for every fixed choice of positive contractions.
Keep the earlier contractions fixed and apply \eqref{eq:tz}
backwards with any fixed sufficiently small last contraction.
The limsup is bounded by $c_{r,u}(\tau)$, hence is zero. Repeat
to return to the first list. Since all norms are at most one, the
same holds for their powers. There are only finitely many possible
list sizes and we may take the largest order by monotonicity of
the Gowers norms. This proves the first assertion.

For the last assertion take one affine function per remaining
point, duplicating one when necessary to obtain $m_0$. Take the
radii small so $H$ has full rank. Replace every plane in $F_v$
by a space of dimension $q=\lfloor(n-d)/m_0\rfloor\ge n/(2m_0)$,
using its unit sphere. The difference law is absolutely continuous
since the difference map has surjective differential away from
parallel pairs. Truncation and comparison with a cube work as
before. Now $q2^a\ge n$ for $a=\lceil\log_2(2m_0)\rceil$, giving
\eqref{eq:order}.
\end{proof}

\section{Polynomial identities on rigid copies}\label{sec:poly}

The next result detects all polynomial phases that are constant
on the copies at one scale. Work over $\C$, with the bilinear
extension of the real dot product. For $n\ge\max(d,2)$ put
\[
 \rho(z)=\sum_{i=1}^n z_i^2,\qquad
 V_j(P)=\{(h(p_i))_i:\deg h\le j\}\subset\C^k,\qquad
 L_j(P)=V_j(P)^\perp .
\]
An isometric embedding of the affine span is implicit. Fix a basis
$Y_{b,\nu}$ of the homogeneous harmonic polynomials of degree $b$,
taking $Y_{0,1}=1$. For a list of polynomials on $\R^n$ write
\begin{equation}\label{eq:fischer}
 \copyeq{(q_i(z))_(i=1 to k)=sum_(a,b,nu) c_(a,b,nu) rho(z)^a Y_(b,nu)(z)}{
 (q_i(z))_{i=1}^k
       =\sum_{a,b,\nu} c_{a,b,\nu}\,\rho(z)^a Y_{b,\nu}(z).
 }
\end{equation}
This decomposition is unique. In the monomial inner product with
squared norms $\alpha!$, multiplication by $\rho$ is adjoint to
the Laplacian. Thus homogeneous polynomials split orthogonally into
harmonics and multiples of $\rho$, and one iterates.

\begin{theorem}[Polynomial kernel]\label{thm:kernel}
If $P$ is spherical, then
\begin{equation}\label{eq:kernel}
 \copyeq{sum_i q_i(x+R p_i)=0 for all x,R iff c_(a,b,nu) in L_(a+b)(P) for all a,b,nu}{
 \sum_i q_i(x+Rp_i)\equiv0
   \quad\Longleftrightarrow\quad
 c_{a,b,\nu}\in L_{a+b}(P)\quad\text{for all }a,b,\nu .}
\end{equation}
The left side ranges over all translations and orthogonal maps.
For a constant sum only the condition on the constant coefficient
changes, to equality of its coordinate sum with that constant.
\end{theorem}

\begin{proof}
Recentring $P$ does not change either condition. With the centre at
zero and common radius $r$, the expression
$\rho(x+Rp_i)=\rho(x)+r^2+2x\cdot Rp_i$ is affine in $p_i$.
Each term in \eqref{eq:fischer} therefore uses evaluation degree
at most $a+b$. This proves sufficiency.

For necessity we first recover every scale from a single scale.
Rescale the points to have radius one and replace each $q_i(z)$
by $q_i(rz)$, which preserves the coefficient conditions. Write
\[
 \sum_i q_i(x+tRp_i)=\sum_{j\ge0}t^j F_j(x,R),\qquad
 F_j(x,R)=\sum_i\frac{\partial_{Rp_i}^j q_i(x)}{j!}.
\]
Let $\mathcal L$ be the sum of squares of the infinitesimal
coordinate-plane rotations acting on the left on $R$. On a
polynomial in $w=Rp_i$ this is
$\rho(w)\Delta_w-(w\cdot\partial_w)^2-(n-2)w\cdot\partial_w$,
by expanding the squares. Thus
\begin{equation}\label{eq:radialrec}
 \copyeq{(j(j+n-2)+L) F_j=Delta_x F_(j-2), F_(-1)=F_(-2)=0}{
 (j(j+n-2)+\mathcal L) F_j=\Delta_x F_{j-2},
                       \qquad F_{-1}=F_{-2}=0 .
 }
\end{equation}
The decomposition in $w$ puts $F_j$ in the sum of eigenspaces
with eigenvalues $-\ell(\ell+n-2)$ for
$\ell=j,j-2,\ldots\ge0$. For each $\ell$, \eqref{eq:radialrec}
expresses the component of $F_{\ell+2a}$ there as a scalar
multiple of $\Delta_x^a$ of the component of $F_\ell$. Since
$\sum F_j=0$, the latter is killed by a polynomial in $\Delta_x$
with constant term one. This operator is invertible on polynomials
of bounded degree. The eigenvalues are distinct, also when $n=2$,
so every $F_j$ vanishes.

Let $A,B\in O(n)$ vary independently in $R=AR_{12}(\theta)B$.
The extreme Fourier coefficients of $R_{12}(\theta)$ are half
the rank-one matrices with column $e_1\pm\mathrm i e_2$ and row
$(e_1\mp\mathrm i e_2)^\top$. Taking frequency $j$ in $F_j$
therefore gives
\[
       \sum_i(\partial_u^j q_i)(x)(v\cdot p_i)^j=0
       \qquad(\rho(u)=\rho(v)=0).
\]
Indeed a nonzero null vector has orthogonal real and imaginary
parts of equal length, and scaling is harmless. For $j=0$ use
$F_0=0$. The powers $(v\cdot z)^j$ for null $v$ span the degree
$j$ harmonics. To verify this, a homogeneous polynomial orthogonal
to these powers vanishes on the null cone and is divisible by
$\rho$. Divide in the last variable and evaluate the linear
remainder at both roots for a dense open set of the other
variables. The assertion follows by the orthogonal decomposition
above. On the unit sphere, harmonics of degrees through $m$
therefore span all evaluations of degree at most $m$. Applying
$\partial_u^{m-j}$ yields
\begin{equation}\label{eq:nulltest}
 \copyeq{sum_i h(p_i) partial_u^m q_i(x)=0 for deg h <= m and rho(u)=0}{
 \sum_i h(p_i)\partial_u^m q_i(x)=0
                  \qquad(\deg h\le m,\ \rho(u)=0).
 }
\end{equation}

Separate by homogeneous degree $D$ in the $q_i$, which gives
degree $D-m$ in \eqref{eq:nulltest}. Induct on $a$ in increasing
order with $2a+b=D$, subtracting terms already treated by
sufficiency. Set $m=D-a=a+b$. Since
$\rho(x+tu)=\rho(x)+2t x\cdot u$, all remaining terms with higher
radial exponent have degree below $m$ in $t$. At degree $m$
we get
\[
 (2x\cdot u)^a\sum_\nu
       \big\langle h(P),c_{a,b,\nu}\big\rangle Y_{b,\nu}(u)=0 ,
\]
where the pairing is bilinear. Take $x\cdot u\ne0$ for each
nonzero null $u$. A harmonic polynomial vanishing on the null
cone is zero by the same divisibility argument. This proves every
required orthogonality. Subtracting a constant from one polynomial
settles the constant case.
\end{proof}

Two consequences will be used. First, $V_j$ is unchanged by an
invertible affine map, so the kernel and all constant values are
common to the whole cone \eqref{eq:shape}. Second, restriction
along an isometric embedding $W:\R^n\to\R^N$ maps the identity
space in dimension $N$ onto that in dimension $n$, without
increasing the degree in either the restriction or the lift.
In fact $\rho^a Y_b$ lifts to
$\rho_N(z)^aY_b(W^\top z)$, whose harmonic factor is still harmonic.
In the other direction, decompose each restricted harmonic into
$\rho^jY'_{b-2j}$. The indices $a+b-j$ require only a subspace
of the original test polynomials. Both statements apply component
by component to vector-valued identities.

\section{Structured functions on real tori}\label{sec:nil}

Throughout, a nilmanifold will be written $G/\Gamma$, with points
written $g\Gamma$, where $G$ is a connected simply connected nilpotent Lie
group and $\Gamma$ is a discrete cocompact subgroup. Exponential
coordinates identify $G$ with $\frg$ and multiplication is given
by the finite Baker--Campbell--Hausdorff formula. For the cube
structure of degree at most $s-1$ we use a filtration by connected
closed groups $G=G_0=G_1\supseteq\cdots\supseteq G_s=\{1\}$,
with $[G_i,G_j]\subseteq G_{i+j}$ and with compatible lattices.
The lower central series will be denoted by superscripts
$\frg^1=\frg$, $\frg^{i+1}=[\frg,\frg^i]$.

\begin{lemma}[Torus approximation]\label{lem:inverse}
On a fixed real torus $Z$, for every integer $s\ge2$ and
$\eta>0$, each 1-bounded Borel $f$ admits a 1-bounded approximation
\begin{equation}\label{eq:inverse}
 \copyeq{v(y)=J(exp(Ty) Gamma), norm of f-v in U^s(Z) < eta}{
       v(y)=J(\exp(Ty)\Gamma),\qquad
              \|f-v\|_{U^s(Z)}<\eta .}
\end{equation}
Here $T:\R^n\to\frg$ is linear with commuting image,
$\exp(T\Lambda)\subseteq\Gamma$, and the filtered nilmanifold
has degree at most $s-1$. There is a finite list of possible
nilmanifolds, with compact families of continuous 1-bounded
functions $J$, for fixed $s,\eta$. There is no bound on $T$.
\end{lemma}

\begin{proof}
We specify how the inverse theorem enters, in particular the
connectedness of its target. Use Candela and Szegedy
\cite[Definitions 1.2--1.4 and 5.1, Theorems 1.10 and 5.2]{CS}
with order $s-1$. The torus with its ordinary additive cubes is
itself a compact finite-rank coset nilspace. For a 1-bounded
function whose $U^s$ norm is at least $\eta/2$ we obtain correlation
at least $c(s,\eta)>0$ with $F\circ\phi$, where $\phi$ is a
continuous cube morphism and $F$ is a 1-bounded function of bounded
Lipschitz norm. If necessary one projects the outer function onto
the closed unit disc, which does not change the 1-bounded composition.
We can choose the target to be toral. Indeed,
for each complexity bound $m$ the list is finite. For each target
whose $(s-1)$-cube space is disconnected, separate it into two
nonempty clopen sets. The cube measure has full support by the compact bundle construction
in \cite[Section 2.2]{Candela}. It has
positive weak distance from the compact union of the two spaces of
probabilities supported on the respective sets. Prescribe the
balance function at $m$ smaller than all these distances and than
$1/(s-1)$, before applying the inverse theorem. A continuous image
of the connected torus cube space lies on just one side of such
a separation, so these targets are excluded. Theorem 1.10 gives
torality. By Candela~\cite[Theorem 2.9.17 and Remark 2.9.18]{Candela}
we can use the filtered nilmanifolds just described. Continuous
identifications on this finite list preserve equicontinuity of
the outer functions.

Lift the map on $\R^n$ to a continuous $g:\R^n\to G$. For the
$s$-cube group $H$ in $G^{\{0,1\}^s}$ one has
\[
 \Lie H=\sum_{S\subseteq[s]}
          \Big(\prod_{i\in S}\omega_i\Big)\otimes\Lie G_{|S|}.
\]
Indeed the displayed space is bracket closed by the filtration
and multiplication of face indicators. Its exponential is closed.
The upper face groups generate it since the differential of their
product at the identity is onto, and arbitrary faces give the same
group by inclusion-exclusion within a one-parameter subgroup.
On any additive cube the lifted tuple is in $H\Gamma^{\{0,1\}^s}$.
Its image in the left quotient by $H$ varies continuously in all
cube parameters and takes only countably many values. It is constant
and hence trivial by the constant cubes. Taking logarithms gives
zero $s$-fold differences of $\log g$, since $\Lie G_s=0$.
Convolution with a smooth approximate identity and differentiation
in the increments show that $\log g$ is an ordinary polynomial of
degree at most $s-1$.

For a period basis $\lambda_j$, continuity gives
$g(y+\lambda_j)=g(y)\gamma_j$ with fixed $\gamma_j\in\Gamma$.
The $\gamma_j$ commute, as do their logarithms by nilpotence of
the adjoint maps. Set $T\lambda_j=\log\gamma_j$. Then
$g(y)\exp(-Ty)$ is periodic with polynomial logarithm, hence
constant. We may choose $g(0)$ in a fixed compact set of
representatives by right multiplication by a lattice element.
Absorb left translation by $g(0)$ in $F$. The outer functions
still form a relatively compact family.

Finally start with $v=0$. If $\|f-v\|_{U^s}\ge\eta$, apply the
correlation conclusion to $(f-v)/2$ and adjust a phase to obtain
a test $\psi$ with $\Re\langle(f-v)/2,\psi\rangle\ge c$. Add
$c\psi$ to $v$ and project pointwise to the closed unit disc.
This decreases the squared $L^2$ error by at least $c^2$, since
projection cannot increase the distance to $f$. After boundedly
many steps, taking products of the targets and closures of the
outer families gives \eqref{eq:inverse}.
\end{proof}

Two features of this lemma are useful. First, for each prescribed
accuracy we can select an approximation measurably from the input
in $L^1$ since the possible $T$ are countable by their values on periods,
and one can take countable dense outer families and start with a
strictly smaller tolerance. The norm test is Borel by telescoping
the cube integral. Second, after restriction to a linear subspace
the period condition may be lost, but the maps are still cube
morphisms on the real vector space. We record the relevant testing
statement.

\begin{lemma}[Local testing]\label{lem:testing}
Let uniformly bounded $w_j$ be supported on a fixed ball, extended
by zero to a fixed cubic torus of side greater than ten times its
radius, with $\|w_j\|_{U^s}\to0$. Let
$\Phi_j(y)=\exp(T_jy)\Gamma$ on $\R^n$ for one of the filtered
targets above, with commuting linear images but no period assumption.
For every continuous test $J$ on the closed ball times the target,
\[
 \copyeq{integral w_j(y) J(y,Phi_j(y)) dy tends to 0}{
              \int w_j(y)J(y,\Phi_j(y))\dd y\longrightarrow0.}
\]
Finite products of fixed targets are allowed.
\end{lemma}

\begin{proof}
Add $s$ independent increments in a sufficiently small fixed box
about zero. There is no wrap-around at any vertex of interest.
On the compact set of such bounded additive cubes coupled with
nilmanifold cubes, all vertices except the initial one determine
that vertex continuously. For the Euclidean component this follows
by the alternating sum, and for the target by cube uniqueness in
degree at most $s-1$ and compactness. Stone--Weierstrass therefore
approximates the test uniformly by sums of products of continuous
functions of the other vertices. Extend the resulting vertex
functions boundedly on the fundamental cube. Approximate the box
densities of the increments in $L^1$ by trigonometric polynomials.
Each character of an increment can be written as a character at a
neighbouring vertex times its conjugate at the initial vertex.
The cube Cauchy--Schwarz inequality bounds each term by a constant
times $\|w_j\|_{U^s}$, since modulation preserves this norm for
$s\ge2$. Both approximation errors can be made arbitrarily small.
\end{proof}

\section{Equidistribution with real analytic parameters}\label{sec:equi}

We prove the qualitative form needed for rotation parameters. No
rate of escape of the coefficients is assumed. Call a connected
subgroup $K$ of $G$ rational if $K\cap\Gamma$ is cocompact in $K$.
Write $\bar K=K/(K\cap\Gamma)$ and $m_{\bar K}$ for its invariant
probability. A horizontal character means a real homomorphism
$\chi:G\to\R$ with $\chi(\Gamma)\subseteq\Z$. We also use $\chi$
for its differential in exponential coordinates.

\subsection{Lattices}
Here are the lattice facts used below. The real span of $\log\Gamma$
is invariant under $\Ad\gamma$, hence under its logarithm
$\operatorname{ad}(\log\gamma)$ by nilpotence. It is a subalgebra.
Its image in the abelianization is all, since otherwise a nonzero
linear functional would induce a surjection from the compact
$G/\Gamma$ onto $\R$. If the span is $\frh$, then
$\frg=\frh+\frg^2$ implies successively
$\frg=\frh+\frg^l$ by taking brackets. Thus the span is $\frg$.
In particular horizontal characters are countable, as are rational
connected subgroups, by applying the same argument inside each.

Let $Z_0$ be the centre. Its Lie algebra exponentiates onto it.
The lattice projects discretely to $G/Z_0$: if $z_j\gamma_j\to1$
with $z_j$ central, conjugation by $\gamma_j$ eventually fixes
each of finitely many lattice elements whose logarithms span
$\frg$, by discreteness. Thus $\gamma_j$ is eventually central.
Cocompactness passes to the quotient, and the fibre $Z_0/(Z_0\cap
\Gamma)$ is a compact torus. More generally a connected normal
subgroup with cocompact lattice intersection gives discrete
projection of $\Gamma$, since correcting elements in the subgroup
can first be reduced to a compact set modulo that lattice. In
particular this applies to the connected kernel of a character
of the central torus, lifted as a linear hyperplane in the centre.
Every nontrivial $G$ has a nonzero horizontal character, by using
the dual lattice in the abelian case and induction on the quotient
by the centre otherwise. The kernel of a horizontal character is
connected and rational: $\chi(\Gamma)$ is discrete, so its fibre
over zero modulo $\chi(\Gamma)$ is compact. These arguments also
apply with rational subgroups in place of $G$.

\begin{lemma}[Rational subgroups]\label{lem:lattices}
The space $\frg_{\mathbb Q}=\Span_{\mathbb Q}\log\Gamma$ is a
rational form of $\frg$. A connected subgroup is rational precisely
when its Lie algebra has a basis in this form. In particular,
intersections and coordinate projections of rational connected
subgroups of products are rational. The quotient by a rational
connected normal subgroup has the projected lattice and rational form.
\end{lemma}

\begin{proof}
First, $\frg_{\mathbb Q}$ is closed under brackets by the same
adjoint argument as above, since the logarithm of a unipotent
operator is a polynomial with rational coefficients. For every
$Y\in\frg_{\mathbb Q}$ there is an integer $m\ge1$ with
$\exp(mY)\in\Gamma$. To see this, work in the rational Lie algebra
generated by finitely many logarithms expressing $Y$, with the
Baker--Campbell--Hausdorff product. Induct on its nilpotency class.
In the abelian case clear denominators. Modulo the last nonzero
lower central term, some multiple of $Y$ is a group word in the
generators. The error is a rational combination of brackets of
length equal to the class. These are central and agree with the
corresponding iterated group commutators, since longer terms
vanish. Taking a further power clears these denominators as well.

We can choose a real basis in $\log\Gamma$ spanning
$\frg_{\mathbb Q}$ over $\mathbb Q$. Indeed, lift such a
basis inductively from $G/Z_0$ and adjoin a basis of the central
lattice. For $X\in\log\Gamma$ subtract a rational combination
$Y$ of the lifts so that $X-Y$ is central. By the power assertion,
$\exp(m(X-Y))=\exp(mX)\exp(-mY)$ lies in the central lattice
for some $m\ge1$. This proves the claim, with the abelian case
immediate.

For a rational subgroup, apply the real span argument to its
lattice. Conversely, given a rational basis of a subalgebra, take
one adapted to its own lower central series, whose terms are
rational by the bracket formula. Scale the vectors so that their
exponentials belong to $\Gamma$. In exponential coordinates, right
multiplication by integer powers of these elements reduces the
coordinates of each successive layer to $[0,1]$ without disturbing
earlier layers. This gives a compact set of representatives.
Intersections, images and quotients now follow by rational linear
algebra in exponential coordinates and the discreteness argument
above.
\end{proof}

\begin{lemma}[Analytic parameters]\label{lem:equi}
Let $\Omega$ be a connected real analytic manifold with an
absolutely continuous probability $\nu$ in local coordinates.
Let $B_j:\Omega\to\frg$ belong to a fixed finite-dimensional real
space of analytic maps. Suppose for every nonzero horizontal
character
\begin{equation}\label{eq:escape}
 \copyeq{norm of chi B_j modulo constants tends to infinity}{
             \|\chi B_j\bmod\R\|\longrightarrow\infty}
\end{equation}
in the corresponding finite-dimensional quotient. Then the laws
of $(z,\exp B_j(z)\Gamma)$ for $z$ of law $\nu$ converge weakly
to $\nu\otimes m_{G/\Gamma}$.
\end{lemma}

\begin{proof}
Use induction on $\dim G$, the zero-dimensional case being immediate.
Disintegrate a subsequential limit as $\nu(\dd z)\mu_z$. Projection
to any of the lower-dimensional central quotients described above
preserves \eqref{eq:escape} by pullback of characters. In particular
$\mu_z$ projects to Haar probability modulo the centre for almost
all $z$. Write $Y=G/\Gamma$ and $T=Z_0/(Z_0\cap\Gamma)$. For
$F\in C(Y)$ let
\[
 F_\xi(y)=\int_T\overline{\xi(t)}\,F(ty)\dd t,\qquad \xi\in\widehat T.
\]
If $\dim Z_0\ge2$, each nonconstant component factors through
the quotient by a positive-dimensional rational central
hyperplane. Its integral against $\mu_z$ is zero by induction.
Together with the constant component this determines $\mu_z$ by
uniform Fej\'er approximation in the central torus. All the
characters and required dense families of tests are countable.

Suppose now $\dim Z_0=1$. We first show that $\mu_z$ is invariant
under some nontrivial one-parameter subgroup for almost every
$z$. Work in a connected coordinate chart with compact subboxes.
Put $g_j=\exp B_j$ and
\[
                A_{j,l}(z)=(\partial_l g_j)g_j^{-1}.
\]
These right logarithmic derivatives belong to a fixed
finite-dimensional space of analytic functions by the finite
bracket formula for the differential of the exponential. Their
joint norm $M_j$ there tends to infinity: application of any fixed
nonzero horizontal character gives the ordinary differential of
$\chi B_j$, and restriction followed by differentiation is injective
modulo constants by analyticity. On a further subsequence some
$A_{j,l}/M_j$ converges locally uniformly to an analytic $V$ not
identically zero. Then
\[
 g_j(z+t e_l/M_j)g_j(z)^{-1}\longrightarrow\exp(tV(z))
\]
locally uniformly for bounded $t$, by the differential equation
for the left side with initial value one. Translating the parameter
by $t e_l/M_j$ costs $o(1)$ against a compactly supported test by
$L^1$ translation continuity of its weighted density. Testing the
joint weak limit therefore gives invariance of $\mu_z$ under
$\exp(tV(z))$, first for rational and then all real $t$.
The zero set of $V$ is null. A countable cover suffices, since the
joint limit has already been fixed.

For such $z$ the functional $F\mapsto\int F_\xi\dd\mu_z$ is bounded
on $L^2(m_Y)$, even though $\mu_z$ need not initially be absolutely
continuous. Indeed $|F_\xi|^2$ descends modulo $T$, so
\[
 \left|\int F_\xi\dd\mu_z\right|^2
     \le\int |F_\xi|^2\dd m_Y\le\|F\|_{L^2(m_Y)}^2 .
\]
Its representing vector in the left regular action on $Y$ is
fixed by $\exp(tV(z))$ since central projection commutes with that
action. Any such vector is fixed by a nontrivial central flow.
To see this set $V=V(z)$. Unless $V$ is central, take the largest
$l$ with $[V,\frg^l]\ne0$ and $W\in\frg^l$ with $V'=[V,W]\ne0$.
Then $[V,V']=0$, and
\[
  \exp(tV)\exp(uW/t)\exp(-tV)=\exp(uW/t+uV')\to\exp(uV').
\]
By unitarity and strong continuity the vector is fixed by this
limit. Iterating moves strictly down the lower central series
with nonzero vectors and eventually reaches the centre. Its
dimension is one. For $\xi\ne1$ a central-invariant functional
on this Fourier component is zero. Again all central components
are determined, proving the claim.
\end{proof}

\section{One factorization for all shapes}\label{sec:descent}

Call a map $a:\R^n\to G$ admissible if
$\log a(y)=\sum_{l\ge1}q_l(y)$ with $q_l$ homogeneous of degree $l$
taking values in $\frg^l$. These maps form a finite-dimensional
nilpotent group under pointwise multiplication. In particular they
take zero to the identity. We always use the lower central series
of the given ambient group for this definition.

\begin{proposition}\label{prop:descent}
Suppose $n>d$ and let $T_j:\R^n\to\frg$ be linear with commuting
image. After passage to a subsequence there are admissible maps
$a_j$ converging in coefficients to $a$, and rational connected
groups $K\le G$, $H\le G^k$ with
\begin{equation}\label{eq:diag}
 \copyeq{diagonal K contained in H contained in K^k}{\diag K\le H\le K^k,}
\end{equation}
such that, writing $\exp(T_jy)=a_j(y)b_j(y)$,
\[
         (b_j(x+UQ^{1/2}p_i))_i\in H
                 \qquad\text{for every }x,U,\ Q\in\Sigma(P).
\]
For any converging sequence $Q_j\to Q$ inside the cone, with any
fixed absolutely continuous law of $x,U$, one has
\begin{equation}\label{eq:joint}
 \copyeq{(x,U,(exp(T_j y_ij) Gamma)_i) converges in law to (x,U,(a(y_i) u_i)_i), u Haar on H bar}{
 (x,U,(\exp(T_j y_{ij})\Gamma)_i)
        \ \Longrightarrow\ (x,U,(a(y_i)u_i)_i),}
\end{equation}
where $y_{ij}=x+UQ_j^{1/2}p_i$, $y_i=x+UQ^{1/2}p_i$ and $u$ has law
$m_{\bar H}$ independently. The one-point limit for any absolutely
continuous law of $y$ is $(y,a(y)v)$ with independent $v$ of law
$m_{\bar K}$.
\end{proposition}

\begin{proof}
Start with $H=G^k$, $b_j(y)=\exp(T_jy)$ and $a_j=1$.
At any stage let $\cV$ be the real vector space of logarithms $q$
of admissible maps such that $(q(x+UQ^{1/2}p_i))_i$ is in $\frh$
for every $x,U,Q$. It is important that the \emph{same} polynomial
is used at every vertex. For a horizontal character $\chi$ of
$H$, extend its differential linearly to $\frg^k$ and define
\[
 \cL_{Q,\chi}q:(x,U)\longmapsto
              \chi\big((q(x+UQ^{1/2}p_i))_i\big)\bmod\R .
\]
Here the quotient is by constant functions of $(x,U)$.
The kernel is independent of $Q$ by Theorem~\ref{thm:kernel}
applied to the scalar coordinate summands. If the function is
constant, the constant is zero: let the scale tend to zero
and then take $x=0$. The ranges lie in the same finite-dimensional
space of restrictions of polynomials in $x,U$, modulo constants.
On the quotient by the common kernel these maps are bounded above
and below on each compact set of shapes, by continuity and
compactness of the unit sphere.

Put $q_j=\log b_j$. At one fixed shape either all nonzero
horizontal characters have norms $\|\cL_{Q,\chi}q_j\|$ tending to
infinity, or there is a nonzero one with bounded norms along a
subsequence. In the second case take $w_j$ to be the projection
of $q_j$ onto a fixed complement of the common kernel \emph{in}
$\cV$. These polynomials are bounded in coefficients. After taking
a subsequence they converge. Replace
\[
 a_j(y)\ \text{by }a_j(y)\exp w_j(y),\qquad
 b_j(y)\ \text{by }\exp(-w_j(y))b_j(y),\qquad
 H\ \text{by }\ker\chi\text{ in }H .
\]
The tuple of new remainders is in the smaller group at every shape
by additivity of the character. Admissibility follows from the
bracket formula in the ambient group. The group is rational,
connected and of strictly smaller dimension. Thus the process
terminates, with convergence of the accumulated left factors.

At termination the first alternative holds also along every
convergent sequence of shapes in the cone. Apply
Lemma~\ref{lem:equi} on $\R^n\times\St(n,d)$, connected since
$n>d$, to the tuple of logarithms. The tuple has polynomial
dependence on $x,U$ of bounded degree. We obtain independent
Haar law on $\bar H$ for the remainders, and multiplying back gives
\eqref{eq:joint}.

Set $K=\{g:\diag(g)\in H\}$, a connected subgroup in exponential
coordinates. It is rational by Lemma~\ref{lem:lattices}, applied to the
intersection of $H$ with the diagonal and projection onto the
first factor.
Taking scales to zero in the exact membership shows $b_j(y)\in K$
for every $y$. The support of $m_{\bar H}$ is consequently
contained in $(\bar K)^k$. Taking tangent spaces at the identity
and exponentiating gives $H\le K^k$. Each projection is now onto
$K$ and sends Haar probability to Haar probability. The
one-point assertion follows by choosing $x$ so that $y_1$ has
the desired law independently of $U$. No equidistribution at
scale zero was used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:continuity}]
First use a fixed cubic torus in a fixed admissible dimension.
If two sequences of shapes tend to the same point but the averages
stay separated, apply Lemma~\ref{lem:inverse} to each input with
$s$ from Lemma~\ref{lem:uniform}. Telescoping, the change in both
averages can be made smaller than half the separation by a single
sufficiently small tolerance. This follows from the sequential
form of Lemma~\ref{lem:uniform} applied to the error divided by two.
Take a subsequence fixing the list of targets and giving uniform
limits of the outer functions. Use their product target, recording
all coordinates at every point. Proposition~\ref{prop:descent}
gives the same joint limit for the two shape sequences, with $x$
uniform on a fundamental cube. This contradicts separation.

To make the assertion uniform in the torus, scale and dimension,
put $n_0=n_*(P)$ and fix $M>0$ larger than every
$|Q^{1/2}p_i|$ under consideration. Choose a continuous radial
function $\psi:\R^{n_0}\to[0,1]$ equal to one for $|z|\le 2M$
and zero for $|z|\ge 3M$. For a uniform frame $W\in\St(n,n_0)$
and an independent uniform $y\in Z$, periodize
\[
               z\longmapsto\psi(z)f_i(y+tWz)
\]
on the fixed torus of side $20M$. In a nonzero product all points
are in a single translate of the support. Averaging the small-torus
count in $W,y$, translation invariance and the uniform distribution
of a composed frame give exactly
\[
 C_Z(t^2Q;\mathbf f)\,(20M)^{-n_0}
                \int_{\R^{n_0}}\prod_i\psi(z+UQ^{1/2}p_i)\dd z .
\]
Here $U$ is any fixed $d$-frame in $\R^{n_0}$ by radiality. The
second factor is continuous and bounded below by the normalized
volume of the ball of radius $M$. The fixed-torus conclusion
therefore gives \eqref{eq:uniform}, including the asserted
uniformities.
\end{proof}

\section{Recurrence and comparison of shapes}\label{sec:rec}

The uniform continuity theorem lets us use a discrete ergodic
theorem even when the sets have no uniform modulus of translation
continuity. We first describe the two-parameter averages needed
for the pinned assertion.

\subsection{Two parameters on changing probability spaces}

\begin{lemma}\label{lem:rect}
On a sequence of flat tori, take 1-bounded measurable functions
$u_{ij}$ and random vectors $v_{ij},w_{ij}$ independent of the
Haar point $x$. Within a fixed $j$ the vectors may be dependent.
Use finitely many factors and set
\[
 D_j(r,s)=\E\prod_i u_{ij}(x+rv_{ij}+sw_{ij}).
\]
If the values converge at integer pairs to $D$, the averages of
$D$ on integer rectangles whose two side lengths tend to infinity
have a common limit, regardless of their locations. This also
holds for a finite linear combination when only that combination
has pointwise limits.
\end{lemma}

\begin{proof}
For $l$ factors push the law of $x$ and the vectors to the compact
metric array space with entries in the closed unit disc
\[
       \left(u_{ij}\left(x+\sum_{a=1}^l (m_av_{aj}+n_aw_{aj})\right)
         \right)_{1\le i\le l,\ (m,n)\in\Z^{2l}} .
\]
Each law is shift invariant by conditioning on the vectors.
So is any weak subsequential limit. The desired values are the
integrated products of the zeroth coordinate functions shifted by
the commuting $\Z^2$ actions on the respective pairs of indices.
Austin's norm convergence theorem~\cite[Theorem A]{Austin} applies
to any F{\o}lner sequence in $\Z^2$. To put the actions $S_i$
in cumulative form use $S_1,S_1^{-1}S_2,\ldots,S_{l-1}^{-1}S_l$.
Rectangles of the stated kind are F{\o}lner and two sequences can
be interlaced. For a linear combination take simultaneous weak
subsequences for the finitely many array laws.
\end{proof}

\begin{lemma}[Two metrics]\label{lem:pencil}
For any two positive definite real symmetric $d$ by $d$ matrices
$Q,H$ there are real $(d+1)$ by $d$ matrices $B,T$ such that
\begin{equation}\label{eq:pencil}
  \copyeq{(r B+s T)^T (r B+s T)=r^2 Q+s^2 H for real r,s}{
  (rB+sT)^\top(rB+sT)=r^2Q+s^2 H\quad(r,s\in\R).}
\end{equation}
\end{lemma}

\begin{proof}
This is a special case of real polynomial matrix factorization
\cite[Corollary 2.8]{Factor}. Here is a direct argument. By congruence reduce to
$Q=I$ and $H=\diag(\lambda_1,\ldots,\lambda_d)$ with strictly
decreasing positive entries, passing to a limit for ties. Pair the
odd entries $\alpha_i$ with the next even entries $\beta_i$ and
append a zero $\beta$ if necessary. Set the even coordinates of
$v$ to zero and choose
\[
       v_{2i-1}^2=\frac{\prod_j(\alpha_i-\beta_j)}
                           {\prod_{j\ne i}(\alpha_i-\alpha_j)} .
\]
The numbers are nonnegative by interlacing. The characteristic
polynomial of the odd block of $H-vv^\top$ agrees with
$\prod_i(t-\beta_i)$ at each $\alpha_i$, by expansion of a rank-one
determinant, and both are monic of the same degree. All positive
eigenvalues of $H-vv^\top$ therefore occur in pairs. On their
two-planes take skew blocks with the respective singular values
$\sqrt{\beta_i}$, and zero on the kernel, obtaining $K^\top=-K$
with $K^\top K=H-vv^\top$. Stack $I$ over a zero row for $B$
and $K$ over $v^\top$ for $T$. These factors are bounded as the
eigenvalues coalesce.
\end{proof}

\begin{proposition}[Pinned limit comparison]\label{prop:pinned}
Given any sequence of the data in \eqref{eq:count}, including
varying dimensions at least $n_*(P)$, one can pass to a subsequence
such that
\[
 D(A,B)=\lim_j\|g_{Z_j,A}-g_{Z_j,B}\|_2^2
\]
exists locally uniformly on $\Sigma(P)^2$. On every nonempty
compact subset $\cK$ of the cone,
\begin{equation}\label{eq:pinlimit}
 \copyeq{limit as L goes to infinity of sup for r,s>=L and Q,H in K of D(r^2 Q,s^2 H)=0}{
 \lim_{L\to\infty}
   \sup_{\substack{r,s\ge L\\Q,H\in\cK}}
                     D(r^2Q,s^2H)=0.}
\end{equation}
\end{proposition}

\begin{proof}
Use Theorem~\ref{thm:continuity} and compact exhaustion to obtain
the subsequence. The square root of $D$ is a pseudometric. For
fixed $Q$, the function $D(r^2Q,s^2Q)$ on the positive integers
has a common rectangle mean by Lemma~\ref{lem:rect}. Indeed, expand
the square with two independent frames and conjugate the second
product. The axes, if needed, can be filled in by a further
subsequence of the array laws. The rectangle mean is also the
pointwise limit as both positive real variables tend to infinity.
For any tolerance take integer points of
$[r,(1+\eps)r]\times[s,(1+\eps)s]$. The function varies by at
most the tolerance for a sufficiently small fixed $\eps$, by
uniform relative continuity in each argument. The mean on these
rectangles tends to the common limit. Taking $r=s$ shows the
limit is zero.

For different shapes compare instead
\[
                        D(r^2Q+s^2H,r^2Q).
\]
The cone is closed under positive sums. In dimension at least $d+1$
a uniform $(d+1)$-frame times $rB+sT$ from Lemma~\ref{lem:pencil}
has the law of a uniform $d$-frame times $(r^2Q+s^2H)^{1/2}$.
Thus every product in the expansion again has linear shifts in
$r,s$ and Lemma~\ref{lem:rect} applies. Along each ray $s=ur$,
$u>0$, the same rectangle argument works, using compact
neighbourhoods of $Q+u^2 H$ and $Q$ after taking out $r^2$.
All rays give the same limit. As $u\downarrow0$ the expression
tends to zero uniformly in $r$ by Theorem~\ref{thm:continuity}.
Hence $r^2Q$ and $r^2(Q+H)$ approach one another in the
pseudometric as $r\to\infty$. Interchange $Q,H$ and use the
triangle inequality, then apply the first comparison for different
scales. Finally use a finite net in $\cK$, since the continuity
bound on normalized shapes is independent of the scale.
\end{proof}

\subsection{Returning to one scale}
Let $h$ be a length in the density Hales--Jewett theorem
\cite[Theorem 1.4]{DHJ} for $k$ letters and density $\delta/2$.
There are $M=(k+1)^h-k^h$ combinatorial lines, specified by a
nonempty set of wildcard positions and letters elsewhere.
On a flat torus let $E$ have measure $\alpha\ge\delta/2$.
For a scale $t>0$ and fixed shape $Q$ send a word $w$ to
\[
                 x+tUQ^{1/2}\sum_{l=1}^h p_{w_l}.
\]
The expected proportion in $E$ is $\alpha$, so with probability
at least $(\alpha-\delta/2)/(1-\delta/2)$ there is a line in $E$.
Averaging out the fixed letters by translation, we get
\begin{equation}\label{eq:dhj}
 \copyeq{sum over lines L of C_Z(q_L^2 t^2 Q;1_E) >= (alpha-delta/2)/(1-delta/2)}{
 \sum_{\text{lines }L}C_Z(q_L^2 t^2Q;\one_E)
                  \ge\frac{\alpha-\delta/2}{1-\delta/2},}
\end{equation}
where $q_L$ is the number of wildcards. In fact the image of a
line with fixed-letter sum $v$ consists of the points
$x+tUQ^{1/2}v+q_LtUQ^{1/2}p_i$. Conditional on $U$ the first two
terms still give a Haar point. There are $\binom hq k^{h-q}$
lines with $q$ wildcards. Injectivity of the word map is unnecessary.

\begin{proof}[Proof of Theorems~\ref{thm:large} and \ref{thm:shapes}]
Periodize $E_j=A\cap B_j$ on the torus $Z_j$ with fundamental
cube $B_j$. Write $\alpha_j=|E_j|/|B_j|$. For fixed $t$ and compact
$\cK$, discard a boundary layer of width
$t\max_{Q\in\cK,i}|Q^{1/2}p_i|$. Its relative volume is $o_j(1)$,
uniformly for $t$ in bounded intervals. Thus the torus counts
differ from $M_{B_j}$ by $o_j(1)$, and the same comparison holds
for integrals of pointwise minima of finitely many pinned counts.

Take the subsequence of Proposition~\ref{prop:pinned} with the
indicators as inputs. By Theorem~\ref{thm:continuity} and compact
exhaustion, pass once more so that $C_{Z_j}(H;\one_{E_j})$
converges locally uniformly on $\Sigma(P)$. This makes the inner
limit of \eqref{eq:compact} exist for every compact $\cK$ and every
$t>0$ on the same subsequence. Relabel it by $j$. Set
\[
 \copyeq{b_j(t)=sup for Q,H in K and 1<=q<=h of norm_2(g_(Z_j,q^2 t^2 Q)-g_(Z_j,t^2 H))}{
 b_j(t)=\sup_{\substack{Q,H\in\cK\\1\le q\le h}}
       \|g_{Z_j,q^2t^2Q}-g_{Z_j,t^2H}\|_2 .}
\]
First let $j\to\infty$ with $t$ fixed. The parameters in the
supremum then range over a compact set, so $b_j(t)$ converges to
the corresponding supremum of $\sqrt D$. Next let $t\to\infty$.
By \eqref{eq:pinlimit} this supremum tends to zero.

Fix $Q_0\in\cK$. For all large $j$, \eqref{eq:dhj} selects a line
at $Q_0$ with count at least
$a_j=(\alpha_j-\delta/2)/((1-\delta/2)M)$. The line may depend on
$j,t$. Pairing with $\one_{E_j}$ and using Cauchy--Schwarz gives
\[
 \inf_{H\in\cK} C_{Z_j}(t^2H;\one_{E_j})\ge a_j-b_j(t).
\]
Taking the two limits in the order above proves \eqref{eq:compact}
with
\begin{equation}\label{eq:constant}
 \copyeq{c(k,delta)=delta/((2-delta) ((k+1)^h-k^h))}{
        c(k,\delta)=\lim_j a_j=\frac{\delta}{(2-\delta)M}.}
\end{equation}
Returning to the full sequence can only increase the inner
$\limsup$. Taking one shape and cubes witnessing $d^*(A)>0$ proves
Theorem~\ref{thm:large}.

For $\cF$ of size $m$ put
$Y_j=\one_{E_j}\min_{H\in\cF}g_{Z_j,t^2H}$. Its integral is at least
$a_j-m b_j(t)$, by subtracting from the selected line count the
sum of the $m$ pinned $L^1$ errors. On the other hand,
\[
 \copyeq{a_j-m b_j(t) <= integral Y_j <= tau alpha_j + (1-tau) |V_t intersect B_j|/|B_j| + o_j(1)}{
 a_j-m b_j(t)\le\int_{Z_j}Y_j
 \le \tau\alpha_j+(1-\tau)\frac{|V_t\cap B_j|}{|B_j|}+o_j(1),}
\]
since $Y_j$ is supported on $E_j$, is at most one, and is at most
$\tau$ off $V_t$ away from the boundary. This proves
\eqref{eq:pindensity}, including the stated uniformity.
\end{proof}

\begin{example}[Why a subsequence is needed]\label{ex:limits}
Take $P=\{0,1\}$ and $n\ge2$. Choose a sequence of positive
integers $m_j$ in which every integer occurs infinitely often,
and put $t_j=2^{m_j}$. Tile disjoint cubes $B_j$ of side $4jt_j$
by $j^n$ cells of side $4t_j$. Let $A$ be the union of the balls
of radius $t_j/4$ centred in those cells, over all $j$. Each cube
has the same density $|B(0,1)|/16^n$. Every point of $A\cap B_j$
has distance greater than $t_j$ from the boundary. Distances
within a ball are at most $t_j/2$ and between balls in $B_j$ at
least $7t_j/2$. Thus $M_{B_j}(A;t_j,P)=0$. For every $m\ge1$ the
inner $\liminf_j$ at $t=2^m$ is zero. It cannot replace the
$\limsup_j$ in \eqref{eq:large} on the original sequence.
\end{example}

\section{A dimension saving and a power modulus}\label{sec:angles}

For some configurations one can prove uniform continuity without
an inverse theorem, in dimension just one above the affine span.
Write $l'$ for the column gradient of an affine function and put
\[
  D_{lm}=\tfrac12(l'm'^\top+m'l'^\top),\qquad
  \cD(P)=\Span_\R\{D_{lm}:l(p_i)m(p_i)=0\text{ for every }i\}.
\]
A positive definite form in this span makes $P$ spherical in that metric, by
subtracting the linear and constant parts of the products.
The definition of $C_Z$ makes sense for every positive definite form.

\begin{theorem}[Split quadrics]\label{thm:angle}
In dimension $\copyeq{n >= d+1}{n\ge d+1}$, for positive definite $Q,H$ whose
difference belongs to $\cD(P)$, one has
\begin{equation}\label{eq:holder}
 \copyeq{abs(C_Z(t^2 H;f)-C_Z(t^2 Q;f)) <= C(P,n) min(1,sqrt(norm(H-Q)/lambda_min(Q)))}{
 |C_Z(t^2H;\mathbf f)-C_Z(t^2Q;\mathbf f)|
 \le C_{P,n}\min\left(1,\sqrt{\frac{\|H-Q\|}{\lambda_{\min}(Q)}}\right)}
\end{equation}
for every positive $t$. In particular Theorems~\ref{thm:large}
and~\ref{thm:shapes} hold in these dimensions when $\copyeq{I in D(P)}{I\in\cD(P)}$
and the compact family in the latter theorem lies in $\cD(P)$.
This applies to every spherical configuration in general affine
position with at most $2d$ points and all its spherical affine images.
\end{theorem}

\begin{proof}
First change $Q$ by just a multiple of $D_{lm}$. Suppose
$\eta=\|Q^{-1/2}(H-Q)Q^{-1/2}\|<1/2$, using operator norms.
For independent gradients take a common zero as origin. In the
$Q$-orthogonal complement of $W=\ker l'\cap\ker m'$ (identifying
gradients with covectors here), use the basis $w,w'$ dual to
$l,m$. Thus $p_i=z_i+l(p_i)w+m(p_i)w'$ with $z_i\in W$.
The decomposition is unchanged under $H$. Only the inner product
of $w,w'$ changes. Condition on the image of $W$ and the
translation. The two unit directions are uniform with a fixed
angle $\theta$ in dimension $a=n-d+2\ge3$. Since each factor
uses at most one direction, we integrate two 1-bounded functions,
one per direction, against this angular law. The two functions
are the same for the two metrics.

The angle operator on the unit sphere has, on degree $j$ harmonics,
multiplier
\begin{equation}\label{eq:gegen}
 \copyeq{P_(j,a)(cos theta)=c_a integral_(-1 to 1) (cos theta + i z sin theta)^j (1-z^2)^((a-4)/2) dz}{
 P_{j,a}(\cos\theta)=c_a\int_{-1}^1
       (\cos\theta+\mathrm i z\sin\theta)^j(1-z^2)^{(a-4)/2}\dd z ,
 }
\end{equation}
normalized by $P_{j,a}(1)=1$. Indeed, average
$(x_1+\mathrm i x_2)^j$ over the stabilizer of the first axis.
An invariant harmonic is determined by its value on the axis,
as the Laplace equation determines successively the coefficients
of $x_1^{j-2b}(\sum_{i>1}x_i^2)^b$. Averaging any harmonic in
this way proves the multiplier identity. For $j\ge1$,
\[
 |P_{j,a}(\cos\theta)|+
         j^{-1}|\partial_\theta P_{j,a}(\cos\theta)|
          \le C_a(1+j\sin\theta)^{-1/2}.
\]
Indeed for $j\sin\theta\ge2$ remove endpoint intervals of length
$h=(j\sin\theta)^{-1}$. Their mass is $O_a(\sqrt h)$. On the
remainder the weight has endpoint values and variation
$O_a(h^{-1/2})$. Integrate the power using its primitive of
degree $j+1$ divided by $(j+1)\mathrm i\sin\theta$.
For the normalized derivative use degree $j-1$ and multiply the
weight by $-\sin\theta+\mathrm i z\cos\theta$. The smaller values
of $j\sin\theta$ need only the triangle inequality.

Metric comparison on the sum and difference of the normalized
basis vectors gives
$|\cos\theta'-\cos\theta|\le\eta(1-|\cos\theta|)$.
Thus $|\theta'-\theta|\le C\eta\sin\theta$ and intermediate
sines are comparable. Each multiplier changes by at most
\[
 C_a(1+j\sin\theta)^{-1/2}\min(1,\eta j\sin\theta)
                      \le C_a\sqrt\eta .
\]
Orthogonality and Cauchy--Schwarz give the same bound for the
conditional integral.

If the gradients are dependent and the change nonzero, there
are two parallel layers. The projected in-layer coordinates are
unchanged, and the separation changes from $L$ to $L'$ with
$|L'/L-1|\le C\eta$. Fix the image of the common direction space.
After averaging the translation, the two products are paired by
spherical convolution in the orthogonal complement, now of
dimension $a=n-d+1\ge2$. On the torus frequency $\xi$ the multiplier
is $B_a(2\pi t L|\operatorname{proj}_{\perp}\xi|)$, where
\[
          B_a(v)=c'_a\int_{-1}^1 e^{\mathrm i vz}
                                 (1-z^2)^{(a-3)/2}\dd z .
\]
The same endpoint cut and integration by parts give
$|B_a(v)|+|B'_a(v)|\le C_a(1+|v|)^{-1/2}$. The change is bounded
by $C_a\sqrt\eta$ and Parseval suffices. No rationality of the
complement with respect to the periods is needed.

Now choose a basis of $\cD(P)$ among the generators. The sum of
the norms of the corresponding increments is at most
$C_P\|H-Q\|$. If this is smaller than $\lambda_{\min}(Q)/4$ we
can use the single-step bounds successively. Otherwise increase
the constant and use the trivial bound. This proves
\eqref{eq:holder}. On the indicated cone, the proof of
Section~\ref{sec:rec} uses only this continuity and closure under
positive sums, so gives both conclusions for fixed $n$.

For the final assertion we give the elementary spanning argument.
For at most $2d$ points in general affine position, every polynomial
of degree at most two vanishing on the points is a linear
combination of products of affine forms that vanish there.
Induct on the number of points, the empty set being immediate.
Remove a point $p$. Modulo the desired span, any product vanishing
on the remaining points is either zero or can be normalized so
both factors are one at $p$. Assign each remaining point to a
factor vanishing there. Each side has size at most $d$. For a
fixed assignment all such normalized products are congruent,
by changing one factor at a time. When one point can move to the
other side without exceeding capacity, the two assignments admit
a common product: impose the extra zero on the receiving factor,
possible by general position. The assignment graph is connected,
since among the two sides there is at least one vacant place.
In detail, move a misplaced point if its target has room, and
otherwise first move a misplaced point back from that full side.
Hence all normalized products are congruent. In a combination
vanishing also at $p$ their coefficients sum to zero. Apply
this to the quadratic equation of each sphere in the given
metric and take quadratic parts.
\end{proof}

For instance an arbitrary cyclic quadrilateral needs only dimension
three here. The vertices of a rectangular box are handled by
$x_i(x_i-1)$ after diagonal normalization. The construction also
applies to unions of dependent layers: neither support of $l,m$
has to be affinely independent. For five distinct points on a
circle two lines no longer cover the configuration. A conditional
squaring argument for this and larger examples is given in
Appendix~\ref{app:power}.

\section{The number of exceptional scales}\label{sec:variation}

There is also a uniform finite-scale consequence. Its additional
input is the norm-variation theorem of van Doorn, Durcik, Roos,
Slav\'ikov\'a and Thiele~\cite[Theorem 1.2]{VDRST}. The proofs of
Theorems~\ref{thm:large}, \ref{thm:shapes}, \ref{thm:specified}
and~\ref{thm:continuity} are independent of this input.

\begin{theorem}[Exceptional intervals]\label{thm:bad}
For the shapes and dimensions of Theorem~\ref{thm:shapes}, any
measurable set $E$ of density at least $\copyeq{delta > 0}{\delta>0}$ on a flat torus
has
\begin{equation}\label{eq:bad}
 \copyeq{number of j with inf for 2^j <= t <= 2^(j+1), Q in K of C_Z(t^2 Q;1_E) < c(k,delta)/4 is bounded by B(P,K,delta)}{
 \#\Big\{j\in\Z:
       \inf_{\substack{2^j\le t\le2^{j+1}\\Q\in\cK}}
            C_Z(t^2Q;\one_E)<\tfrac14 c(k,\delta)\Big\}
                     \le B(P,\cK,\delta)<\infty.}
\end{equation}
The result also holds in the range of Theorem~\ref{thm:angle},
with the bound allowed to depend on $n$.
\end{theorem}

\begin{proof}
For a function $A$ of a positive real variable with values in a
normed space, let $V^q(A)$ be the supremum over finite increasing
sequences of the $\ell^q$ norm of consecutive increments in that
space. Write $A(t)=g_{Z,t^2Q}$ in $L^2(Z)$ or
$A(t)=C_Z(t^2Q;\mathbf f)$ in $\C$, and
$B(t)=t^{-1}\int_0^t A(u)\dd u$.
For $q>2^{\max(1,k-2)}$,
\begin{equation}\label{eq:variation}
 \copyeq{V^q(B) <= C_(k,q)}{
 V^q(B)\le C_{k,q}.
 }
\end{equation}
Indeed on $Z\times\St(n,d)$ use the commuting transformations
$(x,U)\mapsto(x+\eps UQ^{1/2}p_i,U)$ for $i\ge2$ and the functions
$f_i(x)$. If there is only one transformation, add an identity and
the constant one. The required $L^{2l}$ norms for $l$ transformations
are at most one. Apply the cited theorem to the discrete averages
from $0$ through $N-1$ and take the contraction averaging in $U$,
followed for the scalar case by pairing with $f_1$. At each fixed
finite sequence of times take $N=\lfloor t/\eps\rfloor$ and
$\eps\downarrow0$. The Riemann sums converge in $L^2$ by translation
continuity and telescoping, proving \eqref{eq:variation} before
taking any supremum.

Given $0<\tau\le2$ choose $0<\eta\le1$ so that changing $t$ to
$ut$ for $1\le u\le1+\eta$ changes $A$ by at most $\tau/4$,
uniformly by Theorem~\ref{thm:continuity} or
Theorem~\ref{thm:angle}. The moving average
\[
 B_\eta(t)=\frac{(1+\eta)B((1+\eta)t)-B(t)}{\eta}
\]
differs from $A(t)$ by at most $\tau/4$ and has variation at most
$3C_{k,q}/\eta$. For every finite increasing sequence, therefore,
\begin{equation}\label{eq:jumps}
 \copyeq{number of increments of norm >= tau is at most (6 C_(k,q)/(tau eta))^q}{
 \#\{i:\|A(t_{i+1})-A(t_i)\|\ge\tau\}
                  \le (6C_{k,q}/(\tau\eta))^q.}
\end{equation}
If a uniform modulus $H|u-1|^\gamma$ is available, take
$\eta=\min(1,(\tau/(4H))^{1/\gamma})$. Grouping the increments
dyadically proves a uniform bound for $V^p(A)$ for every
$p>2^{\max(1,k-2)}(1+1/\gamma)$. This concerns variation of the
normed-space valued function, without a pointwise supremum in $x$.

Set $c=c(k,\delta)$ and first consider one shape. By
\eqref{eq:dhj} every $t$ has a multiple $bt$ with
$1\le b\le h$ and count at least $c$. If the count at $t$ is
below $c/2$, this gives a jump of at least $c/2$ in $[t,ht]$.
Choose one such $t$ from each offending dyadic interval and split
their indices into residue classes modulo $2+\lceil\log_2 h\rceil$.
The jump intervals in each class are disjoint. Apply
\eqref{eq:jumps} to their endpoints, initially to any finite
subfamily. Finally use a finite net in $\cK$ with scalar count
error at most $c/4$, uniformly in $t$. The bound is the product
of the net size, the number of residue classes and the right side
of \eqref{eq:jumps} for $\tau=c/2$.
\end{proof}

For $E\subset[0,1]^n$ of volume at least $\delta$, take a torus of
side $L>2+2\max_{Q,i}|Q^{1/2}p_i|$. For $0<t\le1$ all contributing
points lie in a single period since $p_1=0$. The same conclusion
holds for the unnormalized Euclidean integral on these scales
with threshold $L^n c(k,\delta/L^n)/4$. The estimate controls the
total number of exceptional intervals, however far apart they lie.

\section{A prescribed scale on random sections}\label{sec:records}

We now prove Theorem~\ref{thm:specified}. The main difficulty is
that a function can oscillate arbitrarily rapidly even when the
dimension is large. We first take a limit on each fixed-dimensional
section. Oscillations survive there as translations on compact
nilmanifolds. We compare the translations on intersecting sections,
then choose polynomial translations in increasing dimensions that
make the dependence on direction uniformly continuous in mean
square. These translations preserve the obstruction to a copy.
Finally a Gaussian limit will rule out the obstruction.

Suppose \eqref{eq:specified} fails for a fixed $P,\delta$. By
rescaling the lattice and translating the configuration we may take
$t=1$, $|p_i|=R>0$. There are tori $Z_j$ of dimensions $D_j\to\infty$
and Borel functions $0\le f_j\le1$ such that
\begin{equation}\label{eq:badcount}
 \copyeq{integral f_j >= delta, E_(z,U) product_i f_j(z+U p_i) tends to 0}{
       \int f_j\ge\delta,\qquad
       \E_{z,U}\prod_i f_j(z+Up_i)\longrightarrow0 .}
\end{equation}
Take $m_0,s$ from \eqref{eq:order} and fix
\[
           m=\max\{2d+2m_0,s+1,2(d+1),d+3\}.
\]
All sections used for taking limits have dimension at least $m$.
Choose a uniform $z\in Z_j$, independently of the frames, and use
the same $z$ in a system of sections. For a uniform $b$-frame $B$,
with $b$ fixed as $j\to\infty$, consider
\[
           f_{j,B}(y)=f_j(z+By),\qquad y\in\R^b .
\]
We also write $B$ for its image. Whenever only subspaces have been
specified, give the distinct spaces independent uniform orthonormal
parametrizations. The relative frame of $C\subset B$ is the isometry
$L$ such that $C=BL$.

\subsection{Controlling restriction errors}

Let $D_r^b$ denote the closed radius-$r$ ball about zero, and
measure uniformity of functions on this ball by zero extension to
the cubic torus of side $100\sqrt b(r+R+1)$. Use normalized measure
on the torus.

\begin{lemma}\label{lem:cuberestriction}
For fixed $m\le c\le b$ and $r$, if uniformly bounded $w_j$ on
$D_r^b$ tend to zero in $U^s$, then
\[
          \E_{L\in\St(b,c)}\|w_j\circ L\|_{U^s}^{2^s}\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
Cubes contributing to the zero-extended norm lift uniquely with
initial vertex in the ball and increments of length at most $2r$.
Indeed the difference on each parallel edge has the same short
representative. In real cube coordinates $(y,h_1,\ldots,h_s)$,
averaging the lower-dimensional integral over $L$ gives an $L^1$
weight on the higher-dimensional cube parameters. To see this, the
$s+1$ vectors in dimension $c$ are independent almost surely.
Variations inside their image plane are free. An infinitesimal
rotation taking the plane into its orthogonal complement can give
arbitrary specified normal variations on all the vectors at once.
Thus the map is a submersion off a null set, which gives the
assertion by local coordinates. The weight depends only on the
domains and dimensions. Push it to the larger torus and approximate
in $L^1$ by trigonometric polynomials. Each character of the
parameters is a product of characters on vertices, so cube
Cauchy--Schwarz and modulation invariance give the conclusion.
\end{proof}

For each integer $r\ge1$ and accuracy index $l\ge1$, choose from
$f_{j,B}$ alone a 1-bounded approximation on $D_r^b$,
\begin{equation}\label{eq:sectionapprox}
 \copyeq{v_(j,B,r,l)(y)=J_(j,B,r,l)(Phi_(j,B,r,l)(y)), Phi_(j,B,r,l)(y)=exp(T_(j,B,r,l) y) Gamma}{
 v_{j,B,r,l}(y)=J_{j,B,r,l}(\Phi_{j,B,r,l}(y)),\qquad
              \Phi_{j,B,r,l}(y)=\exp(T_{j,B,r,l}y)\Gamma .
 }
\end{equation}
We use Lemma~\ref{lem:inverse} on the zero extension, with the
measurable choice described there. Multiplication by the fixed ball
indicator preserves convergence to zero in $U^s$, by trigonometric
approximation in $L^1$ and boundedness. By
Lemma~\ref{lem:cuberestriction} we may therefore require the error
on the ball to have $2^s$-th power of its norm at most $2^{-l}$,
and the same bound in expectation after restriction to every
dimension $m\le c<b$. There are only finitely many requirements
for fixed $b,r,l$. The finite lists of targets and compact families
of outer functions can depend on all three indices.

\subsection{Joint limits and their coordinates}

We describe the random data retained on a section. All the
probability measures in the following list are formed \emph{after}
fixing the section and $z$. Write $\Phi_{j,B}$ for the list of its
auxiliary coordinates.
\begin{enumerate}[label=(\roman*)]
\item Retain the types of the targets and the outer functions in
\eqref{eq:sectionapprox}. Retain, on each integer ball with $y$
uniform, the law of $(y,f_{j,B}(y),\Phi_{j,B}(y))$.
\item For $x$ uniform in each such ball, $V$ an independent uniform
$d$-frame and $h>0$ rational, put $y_i=x+hVp_i$. Retain the law
of $(x,V,(\Phi_{j,B}(y_i))_i)$. At $h=1$ also retain the mean of
$\prod_i f_{j,B}(y_i)$.
\end{enumerate}
These data, called the record on $B$, do not use any larger
section. For a flag, form additional joint records on its smallest
space by adjoining the auxiliary coordinates from larger members,
restricted by the relative frames. Keep all sublists needed for
forgetting coordinates, the relative frames and the restriction
errors above. Each finite product of coordinate targets comes from
a finite list. We can use disjoint unions for these choices and
projective consistency for the countable lists.

The random records have values in compact metrizable spaces, with
weak topology for measures. In particular we have not retained the
unbounded maps $T_{j,B,r,l}$. We use countably many finite diagrams
of frames, including the marked probability measures introduced in
Section~\ref{sec:mark}. First pass to a common subsequence giving
weak convergence of their laws, with every diagram dimension fixed.
Identical marginal laws and continuous projection identities persist.
A limiting record almost surely is approximable by a sequence of
actual records, by taking shrinking neighbourhoods in the support.
The arguments on a fixed record below are applied to such sequences.

For a finite list with product target $G/\Gamma$,
Proposition~\ref{prop:descent} gives rational connected subgroups
$K\le G$, $\diag K\le H\le K^k$, and an admissible $e$, such that
the conditional auxiliary laws in (i) and (ii) are
\begin{equation}\label{eq:record}
 \copyeq{e(y)_* m_(bar K), (e(y_i))_(i*) m_(bar H)}{
 e(y)_*m_{\bar K},\qquad
                (e(y_i))_{i*}m_{\bar H}.
 }
\end{equation}
The stars denote pushforward by left translation. These laws have
continuous versions in their base variables, with the \emph{same}
$H,e$ at every positive rational scale. Restricted maps are still
commuting linear exponentials. The assertion thus applies equally
to joint records.

Here are details ensuring that these factorizations can be used
simultaneously. The groups are unique. Compare continuous versions
at $y=0$ and, by extension, at $x=0,h=0$. The tangent spaces of the
supports give the Lie algebras. We do not assert convergence of
the original sequence at scale zero. Two choices $e,e'$ differ on
the right by $a=e^{-1}e'$ with $a(y)\in K$ and
\[
               (a(x+hVp_i))_i\in H \qquad(x,V,\ h\ge0).
\]
Indeed the latter tuple first lies in $H\Gamma^k$, by equality of
supports and continuity. Its image in $H\backslash G^k$ is connected
and countable as $x,h$ vary for fixed $V$, and contains the identity
coset. This proves membership in $H$. The same argument applies
at one point. Conversely these right factors preserve both laws.

Projections to shorter lists are onto for the groups, by applying
uniqueness to the projected laws. Admissible right factors form a
closed connected subgroup in the finite-dimensional polynomial
group: their logarithms obey linear membership conditions.
Possible $e$'s thus form a coset. The images in a fixed level of
the choices at all later levels form a decreasing sequence of
nonempty cosets, eventually constant by dimension in exponential
coordinates. The stable images project onto one another, giving
compatible choices.

All choices may be made Borel. In a fixed target the rational
groups are countable. For each choice, \eqref{eq:record} is a
closed condition on the measures and a bounded closed coefficient
box, tested by continuous integrals. Testing existence in a box
after projection from a later level is a countable union of compact
projection tests, exhausting the later coefficients by boxes.
Meeting the stable image is equivalent to meeting every later
image. The same tests with a prescribed previous projection allow
nested closed boxes of shrinking diameter to select coefficients,
level by level. No continuity of this selection in a weak limit is
required.

Write $K_B,H_B$ for the inverse limits of the groups, and
$\bar K_B,\bar H_B$ for the inverse limits of the compact
homogeneous spaces with their consistent probabilities
$\kappa_B,\eta_B$. The bars are spaces, not group quotients by
normal subgroups. A projection to any group level is onto by
successive lifting.

\subsection{A zero integral on every translated diagonal}

Remove the left translation $e_B(y)$ in (i) and let $F_B(y,u)$
be the conditional mean of the colour variable given $y$ and all
the resulting coordinates $u\in\bar K_B$. Use measurable versions,
obtained for instance by conditional means on refining finite
partitions and martingale convergence. Restrictions to smaller
balls agree almost everywhere by consistency. We have
\begin{equation}\label{eq:mass}
 \copyeq{0<=F_B<=1, E integral F_B(y,u) d kappa_B(u) >= delta for a.e. y}{
 0\le F_B\le1,\qquad
       \E\int F_B(y,u)\dd\kappa_B(u)\ge\delta
                       \quad\text{for a.e. }y ,
 }
\end{equation}
since $z$ was uniform, testing first against continuous weights in
$y$. The remaining expectation is over the record.

\begin{proposition}\label{prop:zero}
Almost surely, whenever $y_i=x+Vp_i$ are Lebesgue points of
$y\mapsto F_B(y,\cdot)$ in $L^1(\kappa_B)$,
\begin{equation}\label{eq:zero}
 \copyeq{integral over K bar product_i F_B(y_i,h_i u) d kappa_B(u) = 0 for all h in H_B}{
    \int_{\bar K_B}\prod_i F_B(y_i,h_i u)\dd\kappa_B(u)=0
                                  \quad\text{for all }h\in H_B .}
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:badcount} the nonnegative product averages retained in
(ii) at scale one have limiting expectation zero on each ball.
Fix $r$ and restrict all vertices to $D_r^b$. The unnormalized
integral of the product there tends to zero along any sequence
approaching such a record, by domination using $|x|\le r+R$.
Replace the colour variables by \eqref{eq:sectionapprox} at
separate accuracies $l_i$. By Lemma~\ref{lem:uniform} the error
is at most $\sum_i \omega_r(l_i)$ with $\omega_r(l)\to0$, uniformly
in the other indices. Indeed one uses the zero extensions of the
restricted factors and the ordinary torus count multiplied by the
torus volume. All vertices must lie in the same translated ball
when the product is nonzero.

For fixed indices take the limit using (ii) and \eqref{eq:record};
the ball boundaries are null for the base measure. On the one-point
space the limiting approximants
$J_{B,r,l}((e_B(y)u)_{r,l})$ converge weak-star to $F_B$ as
$l\to\infty$ on the ball. To verify this, test against a continuous
function of $y$ and finitely many original auxiliary coordinates.
A discrepancy bounded away from zero along increasing $l$ would,
by (i), give the same discrepancy for actual records chosen far
enough along the sequence for each $l$, contrary to
Lemma~\ref{lem:testing}. These tests are dense in $L^1$ since
translation by $e_B$ is invertible over $y$. In the product integral
each one-point marginal is absolutely continuous with respect to
$\dd y\,\dd\kappa_B$. It is therefore weak-star continuous in
each factor separately. Send the $l_i$ to infinity \emph{successively}.
By nonnegativity and exhaustion,
\begin{equation}\label{eq:Hzero}
 \copyeq{integral_(bar H_B) product_i F_B(x+V p_i,u_i) d eta_B(u)=0 for a.e. (x,V)}{
 \int_{\bar H_B}\prod_i F_B(x+Vp_i,u_i)\dd\eta_B(u)=0
                                \quad\text{for a.e. }(x,V).
 }
\end{equation}
This extends to the tuples in the proposition. Average over an
$\eps$-ball of translations and a neighbourhood of frames moving
each vertex by at most $\eps$. Each resulting vertex has density
at most $O_b(\eps^{-b})$ on its $2\eps$-ball. Telescoping and
Lebesgue differentiation give the extension. The vector-valued
differentiation assertion follows by approximation by simple
functions and the scalar maximal inequality for the norm.

We give the diagonal argument since a diagonal can have zero
$\eta_B$-measure. For measurable $E_i\subset\bar K_B$ with
$\kappa_B(\bigcap_i E_i)>0$, at some finite level the conditional
probabilities of the $E_i$ are all greater than $1-1/(2k)$ on
a common positive-measure set, by martingale convergence. In the
finite-level space of $H$ there is a positive-measure set on which
each coordinate has its respective high conditional probability.
Indeed take a density point of the common set and its diagonal
lift. The coordinate maps are smooth submersions, so on a small
ball about the lift the relative measure of each failure tends to
zero, by product coordinates and bounded local densities.

Conditional on that level of $\bar H_B$, each one-point marginal
is the corresponding conditional law on $\bar K_B$. At a later
finite level the fibre measure is invariant under the kernel of
projection of the group to the earlier level. This alone need not cover all the sheets of a fibre. Use the full
preimage of the stabilizer of the earlier point instead. This
group acts transitively on the fibre and projects
onto the one-point stabilizer preimage. At the identity coset this
last surjectivity follows by lifting diagonal elements, and at
other points by conjugation. The fibre probability is the invariant
probability there, by Haar disintegration. Passing to the inverse
limit proves the assertion. A union bound now gives positive
$\eta_B$-mass to $\prod_i E_i$. Apply the contrapositive to the
positive sets after any left translation by $h\in H_B$ in
\eqref{eq:Hzero}. Invariance gives \eqref{eq:zero} with the
same exceptional set for all translations.
\end{proof}

\section{Changes of coordinates on nested sections}\label{sec:flags}

The choices of nilmanifolds in \eqref{eq:sectionapprox} can differ
from section to section. We next identify precisely the part of
their translation actions that can be compared.

\subsection{Restriction of the measures}

Suppose $C=BL$, with $b\ge c\ge m$, where the uniform relative
frame $L$ is independent of the record on $B$ before taking the
limit. We use this hypothesis on individual flags, also when the
record on $B$ includes coordinates from higher spaces on that flag.

\begin{lemma}\label{lem:restrict}
The marginal on the $B$-coordinates of the limiting joint record
on $C$ agrees almost surely with restriction of the corresponding
conditional laws on $B$ by $y\mapsto Ly$ and
$(x,V)\mapsto(Lx,LV)$. This includes the colour in (i).
\end{lemma}

\begin{proof}
On the product of a fixed ball and the space of $d$-frames, use
normalized volume. For bounded continuous $\psi$ consider
\[
       W_\psi a(L)=\int\psi(x,V)a(Lx,LV)\dd x\dd V.
\]
This maps a bounded ball of $L^\infty$ with its weak-star topology
continuously into strong $L^2(\dd L)$. In fact, take two independent
samples $(x,V),(x',V')$ in dimension $c$ and apply the same $L$.
Their joint image has an $L^1$ density against product volume in
dimension $b$. The $2(d+1)$ vectors are independent almost surely
in the linear algebra sense. Tangential variations inside the image
plane come from the two samples, and arbitrary normal variations
come from a single infinitesimal rotation as in
Lemma~\ref{lem:cuberestriction}. Expanding the squared norm and
approximating the resulting weighted $L^1$ density by sums of
products proves continuity. For one-point laws take $d=0$ in this
argument.

For any continuous test of the auxiliary variables take $a$ to be
its conditional mean over the base of the upper record. This
depends weak-star continuously on the measure since the base
marginal is fixed. The resulting continuous $L^2$-valued map on
the compact space of upper records is uniformly approximable in
that norm by sums $b_i(\text{record})d_i(L)$ with continuous
factors, by a finite partition of unity. Independence makes the
error small in mean square at the actual random $L$, both before
and after taking limits. The lower-record test agrees with the
restriction before passage to the limit, so the same equality
holds afterwards by the continuous approximations. A countable
determining family suffices.
\end{proof}

Denote the combined record at $C$ by a subscript $*$ and the maps
forgetting coordinates by $\pi_D$, $D=B,C$, with $L_B=L$, $L_C=\Id$.
By Lemma~\ref{lem:restrict} and uniqueness in \eqref{eq:record},
\begin{equation}\label{eq:onto}
 \copyeq{pi_D K_* = K_D, (pi_D)^k H_* = H_D}{
 \pi_D K_*=K_D,\qquad \pi_D^{\,k}H_*=H_D .
 }
\end{equation}
For $B$ we use the continuous formulas at $(Lx,LV)$, including
extension to $h=0$. Surjectivity at infinite level follows as
well. For a prescribed element, the finite-level preimages in
logarithms are affine spaces, and their projections from later
levels to any fixed one stabilize by dimension. The induced maps
on the compact spaces preserve the specified measures.

For the compatible choices in \eqref{eq:record} put
\begin{equation}\label{eq:achange}
 \copyeq{a_D(y)=e_D(L_D y)^(-1) pi_D e_*(y) in K_D, (a_D(x+h V p_i))_i in H_D}{
 a_D(y)=e_D(L_Dy)^{-1}\pi_D e_*(y)\in K_D,\qquad
                    (a_D(x+hVp_i))_i\in H_D .
 }
\end{equation}
These memberships follow from the connectedness argument for
\eqref{eq:record}. At each finite level $\log a_D$ vanishes at zero
and has total degree at most $s-1$ by admissibility in the
\emph{ambient} product. We make no assertion about the degree in
the lower central series of a subgroup.

\begin{lemma}\label{lem:sameF}
For almost every pair of records,
\begin{equation}\label{eq:sameF}
 \copyeq{F_C(y,a_C(y) pi_C u)=F_B(Ly,a_B(y) pi_B u) for a.e. (y,u)}{
    F_C(y,a_C(y)\pi_C u)=F_B(Ly,a_B(y)\pi_B u)
         \quad\text{for a.e. }(y,u)\in\R^c\times\bar K_* .}
\end{equation}
\end{lemma}

\begin{proof}
Both the approximations on $C$ and those restricted from $B$
converge weak-star to the conditional colour mean of the combined
record. Use the one-point test in the proof of
Proposition~\ref{prop:zero} with any fixed finite list of the
combined variables. The recorded powers of the restricted errors
have summable expectations, so the errors vanish almost surely.
Thus the conditional mean is measurable for each of the two
coordinate lists separately. Its projections are given by
Lemma~\ref{lem:restrict} and \eqref{eq:achange}. Null sets of
$F_B$ cause no ambiguity since the one-point marginal averaged
over $L$ is absolutely continuous.
\end{proof}

The argument includes forgetting coordinates at the same base.
For a flag one first combines all lists at a given space from that
space and its ancestors, and only then restricts to the next space.
No independence of a distinguished direction from data on two
different branches of a diagram is being assumed.

\subsection{Isotypic components}

On $\cV_B=L^2(\bar K_B,\kappa_B;\C)$ write $T_g W(u)=W(gu)$.
Thus $g\mapsto T_{g^{-1}}$ is a strongly continuous unitary
representation. We use all copies of an irreducible representation
together, calling its equivalence class a type.

For clarity, this action is a countable orthogonal sum of
irreducibles. At a finite level the integrated operators for
continuous compactly supported group functions have continuous
kernels on the compact homogeneous space, locally given by locally
finite sums over the lattice. They are compact. On any nonzero
closed invariant subspace their norm closure is a nonzero
$C^*$-algebra of compact operators, by convolution, adjoints and
an approximate identity. Functional calculus for a nonzero
positive compact operator gives a nonzero finite-rank projection
in this algebra. Take such a projection $P_0$ of least positive
rank. Its corner consists of scalars times $P_0$, by spectral
projections in the corner. A unit vector $w$ in its range generates
an irreducible cyclic space. Indeed on this space the range of
$P_0$ is $\C w$, and an invariant orthogonal projection commutes
with $P_0$, hence fixes or kills $w$. Cyclicity then gives the
claim. The group operators are strong limits of integrated
operators by translating an approximate identity. A maximal
orthogonal family exhausts the space. At infinite level apply this
argument to successive orthogonal increments of the finite-level
spaces, whose union is dense by conditional expectation.
Surjectivity of group projections preserves inequivalence and
irreducibility under pullback. Schur's lemma makes the isotypic
sums intrinsic.

Let $V_{B,\rho}(y)$ be the projection of $F_B(y,\cdot)$ onto type
$\rho$ and put
\[
      w_{B,\rho}(y)=\|V_{B,\rho}(y)\|_2^2,\qquad
                    \sum_\rho w_{B,\rho}(y)\le1 .
\]
A type is active if its weight is positive on a set of positive
Lebesgue measure. These decompositions may be fixed measurably.
Finite target lists, rational groups and their coordinate maps
have countably many possibilities. Fix decompositions once on
each finite space. Equivalence of two finite-level types after
pullback is decided at a common finite level, by surjectivity.
This uses a countable table of equivalences. Isotypic projections
at the limit are strong limits of the corresponding projections
of the finite conditional expectations.

Project \eqref{eq:sameF} onto the types of the common group.
Each active type of $C$ matches a unique active type of $B$ and
distinct types match distinct types. Indeed the pullbacks are
isometric intertwiners, translations preserve types, and inactive
upper types are zero almost everywhere on a random section. For
the matched pairs,
\begin{equation}\label{eq:match}
 \copyeq{w_(C,rho)(y)=w_(B,lift rho)(L y) for a.e. y}{
 w_{C,\rho}(y)=w_{B,\rho^\uparrow}(Ly)
                                         \quad\text{a.e. }y .
 }
\end{equation}
Unmatched upper types vanish almost everywhere on this section.
The matching is independent of $y$.

\subsection{A finite quotient and its multiplication order}

For a finite set $S$ of active types of $C$, use their corresponding
types at each space. In a common finite level through which those
representations factor, divide the group by the identity component
of the intersection of their kernels. The resulting group $L_S$
is connected simply connected nilpotent. Keeping a discrete kernel
is useful here. The quotient is canonical under passage to a higher
level, since a surjection between simply connected nilpotent groups
has connected kernel and pulls back the Lie algebra of the common
kernel to its full preimage. Equivalent pullbacks to $K_*$ have
equal kernels. Consequently we have identified quotients
$\ell_D:K_D\to L_S$ with
\begin{equation}\label{eq:quotient}
 \copyeq{ell_B pi_B=ell_C pi_C, J_S=(ell_B)^k H_B=(ell_C)^k H_C <= L_S^k}{
 \ell_B\pi_B=\ell_C\pi_C,\qquad
        J_S=\ell_B^{\,k}H_B=\ell_C^{\,k}H_C\ \le L_S^k .
 }
\end{equation}
The last equality uses \eqref{eq:onto}. The group $J_S$ is closed
and connected, as seen in exponential coordinates. These quotients
require no lattice. Adjoining types gives surjections of both
groups onto the previous ones. For the empty list take the trivial
groups. All the groups and identifications have descriptions from a
countable list by the finite-level construction.

Define
\begin{equation}\label{eq:change}
 \copyeq{b_(BC,S)(y)=ell_B(a_B(y)) ell_C(a_C(y))^(-1)}{
          b_{BC,S}(y)=\ell_B(a_B(y))\ell_C(a_C(y))^{-1}.}
\end{equation}
It takes zero to the identity, and its tuple on each copy of $hP$
belongs to $J_S$. Modulo the $(r+1)$-st lower central term of
$\Lie L_S$ its logarithm has degree at most $(s-1)r$, since only
brackets of length at most $r$ occur. Refining a joint record at
the same base multiplies both factors before inversion on the right
by the same element, by \eqref{eq:achange} and \eqref{eq:quotient}.
This proves independence of refinement. In a flag $D\subset C\subset B$
with relative map $I$ from $D$ to $C$, using the triple record on
$D$ gives
\begin{equation}\label{eq:flag}
 \copyeq{b_(BD,S)(y)=b_(BC,S)(I y) b_(CD,S)(y)}{
               b_{BD,S}(y)=b_{BC,S}(Iy)b_{CD,S}(y) .}
\end{equation}
Here $S$ is active on $D$. Restricting the joint record of $B,C$
to $D$ preserves the earlier matching. All these formulas commute
with forgetting types.

Write $V_{B,S}=\sum_{\rho\in S}V_{B,\rho}$. On this subspace a
translation by $g\in L_S$ is defined using any lift, with continuous
lifts available by linear splittings in logarithms at a finite
level. Writing $\pi_D^*$ for pullback to the common space gives
\begin{equation}\label{eq:transport}
 \copyeq{pi_B^* T_g V_(B,S)(L y)=pi_C^* T_(b_(BC,S)(y)^(-1) g) V_(C,S)(y)}{
       \pi_B^* T_g V_{B,S}(Ly)
          =\pi_C^* T_{b_{BC,S}(y)^{-1}g} V_{C,S}(y) .}
\end{equation}
To see the order, project \eqref{eq:sameF} and replace $u$ by
$wu$, where the common image of $w$ is $\ell_B(a_B(y))^{-1}g$.
This is a Hilbert space identity for almost every $y$ and then
\emph{every} $g$. In particular differences at two such points
may be compared in a single Hilbert space.

\section{From great circles to a polynomial on the sphere}\label{sec:great}

We give the analytic estimates for passing from section-dependent
choices to one choice on a large space. All sphere measures are
probabilities. A sequence of random vectors in a fixed finite
dimension is called tight if its norms are bounded in probability,
written $O_{\PP}(1)$. We will need this notion for coefficients
with no a priori moment bounds.

\subsection{Harmonic estimates}

Let $\cH_j(N)$ be the real harmonics of degree $j$ on $S^{N-1}$ and
let $\cP_l(N)$ be the restrictions of homogeneous polynomials of
degree $l$. Thus $\cP_l(N)=\bigoplus_{j=l,l-2,\ldots\ge0}\cH_j(N)$.
The harmonic spaces are orthogonal by the spherical Laplacian and
complete by polynomial approximation. From \eqref{eq:gegen},
for $N\ge3$, $j\ge1$ and $|u|\le r<1$,
\begin{equation}\label{eq:mult}
 \copyeq{abs(P_(j,N)(u)) <= abs(u) for j=1, <= u^2+(1-u^2)/(N-1) for j>=2, <= 4/(N-1)+(r^2+(1-r^2)/4)^(j/2)}{
 \begin{aligned}
|P_{j,N}(u)|&\le |u|,\quad j=1,\\
 |P_{j,N}(u)|&\le u^2+(1-u^2)/(N-1),\quad j\ge2,\\
 |P_{j,N}(u)|&\le 4/(N-1)+\big(r^2+(1-r^2)/4\big)^{j/2} .
\end{aligned}
 }
\end{equation}
Indeed $z$ in the integral has second moment $1/(N-1)$, and the
last bound separates $|z|>1/2$.

A polynomial $Y$ of degree at most $l$ satisfies
$\|Y\|_4\le C_l\|Y\|_2$ uniformly in $N$. Here is a direct proof.
For a homogeneous harmonic $Y$ of degree $j$, evaluate the
associated traceless symmetric tensor $A$ on a standard Gaussian
vector. The second moment is $j!\|A\|^2$ in the Euclidean tensor
norm. By Gaussian pairing, the fourth moment is a sum over pairings
between four copies, with all internal pairs zero by tracelessness.
Each contraction has absolute value at most $\|A\|^4$: contract
two tensors at a time over all their mutual indices, using
Cauchy--Schwarz in the contracted indices, and use the tensor
product when there are no mutual indices. Polar decomposition and
$\E |G|^{4j}\ge(\E|G|^{2j})^2$ transfer the bound to the sphere.
The finite orthogonal decomposition gives the assertion. This
also gives the estimate for the Euclidean norm of vector-valued
polynomials, by the triangle inequality on the squared components.

Two consequences will be used repeatedly. If $X,X'$ are jointly
uniform at fixed inner product $|u|\le r<1$ and $E$ has measure
$p$, then for every $\eta>0$ and all sufficiently large $N$,
\begin{equation}\label{eq:smallset}
 \copyeq{Pr(X in E, X' in E) <= C_(r,eta) p^(3/2) + eta p}{
   \PP(X\in E,\ X'\in E)\le C_{r,\eta}p^{3/2}+\eta p .}
\end{equation}
Use \eqref{eq:mult} to make the high-degree multipliers at most
$\eta$ in modulus. The $L^2$ norm of the low projection of
$\one_E$ is at most $C p^{3/4}$ by duality with the fourth-moment
bound. Next let $U$ be a uniform $a$-frame in $\R^N$, $1\le a\le N$,
$N\ge3$. The exact variance bound is
\begin{equation}\label{eq:variance}
 \copyeq{Var_U integral phi(Uv) dv <= (N-a)/(a(N-1)) norm(phi-mean(phi))_2^2}{
 \operatorname{Var}_U\int_{S^{a-1}}\phi(Uv)\dd v
       \le \frac{N-a}{a(N-1)}
                \left\|\phi-\int\phi\right\|_2^2 .}
\end{equation}
To see this, let $u$ be the inner product of two independent
directions on $S^{a-1}$. Average \eqref{eq:gegen} over $u$.
Odd degrees vanish. Writing $(x)_j=x(x+1)\cdots(x+j-1)$, the
multiplier on the squared norm at degree $2j$ is
\begin{equation}\label{eq:even}
 \copyeq{lambda_(2j)=sum_(h=0 to j) (-1)^h binom(2j,2h) (1/2)_(j-h) ((a-1)/2)_h (1/2)_h / ((a/2)_j ((N-1)/2)_h) = (1/2)_j ((N-a)/2)_j / ((a/2)_j ((N-1)/2)_j)}{
 \begin{aligned}
 \lambda_{2j}
 &=\sum_{h=0}^j(-1)^h\binom{2j}{2h}
   \frac{(1/2)_{j-h}((a-1)/2)_h}{(a/2)_j}
   \frac{(1/2)_h}{((N-1)/2)_h}\\
 &=\frac{(1/2)_j}{(a/2)_j}\,
                     \frac{((N-a)/2)_j}{((N-1)/2)_j}.
 \end{aligned}
 }
\end{equation}
The first equality uses the beta moments of $u^2$ and $z^2$, with
$u^2=1$ at $a=1$. For the second, use
$\binom{2j}{2h}(1/2)_h(1/2)_{j-h}=\binom jh(1/2)_j$ and the
binomial expansion of $\E(1-X)^j$ for $X$ beta with parameters
$(a-1)/2,(N-a)/2$, interpreted as zero or one at the endpoints.
The multipliers decrease weakly, so after removal of constants
the largest is $\lambda_2$. This gives \eqref{eq:variance} with
equality on every degree-two harmonic.

\begin{lemma}\label{lem:circleL2}
For fixed $l\ge0$, sufficiently large $N$ and $U$ a uniform
two-frame,
\[
  \E_U\operatorname{dist}_2(F\circ U,\cP_l(2))^2
    \ge c_l\,\operatorname{dist}_2(F,\cP_l(N))^2
                     \qquad(F\in L^2(S^{N-1})),
\]
where $c_l>0$ is independent of $N$.
\end{lemma}

\begin{proof}
For $I_l=\{-l,-l+2,\ldots,l\}$, expand the squared circle
projection in Fourier coefficients. By rotation invariance the
multiplier on the squared degree-$j$ norm in the left side is
\[
    1-\sum_{h\in I_l}\int_0^{2\pi}
       P_{j,N}(\cos\theta)e^{-\mathrm i h\theta}\frac{\dd\theta}{2\pi}.
\]
It is zero for the degrees in $\cP_l(N)$. For every other fixed
$j$ it tends to the positive probability that a symmetric simple
random walk after $j$ steps is outside $I_l$, since the integrand's
zonal factor tends to $(\cos\theta)^j$. If both $j,N$ tend to
infinity the multiplier tends to one by \eqref{eq:mult} and
dominated convergence. This proves the uniform separation.
\end{proof}

\subsection{Local errors bounded only in probability}

\begin{theorem}[Polynomial approximation in probability]\label{thm:circle}
Let $F_N$ be finite real measurable functions on $S^{N-1}$.
For a uniform two-frame $U$ let $\copyeq{q_U in P_l(2)}{q_U\in\cP_l(2)}$ be random, with
any conditional law given $U$. Take $v$ uniform on the circle,
independently of $(U,q_U)$. If $\copyeq{F_N(Uv)-q_U(v) = O_P(1)}{F_N(Uv)-q_U(v)=O_{\PP}(1)}$,
then there are deterministic $\copyeq{Q_N in P_l(N)}{Q_N\in\cP_l(N)}$ such that
\begin{equation}\label{eq:polytight}
 \copyeq{F_N(X)-Q_N(X)=O_P(1) for X uniform on S^(N-1)}{
           F_N(X)-Q_N(X)=O_{\PP}(1),\qquad X\text{ uniform on } S^{N-1}.}
\end{equation}
If the hypothesis holds with convergence to zero in probability,
so does the conclusion.
\end{theorem}

\begin{proof}
Subtract any global polynomial and its restriction from $F_N,q_U$,
writing $G,h_U$ for the residuals. Write $p_N(M)$ for the tail of
$|G(X)|$ above $M$ and $e_N(M)$ for the corresponding tail of
$|G(Uv)-h_U(v)|$, which is unchanged by subtraction. Set
$D=l+1$, $c=1/(8\sqrt D)$. The circle bound
$\|h\|_\infty\le\sqrt D\|h\|_2$ follows from its $D$ Fourier
coefficients. If $\|h\|_\infty>3M/4$, the set $|h|>2cM$ has measure
at least $1/(2D)$, by integrating $|h|^2$ on and off that set.
Choose $r<1$ so that for every $v$ the arc $|v\cdot w|>r$ has
measure less than $1/(4D)$.

On $|G(Uv)|>M$ with error at most $cM$, an independent $w$ on the
\emph{same} circle therefore has probability at least $1/(4D)$ of
satisfying $|v\cdot w|\le r$ and $|h_U(w)|>2cM$. Pay for the
error at $w$ and then use \eqref{eq:smallset} at each allowed
inner product, dropping the conditions on the polynomial. This gives
\begin{equation}\label{eq:circletails}
 \copyeq{p_N(M) <= (1+4D) e_N(cM)+4D (C_(r,eta) p_N(cM)^(3/2) + eta p_N(cM))}{
 p_N(M)\le(1+4D)e_N(cM)
                +4D\big(C_{r,\eta}p_N(cM)^{3/2}+\eta p_N(cM)\big).
 }
\end{equation}
Choose $\eta$ and then $\alpha\in(0,1/4)$ so that
$4D(C_{r,\eta}\sqrt\alpha+\eta)\le c^5$.

First suppose $p(1)\le\alpha$, where $p(M)=\limsup_N p_N(M)$,
and $e_N(M)\to0$ at each $M>0$. Iterating gives
$p(c^{-j})\le\alpha c^{5j}$, in particular $M^2p(M)\to0$.
Clip $G$ to $[-M,M]$, obtaining $G^{(M)}$. On circles where
$\|h_U\|_\infty>8\sqrt D M$, compare it with zero. The limsup
probability of these circles is at most $2D p(M)$ since
$|h_U|>2M$ on a proportion at least $1/(2D)$ there. On all other
circles compare it with $h_U$. Off the clipping set the bounded
error goes to zero in probability for fixed $M$, and on the
clipping set it is at most $(1+8\sqrt D)M$. Consequently
\[
 \limsup_N\E_U\operatorname{dist}_2(G^{(M)}\circ U,\cP_l(2))^2
                     \le C_l M^2 p(M).
\]
Lemma~\ref{lem:circleL2}, projection and a sufficiently slow choice
$M\to\infty$ give global polynomial approximation of $G$ with
error tending to zero in probability.

For the general case let
\[
   b_N=\inf\{b>0:\ \exists Q\in\cP_l(N),\
                         \PP(|F_N(X)-Q(X)|>b)\le\alpha\}.
\]
This is finite. If $b_N\to\infty$ on a subsequence, subtract a
polynomial achieving the bound at $2b_N$ and divide the residuals
by $2b_N$. The normalized case just proved applies. Using error
threshold $1/4$ and rescaling would make $b_N/2$ admissible, a
contradiction. Thus we may subtract polynomials with
$p_N(M_0)\le\alpha$ at a common finite $M_0>0$. In
\eqref{eq:circletails} take first the limsup in $N$ and then $M\to\infty$.
Tightness gives $p(\infty)\le c^5p(\infty)$, proving
\eqref{eq:polytight}. If the original errors tend to zero, divide
by $M_0$ and apply the normalized case once more.
\end{proof}

\section{Compatible polynomial translations}\label{sec:glue}

Let $L$ be a finite-dimensional connected simply connected
nilpotent Lie group with Lie algebra $\mathfrak l$, and let
$J\le L^k$ be connected and closed, with Lie algebra $\mathfrak j$.
Write $\mathfrak l^r$ for its lower central terms, starting at
$r=1$. Fix $s$ as in \eqref{eq:order}. For $N\ge m$ let
$\mathfrak a_N(L,J)$ consist of the polynomial maps
$q:\R^N\to\mathfrak l$ satisfying
\begin{equation}\label{eq:allowed}
 \copyeq{q(0)=0, deg(q mod l^(r+1)) <= (s-1)r for r>=1, (q(x+h V p_i))_i in j for all x,V and real h}{
 \begin{aligned}
      q(0)&=0,\qquad \deg(q\bmod\mathfrak l^{r+1})\le(s-1)r
                                            &&(r\ge1),\\
      (q(x+hVp_i))_i&\in\mathfrak j
                                            &&(x,V,\ h\in\R).
 \end{aligned}
 }
\end{equation}
Here $x\in\R^N$ and $V\in\St(N,d)$. These spaces are Lie algebras
under pointwise bracket. A coefficient of total degree $a>0$
must belong to $\mathfrak l^{\lceil a/(s-1)\rceil}$, a condition
preserved by brackets, and the tuple constraint is preserved as
well. Set $\cA_N(L,J)=\exp\mathfrak a_N(L,J)$, a group under
pointwise multiplication. In particular \eqref{eq:change} belongs
to this group in the dimension of the smaller space. In any fixed
dimension tightness for its elements will mean tightness of all
coefficients of the logarithm.

\subsection{Dimension-independent coefficient spaces}

Represent $q$ by $q(tv)$ for $|v|=1$, with coefficients in the
fixed vector space of $\mathfrak l$-valued polynomials in $t$
of degree at most $(s-1)$ times the nilpotency class of $L$.

\begin{lemma}\label{lem:radial}
In these coordinates there are finite-dimensional spaces $W_j$
independent of $N\ge m$ such that
\begin{equation}\label{eq:radial}
 \copyeq{a_N(L,J)=direct sum_(j>=0) H_j(N) tensor W_j, W_(j+2) subset W_j}{
 \mathfrak a_N(L,J)=\bigoplus_{j\ge0}\cH_j(N)\otimes W_j,\qquad
                 W_{j+2}\subseteq W_j .
 }
\end{equation}
The same holds on imposing fixed linear restrictions on the
coefficient vectors, taking fixed linear images, or intersecting
spaces of this form. If $W_j=W_{j+2}\oplus B_j$, one also has
\begin{equation}\label{eq:radialsplitting}
 \copyeq{a_N(L,J)=direct sum_j P_j(N) tensor B_j}{
 \mathfrak a_N(L,J)
                  =\bigoplus_j\cP_j(N)\otimes B_j .
 }
\end{equation}
The latter splitting respects restriction to smaller spheres of
dimensions in this range.
\end{lemma}

\begin{proof}
Apply \eqref{eq:fischer} to $q$ componentwise. For each
$\lambda=(\lambda_i)_i$ annihilating $\mathfrak j$, the condition
on $\sum_i\lambda_i q(x+hVp_i)$ is exactly the separate condition
of Theorem~\ref{thm:kernel} for each term
$|y|^{2a}Y_{j,\nu}(y)w$, $w\in\mathfrak l$. Namely
$(\lambda_i w)_i\in L_{a+j}(P)$. It suffices to test $h=1$,
since dilating $P$ leaves these spaces unchanged at nonzero $h$,
and then one uses continuity. This describes $W_j$ by the
independent coefficients of $t^{2a+j}$, with the degree and
constant-term constraints from \eqref{eq:allowed}. It is independent
of $N$. Replacing $j+2$ by $j$ at fixed radial degree increases
$a$ by one, hence relaxes the annihilator condition. This proves
the inclusion. Linear restrictions, images and intersections act
on the $W_j$ separately, preserving the inclusion. The degrees of
$t$ have the parity of $j$, so the $B_j$ for the two parities are
also independent. Regrouping gives \eqref{eq:radialsplitting},
and homogeneous polynomials restrict to homogeneous polynomials.
\end{proof}

We record a lifting observation. Suppose a fixed map on the value
spaces gives a surjection between two such families. A deterministic
sequence in the image with tight restriction to a random $m$-frame
has lifts with the same property. Indeed choose bounded linear right
inverses on each $W_j$ and apply them in \eqref{eq:radial}. They
increase the spherical $L^2$ norm of the vector of radial coefficients
by at most a fixed factor. The input norms are bounded, since
tightness of the values on a random direction implies this by
the fourth-moment bound and Paley--Zygmund applied to the squared
norm. For the lifts, the expected squared norm on the random
$m$-frame equals the squared norm on the large sphere. In fixed
dimension $m$ this controls the coefficients by equivalence of
norms. The right inverses need not commute with restriction.

\subsection{Matching along one random ray}

\begin{proposition}\label{prop:glue}
For each $N$ let $U$ be a uniform $m$-frame in $\R^N$ and
$h_U\in\cA_m(L,J)$ a random element with any conditional law
given $U$. Take $v$ uniform in $S^{m-1}$ independently of these
data. Given $X=Uv$, let $(U',h_{U'},v')$ be a conditionally
independent copy, so $U'v'=X$. Suppose the coefficients in $t$ of
\begin{equation}\label{eq:ray}
 \copyeq{log(h_U(tv)^(-1) h_(U')(tv'))}{
 \log\big(h_U(tv)^{-1}h_{U'}(tv')\big)
 }
\end{equation}
are tight as $N\to\infty$. There are deterministic
$g_N\in\cA_N(L,J)$ such that
\begin{equation}\label{eq:glued}
 \copyeq{coefficients of log(g_N(U y)^(-1) h_U(y)) are tight}{
      \log\big(g_N(Uy)^{-1}h_U(y)\big)=O_{\PP}(1)
                          \quad\text{in coefficients in }y .}
\end{equation}
\end{proposition}

\begin{proof}
First use additive notation, allowing any linear family in
Lemma~\ref{lem:radial}. Express the radial coefficient vector at
$v$ in bases of the $B_j$, and take coordinatewise conditional
medians given $X$. They can be taken measurably by rational
thresholds. In each coordinate the difference from the median is
tight. Indeed when it exceeds $M$ in absolute value, the independent
conditional sample lies on the other side of the median with
probability at least $1/2$, giving a difference greater than $M$.

Each median function on $S^{N-1}$ therefore differs on the random
section from a member of $\cP_j(m)$ by a tight error on a uniform
direction. Choose a further independent two-frame inside the
$m$-frame. Theorem~\ref{thm:circle} on the composed two-frame
gives a global polynomial in $\cP_j(N)$ for this coordinate.
Reassemble by \eqref{eq:radialsplitting}. The difference is tight
on a uniform direction in the section, hence in coefficients in
dimension $m$. Indeed by compactness, a polynomial of unit
coefficient norm has radial coefficient vector of norm at least
some $\gamma>0$ on a proportion at least $\gamma$ of the sphere.
This proves the additive assertion.

Proceed through the lower central series. At the start of step $r$
the current local residual $h$ has logarithm tight modulo
$\mathfrak l^r$, true initially for $r=1$. In the fixed space
$\mathfrak a_m$ split it by a linear section as
$\log h=e+b$, with $e$ tight and $b$ taking values in
$\mathfrak l^r$. In \eqref{eq:ray} modulo $\mathfrak l^{r+1}$
every bracket containing $b$ or $b'$ vanishes, and the remaining
brackets have tight coefficients. Thus the difference of the
two $b$'s on the common ray is tight modulo $\mathfrak l^{r+1}$.
Apply the additive assertion to the image, in
$\mathfrak l^r/\mathfrak l^{r+1}$, of the maps in
$\mathfrak a_N$ valued in $\mathfrak l^r$. These families are
covered by Lemma~\ref{lem:radial}. Lift the result to such a map
$\widetilde b_N$ and replace $h(y)$ by
$\exp(-\widetilde b_N(Uy))h(y)$. The logarithm is now tight
modulo $\mathfrak l^{r+1}$. The relative product in \eqref{eq:ray}
is exactly unchanged, since the same element multiplied both
values on the left. The product of the global factors
$\exp(\widetilde b_N)$ in order of construction gives $g_N$.
\end{proof}

\section{Detecting the significant types on a small section}\label{sec:detect}

Return to the limiting records of Section~\ref{sec:records}.
Use $I=[R+1,R+2]$ with Lebesgue probability. On a $b$-dimensional
section $B$ let
\[
       \alpha_\rho(v)=\int_I w_{B,\rho}(tv)\dd t,\qquad
       \beta_\rho(B)=\int_{S^{b-1}}\alpha_\rho(v)\dd v .
\]
The sum of the $\alpha_\rho$ is at most one almost everywhere.

\begin{lemma}\label{lem:energy}
With expectation over the records,
\begin{equation}\label{eq:energy}
 \copyeq{lim as tau decreases to 0 of sup over b>=m of E sum_(beta_rho<=tau) beta_rho = 0}{
   \lim_{\tau\downarrow0}\ \sup_{b\ge m}\
               \E\sum_{\beta_\rho(B)\le\tau}\beta_\rho(B)=0 .}
\end{equation}
\end{lemma}

\begin{proof}
The multiset of nonzero $\alpha_\rho(v)$ on a uniform direction
has a law independent of $b$. Restrict to a uniform $m$-frame and
use \eqref{eq:match} on a uniform direction in it. Unmatched
weights are zero on that section. For a uniform pair $v,w$ at
angle $\theta$, the same matching works at both points. Hence
\[
      \E\sum_\rho|\alpha_\rho(v)-\alpha_\rho(w)|\longrightarrow0
                      \quad(\theta\to0)
\]
uniformly in dimension. The expectation is exactly that in
dimension $m$, where the assertion follows by finite truncation,
$L^1$ approximation by continuous functions and bounded convergence.

First discard terms with $\alpha_\rho(v)\le u$, at arbitrarily
small total expected cost as $u\downarrow0$ by the multiset law.
If $\alpha_\rho(v)>u$ and $\alpha_\rho(w)\le u/2$, the former
is at most twice the absolute difference. Choose a small fixed
positive $\theta$ to bound that contribution. For the other terms
put $E_\rho=\{\alpha_\rho>u/2\}$, $p_\rho=|E_\rho|$. Given the
record, apply \eqref{eq:smallset} to the remaining sum in high
dimension. Its contribution is at most
\[
   \sum_{\beta_\rho\le\tau}\PP(v,w\in E_\rho)
   \le\sum_{\beta_\rho\le\tau}(C_{\theta,\eta}p_\rho^{3/2}+\eta p_\rho)
   \le\frac2u\big(C_{\theta,\eta}\sqrt{2\tau/u}+\eta\big).
\]
Choose $\eta$ and then $\tau$ small. The finitely many remaining
dimensions are handled by dominated convergence.
\end{proof}

Take $B$ of dimension $2N$, $Y$ a uniform $N$-plane in $B$ and
$A$ a uniform $a$-plane inside $Y^\perp$ in $B$, where $m\le a\le N$.
The planes are chosen independently of the intrinsic record of
$B$. Select, from $A$ alone, the types with $\beta_\rho(A)>\tau/2$
and carry them to $B$. There are at most $2/\tau$ of them.
Writing $P_A$ for the mean over the unit sphere of $A$,
\eqref{eq:match} shows that any upper type with $P_A\alpha_\rho>0$
has that weight on $A$. By \eqref{eq:variance} and Chebyshev, the
probability of missing even one type with $\beta_\rho(B)>\tau$ is
at most
\[
    \frac{4}{\tau^2}\frac{2N-a}{a(2N-1)}
            \sum_\rho\|\alpha_\rho\|_2^2
       \le \frac{4}{\tau^2}\frac{2N-a}{a(2N-1)}.
\]
On this failure event bound the loss on $Y$ by one. Elsewhere it
is at most $\sum_{\beta_\rho(B)\le\tau}P_Y\alpha_\rho$. Its
unrestricted expectation is bounded by \eqref{eq:energy}, since
$Y$ is marginally uniform given the record on $B$. Independence
of $A$ and $Y$ is unnecessary.

In particular, choose positive $\eps_l$ with
$\sum_{l\ge1}2^l\eps_l<\delta/16$. We can choose thresholds
$\tau_l\downarrow0$ and strictly increasing integers $a_l\ge m$
so that the following holds for every $N\ge a_l$. Use nested
uniform planes $A_l$ in $Y^\perp$ of dimensions $a_l$. At level
$l$ take the types above threshold $\tau_l/2$ on $A_l$, together
with all earlier choices carried to $A_l$. Denote the resulting
finite set by $S_l$, also when carried to larger spaces. Then
\begin{equation}\label{eq:loss}
 \copyeq{E Delta_l <= epsilon_l, Delta_l = integral_(I x S(Y)) norm(F_B(tv,.) - V_(B,S_l)(tv))_2^2 dt dv}{
  \E\Delta_l\le\eps_l,\qquad
  \Delta_l=\int_{I\times S(Y)}
             \|F_B(tv,\cdot)-V_{B,S_l}(tv)\|_2^2\dd t\dd v .}
\end{equation}
Importantly the selection itself uses only the flag through $A_l$,
whose marginal law is independent of $N$. We use coordinates
for $L_l=L_{S_l}, J_l=J_{S_l}$ from that flag and write
$\pi_{pl}:L_p\to L_l$ for forgetting types when $p\ge l$.

\section{Pairs of sections with a common direction}\label{sec:mark}

The parameter $N$ is still fixed while $j\to\infty$. Choose a
uniform isometry $U:\R^m\to Y$ and an independent uniform unit
vector $v$ of $\R^m$. Set $X=Uv$ and sample a second pair $U',v'$
independently given $X$. For $a_l\le N$ use the flags
\begin{equation}\label{eq:spaces}
 \copyeq{A_l subset C_l=A_l plus R X subset M_l=A_l plus U R^m subset B, M'_l=A_l plus U' R^m}{
 A_l\ \subset\ C_l=A_l\oplus\R X\
     \subset\ M_l=A_l\oplus U\R^m\ \subset\ B,\qquad
               M'_l=A_l\oplus U'\R^m ,
 }
\end{equation}
as well as those from $M_l\subset M_p$ for $l<p$, and their
subflags. We may take $N>m$. Give each space its own independent
uniform parametrization, using the same parametrization at common
nodes. In formulas we suppress the changes by relative isometries.

Each individual flag has the invariant flag law by orthogonal
invariance. In that flag, conditional on its ancestors, a lower
relative frame is uniform and independent of the upper records.
This is precisely the independence used in Section~\ref{sec:flags};
it need not hold given all the other subspaces in the diagram.
Matching the types along different flags starting at $A_l$ is
consistent by \eqref{eq:flag}. We will use \eqref{eq:transport}
for $B,M_l$ at $tUv$ with $t\in I$. Although $U\R^m$ is a null
subspace in $M_l$, conditional on the frames $B,M_l$ alone it
is uniform inside $M_l$ and independent of their two-space record.
In coordinates this independence holds before passage to the
limit and persists by the product law. First apply
\eqref{eq:transport} simultaneously to every finite set of active
types on $M_l$, then evaluate at almost all $t,v$ by this uniformity.
Only afterwards select $S_l$. This order avoids restricting an
almost-everywhere identity to a distinguished null set.

\subsection{Two comparison identities}

Using the coordinates from the reference flag put
\[
              h_l(y)=b_{B M_l,S_l}(Uy)\in L_l,\qquad y\in\R^m .
\]
Then $h_l\in\cA_m(L_l,J_l)$. The identities \eqref{eq:flag} are
polynomial identities and give, for $l<p$,
\begin{equation}\label{eq:two}
 \copyeq{h_l(tv)^(-1) h'_l(tv')=b_(M_l C_l)(tX) b_(M'_l C_l)(tX)^(-1), h_l(y)^(-1) pi_(pl) h_p(y)=b_(M_p M_l)(Uy)^(-1)}{
 \begin{aligned}
 h_l(tv)^{-1}h'_l(tv')&=
    b_{M_l C_l,S_l}(tX)\, b_{M'_l C_l,S_l}(tX)^{-1},\\
 h_l(y)^{-1}\pi_{pl}(h_p(y))&=b_{M_p M_l,S_l}(Uy)^{-1}.
 \end{aligned}}
\end{equation}
For example $h_l(tv)b_{M_l C_l,S_l}(tX)$ is the change from
$C_l$ to $B$ whichever branch is used. For fixed $l,p$ the
individual factors on the right are taken on flags of fixed
dimensions. Their marginal laws, including the reference flag
and the indicated directions in local coordinates, do not depend
on $N$. This follows by marginalizing the original diagrams before
taking the common subsequence. The choices after taking the limits
are fixed measurable functions of those small records. Thus both
left sides have tight logarithmic coefficients. More precisely we
can restrict the countable group data to finite lists at arbitrarily
small probability cost, then use the fixed multiplication polynomials
on these lists. No tightness of $h_l$ itself has been claimed.

\subsection{Conditional independence in the limit}

To use Proposition~\ref{prop:glue} the first comparison in
\eqref{eq:two} must hold for conditionally independent marked
frames. We justify this passage through the weak limit.

\begin{lemma}\label{lem:mark}
Let $2\le m\le N$ be fixed and let $\nu$ be a law of $(U,w)$
on $\St(N,m)$ times a compact metric space, with uniform frame
marginal. Adjoin an independent uniform $v\in S^{m-1}$ and set
$X=Uv$. The law of two copies of $(U,w,v)$ independent given $X$
is weakly continuous in $\nu$.
\end{lemma}

\begin{proof}
For a continuous real $\psi$ the operator
\[
           D_\psi F(U)=\int_{S^{m-1}}\psi(v)F(Uv)\dd v
\]
is compact from sphere $L^2$ to frame $L^2$. The kernel of
$D_\psi^*D_\psi$ in absolute value is bounded by $\|\psi\|_\infty^2$
times the density of two independent directions on one common
uniform frame relative to independent ambient directions. At
inner product $u$ this density is
$c_{m,N}(1-u^2)^{(m-N)/2}$, the ratio of the two inner product
densities. It has integral one on each row and column, with
uniformly vanishing tail integrals by invariance. Truncation gives
Hilbert--Schmidt kernels with errors tending to zero in operator
norm by the Schur bound. This proves compactness.

For continuous real $a(U,w)$, the function
$\widetilde a(U)=\E_\nu[a\mid U]$ varies weakly in $L^2$ under weak
convergence of $\nu$, by boundedness and the fixed marginal. Hence
\[
             \E[a(U,w)\psi(v)\mid X]=D_\psi^*\widetilde a(X)
\]
varies strongly in $L^2$. Integrating products of two such
conditional expectations gives the claim by uniform density of
finite sums of product tests.
\end{proof}

At finite $j$ take as outer data the records of $B,Y$, the reference
planes $A_l$ and the flags among these spaces. In the basis of $Y$
also retain the probability measure $\nu_{j,N}$ obtained with the
outer sample fixed, by sampling $U$ and the parametrizations of
the $M_l$. Its mark $w$ contains all records on that branch needed
to define the $h_l$, including the relative frames. It excludes
$v$ and the $C_l$. These are the compact records, before any
nilpotent groups are extracted. The full diagram includes both
samples and the shared $C_l$ records. Conditional on the underlying
outer sample, the marginal of the two marked branches is the
law in Lemma~\ref{lem:mark} for $\nu_{j,N}$.

Include these measures in the convergence in
Section~\ref{sec:records}. Testing against any continuous function
of the outer data including the retained measure, the lemma
identifies the limiting conditional law of the two marked branches
with that constructed from the limiting $\nu_N$. Now extract
$h_l$ measurably from the outer data and one marked branch. This
gives exactly the sampling in Proposition~\ref{prop:glue}.
The extra records on $C_l$ establish the bound in \eqref{eq:two}
without being conditioned on in the sampling.

\subsection{Selection of the outer data}

For $l$ and an integer $D>0$ define a function of one branch
\[
 \begin{split}
 Z_{l,D}(\xi)=\sup_{0\le\theta\le\xi,\,r}
     \int_I\E_{v,w}\big\|&
       T_{r(tv)}V_{M_l,S_l}(tUv)\\[-2pt]
        &-T_{r(tw)}V_{M_l,S_l}(tUw)\big\|_2^2\dd t .
 \end{split}
\]
Here $v,w$ are unit vectors uniform at angle $\theta$ in $\R^m$.
The logarithm of $r:\R^m\to L_l$ ranges over the coefficient ball
of radius $D$ in degree at most $(s-1)$ times the nilpotency class
of $L_l$. Its translates of this fixed vector-valued function form
a compact set in $L^2(\dd t\,\dd v;\cV_{M_l})$ by strong continuity
and bounded convergence. Each function in this set has angular
increments tending to zero in mean square by continuous
approximation. The norm of the increment is $2$-Lipschitz in the
function, by the uniform marginals, so this conclusion is uniform
on the compact set. Continuity in angle and coefficients makes
the supremum measurable. Thus $0\le Z_{l,D}\le4$ and its
expectation before conditioning goes to zero as $\xi\downarrow0$,
uniformly in $N$, since it uses only a fixed small diagram.

We may now choose one outer sample for each $N$, passing to a
subsequence in $N$ so that the following properties hold.
\begin{enumerate}[label=(\roman*)]
\item The mean of $F_B(tv,u)$ over $I\times S(Y)\times\bar K_B$
is at least $\delta/2$, and $\Delta_l\le2^{-l}$ at all available
levels.
\item On every fixed finite initial segment the groups $L_l,J_l$,
their projection maps and coordinate descriptions are eventually
constant. The logarithmic coefficients in both comparisons
\eqref{eq:two} are tight under the conditional branch laws at
every fixed pair of levels.
\item For every fixed $l,D$ one has
\begin{equation}\label{eq:modulus}
 \copyeq{lim_(xi to 0+) limsup_N E_(nu_N) Z_(l,D)(xi)=0}{
 \lim_{\xi\downarrow0}\limsup_{N\to\infty}
                              \E_{\nu_N} Z_{l,D}(\xi)=0 .
 }
\end{equation}
\end{enumerate}

Indeed the mass event has probability at least $\delta/2$ by
\eqref{eq:mass} and the uniform choice of $Y$. Failures for the
$\Delta_l$ cost at most $\sum_l2^l\eps_l<\delta/16$. Restrict
the discrete data on successive initial segments to finite lists
at total cost less than $\delta/16$. For each fixed comparison and
integer $q\ge1$, choose a coefficient bound so that the conditional
probability of exceeding it is at most $2^{-q}$ outside an outer
exception of arbitrarily small prescribed probability, using
unconditional tightness and Markov's inequality. Likewise choose
$\xi$ for each $l,D,q$ so that the conditional expectation in
\eqref{eq:modulus} is at most $2^{-q}$ off a prescribed exception.
Allocate total probability less than $\delta/8$ to these countably
many exceptions. Impose only conditions at available levels.
Keep all the almost sure properties above and the Lebesgue-point
property used below. A diagonal subsequence of the finite lists
then gives (i)--(iii). None of the bounds needs to be uniform in
the level.

\section{A single sequence with bounded harmonic tails}\label{sec:restore}

\subsection{Compatibility as the accuracy increases}

Work with the selected outer samples and the eventual data on each
fixed initial segment. Write
$\cA_{l,n}=\cA_n(L_l,J_l)$ for $n\ge m$ and put
\[
             \cD_{l,n}=\bigcap_{p\ge l}\pi_{pl}\cA_{p,n}.
\]
The images form a decreasing sequence of groups. It stabilizes at
some $p=p(l)$ \emph{independent of $n$}. In logarithms, by
Lemma~\ref{lem:radial}, each image is specified by subspaces in
a fixed finite list of radial coefficient spaces at level $l$.
Each decreasing chain of those subspaces stabilizes. In particular
$\pi_{l+1,l}\cD_{l+1,n}=\cD_{l,n}$ by projection from a common
sufficiently high level. Surjectivity on the original
$\cA_{l,n}$ is not needed.

By Proposition~\ref{prop:glue} applied to the first comparison
in \eqref{eq:two}, for every fixed $l$ we obtain
$p_{N,l}\in\cA_{l,N}$ such that
\begin{equation}\label{eq:resid}
 \copyeq{log(p_(N,l)(Uy)^(-1) h_l(y)) = O_P(1) in coefficients}{
 \log\big(p_{N,l}(Uy)^{-1}h_l(y)\big)
                           =O_{\PP}(1)\quad\text{in coefficients}.
 }
\end{equation}
By the second comparison in \eqref{eq:two} we can replace
$p_{N,l}$ by $\pi_{p(l),l}p_{N,p(l)}\in\cD_{l,N}$ while preserving
\eqref{eq:resid}. Make these replacements from the original family.
Only products of tight relative terms are involved.

We now choose $g_{N,l}\in\cD_{l,N}$ satisfying \eqref{eq:resid}
in place of $p_{N,l}$, with exact compatibility. Start with
$g_{N,1}=p_{N,1}$. For $\pi=\pi_{l+1,l}$ put
\[
             d_N=(\pi p_{N,l+1})^{-1}g_{N,l}\in\cD_{l,N}.
\]
On a uniform $m$-frame its logarithmic coefficients are tight,
by inserting $\pi h_{l+1}$ and then $h_l$ in this relative product
and using \eqref{eq:resid} and \eqref{eq:two}. Apply the lifting
observation after Lemma~\ref{lem:radial} to logarithms to obtain
$\widetilde d_N\in\cD_{l+1,N}$ with the same tightness. Set
\[
       g_{N,l+1}=p_{N,l+1}\widetilde d_N,\qquad
                       \pi g_{N,l+1}=g_{N,l}.
\]
Right multiplication leaves \eqref{eq:resid} valid since the
new relative product is multiplied on the left by
$\widetilde d_N(Uy)^{-1}$. Choose $b_N\to\infty$ sufficiently
slowly that the data through every $p(l)$ needed for $l\le b_N$
are available and coincide with the eventual data. Perform the
induction to $b_N$. The bound \eqref{eq:resid} will be used only
at fixed levels, never uniformly at the changing last level.

\subsection{Preserving the forbidden configuration}

Identify $Y$ with $\R^N$ and take
\begin{equation}\label{eq:latitude}
 \copyeq{x_i(t)=(p_i,sqrt(t^2-R^2))/t, y_i=t W x_i(t)}{
       x_i(t)=t^{-1}(p_i,\sqrt{t^2-R^2})\in S^d,\qquad
                  y_i=tW x_i(t),\quad t\in I,}
\end{equation}
where $W:\R^{d+1}\to Y$ is a uniform isometry. This is a copy of
$P$ with its original distances. Its centre is perpendicular to
the directions of the copy, so direct substitution into an
almost-everywhere statement about translations would be invalid.
Before selection of the outer sample, $Y$ is uniform independently
of the intrinsic record on $B$. Hence each $y_i$ has an absolutely
continuous distribution in $B$ given that record when $t$ is
uniform on $I$. Thus in the selection of Section~\ref{sec:mark}
we can and do require Proposition~\ref{prop:zero} to apply for
almost every $t,W$.

Lift $g_{N,b_N}(y)$ pointwise to $a(y)\in K_B$ under the quotient
at the final level. Such a measurable lift is obtained by linear
right inverses in logarithms and successive lifting. Put
\[
        F_N^*(t,v,u)=F_B(tv,a(tv)u),\qquad v\in S(Y),\quad u\in\bar K_B .
\]
The function has values in $[0,1]$ and retains mean at least
$\delta/2$ by invariance. The tuple of its pointwise lifts need
not belong to $H_B$. Instead, for each tuple \eqref{eq:latitude}
use \eqref{eq:allowed} and \eqref{eq:quotient} to lift
$(g_{N,b_N}(y_i))_i$ to \emph{one tuple} $(h_i)_i\in H_B$.
The translations by $a(y_i)$ and $h_i$ have identical actions on
$V_{B,S_{b_N}}$. By \eqref{eq:zero} and telescoping the products
of the original bounded functions,
\[
 \int\prod_i F_N^*(t,Wx_i(t),u)\dd\kappa_B(u)
 \le 2\sum_i\|F_B(y_i,\cdot)-V_{B,S_{b_N}}(y_i)\|_2 .
\]
This pointwise inequality requires no measurable choice of the
tuple lift. The uniform vertex marginals and \eqref{eq:loss} with
the selected bounds imply
\begin{equation}\label{eq:prodsmall}
 \copyeq{E_(t,W,u) product_i F_N^*(t,W x_i(t),u) <= 2k 2^(-b_N/2) tends to 0}{
     \E_{t,W,u}\prod_i F_N^*(t,Wx_i(t),u)
                   \le 2k\,2^{-b_N/2}\longrightarrow0 .}
\end{equation}

\subsection{Mean-square control of small angles}

For $v,w$ uniform at angle $\theta$ in $S(Y)$ write
$D_N(\theta)=\E_{t,v,w,u}|F_N^*(t,v,u)-F_N^*(t,w,u)|^2$.
For fixed $l\le b_N$, replacing $F_N^*$ by
$T_{g_{N,l}(tv)}V_{B,S_l}(tv)$ costs at most $2^{-l/2}$ in $L^2$
by exact projection and the selected $\Delta_l$. Sample both
directions in the same uniform $m$-frame $U$. Pulling back the
two vectors by \eqref{eq:transport} expresses their squared
increment in the small section $M_l$ with
\[
                      r(y)=h_l(y)^{-1}g_{N,l}(Uy).
\]
This map depends on the marked frame, before taking the two
directions inside the frame or the radius. Its logarithm has
tight coefficients by \eqref{eq:resid}. Thus for every $D>0$,
\[
 \sup_{\theta\le\xi}\sqrt{D_N(\theta)}
    \le 2\,2^{-l/2}
       +\big(\E_{\nu_N} Z_{l,D}(\xi)
              +4\PP_{\nu_N}(\|\log r\|_{\mathrm{coeff}}>D)\big)^{1/2}.
\]
Choose $l$ and then an integer $D$ large, then use
\eqref{eq:modulus}. This gives
\begin{equation}\label{eq:angsmall}
 \copyeq{lim_(xi to 0+) limsup_N sup_(0<=theta<=xi) D_N(theta)=0}{
 \lim_{\xi\downarrow0}\limsup_N\sup_{0\le\theta\le\xi}
                                            D_N(\theta)=0 .
 }
\end{equation}
Let $\Pi_{N,j}$ denote harmonic projection of degree $j$ in the
sphere variable. At fixed positive small angle each squared
harmonic norm in $D_N(\theta)$ has multiplier
$2(1-P_{j,N}(\cos\theta))$, nonnegative and at least one for all
large $j,N$ by \eqref{eq:mult}. Hence
\begin{equation}\label{eq:lowtail}
 \copyeq{lim_(D to infinity) limsup_N E_(t,u) sum_(j>D) norm(Pi_(N,j) F_N^*(t,.,u))_2^2=0}{
 \lim_{D\to\infty}\limsup_N\E_{t,u}
            \sum_{j>D}\|\Pi_{N,j}F_N^*(t,\cdot,u)\|_2^2=0 .
 }
\end{equation}

Choose $t_N,u_N$ so that $G_N(v)=F_N^*(t_N,v,u_N)$ satisfies
\begin{equation}\label{eq:sequence}
 \copyeq{integral G_N >= delta/4, E_W product_i G_N(W x_i(t_N)) tends to 0, harmonic L2 tails vanish uniformly in the limit}{
 \begin{gathered}
      \int G_N\ge\delta/4,\qquad
            \E_W\prod_iG_N(Wx_i(t_N))\longrightarrow0,\\
          0\le G_N\le1,\qquad
      \lim_{D\to\infty}\limsup_N\sum_{j>D}\|\Pi_{N,j}G_N\|_2^2=0 .
 \end{gathered}}
\end{equation}
Indeed the mass condition has probability at least $\delta/4$.
By Markov's inequality and \eqref{eq:prodsmall} we may require
the product average to tend to zero at a cost tending to zero.
For each $q\ge1$ choose a cutoff $D_q$ using \eqref{eq:lowtail}
so the tail exceeds $2^{-q}$ with probability at most
$\delta 2^{-q}/16$ for all sufficiently large $N$. Require the
bounds on a growing initial segment of $q$'s. Finally pass to
$t_N\to t_*\in I$. We may replace $x_i(t_N)$ by $x_i(t_*)$ in
\eqref{eq:sequence} since the high tail is small and
$P_{j,N}(\cos\theta)\to1$ as $\theta\to0$ uniformly in $N$ for
bounded $j$ by \eqref{eq:gegen}. Each replacement thus has
vanishing mean-square error.

\section{The joint Gaussian limit}\label{sec:gaussian}

We give a limit theorem for arbitrary finite real Gram matrices.
The use of one function at every vertex and of the same variables
for different input correlations is important. The argument is
related to Gaussian polynomial closure and weighted chaos
decompositions in \cite{HMP,Assaad,Jones}. We include the details
for rotations and joint inputs, including singular matrices and
negative correlations.

\begin{theorem}[Rotated low-degree limits]\label{thm:gauss}
Let $\copyeq{G_N: S^(N-1) -> [0,1]}{G_N:S^{N-1}\to[0,1]}$ be measurable with
\begin{equation}\label{eq:G1}
 \copyeq{lim as D tends to infinity of limsup_N sum_(j>D) norm(Pi_(N,j) G_N)_2^2 = 0}{
    \lim_{D\to\infty}\limsup_{N\to\infty}
                  \sum_{j>D}\|\Pi_{N,j}G_N\|_2^2=0 .}
\end{equation}
A subsequence has the following joint limits. There is a single
measurable $F$ with values in $[0,1]$ on a countable product of
standard Gaussian lines and mutually independent centred Gaussian
fields $Z_{l,a}$, $l,a\ge1$, such that
\begin{equation}\label{eq:G2}
 \copyeq{(G_N(W x_i))_i converges in law to (F((Z_(l,a)(x_i))_(l,a)))_i, E Z_(l,a)(x) Z_(l,a)(y)=(x dot y)^l}{
 \begin{gathered}
        (G_N(Wx_i))_{i=1}^p\ \Longrightarrow\
                \big(F((Z_{l,a}(x_i))_{l,a})\big)_{i=1}^p ,\\
        \E Z_{l,a}(x) Z_{l,a}(y)=(x\cdot y)^l .
 \end{gathered}}
\end{equation}
Here $x_1,\ldots,x_p$ are any finite list of unit vectors and
$W$ is a uniform isometric embedding of their linear span.
Convergence for fixed $p$ is uniform over their Gram matrices
in bounded Lipschitz distance. Conversely every such $F$ occurs.
\end{theorem}

\begin{proof}
\emph{Replacing a frame by Gaussian inputs.}
Place the vectors in $\R^p$ and take an $N\times p$ matrix $A$ of
independent standard Gaussians. In the polar decomposition
$A/\sqrt N=WB$, $W$ is a uniform frame independent of
$B=(A^\top A/N)^{1/2}$ by invariance. For fixed $p$,
$B\to\Id$ in every finite moment by the entrywise law of large
numbers with moment bounds and continuity of the positive square
root. For a degree-$j$ harmonic $h$ extended homogeneously,
\begin{equation}\label{eq:polar}
 \copyeq{E abs(h(Wx)-h(Ax/sqrt N))^2 <= o_(j,p)(1) norm(h)_2^2 for norm(x)=1}{
 \E|h(Wx)-h(Ax/\sqrt N)|^2
                         \le o_{j,p}(1)\|h\|_2^2\qquad(|x|=1).
 }
\end{equation}
Indeed each coefficient of the polynomial $z\mapsto h(Wz)$ is
a fixed linear combination of values on finitely many unit vectors
in $\R^p$ by interpolation. Its expected squared modulus is thus
$O_{j,p}(\|h\|_2^2)$. For $j\ge1$ the squared difference is bounded
after averaging in $W$ by this quantity times
$C_{j,p}\|B-\Id\|^2(1+\|B\|)^{2j-2}$. Constants are unchanged.

Write $I_j(a)$ for contraction of a symmetric tensor $a$ with the
degree-$j$ Wick tensor of a standard Gaussian input $z$. Thus
\[
 \exp(u\cdot z-|u|^2/2)=
     \sum_{j\ge0}\frac{I_j(u^{\otimes j})(z)}{j!},\qquad
                 \E I_j(a)^2=j!\|a\|^2 .
\]
Polarization defines $I_j$ linearly. Multiplying the generating
functions and taking expectation shows that moments sum over
pairings without pairs internal to a single Wick tensor. Between
inputs $Ax_i,Ax_{i'}$ each paired index contributes the scalar
$x_i\cdot x_{i'}$ times the identity contraction. Without taking
expectation, multiplication leaves unpaired indices in a single
Wick tensor and sums over the same partial pairings, by the same
exponential identity. For $h=\Pi_{N,j}G_N$, the polynomial
$h(z/\sqrt N)$ is exactly $I_j(a_{N,j})(z)$ for its symmetric
coefficient tensor, since every trace correction vanishes.
By \eqref{eq:polar} or the independent Gaussian radius, for each
$j$ these tensors are bounded in norm.

\emph{Separating tensors with no large partial contraction.}
Fix a free ultrafilter $\mathcal U$ on the dimension sequence.
In degree $j$ take the Hilbert ultraproduct $\mathcal T_j$ of
$\operatorname{Sym}^j\R^N$, namely bounded sequences modulo sequences
whose norm has ultralimit zero, with the ultralimit inner product.
For completeness, a Cauchy subsequence with successive distances
less than $2^{-r}$ has a limit by taking representatives with
successive differences at most $2^{1-r}$ on decreasing sets of
the ultrafilter, also requiring $N\ge r$ there. Use at $N$ the
last representative for which these requirements hold. The
summable differences give boundedness and convergence.

Symmetric tensor product $\odot$ descends to these spaces by
contractivity of symmetrization. Put
\[
 \mathcal E_j=
   \left(\overline{\Span}\{b\odot c:\ b\in\mathcal T_u,\
                  c\in\mathcal T_{j-u},\ 0<u<j\}\right)^\perp
                  \subseteq\mathcal T_j .
\]
Thus $\mathcal E_1=\mathcal T_1$. By induction products from the
$\mathcal E_l$ of total degree $j$ span a dense subspace of
$\mathcal T_j$. Only countably many finite approximations are
needed for all $[a_{N,j}]$, so in each $\mathcal E_l$ it suffices
to take an orthonormal basis $e_{l,a}=[e_{l,a,N}]$ of a separable
subspace containing the factors used. We allow empty or finite
lists and add unused independent variables to $F$.

Every flattening of $e_{l,a,N}$ into $u$ against $l-u$ indices,
$0<u<l$, has operator norm tending to zero along $\mathcal U$.
Otherwise top left and right singular unit vectors, chosen in
the symmetric powers by symmetry, give a product with nonzero
ultralimit inner product. Consequently contracting two basis
tensors over a positive number of indices which leaves a free
index on at least one of them gives a tensor of norm
$o_{\mathcal U}(1)$. Use the operator norm on that side and the
Hilbert--Schmidt norm on the other.

\emph{Joint convergence.}
For any finite list of indices consider the variables
\[
                 Z_{l,a,N}(x_i)
          = I_l(e_{l,a,N})(Ax_i)/\sqrt{l!}.
\]
In a pairing contributing to a joint moment, if two blocks are
connected without being fully paired to each other, contract all
edges between these two first. The norm just estimated tends to
zero. Remaining contractions are bounded by the product of the
tensor norms, by merging blocks over all shared edges at each
step. This creates no internal edges. The surviving complete
block pairs have equal degrees and give, after normalization,
$\one_{a=a'}(x_i\cdot x_{i'})^l$ in the limit. These are Gaussian
moments, determining the finite-dimensional laws. Tightness and
uniform integrability of every fixed moment follow from the same
bounds at higher even orders. The argument holds unchanged along
any converging Gram matrices, using their limiting entries, even
for negative entries. The fields exist by applying independent
isonormal Gaussian processes to $x^{\otimes l}$.

For a list $\alpha_1,\ldots,\alpha_b$, with $\alpha=(l,a)$,
degrees $l_i$ summing to $j$ and multiplicities $m_\alpha$, the
Wick product satisfies at a single input
\begin{equation}\label{eq:wick}
 \copyeq{I_j(sym tensor_(i=1 to b) e_(alpha_i,N))(Ax)/product_i sqrt(l_i!) = product_alpha He_(m_alpha)(Z_(alpha,N)(x)) + o_(L2,U)(1)}{
 \frac{I_j(e_{\alpha_1,N}\odot\cdots\odot e_{\alpha_b,N})(Ax)}
             {\prod_i\sqrt{l_i!}}
       =\prod_\alpha \mathrm{He}_{m_\alpha}(Z_{\alpha,N}(x))
                                +o_{L^2,\mathcal U}(1),
 }
\end{equation}
where $\mathrm{He}_r$ denotes the probabilists' Hermite polynomial.
In fact, multiply the Wick product for the first $b-1$ factors by
the last normalized variable. The term with no contraction is the
left side. If only part of a block is paired, or indices are split
over several blocks, the same partial contraction estimate kills
that term in $L^2$. Complete matches with an earlier block each
give one after normalization, up to a vanishing error, and their
number is its earlier multiplicity. This is precisely
$\mathrm{He}_{r+1}(z)=z\mathrm{He}_r(z)-r\mathrm{He}_{r-1}(z)$.
Multiplying a vanishing $L^2$ error by the new variable is valid
by the fourth-moment bound for fixed-degree Gaussian polynomials.
For each Wick degree this follows from the pairing bound above,
and a finite sum uses orthogonality.

\emph{Completion and uniformity.}
At a single input, \eqref{eq:wick} and moment convergence give
an isometry from the closed span of these degree-$j$ products
with squared norm $j!\|\cdot\|^2$ to the corresponding closed span
of Hermite products of weight $\sum_{l,a}l m_{l,a}=j$.
Apply it to $[a_{N,j}]$ to obtain $F_j$, including the limiting
constant in degree zero. Distinct weights are orthogonal and
$\|F_j\|_2^2=\lim_{\mathcal U}\|\Pi_{N,j}G_N\|_2^2$ by
\eqref{eq:polar}. Hence $F=\sum_j F_j$ converges in $L^2$.
Approximate first in degree using \eqref{eq:G1}, then by finitely
many products. The errors at a finite list of points are bounded
by their identical one-point norms. For the finite approximations
use the continuous mapping theorem on the Gaussian limits of
the $Z_{l,a,N}$, without assuming moment determinacy for higher
polynomials of Gaussians. This proves \eqref{eq:G2} along
$\mathcal U$, and the one-point law permits a version in $[0,1]$.

The limiting law depends continuously on the Gram matrix by the
same finite approximations. If convergence in bounded Lipschitz
distance failed to be uniform along $\mathcal U$ for a fixed $p$,
choose violating Gram matrices and take their ultralimit in the
compact correlation set. The varying-matrix proof gives a
contradiction. Finite intersection in $\mathcal U$ gives one
ordinary subsequence for the countably many $p$.

\emph{Converse.}
For each of finitely many pairs $(l,a)$ choose $M$ disjoint blocks
of $l$ coordinates, disjoint also across pairs, and use
\[
           M^{-1/2}\sum_{b=1}^M
                   \prod_{i\in I_{l,a,b}}\sqrt N\,v_i .
\]
Each is harmonic by multilinearity. With $v=Ax/\sqrt N$ the
ordinary multivariate central limit theorem gives the fields in
\eqref{eq:G2} as $M\to\infty$, for the selected pairs, by
independence of blocks. This works for varying convergent Gram
matrices by bounded moments. Moments of every fixed order converge
by the same independence, or by uniform higher Gaussian polynomial
moments. Equation~\eqref{eq:polar} transfers the conclusion to
$v=Wx$, since the spherical norms are bounded by the Gaussian
norms by polar decomposition. Higher fixed moments remain bounded
by pairing and the Gaussian radius.

Use a nested enumeration of pairs, with both the number used and
the number of blocks per pair tending slowly to infinity within
$N$ coordinates. Approximate $F$ in Gaussian $L^2$ by polynomials
$Q_r$ in finitely many coordinates, with error at most $2^{-r}$.
Let $G_N$ be $Q_{r(N)}$ of the block variables clipped to $[0,1]$.
Choose $r(N)\to\infty$ slowly enough that for each $r\le r(N)$
the squared distance from the clipped $Q_r$ is at most
$(2^{-r}+2^{-r(N)})^2+2^{-r(N)}$. Such choices follow by one-point
convergence for each finite list and the contraction of clipping.
For fixed $r$ the difference of $Q_r$ and its clipping has limiting
norm at most $2^{-r}$ by moment bounds. Thus the resulting sequence
is arbitrarily well approximated in $L^2$ by polynomials of fixed
degree, giving \eqref{eq:G1}, and has the claimed joint limits
by the uniform vertex marginals.
\end{proof}

\begin{corollary}[The diagonal criterion]\label{cor:diagonal}
For fixed unit vectors $x_i$ with Gram matrix $M$, the condition
$\one\in\operatorname{im}M$ is necessary and sufficient for
the following assertion. Every sequence as in \eqref{eq:G1}
with values in $[0,1]$ and means bounded away from zero satisfies
\[
 \copyeq{liminf_N E_W product_i G_N(W x_i)>0}{
        \liminf_N \E_W\prod_i G_N(Wx_i)>0.}
\]
\end{corollary}

\begin{proof}
If $\one\in\operatorname{im}M$ there is a vector $v$ with
$x_i\cdot v=1$ for all $i$. Its tensor powers show that the
support of each joint Gaussian coordinate in \eqref{eq:G2}
contains the diagonal. Suppose a subsequence has product mean
tending to zero and take its limit from Theorem~\ref{thm:gauss}.
The event $E=\{F>\eps\}$ has positive probability for some
$\eps>0$. On a positive-measure set $B$ of finitely many coordinates
the conditional probability of $E$ exceeds $1-1/(2p)$, by
martingale convergence. A density point of $B$, repeated $p$
times, lies in the linear support of the joint finite Gaussian.
Each coordinate projection from that support is onto. On a small
ball of radius $r$ there, the normalized volume projects with
density $O(r^{-b})$ in each $b$-dimensional marginal. Thus all
$p$ projections belong to $B$ on a positive relative volume,
hence with positive Gaussian probability. The remaining fields
are independent of these first fields. Conditional on this event,
the union bound gives probability at least $1/2$ of simultaneous
membership in $E$. This contradicts the zero product limit.

Otherwise choose $a\in\ker M$ with $\sum a_i\ne0$. A sufficiently
small interval about one cannot contain all entries of a vector
orthogonal to $a$. Use its indicator on a single degree-one
Gaussian coordinate in the converse of Theorem~\ref{thm:gauss}.
The limiting product is zero and the one-point mean is positive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:specified}]
Take the fixed vectors $x_i(t_*)$ obtained from
\eqref{eq:latitude} and \eqref{eq:sequence}. Their last coordinate
is a common positive number. A multiple of the last basis vector
therefore has inner product one with all of them. The contradiction
to Corollary~\ref{cor:diagonal} proves \eqref{eq:specified} for
each $P$. For compact families, apply Theorem~\ref{thm:continuity}
at each $Q$ to preserve half the pointwise lower bound throughout
a neighbourhood, uniformly in scale and all sufficiently large
dimensions. Take a finite subcover, the maximum of the dimension
thresholds and the minimum of the resulting bounds.
\end{proof}

\section{Simultaneous rotations and the common Gram condition}\label{sec:matrices}

In the rest of the main text let $\mathcal M_b=\R^{b\times p}$
with its Frobenius norm. The number of columns $p$ is fixed.
Here rotations of $\mathcal M_b$ act on the left. All frames are
real, and all probability measures on spaces of frames are
invariant under this action.

\subsection{The obstruction}
The linear equations for a centre are
\[
              P_i^\top P_i=P_i^\top C+C^\top P_i+D
                               \qquad(D=D^\top).
\]
If they have no solution, orthogonal separation provides symmetric
$B_i$ with
\begin{equation}\label{eq:witness}
 \copyeq{sum B_i=0, sum P_i B_i=0, sum trace(B_i P_i^T P_i)=1}{
 \sum_i B_i=0,\quad
 \sum_i P_i B_i=0,\quad
 \sum_i\operatorname{tr}(B_iP_i^\top P_i)=1 .}
\end{equation}
Colour $Y$ by the intervals of length $1/(2k)$ containing the
residues of all $\operatorname{tr}(B_iY^\top Y)$ modulo two.
For a copy $Y_i=X+UP_i$ the sum of the $i$-th quantities at $Y_i$
is one. At any one point it is zero. Monochromaticity makes the
difference modulo two have absolute representative less than
$1/2$, which is impossible. This proves (iii) implies (i) in
Theorem~\ref{thm:matrix}. For example, the three row vectors
$(0,0),(1,0),(0,1)$ lie on a circle in the plane but admit no
common Gram centre. The first nonzero row requires $C=(1/2,0)$
and the second requires $C=(0,1/2)$.

\subsection{Scale and metric changes}

Write $\Sigma_p$ for the positive definite $d$ by $d$ matrices
$H$ such that $H^{1/2}P_i$ admit a common Gram centre.
Equivalently $P_i^\top H P_i=P_i^\top C_H+C_H^\top P_i+D_H$
for some $C_H,D_H$ and all $i$. As before, the cone is relatively
open and convex when nonempty.

\begin{lemma}\label{lem:mtkernel}
For $n\ge2d$ the identity
\[
             \sum_i q_i(X+UH^{1/2}P_i)=c
                 \qquad (X\in\mathcal M_n,\ U\in\St(n,d))
\]
for polynomials $q_i$ on $\mathcal M_n$ at one $H\in\Sigma_p$
holds with the same constant at every $H\in\Sigma_p$.
\end{lemma}

\begin{proof}
By a change of coordinates and translation take the original
metric to be $I$ and $P_i^\top P_i$ independent of $i$. Indeed,
in the original normalized coordinates any other linear embedding
is, up to an isometry, the positive square root of its pullback
metric. Translating all the matrices is absorbed by $X$.
Fix a target $H$ and a frame $U$. For $h>0$ small put
\[
  S=(I-h^2H)^{1/2},\quad D=-h^2 S^{-1}C_H,\quad
                    T=hUH^{1/2}.
\]
Then
\[
    (SP_i-D)^\top(SP_i-D)=P_i^\top P_i-h^2D_H+D^\top D
\]
is independent of $i$. Take a uniform $d$-frame $W$ orthogonal to
$U$. The matrix $T+WS$ is an isometry and the terms $W(SP_i-D)$
have identical marginal laws. Substitute this isometry and
$X-WD$ in the identity and average. The result is
\[
 \mathcal T\left(\sum_i q_i(\,\cdot+TP_i)\right)=c,\qquad
 \mathcal T f(X)=\E_W f(X+W(SP_1-D)).
\]
The operator $\mathcal T-I$ lowers degree, so $\mathcal T$ is
invertible on each space of polynomials of bounded degree and
fixes constants. Remove it and continue polynomially in $h$ to
$h=1$. No joint independence of the perturbations was needed.
\end{proof}

\begin{proposition}\label{prop:mtlarge}
Assume all pairwise differences have column rank $p$ and
$\Sigma_p\ne\varnothing$. For
\begin{equation}\label{eq:rows}
 \copyeq{n>=2d+2p max(2,k-1)}{n\ge2d+2p\max(2,k-1)}
\end{equation}
the uniform continuity and simultaneous large-scale conclusions
of Theorems~\ref{thm:continuity} and~\ref{thm:shapes} hold with
$\Sigma_p$ and $\mathcal M_n$ in place of $\Sigma(P)$ and
$\R^n$. Cubes and densities are taken in all $np$ coordinates.
\end{proposition}

\begin{proof}
Fix one vertex, say $P_1$. For each other vertex choose a
$p$ by $d$ left inverse $M_i$ of $P_1-P_i$, repeating a choice
if needed to make $m_0$ as in \eqref{eq:order}. In orthogonal
subspaces use a fixed $d$-frame $W$ and $m_0$ independent uniform
$p$-frames $V_i$, each in its own $a$-plane,
$a=\lfloor(n-d)/m_0\rfloor$. Take
\[
 Y(P)=WB P+\eta\sum_i V_iM_i(P-P_i),\qquad
                 B^\top B=H-\eta^2\sum_i M_i^\top M_i>0 .
\]
One $\eta>0$ works on any given compact set of metrics. The
linear part has Gram $H$. Thus a common uniform left rotation
and a Haar translation give the configuration law. At $P_1$ the
variable part is $\eta\sum_i V_i$, and every other vertex omits
at least one variable.

Here $a\ge2p$ and $a\ge n/(2m_0)$. The difference of two
independent $p$-frames in $\R^a$ is absolutely continuous in
$\mathcal M_a$. The normal space at $V$ consists of $VS$ with
$S$ symmetric, by differentiating the frame equations. Almost
surely the column spaces of two frames meet trivially, so the
differential of subtraction is onto. Thus the box estimate and
replacement in \eqref{eq:boxbound}--\eqref{eq:squarebound} apply
with cubes in $\mathcal M_a$. After concatenation each sum contains at
least $2m_0$ independently rotated $a$-planes. They span $\R^n$
almost surely since $2m_0a\ge n$. Their matrix spaces then span
$\mathcal M_n$ since every column varies freely.
This proves Lemma~\ref{lem:uniform} with exactly the order
\eqref{eq:order}, now in the row range \eqref{eq:rows}.

In Proposition~\ref{prop:descent} use
$\mathcal M_n\times\St(n,d)$ and Lemma~\ref{lem:mtkernel}
for the scalar tests. The parameter space is connected, and
$\Sigma_p$ contains all positive multiples of each of its
elements, so constant tests vanish by setting the scale and
then the translation to zero. All group steps and the compact
comparison on the quotient are unchanged. The cutoff in the
proof of Theorem~\ref{thm:continuity} now uses the Frobenius
ball in $\mathcal M_{2d+2pm_0}$, with cube volume computed in
$(2d+2pm_0)p$ variables. The cutoff integral is independent of
the frame by left invariance. Finally the pencil
\eqref{eq:pencil} acts by left multiplication on each matrix.
The random vectors in Lemma~\ref{lem:rect} and the sums in the
word construction are in the additive group of matrices.
This gives the same pinned comparison and the same lower
bound \eqref{eq:constant}.
\end{proof}

\section{Averages on spaces of frames}\label{sec:frames}

Write $V_N=\St(N,p)$. As $N$ increases we keep $p$ fixed.
Two frames $X,Y$ have overlap $D=X^\top Y$ with $\|D\|\le1$,
where an unmarked matrix norm is the operator norm. For $N\ge2p$
a uniform pair at fixed overlap can be sampled by
\begin{equation}\label{eq:framepair}
 \copyeq{Y=X D + X_perp (I-D^T D)^(1/2)}{
 Y=XD+X_\perp(I-D^\top D)^{1/2}
 }
\end{equation}
with $(X,X_\perp)$ a uniform $2p$-frame. Indeed, such pairs form
one orbit under the common left action. Write $\E_D$ for the
corresponding expectation.

\subsection{A sharp section estimate}

For $p\le a\le N$, $N>p$, and a uniform $a$-frame $U$ in $\R^N$,
\begin{equation}\label{eq:framevar}
 \copyeq{Var_U E_(v in St(a,p)) f(Uv) <= p(N-a)/(a(N-p)) Var(f)}{
 \operatorname{Var}_U\E_{v\in V_a} f(Uv)
       \le \frac{p(N-a)}{a(N-p)}\operatorname{Var}(f).}
\end{equation}
This agrees with the Grassmannian Radon transform spectrum in
\cite[Theorem 6.1]{SZ} in the range $p\le a\le N-p$.
We give a proof for the full range using only \eqref{eq:variance}.

Average first over the choice of basis within a $p$-plane, which
leaves the left side unchanged and can only decrease the right
side. Write $J\subset P\subset L$ for a uniform flag of dimensions
$p-1,p,a$. We induct on $p$, starting at one. By duality take a
mean-zero unit vector $g(L)$ in real $L^2$, set
$\rho=\|\E(g\mid P)\|_2$ and suppose $\rho>0$. Put
$f(P)=\E(g\mid P)/\rho$, $f_0=\E(f\mid J)$, $t=\|f_0\|_2^2$.
Conditional independence given $P$ gives $\E(g\mid J)=\rho f_0$.
Induction by duality for dimensions $p-1,p$ gives
\[
 t\le\beta=\frac{(p-1)(N-p)}{p(N-p+1)}<1 .
\]
In the orthogonal complement of $J$ apply the line estimate to
the remaining line in $P$ and the remaining $(a-p+1)$-plane in
$L$. By conditional and ordinary Cauchy--Schwarz,
\[
 \rho(1-t)=\E[(f-f_0)(g-\rho f_0)]
     \le\sqrt{q(1-t)(1-\rho^2t)},\qquad
               q=\frac{N-a}{(a-p+1)(N-p)}.
\]
This yields $\rho^2\le q/(1-(1-q)\beta)=p(N-a)/(a(N-p))$.
Equality in \eqref{eq:framevar} is attained by
$f(P)=|\operatorname{proj}_P v|^2-p/N$ for a fixed unit vector $v$.
In fact its conditional mean given $L$ is
$(p/a)(|\operatorname{proj}_L v|^2-a/N)$, and squared projection
on a uniform $j$-plane has variance $2j(N-j)/(N^2(N+2))$
by the beta moments.

\subsection{Mixing over the overlap}

We need bounds for arbitrary functions on frames. Write
$\mathbb B=\{D\in\R^{p\times p}:\|D\|<1\}$. For a full-rank
matrix put $\operatorname{pol}(G)=G(G^\top G)^{-1/2}$.

\begin{lemma}\label{lem:mixture}
Let $\omega\in L^1(\mathbb B)$ be fixed. Let $G,G'$ be
independent standard Gaussian $N$ by $p$ matrices, and set
$H_D=GD+G'(I-D^\top D)^{1/2}$. Then
\begin{equation}\label{eq:mixture}
 \copyeq{abs(integral_B (E_D f(X)g(Y) - E f(pol G)g(pol H_D)) omega(D) dD) <= o_omega(1) norm(f)_2 norm(g)_2}{
 \begin{aligned}
&\left|\int_{\mathbb B}\left(\E_D f(X)g(Y)-
          \E f(\operatorname{pol}G)g(\operatorname{pol}H_D)\right)
                                  \omega(D)\dd D\right|\\
 &\hspace{42mm}\le o_\omega(1)\|f\|_2\|g\|_2 .
\end{aligned}
 }
\end{equation}
If $f$ is orthogonal to all frame polynomials of degree at most $j$,
then
\begin{equation}\label{eq:mixhigh}
 \copyeq{abs(integral E_D f(X)g(Y) omega(D) dD) <= (integral norm(D)^(j+1) abs(omega(D)) dD + o(1)) norm(f)_2 norm(g)_2}{
 \left|\int_{\mathbb B}\E_D f(X)g(Y)\,\omega(D)\dd D\right|
 \le\left(\int_{\mathbb B}\|D\|^{j+1}|\omega(D)|\dd D+o_\omega(1)\right)
                                             \|f\|_2\|g\|_2.}
\end{equation}
For a probability density $\omega$ and $\eta>0$, in all sufficiently
large dimensions,
\begin{equation}\label{eq:msmall}
 \copyeq{integral_B Pr_D(X,Y in E) omega(D) dD <= C_(omega,eta) volume(E)^(3/2) + eta volume(E)}{
 \int_{\mathbb B}\PP_D(X,Y\in E)\,\omega(D)\dd D
             \le C_{\omega,\eta}|E|^{3/2}+\eta |E|
 }
\end{equation}
for every measurable $E\subseteq V_N$ of probability $|E|$.
\end{lemma}

\begin{proof}
The Gaussian pair after taking polar factors is left invariant.
It suffices to compare the two mixing measures, since the
expectation of $f(X)g(Y)$ on each orbit is at most
$\|f\|_2\|g\|_2$ in modulus. Couple all row dimensions by taking
initial segments of infinite Gaussian arrays. Almost surely
$[G,G']^\top[G,G']/N\to I_{2p}$. The actual overlap of the polar
factors is a smooth function of this fixed-size matrix and $D$
near the limit, on each closed ball of radius less than one.
As a map of $D$ it converges to the identity in $C^1$ there.
For a continuous density supported inside the ball, the
push-forward converges in total variation. Indeed, the difference
from the identity has Lipschitz constant less than one eventually,
so the map is injective with Jacobian tending uniformly to one.
Its image contains the support for large $N$, by contraction
on a ball about each point of the support. Apply change of
variables and uniform continuity of the zero extension.
Average over the arrays and approximate in $L^1$ for general
signed densities. This proves \eqref{eq:mixture}.

Conditioning a polynomial of the Gaussian entries on
$\operatorname{pol}G$ gives a frame polynomial of no greater
degree, by independence of the polar factors. Thus the lift of $f$
has no Hermite degrees up to $j$ under the stated orthogonality.
On degree $l$ the conditional expectation from $H_D$ to $G$
has norm at most $\|D\|^l$. Diagonalize by the two orthogonal
factors of a singular value decomposition, then apply the
one-dimensional Hermite generating function in each coordinate.
This proves \eqref{eq:mixhigh}. For \eqref{eq:msmall}, split the
Gaussian lift of $\one_E$ into degrees at most $j$ and higher.
The lower projection has norm at most $C_j|E|^{3/4}$ by duality
and the fourth-moment bound in Section~\ref{sec:gaussian}.
Use dominated convergence to make the high-degree bound at most
$\eta |E|/2$, then take $N$ large in \eqref{eq:mixture}.
\end{proof}

For independent uniform $v,w$ in $V_m$ with $m\ge2p$, their
overlap has a density $\omega_m$ positive almost everywhere on
$\mathbb B$. In coordinates with $v$ standard the bottom $m-p$
rows of $w$ have rank $p$ almost surely, as is seen by Gaussian
polar decomposition. On this set projection to the top $p$ rows
has surjective derivative since the bottom rows can absorb any
infinitesimal change of Gram matrix. Its image is $\mathbb B$.
Local coordinates give the density and its positivity. In
particular \eqref{eq:msmall} applies to the two frames $Uv,Uw$
in a common random $m$-plane for fixed $m$.

\section{Polynomial approximation for several columns}\label{sec:mlin}

The radial decomposition in Section~\ref{sec:glue} uses the fact
that one vector has only one length. For several columns the right
replacement keeps a polynomial in a full $p$ by $p$ matrix of
variables.

\subsection{The spaces of corrections}
Use \eqref{eq:allowed} on $\mathcal M_N$, with $x+hVP_i$
in place of $x+hVp_i$. We also allow value restrictions to fixed
subspaces and images under fixed linear maps of the value space,
iterated finitely often. For any one of these systems the output
space $E$ and a degree bound $S$ are fixed. Let $W$ be the space of
$E$-valued polynomials of degree at most $S$ in a $p$ by $p$ matrix
$A$, with a Euclidean coefficient norm. Identify each polynomial
$q$ of the system with the $W$-valued function
\begin{equation}\label{eq:right}
       \copyeq{f_q(X)(A)=q(XA), X in St(N,p)}{
                    f_q(X)(A)=q(XA),\qquad X\in V_N .}
\end{equation}
This is injective since every matrix in $\mathcal M_N$ is of the
form $XA$. Denote the resulting subspace by $\cV_N$. It is left
orthogonally invariant, and its restriction to a smaller row
space is in the corresponding subspace there.

\begin{lemma}\label{lem:stable}
For $N\ge2p+d$, the space
\[
 \cB_N=\{P:\deg P\le S,\quad X\mapsto P(X_{\rm top})\in\cV_N\}
\]
of $W$-valued polynomials in the first $p$ rows is independent of
$N$ and is closed under $P(T)\mapsto P(cT)$ for scalar $c$.
It describes the entire part of $\cV_N$ fixed by rotations of
the last $N-p$ rows. A decreasing sequence of images at a fixed
level stabilizes simultaneously for all $N\ge2p+d$.
\end{lemma}

\begin{proof}
For a fixed polynomial in the sense of the lemma, invariance and
\eqref{eq:right} give
\[
                 q(Y)=Q(Y_{\rm top},Y^\top Y)
\]
of weighted degree at most $S$ with weights one and two. To see
this directly, average each monomial over rotations of the bottom
rows. Expose successive rows of the random orthogonal matrix and
integrate out the last exposed row first. Conditional on the
preceding ones, it is uniform on the sphere in their orthogonal
complement. Odd products vanish and even products are multiples
of sums of pairings of projected column inner products, by the
Gaussian moment formula and radial independence. Each inner
product is an original one minus the contributions of earlier
rows. Iteration leaves only bottom Gram entries, which can be
expressed using the two displayed arguments. The representation
is unique since those arguments range over a set with interior
in the product with the symmetric matrices.

Thus $P(T)(A)=Q(TA,A^\top A)$. The conditions in
\eqref{eq:allowed} on $Q$ are independent of $N$ in the stated
range. Indeed the tests use only the Gram matrix of the first
$p$ axes, the $p$ columns of $x$, and the $d$ columns of $V$.
All possible such Gram data are realized in $2p+d$ rows.
The weighted degree constraints hold coefficient by coefficient
by uniqueness and homogeneity. The same conclusion holds for
the derived systems. Taking fixed parts commutes with images
by averaging a preimage, and with value restrictions directly.
For $0\le c\le1$ embed the $N$-space into one with $p$ further
rows so that the first $p$ rows are multiplied by $c$, placing
the complementary components in the extra rows. Restriction
then gives the dilation assertion, which extends to all real $c$
by polynomiality.

The fixed part detects any strict inclusion. Otherwise take a
nonzero function in the orthogonal difference, rotate a frame
of nonzero value to the first $p$ axes and average over its
stabilizer. The value at this frame is unchanged. This gives a
nonzero fixed vector in the difference. Now apply the descending
chain property of the finite-dimensional space of polynomials
$P$ at the fixed level.
\end{proof}

\subsection{The local projection}

Fix $m\ge 2p+d$. In this section $U$ is uniform in $\St(N,m)$.
Write $\mathcal P_{N,j}$ for polynomials on $V_N$ of total degree
at most $j$, allowing all components of $W$.

\begin{lemma}\label{lem:projection}
For each fixed system and all sufficiently large $N$,
\begin{equation}\label{eq:mprojection}
 \copyeq{E_U dist_2(f(U .),V_m)^2 >= c dist_2(f,V_N)^2}{
 \E_U\operatorname{dist}_2(f(U\,\cdot),\cV_m)^2
                \ge c\,\operatorname{dist}_2(f,\cV_N)^2}
\end{equation}
for every $f\in L^2(V_N;W)$, where $c>0$ is independent of $N$.
\end{lemma}

\begin{proof}
With $\Pi$ the projection on $\cV_m$ define the positive
contraction $K_N$ by
\[
   \langle f,K_Ng\rangle
              =\E_U\langle f(U\,\cdot),\Pi g(U\,\cdot)\rangle .
\]
It fixes $\cV_N$ pointwise by the restriction property. The
continuous matrix kernel of $\Pi$ is bounded and invariant under
common left rotation, hence depends only on the overlap.
Each entry of $K_N$ is therefore a mixture as in
\eqref{eq:mixhigh} with a fixed signed $L^1$ density, namely the
entry of this kernel times $\omega_m$. For some fixed $j\ge S$
and all large $N$ the operator norm on $\mathcal P_{N,j}^\perp$
is at most $1/2$.

Both $\mathcal P_{N,j}$ and its orthogonal complement are
invariant. In fact conditional averaging of a monomial in $Y$
in \eqref{eq:framepair} yields a polynomial in $X$ of no
higher degree. In the integral over $X_\perp$ each two row
indices paired by orthogonal invariance contribute an entry of
$I-XX^\top$. This follows by writing $X_\perp$ in a fixed
orthonormal basis of the complement and applying the successive
row integration of Lemma~\ref{lem:stable} to the coefficient
vectors in that basis. Transposing $D$ gives the adjoint.

If the inequality failed, there would consequently be unit
eigenvectors orthogonal to $\cV_N$ in $\mathcal P_{N,j}$ with
eigenvalues tending to one. Their eigenspaces in this orthogonal
difference are invariant. The stabilizer argument gives such unit
eigenvectors of the form $P_N(\sqrt N X_{\rm top})$, of degree
at most $j$, since the bottom Gram matrix on frames is
$I-X_{\rm top}^\top X_{\rm top}$. The first $p$ rows of
$\sqrt N X$ converge to independent standard Gaussians in all
fixed moments. Weak convergence follows from Gaussian polar
decomposition, and higher moments are bounded by H\"older and
\[
 \E(\sqrt N X_{11})^{2h}=
      \frac{N^h(2h-1)!!}{N(N+2)\cdots(N+2h-2)} .
\]
This holds also for the first $p$ rows of $\sqrt N U$.
The coefficient Gram matrix tends to a positive definite limit,
so along a subsequence $P_N\to P$ in coefficients with Gaussian
squared norm one. Passing to the limit in the local error gives
\[
                  v\mapsto P(Gv)\in\cV_m
                         \quad\text{for all }G\in\R^{p\times m}.
\]
Indeed the squared error after projection is a nonnegative
polynomial in $G$ whose Gaussian expectation is zero. Take
$G=[I_p,0]$. Lemma~\ref{lem:stable} gives a representation of
$P(v_{\rm top})$ of degree at most $S$ in the top block, hence
$\deg P\le S$ since this block ranges over a set with interior.
It follows that $P(\sqrt N X_{\rm top})\in\cV_N$. Its distance
from the chosen eigenvector tends to zero, a contradiction.
\end{proof}

\subsection{Boundedness in probability and lifts}

Suppose $f_N:V_N\to W$ is finite measurable, $h_U\in\cV_m$
may depend randomly on $U$, and $v\in V_m$ is uniform independent
of $(U,h_U)$. Then
\begin{equation}\label{eq:mlocal}
 \copyeq{f_N(Uv)-h_U(v)=O_P(1) implies f_N(X)-q_N(X)=O_P(1)}{
 f_N(Uv)-h_U(v)=O_{\PP}(1)
   \quad\Longrightarrow\quad
   f_N(X)-q_N(X)=O_{\PP}(1)}
\end{equation}
at a uniform $X\in V_N$ for some deterministic $q_N\in\cV_N$.
Here and below the right side refers to
sequences as $N\to\infty$. To verify the implication use the
proof of Theorem~\ref{thm:circle} with norm tails. By compactness
of the unit sphere of $\cV_m$ and full support of frame measure
there are $c\in(0,1/4),\beta>0$ such that
$\|h\|_\infty>3M/4$ implies $|h(w)|>2cM$ with probability at
least $\beta$. For independent $v,w$ within the same $m$-frame,
\eqref{eq:msmall} with $\omega_m$ gives
\[
 p_N(M)\le (1+\beta^{-1})e_N(cM)
       +\beta^{-1}(C_\eta p_N(cM)^{3/2}+\eta p_N(cM))
\]
in the notation of \eqref{eq:circletails}. Choose $\eta,\alpha$
so the last term is at most $c^5p_N(cM)$ for $p_N(cM)\le\alpha$.
In the normalized argument clip to the ball of radius $M$ and
compare with zero when $\|h\|_\infty>2M/c$. The resulting squared
local error has limsup $O(M^2p(M))$, tending to zero. Use
\eqref{eq:mprojection} and the same quantile argument. This also
proves the version with errors tending to zero in probability.

Two further facts are needed for the induction on levels.
First, a map onto another such space induced by a fixed linear
map of the values admits a uniformly bounded linear right inverse
in the norms of \eqref{eq:right}. Indeed, for this map $T$ the
eigenspace of $TT^*$ for its smallest positive eigenvalue
contains a nonzero stabilizer-fixed vector by the proof of
Lemma~\ref{lem:stable}. The adjoint preserves fixed parts.
In the coordinates $P(\sqrt N X_{\rm top})$ the two fixed parts
are fixed finite-dimensional coefficient spaces with converging
positive definite norm matrices, and the map between them is
constant. Thus the smallest nonzero singular value stays bounded
away from zero. Take the inverse on the orthogonal complement of
the kernel. For zero image take the zero lift.

Second, if $f_N\in\cV_N$ is deterministic and $f_N(X)$ is tight,
its $L^2$ norms are bounded. Otherwise divide along a subsequence
by norms tending to infinity, obtaining unit vectors $z_N$ tending
to zero in probability. Hence $\|z_N\|_{4/3}\to0$. Each fixed
low-degree Hermite projection of $z_N(\operatorname{pol}G)$ tends
to zero in norm by the Gaussian fourth-moment estimate and duality.
But $\langle z_N,K_N z_N\rangle=1$. Apply \eqref{eq:mixture} to
the finitely many entries of the averaged projection kernel.
The high-degree terms are bounded by the sum over these entries
of $\int\|D\|^{j+1}|\omega(D)|\dd D$, tending to zero as
$j\to\infty$. The low-degree terms vanish for fixed $j$, a
contradiction. Consequently a deterministic polynomial tight in
coefficients on uniform $m$-sections lifts with the same property.
Its frame values are tight by \eqref{eq:right}, and after lifting,
the expectation of the squared norm on a uniform section equals
the squared global norm. Apply norm equivalence in fixed row
dimension $m$.

We can now use Proposition~\ref{prop:glue} with $X=Uv$ a shared
$p$-frame. Replace $tv,tv'$ in \eqref{eq:ray} by $vA,v'A$,
requiring tightness of all coefficients in $A$. In the additive
step, take conditional coordinate medians in $W$ and apply
\eqref{eq:mlocal}. Tightness of the resulting difference on
uniform $v$ implies tightness of its coefficients in $m$ rows,
by the same compactness bound used for $h$. The medians themselves
need not satisfy the constraints. The induction modulo successive
lower central terms applies to exactly the value restrictions
and images allowed above. The two left multipliers agree at
$UvA=U'v'A$ for every $A$, so they cancel before coefficients are
taken. This proves \eqref{eq:glued} for matrix arguments.

\section{A prescribed scale for matrices}\label{sec:mflags}

Assume \eqref{eq:gramcenter} and full column rank of the pairwise
differences. After translation the common Gram is positive
definite, since a vector in its kernel would be killed by every
difference. Normalize the Gram to $I_p$ by right multiplication.
This linear change also transforms the period lattice and preserves
normalized Haar measure. As in \eqref{eq:badcount}, failure of
\eqref{eq:matrixcount} gives functions of mean at least $\delta$
on tori with row dimensions $D_j\to\infty$, with counts tending to
zero at scale one.

\subsection{The section parameters}

Use $m_0,s$ in \eqref{eq:order} and fix
\[
            m\ge\max\{2d+2m_0p,\ p(s+1),\ 2(d+p),\ 2p+d\}.
\]
A section of $b\ge m$ rows is parametrized by $z+BY$ with
$Y\in\mathcal M_b$ and $B$ a uniform $b$-frame in row space.
Use balls in $\mathcal M_b$ and cubic tori of side
$100\sqrt{bp}(r+\sqrt p+1)$ for the local approximations.
In a flag of sections the fewer-row member has at least $m$
rows. The following facts give the data of
Sections~\ref{sec:records}--\ref{sec:flags} with matrix arguments.
\begin{enumerate}
\item In the cube restriction the initial vertex and increments
have $p(s+1)$ columns in all. They are linearly independent almost
surely. A single infinitesimal rotation can therefore give arbitrary
normal variations of all columns. This is the submersion in
Lemma~\ref{lem:cuberestriction}. In the two-sample proof of
Lemma~\ref{lem:restrict} there are $2(d+p)$ such columns, from
two centres and two frames. For one-point laws there are only
$2p$. All three weighted integrals thus have the required
absolute continuity.
\item Use the uniformity bound of Proposition~\ref{prop:mtlarge}
and the common polynomial kernel of Lemma~\ref{lem:mtkernel}
at all positive scales. The inverse theorem is on a torus of
dimension $bp$. The functions used in the joint laws have
arguments $Y_i=X+hVP_i$, $V\in\St(b,d)$. Hence
\eqref{eq:record} and the factorization, including exact
membership at all real $h$, hold with the same degree bounds.
In passing from the vanishing count to \eqref{eq:zero} the
normalized volume in a translation ball of radius $\epsilon$
has density $O_b(\epsilon^{-bp})$. This is precisely the
bound needed in the Lebesgue-point argument for each vertex.
\item In \eqref{eq:sameF} replace $y$ by a matrix and $Ly$ by
left multiplication by the relative row frame. The proof by
restriction of the approximations uses the first item and
the same cube testing on $\mathcal M_b$. The identifications
of types, quotient groups and exact identities
\eqref{eq:flag}--\eqref{eq:transport} concern only the group
coordinates. In particular $b_{BC,S}$ satisfies the matrix
version of \eqref{eq:allowed}, since every real scale occurs in
the common tuple constraint.
\end{enumerate}

Let $\Omega$ be a small open ball about $2I_p$ in the space of
$p$ by $p$ matrices such that $A^\top A>I_p$ on its closure.
Use uniform probability on $\Omega$. Replace $tv$ in
Section~\ref{sec:detect} by $vA$, for independent $v\in V_b$
and $A\in\Omega$. This random matrix has an absolutely continuous
law. Indeed $A\mapsto A^\top A$ is a submersion at invertible
$A$, and its orthogonal polar factor is absorbed in $v$.
Thus one can use the same matching for almost every $(v,A)$.

\subsection{From the flags to bounded increments}

Integrating the weights in $A$ gives functions $\alpha_\rho(v)$
on $V_b$. For a pair of frames with overlap $D$ the expected sum
of absolute weight differences equals that on $V_m$, by restriction
to a common $m$-space. It tends to zero as $D\to I$ by
\eqref{eq:framepair}, approximation in $L^1$ and the common
marginals. Choose a fixed probability density in $\mathbb B$
supported sufficiently near $I$ to make this error small.
Now \eqref{eq:msmall} gives \eqref{eq:energy} by the same summation
over $\{\alpha_\rho>u/2\}$. The probability of missing a type
above $\tau$ on the reference $a$-section is at most
$4p/(\tau^2a)$ by \eqref{eq:framevar}. This gives
\eqref{eq:loss} with integration on $\Omega\times V_N$ in the
$N$-plane $Y$.

Use the reference flag in $Y^\perp$ of Section~\ref{sec:mark}.
Take a uniform $m$-frame $U$ in $Y$, and share $X=Uv$,
$v\in V_m$, with the second sample. Thus the common space $C_l$
is $A_l\oplus\operatorname{im}X$. Take $h_l(y)=b_{B M_l,S_l}(Uy)$
on $\mathcal M_m$. Use $j$ for a level above $l$ to avoid a
conflict with the column number. The identities \eqref{eq:two}
now read
\[
 \begin{aligned}
 h_l(vA)^{-1}h'_l(v'A)
    &=b_{M_l C_l,S_l}(XA)\,b_{M'_l C_l,S_l}(XA)^{-1},\\
 h_l(y)^{-1}\pi_{jl}h_j(y)&=b_{M_j M_l,S_l}(Uy)^{-1}.
 \end{aligned}
\]
They hold as polynomial identities in logarithmic coordinates.
Before selecting types, \eqref{eq:transport} applies at $UvA$
by the uniformity of the internal $m$-space given $B,M_l$ and
absolute continuity of the resulting single point. For
Lemma~\ref{lem:mark} take $v\in V_m$. The positive kernel
dominating $D_\psi^*D_\psi$ apart from $\|\psi\|_\infty^2$ is
$\omega_m(D)/\omega_N(D)$ relative to independent frames.
Its row and column integrals are one and the integrals on tails
of the ratio tend to zero uniformly in the respective frame,
by invariance and absolute continuity. Truncation therefore
gives compactness for each fixed $N$, as required for taking
the limit in $j$ of the original functions.

In the modulus test of Section~\ref{sec:mark} take the supremum
over $\|D-I\|\le\xi$, $\|D\|\le1$ and a fixed coefficient ball.
Formula~\eqref{eq:framepair} in the $m$-space and strong continuity
of translations give continuity after integration in $A,v,v_\perp$.
The approximation error for a continuous approximation to the
section functions is uniform because both frame marginals are
uniform and translations are isometries on $L^2$. This gives
\eqref{eq:modulus}. The selection of the outer samples now uses
the very same probability bounds (i)--(iii) of
Section~\ref{sec:mark}. Use the matrix version of
\eqref{eq:glued} and the stabilization and lifting results of
Section~\ref{sec:mlin} in the successive lifts of
Section~\ref{sec:restore}. We obtain compatible $g_{N,l}$ through
some $b_N\to\infty$ with \eqref{eq:resid} at each fixed level.

\subsection{A common left inverse}

For $A\in\bar\Omega$ define
\begin{equation}\label{eq:matrixlatitude}
 \copyeq{S=(A^T A-I)^(1/2), Q_i(A)=[P_i; S] A^(-1), L(A)=[0; S^(-1) A^T], Q_i(A)^T Q_i(A)=Q_i(A)^T L(A)=I}{
 \begin{gathered}
 S=(A^\top A-I)^{1/2},\qquad
 Q_i(A)=\binom{P_i}{S}A^{-1},\qquad
 L(A)=\binom{0}{S^{-1}A^\top},\\
              Q_i(A)^\top Q_i(A)=Q_i(A)^\top L(A)=I .
 \end{gathered}
 }
\end{equation}
With $W=(W_1,W_2)$ a uniform $(d+p)$-frame in $Y$,
$y_i=WQ_i(A)A=W_2 S+W_1P_i$ is a copy at scale one.
Before the outer selection each $y_i$ has an absolutely
continuous distribution in the $2N$-section conditional on its
record. Indeed the conditional law of $WQ_i(A)$ there given $A$
is uniform. This permits including the Lebesgue-point requirement
for almost every $A,W$ in the selection, even though the joint
law of centre and orientation is singular.

Lift $g_{N,b_N}$ pointwise to $a$ as in Section~\ref{sec:restore}
and put $F_N^*(A,X,u)=F_B(XA,a(XA)u)$. As before the separate
tuple lift in $H_B$ has the same action on the selected types.
Consequently
\begin{equation}\label{eq:mproduct}
 \copyeq{0<=F_N^*<=1, E_(A,X,u) F_N^* >= delta/2, E_(A,W,u) product_i F_N^*(A,W Q_i(A),u) <= 2k 2^(-b_N/2)}{
 \begin{gathered}
  0\le F_N^*\le1,\qquad \E_{A,X,u}F_N^*\ge\delta/2,\\
  \E_{A,W,u}\prod_i F_N^*(A,WQ_i(A),u)
                                \le 2k\,2^{-b_N/2}.
 \end{gathered}
 }
\end{equation}
Write $D_N(D)$ for the squared increment averaged over $A,u$
and a pair of uniform frames at overlap $D$. Then
\begin{equation}\label{eq:mtight}
 \copyeq{lim_(xi to 0) limsup_N sup_(norm(I-D)<=xi,norm(D)<=1) D_N(D)=0}{
 \lim_{\xi\downarrow0}\limsup_N
       \sup_{\|I-D\|\le\xi,\ \|D\|\le1}D_N(D)=0 .}
\end{equation}
Indeed each endpoint costs at most $2^{-l/2}$ in $L^2$ on
projecting to $S_l$. In the remaining difference use
\eqref{eq:transport} with $h_l(y)^{-1}g_{N,l}(Uy)$, chosen
before the two inner frames and $A$. At fixed $l$ this has tight
logarithmic coefficients by \eqref{eq:resid}. Bound their tail,
then apply the integrated modulus on a coefficient ball as in
\eqref{eq:angsmall}.

\section{Gaussian inputs with shared rows}\label{sec:mgauss}

The last step requires a common Gaussian array for all vertices.
We give the criterion separately. On Gaussian matrices write
$\mathcal H_{\le j}$ for the space of Hermite degrees at most $j$.

\begin{theorem}\label{thm:rowgauss}
For fixed $k,p,b$, let $\copyeq{Q_(i,N) in St(b,p)}{Q_{i,N}\in\St(b,p)}$ and let $G$ be a
standard Gaussian $N$ by $b$ matrix. The following conditions are
equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each accumulation point $(Q_i)_i$ of the tuples there
exists a $b$ by $p$ matrix $L$ with $\copyeq{Q_i^T L = I_p}{Q_i^\top L=I_p}$ for all $i$.
\item For every sequence of measurable $\copyeq{f_N: M_N -> [0,1]}{f_N:\mathcal M_N\to[0,1]}$
with Gaussian means bounded away from zero and
\begin{equation}\label{eq:hermitetail}
 \copyeq{lim_(j to infinity) limsup_N dist_2(f_N,H_(<=j)) = 0}{
   \lim_{j\to\infty}\limsup_N
            \operatorname{dist}_2(f_N,\mathcal H_{\le j})=0,}
\end{equation}
one has
\begin{equation}\label{eq:rowspos}
 \copyeq{liminf_N E_G product_i f_N(GQ_(i,N))>0}{
             \liminf_N\E_G\prod_i f_N(GQ_{i,N})>0 .}
\end{equation}
\end{enumerate}
Condition \textup{(i)} is equivalent to inclusion of the diagonal
$\copyeq{{(x,...,x): x in R^p}}{\{(x,\ldots,x):x\in\R^p\}}$ in the image of each limiting block
Gram matrix $(Q_i^\top Q_j)_{ij}$.
\end{theorem}

\begin{proof}
Stack the $Q_i^\top$ to obtain a matrix $T$. Since
$\operatorname{im}TT^\top=\operatorname{im}T$, the image assertion
follows by lifting a basis. If it fails, choose $x$ with diagonal
outside the image. Take $f_N$ to be the indicator that the first
row is in a small fixed ball about $x$. On a subsequence with
the specified limit, the joint first rows converge in law to
a vector in the image, which misses the product of the closed
balls. The mean is positive and the Hermite tail is that of
one fixed function. This proves necessity.

For sufficiency suppose the product mean tends to zero on a
subsequence and pass to $Q_{i,N}\to Q_i$. Repeat the tensor
construction in Theorem~\ref{thm:gauss}, now on the Gaussian
space with first chaos $\R^N\otimes\R^p$, using the Hermite
expansion directly. The coordinates are row-column pairs,
and symmetry permutes \emph{pairs}. Put $K_{ij}=Q_i^\top Q_j$.
For two normalized degree-$l$ primitive variables at vertices
$i,j$ with unit tensors $u_N,w_N$, their covariance is
\begin{equation}\label{eq:wcov}
 \copyeq{inner(u_N, (I_N tensor Q_(i,N)^T Q_(j,N))^(tensor l) w_N)}{
 \big\langle u_N,
         (I_N\otimes Q_{i,N}^\top Q_{j,N})^{\otimes l}w_N
                                                      \big\rangle .
 }
\end{equation}
This follows by pairing the Wick tensors and dividing by $l!$.
In partial contractions the operator between flattened tensors
has norm at most one, so all estimates for partial pairings in
Section~\ref{sec:gaussian} still apply. In particular finite lists
of primitive variables again have Gaussian limits. At a single
vertex the covariance operator on the first chaos is the
identity, and the product identity \eqref{eq:wick} and its
$L^2$ isometry apply without change.

For clarity we realize all the limiting covariances at once.
Move the row factors together and write
$u_N=\sum_\alpha u_{\alpha,N}\otimes e_\alpha$ over ordered column
words $\alpha$ of length $l$. Realize the limiting Gram matrix
of the countably many $u_{\alpha,N}$, for all chosen primitive
indices in this degree, by vectors $b_{u,\alpha}\in\ell^2$.
There is no further multinomial factor. Take independent standard
Gaussians $Z_{l,h}$ on $(\R^b)^{\otimes l}$ for $l,h\ge1$ and set
\begin{equation}\label{eq:mtensor}
 \copyeq{Z_(i,l,h)=(Q_i^T)^(tensor l) Z_(l,h), Y_(i,u)=sum_(alpha,h) b_(u,alpha)(h) inner(e_alpha,Z_(i,l,h))}{
 \begin{aligned}
      Z_{i,l,h}&=(Q_i^\top)^{\otimes l} Z_{l,h},\\
      Y_{i,u}&=\sum_{\alpha,h}
                 b_{u,\alpha}(h)\langle e_\alpha,Z_{i,l,h}\rangle .
 \end{aligned}
 }
\end{equation}
The sum converges in $L^2$. At a fixed vertex the $Y_{i,u}$
are independent standard Gaussians by the original orthonormality.
Across vertices their covariances are the limits of
\eqref{eq:wcov} since each pair of column words contributes
$\prod_{r=1}^l(K_{ij})_{\alpha_r\beta_r}$ times the row inner
product. Thus by \eqref{eq:hermitetail} and the completion
argument in Section~\ref{sec:gaussian}, the joint limit along
the ultrafilter consists of the same measurable function of
$(Z_{i,l,h})_{l,h}$ at each vertex, taking values in $[0,1]$
and of positive mean.

For every pair $(l,h)$ the joint support contains every diagonal
tensor, since $L^{\otimes l}$ is a simultaneous right inverse of
$(Q_i^\top)^{\otimes l}$. Condition on finitely many \emph{whole}
pairs $(l,h)$, keeping every column word in each. The remaining
groups of variables are independent of these groups. The
finite-dimensional density-point and union-bound argument in
Corollary~\ref{cor:diagonal} now gives a positive product mean.
This is a contradiction.
\end{proof}

\begin{example}[Losing the diagonal in the limit]\label{ex:lostdiag}
For $p=1$ take $Q_{1,N}=(1,0)^\top$ and
\[
 \copyeq{Q_(2,N)=((1-N^2)/(1+N^2), 2N/(1+N^2))^T, L_N=(1,N)^T}{
 Q_{2,N}=\frac{(1-N^2,2N)^\top}{1+N^2},\qquad L_N=(1,N)^\top.}
\]
At each finite $N$ both inner products with $L_N$ are one. Yet
the limiting columns are opposite. For the indicator of the first
coordinate lying in $(1,2)$ the means are constant and positive,
and \eqref{eq:hermitetail} holds since the function uses one
coordinate. The two first coordinates converge jointly to $(Z,-Z)$
for a standard normal $Z$, so the product mean tends to zero.
This is why Theorem~\ref{thm:rowgauss} tests accumulation points.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:matrix} under the rank assumption]
The implications from (ii) to (iii) and from (iii) to (i) were
proved above. To finish (i) to (ii), define
\[
        f_{N,A,u}(H)=F_N^*(A,\operatorname{pol}H,u).
\]
Use $b=d+p$, $G$ as in Theorem~\ref{thm:rowgauss} and
$W=\operatorname{pol}G$. The pair $WQ_i(A)$ and
$\operatorname{pol}(GQ_i(A))$ is left invariant and its overlap
law is independent of $A,i$, by right invariance of $G$.
It tends in probability to $I$ by $G^\top G/N\to I_b$,
with $b$ fixed. Conditioning on the overlap and applying
\eqref{eq:mtight}, then telescoping, gives
\[
           \E_{A,u,G}\prod_i f_{N,A,u}(GQ_i(A))\longrightarrow0
\]
by \eqref{eq:mproduct}. The average one-point mean is unchanged.

For standard $N$ by $p$ Gaussians $H,H'$ independent, compare
$H$ and $rH+\sqrt{1-r^2}H'$, $0<r<1$. The polar factors have
overlap tending to $rI$. Hence their integrated squared increment
has limsup tending to zero as $r\uparrow1$ by \eqref{eq:mtight}.
For a Gaussian function $f$ this increment is
$2\sum_{j\ge1}(1-r^j)\|f_j\|_2^2$ by the generating function,
where $f_j$ is its degree-$j$ component. Taking $r$ close to
one and then the cutoff large proves the squared tail condition
\eqref{eq:hermitetail} on average in $A,u$.

Select $A_N,u_N$ just as in \eqref{eq:sequence}, with mean at
least $\delta/4$, product tending to zero and all the required
Hermite tail bounds. Every accumulation point of the frames
$Q_i(A_N)$ has the common left inverse given by
\eqref{eq:matrixlatitude} after transposition. This contradicts
Theorem~\ref{thm:rowgauss} and proves \eqref{eq:matrixcount}.
\end{proof}

\section{Shared columns and three-point configurations}\label{sec:joining}

Write $\mathcal D(P)$ for assertion \textup{(ii)} of
Theorem~\ref{thm:matrix}. It suffices to prove it for indicators,
by passing to $\{f\ge\delta/2\}$ and multiplying the resulting
bound by $(\delta/2)^k$. Translation of the pattern and isometric
embedding of its row space do not affect the property.
Any subset inherits it.

\subsection{Two frames in transverse spaces}

Let $V,W$ be uniform frames of fixed sizes $a,b$ in $\R^n$ with
fixed overlap $C=V^\top W$, $\|C\|<1$, under a common uniform
rotation. For $\theta=1-\|C\|$ and measurable $0\le g,h\le1$,
\begin{equation}\label{eq:transverse}
 \copyeq{E g(V)h(W) >= (E g E h)^(1/theta)-o(1), theta=1-norm(C)}{
 \E g(V)h(W)\ge (\E g\,\E h)^{1/\theta}-o_C(1).}
\end{equation}
This is a special case of Guruswami and Li
\cite[Proposition C.2]{GL}, who obtain error $O_C(1/n)$ and
allow more blocks. Here is the qualitative argument, including
the role of the strict norm bound.

The expectation on the left is equicontinuous in the overlap
near $C$ as $n\to\infty$. As in~\cite{GL}, vary one entry and
condition on all columns except the indicated pair. The law of
the conditioned columns does not change. The projections of
the two remaining columns on their span and the residual lengths
are fixed, by their prescribed inner products with these columns.
The residual directions are uniform at a common inner product
which varies affinely with the entry. In a small closed box about
$C$ the whole Gram matrix stays positive definite, so the residual
lengths stay positive and this inner product stays in a compact
subset of $(-1,1)$ by the Schur complement. The conditional
expectation pairs two bounded functions on a sphere in dimension
$n-a-b+2$. Its modulus of change is bounded by the supremum of
the differences of the multipliers in \eqref{eq:gegen}. The
large degrees are uniformly small by \eqref{eq:mult} as the
dimension increases, and bounded degrees are equicontinuous.
Change the finitely many entries successively.

Now take two standard Gaussian matrices $G,H$ with independent
row pairs of cross covariance $C$. Their polar factors have
overlap tending in probability to $C$. Conditioning on this
overlap, equicontinuity and left invariance replace the original
pair by those polar factors with error $o_C(1)$ uniformly in
$g,h$. For completeness, for smooth positive Gaussian inputs
$f_1,f_2$ bounded above and below with bounded derivatives, put
$u_i=(P_t f_i^\theta)^{1/\theta}$, where $P_t$ averages at
$e^{-t}x+\sqrt{1-e^{-2t}}Z$ with a fresh standard Gaussian $Z$.
The derivative of $\E u_1(G)u_2(H)$ is
\[
 -\E\left\{u_1(G)u_2(H)
 \left[(1-\theta)(|v_1|^2+|v_2|^2)
             +2\langle v_1,(I_n\otimes C)v_2\rangle\right]\right\}\le0,
\]
where $v_i$ are the respective logarithmic gradients. This follows
by differentiating $u_i$, whose time derivative is
$(\Delta-x\cdot\nabla)u_i-(1-\theta)u_i|\nabla\log u_i|^2$,
and using joint Gaussian integration by parts. Let $t\to\infty$
and approximate the two polar lifts by smoothing and adding
positive constants tending to zero. Bounded convergence in
the marginals gives the inequality with
$(\E g^\theta\,\E h^\theta)^{1/\theta}$, which implies
\eqref{eq:transverse}.

\begin{lemma}[Joining at a point]\label{lem:join}
Let two patterns containing zero have $\mathcal D$ and let the
spans of their respective columns meet only at zero. Their union
has $\mathcal D$.
\end{lemma}

\begin{proof}
For a set $E$ of density at least $\delta$ on the torus and
a fixed scale, let $g_i(x)$ be the probability of success for
pattern $i$ with zero placed at $x$. If $c_i$ is the lower
bound for density $\delta/4$, then
\[
        |\{x\in E:g_i(x)<c_i/2\}|<\delta/4.
\]
Otherwise use that very set at every vertex. Its count is at
least $c_i$ and at most $c_i/2$. On a set of roots of measure
at least $\delta/2$ both probabilities are thus large.
The restrictions of the common rotation to bases of the two
spans have overlap of norm strictly less than one, since the
spans have zero intersection. Use \eqref{eq:transverse} for
the two success indicators at each of these roots. This gives
a positive lower bound independent of lattice and scale.
A zero-dimensional span requires no estimate.
\end{proof}

We will also use the implication
$\mathcal D(\{P_i\})\Rightarrow\mathcal D(\{P_i J\})$ for a fixed
matrix $J$ changing the number of columns. No rationality is
needed. For a Haar root $x$ in the target torus periodize
$y\mapsto\one_E(x+yJ)$ on a cube of side $L$ in the source
matrix space. Its mean is at least $\delta/2$ for a proportion
at least $\delta/2$ of roots. Apply the hypothesis on those cubes.
For fixed row dimension and scale let $L\to\infty$ to remove
the boundary error. The expected nonperiodized count is exactly
the desired count by invariance in $x$. In particular every
two-point pattern has $\mathcal D$, by factoring its single
difference into a full-column-rank matrix and a right factor.

\subsection{Removing one rank defect}

Translate one point to zero, and name another point $A$.
Suppose a common Gram centre $C$ exists, so for every point $P$
\begin{equation}\label{eq:centerx}
 \copyeq{norm(P x)^2=2 inner(P x,C x) for all x in R^p}{
 |Px|^2=2\langle Px,Cx\rangle\quad(x\in\R^p).
 }
\end{equation}
Let $R$ span all columns of the other points, excluding $A$.
Put $E=R\cap\operatorname{im} A$, $L=\operatorname{proj}_E C$
and $W=A(\ker L)$. If $Ax\in E$ and $Lx=0$, then $Ax=0$
by \eqref{eq:centerx}. Hence $E\cap W=0$ and dimension gives
$\operatorname{im} A=E\oplus W$ with $W\cap R=0$.
Decompose $A=A'+B$ along this direct sum. For every $x$ choose
$w\in\ker L$ with $Aw=Bx$. Then
\[
           |A'x|^2=2\langle A'x,C(x-w)\rangle
                   =2\langle A'x,Cx\rangle .
\]
Thus replacing $A$ by $A'$ preserves the centre condition.
The replacement pattern lies in $R$. Join it at $A'$ to
$\{A',A\}$ by Lemma~\ref{lem:join} and discard any extra point.
It follows that $\mathcal D$ for the replacement implies
$\mathcal D$ for the original pattern.

\begin{proof}[Completion of Theorem~\ref{thm:matrix}]
For three points use induction on the dimension $r$ of the
span of the columns of all differences. Coincidences reduce to
the two-point case or a singleton. If an edge has rank less than
$r$, take one endpoint as zero and the third vertex as $A$.
The replacement reduces the dimension to at most that edge rank.
If every edge has rank $r$, project $C$ to the common span.
For either nonzero point $P$ one has $\ker P=\ker C$.
One inclusion follows from \eqref{eq:centerx}. If $Px=0$,
polarization gives $P^\top Cx=0$, so $Cx=0$ since $P$ maps
onto the span. Remove this common kernel from the column
domain. The three differences now have full column rank $r$
and the centre condition persists. Apply the full-rank result
and the right-factor implication to restore the columns.
\end{proof}

The rank issue is real for estimates with different inputs.
If $(P_i-P_j)v=0$ for $v\ne0$, opposite phases in the shared
coordinate $Yv$ cancel exactly at these two vertices. For
example on a cubic torus with a shared coordinate column one
may use opposite integer characters of that column. In the
local argument the same obstruction occurs for arbitrary
functions of a shared coordinate. The inverse maps $M_i$ in
Proposition~\ref{prop:mtlarge} would have to restore a missing
direction. In the next sections we retain the shared variables explicitly.

\section{Large dilates with shared columns}\label{sec:forest}

Draw an edge $ij$ when $\ker(P_i-P_j)\ne0$. A column combination
in this kernel has exactly the same value at the two vertices of
every copy. We first allow a forest of these edges. We then return
to the same graph class at a prescribed scale.

\begin{theorem}\label{thm:forest}
If the graph is a forest, the conclusion of
Proposition~\ref{prop:mtlarge} holds for $\copyeq{Sigma_p nonempty}{\Sigma_p\ne\varnothing}$
and
\begin{equation}\label{eq:forestdim}
 \copyeq{n >= 2(d+p)+2kp}{n\ge 2(d+p)+2kp .}
\end{equation}
\end{theorem}

We need a relative form of the box estimate because an input may
be arbitrary in the shared columns. Write $d'=d+p$ and append
$I_p$ below each $P_i$, calling the new matrix $P_i'$.
For $H\in\Sigma_p$ use $H'=\diag(H,I_p)$. The new matrices have
full column rank, admit a centre in the new metric and have the
same differences up to zero rows. For a Haar translation the
additional shift is absorbed exactly. Work with $H$ in a fixed
compact subset of $\Sigma_p$ and write
\[
                         Y_i=X+U(H')^{1/2}P_i'.
\]

\subsection{A relative uniformity estimate}

Consider the integral
\begin{equation}\label{eq:localmatrix}
 \copyeq{integral w(X) E_U product_(i in I) f_i(Y_i) product_(j not in I) psi_j(Y_j) dX}{
 \int w(X)\E_U\prod_{i\in I}f_i(Y_i)
                          \prod_{j\notin I}\psi_j(Y_j)\dd X
 }
\end{equation}
for a fixed bounded compactly supported $w$, arbitrary 1-bounded
$f_i$, and 1-bounded $\psi_j$ of the form in
\eqref{eq:inverse} on real matrix space, with no period requirement.
The latter targets have degree at most $a$, belong to a finite list,
and the outer functions belong to compact families. There is no
bound on the coefficients of the linear exponentials.

Fix $i\in I$ with at most one neighbour in $I$. Write $B$ for
the kernel associated to this edge, or zero if there is no
neighbour, and put $A=B^\perp$. Use a cubic period box in
$\mathcal M_n$ in orthogonal column coordinates $A,B$. Take its
side sufficiently large in terms of the compact data. Periodize
the restriction of $f_i$ to the box, using Haar probability there.
Put
\begin{equation}\label{eq:relative}
 \copyeq{R_(B,s)(f)=sup over abs(g)<=1 of norm(f(Y) g(Y_B)) in U^s}{
    \mathcal R_{B,s}(f)=\sup_{|g|\le1}\|f(Y)g(Y_B)\|_{U^s}.}
\end{equation}
Here $Y_B$ denotes the columns on an orthonormal basis of $B$.
For $B=0$ this is the ordinary uniformity norm.

\begin{lemma}\label{lem:relative}
For fixed $n$ in \eqref{eq:forestdim}, if
$\mathcal R_{B,s}(f_i)\to0$, then \eqref{eq:localmatrix} tends
uniformly to zero for the other data above. One may take
\[
   L=2^{\lceil\log_2(2k)\rceil},\quad M=\max(k,a+1),\quad
             u=M^L,\qquad s=(2^u-2)^L.
\]
The same assertion holds without appending rows whenever the
original $P_i$ have full column rank, with $d$ replacing $d'$.
\end{lemma}

\begin{proof}
Use $P_*'=0$ for $w$. As in Proposition~\ref{prop:mtlarge}
use $k$ mutually orthogonal blocks of
$h=\lfloor(n-d')/k\rfloor\ge\max(2p,n/(2k))$ rows, one for
each other unstructured point and the extra point $*$,
repeating $*$ if necessary. Label the corresponding points by
$j(l)$. For a full-rank difference use
$M_l(P_i'-P_{j(l)}')=I_p$. If there is a neighbour it occurs
exactly once, say at $l=1$. There choose
$M_1(P_i'-P_{j(1)}')=J^\top$, where $J$ has as columns an
orthonormal basis of $A$. This is possible by the row space of
the difference. Use independent uniform frames $V_l$ of the
respective column sizes in these blocks. With $W$ a fixed
$d'$-frame in their orthogonal complement, substitute at $P$
the expression
\[
 x+R\left(WC P+\eta\sum_{l=1}^k V_l M_l(P-P_{j(l)}')\right)
                           +\sum_{l=k+1}^M v_l,\qquad
 C^\top C=H'-\eta^2\sum_l M_l^\top M_l>0 ,
\]
where $R$ is uniform orthogonal, $\eta>0$ is sufficiently small
and the extra $v_l$ are independent uniform translations in a
fixed small cube of the entire matrix space. The linear part
has the correct Gram matrix. The change at zero is a translation
of $x$ with Jacobian one. The support of $w$ confines every
contributing $x$ and every argument to the interior of a fixed
large box. Hence we may integrate $x$ on that box and periodize
the distinguished function there, absorbing a fixed volume.

In each of the $M$ variables take a second independent sample.
At every structured vertex the $2^M$ choices give an additive
cube before the exponential and a nilmanifold cube afterwards.
As $M>a$, the original corner of the product of the structured
coordinates is determined continuously by the other corners.
As in Lemma~\ref{lem:testing}, approximate the product of its
outer functions by sums of products over the other corners.
The approximation is uniform by compactness. With the second
samples fixed every new factor misses an original variable.
This is also true of $w$ and every other unstructured factor.
After rescaling fixed bounds we may therefore use
\eqref{eq:boxbound}. At the distinguished vertex all block
directions vary in all columns except that the first, if
exceptional, varies just in $A$.

Replace the frame distributions by boxes as in
Proposition~\ref{prop:mtlarge}. Apply \eqref{eq:tz} for $\log_2 L$
steps. Fix all positive contractions. Each resulting box has $u$
directions indexed by words of length $L$ over the $M$ choices,
each letter using its own position's independent rotation.
A word with an extra translation has a full-dimensional block.
Without an exceptional neighbour the argument of
Lemma~\ref{lem:uniform} finishes the proof, since $u\le s$.
Otherwise the all-first word has a bounded difference density
on the $A$-torus for almost every list of rotations, since
$Lh\ge n$. Replace this difference by Haar there. This suffices by
positivity in the other directions and truncating the density
bound, whose exceptional probability tends to zero. Each other
word contains at least one block with all columns free on a row
subspace of dimension at least $h$.

Write $f=f_i$ and $x=(x_A,x_B)$ for the Haar point at this
stage. Express the first difference as $(z-x_A,0)$ with $z$
independent Haar. Pairing the first two vertices gives
\[
                         F_z(x)=f(x)\overline{f(z,x_B)} .
\]
The other $v=2^u-2$ factors have arguments
\[
           x+d_I\quad\text{or}\quad (z,x_B)+d_I,\qquad
        d_I=\sum_{\alpha\in I}d_\alpha,\quad I\ne\varnothing ,
\]
where the $d_\alpha$ are the other independent differences given
the rotations. For each factor $l$ choose a word $\alpha(l)\in I$
and one all-column block of that word, using only the indices.
Take a fresh translation $w_l$ uniform in a cube of side $\tau$
in the corresponding block. Simultaneously substitute
\[
     x\mapsto x+\sum_l w_l,\qquad
     d_\alpha\mapsto d_\alpha-
                 \sum_{l:\alpha(l)=\alpha} T_l w_l ,
\]
where $T_l$ is identity for the first form of argument and projection
onto the $B$ columns for the second. The latter operation preserves
the row subspace of each block. The error is $o(1)$ as
$\tau\downarrow0$, uniformly in the inputs. Indeed $x$ stays Haar
and the indicated translations of the original box differences
cost $o(1)$ in total variation, by translation continuity of their
fixed densities before rotation. This also handles repeated uses
of one block, since the number is fixed.

Each of the $v$ factors now misses its own $w_l$. The remaining
input is $F_z(x+\sum_l w_l)$. Use box Cauchy--Schwarz again,
followed by \eqref{eq:tz} with independent copies of the entire
rotation list. After $\log_2 L$ steps every direction has bounded
density for almost every sample, as it includes $L$ independently
rotated all-column blocks of at least $h$ rows. For fixed $\tau>0$
the last box order is $v^L=s$ and
$\|F_z\|_{U^s}\le\mathcal R_{B,s}(f)$ for almost every $z$.
The bound after averaging in rotations tends to zero essentially
uniformly in $z$, since any violating choices give a sequence to
which the same box proof applies. Now let $\tau\downarrow0$,
remove the density truncation and reverse the first concatenations
as in Lemma~\ref{lem:uniform}. Finally let the error in the
corner approximation go to zero.
\end{proof}

\subsection{Removing leaves}

On this product torus every 1-bounded $f$ has an approximation
\begin{equation}\label{eq:leaf}
 \copyeq{v(Y)=sum_l g_l(Y_B) psi_l(Y), abs(v)<=1, R_(B,s)(f-v)<eta}{
    v(Y)=\sum_{l=1}^{b} g_l(Y_B)\psi_l(Y),\quad
              |v|\le1,\qquad\mathcal R_{B,s}(f-v)<\eta,}
\end{equation}
where $|g_l|\le1$ and the $\psi_l$ have the form in
Lemma~\ref{lem:inverse}, of degree at most $s-1$. All complexity
bounds, including $b$, are uniform for fixed torus, $s,\eta$.
Indeed, when the relative error is at least $\eta/2$, find a
1-bounded multiplier in the $B$ columns giving a $U^s$ error
greater than $\eta/4$. The inverse theorem in
Lemma~\ref{lem:inverse} applied after division by two gives a
test against the original error, of the form $\bar g\psi$, with
correlation bounded below. Repeat the energy decrease and
projection to the disc. The final approximation is a continuous
function of finitely many such multipliers and nilmanifold points,
with a common modulus at fixed accuracy. Partition the values of
the multipliers into small cells and use a representative in each,
keeping the cell indicators as the $g_l$. The additional uniform
error can be made less than $\eta/2$. For real $0\le f\le1$ one
can instead use the real part of each test and project to $[0,1]$.
The measurable choice assertion after Lemma~\ref{lem:inverse}
continues to hold. Use a countable dense set of bounded simple
functions for the multipliers in $L^1$ and strict tolerances.

\begin{proof}[Proof of Theorem~\ref{thm:forest}]
In \eqref{eq:localmatrix} choose a remaining leaf or an isolated
vertex. First fix the target error for this step and use
Lemma~\ref{lem:relative} to choose $\eta$. Apply
\eqref{eq:leaf} at that vertex. If it has a remaining neighbour
then $Y_{i,B}=Y_{j,B}$ exactly. Pass $g_l$ to that neighbour
in each term, leaving only a structured input at $i$. The
periodic extensions give honest functions of the same real
variable at both endpoints. At the next step a new period box
adapted to a different kernel may be used, since the earlier
structured factors are evaluated on real space. With no remaining
neighbour $g_l$ is constant. This process ends since the graph is
a forest. After each expansion divide the next error budget among
the bounded number of terms already obtained. Only the degrees and
compact families produced at earlier steps are needed.

We have approximated the original local integral to arbitrary
accuracy uniformly over the compact metric family by a bounded
number of entirely structured integrals. Each of these is
equicontinuous in $H$, by Lemma~\ref{lem:mtkernel} and the proof of
Proposition~\ref{prop:descent} on the enlarged pattern. The weight
$w$ just gives an absolutely continuous parameter law, by linearity.
To see uniformity, a violating sequence would admit subsequences
with fixed targets and uniformly convergent outer functions, and
the two converging sequences of metrics with the same limit would
give identical limiting laws.

Use this at the row dimension on the right of
\eqref{eq:forestdim}, with $w$ a compactly supported probability
density. For higher dimensions and arbitrary lattices replace
each input by $Y\mapsto f_i(z+tVY)$ and average over a Haar
point $z$ and a uniform row embedding $V$. The added rows in the
pattern give just a common shift. This proves the uniform
continuity including the pinned version by duality. The pencil
and recurrence in Section~\ref{sec:rec} apply as for
Proposition~\ref{prop:mtlarge}.
\end{proof}

\section{A fixed order for all the edges}\label{sec:edge}

\begin{theorem}[Shared columns]\label{thm:edgetree}
The equivalence in Theorem~\ref{thm:matrix} holds whenever the
graph of rank-deficient differences is a forest.
\end{theorem}

For $k\le3$ this follows from Theorem~\ref{thm:matrix}.
For $k\ge4$ there is a nonedge, so the common Gram matrix
after centring is positive definite. Assume the Gram condition
and normalize as in Section~\ref{sec:mflags}. In particular
$P_i^\top P_i=I$. To each edge $e=ij$ associate an orthonormal
basis matrix $J_e$ of $\ker(P_i-P_j)$ of width $r_e$,
$0<r_e<p$. The common part of $Y_i=X+VP_i$ and $Y_j$ is
\[
              z_e=Y_iJ_e=Y_jJ_e,\qquad
              S_e=\binom{J_e}{P_iJ_e},\qquad z_e=(X\ V)S_e .
\]
Two distinct $S_e$ have disjoint images except for zero:
otherwise their upper blocks give the same nonzero column
combination on at least three vertices, a triangle. The
$J_e$ need have this property only for incident edges.

There are three issues. First we must obtain one law for all
the edge variables on a section. Repeated use of the leaf
estimate with previously constructed tests would continually
raise the degree. We show that, at two specific steps, only
a quotient of a high-degree test can contribute. Second we
must compare the edge variables on different sections, without
a preferred parametrization of their conditional laws. We will
do this by comparing kernels of second moments. Third we must
retain positivity when several edges meet. For this we use a
conditional Gaussian comparison and a probability construction
on trees.

\subsection{Testing through a quotient}

In this section fix a row dimension $b$ sufficiently large in
terms of $d,p,k$ and the orders specified below. Work on bounded
windows in real space and use period boxes as in
Section~\ref{sec:forest}. Ordinary coordinates are the linear
exponentials of Lemma~\ref{lem:inverse}, or their real
restrictions. An order $s$ allows degree at most $s-1$.
We give some details on the use of an auxiliary, possibly larger,
order $u$.

Let $v_j(z)$ be 1-bounded on a fixed period box, and $B_j$ a
bounded continuous test of the physical parameters and finitely
many ordinary coordinates, possibly of higher order. Integrate
against a fixed bounded compactly supported density in the
parameters, with bounded $z$-marginal density. We use this
argument where, for uniformly bounded $w_j$,
\begin{equation}\label{eq:hightest}
 \copyeq{norm(w_j,U^u) -> 0 implies integral w_j(z) B_j -> 0}{
 \|w_j\|_{U^u}\to0\quad\Longrightarrow\quad
                         \int w_j(z)B_j\longrightarrow0 .}
\end{equation}
Take ordinary $U^u$ approximations to $v_j$ of increasing
accuracy, with error tending to zero as the accuracy index
increases, uniformly in $j$. Include their successive lists
of coordinates $\Phi_{j,l}$ at $z$ in a joint limit. Pass to
subsequences so that targets and outer functions stabilize or
converge at each fixed index, and denote the limiting test by
$B$. Put $V_l=\E[v\mid z,\Phi_l]$ for the limiting one-point
colour $v$ and limiting coordinates $\Phi_l$ of the first $l$
approximations. We use the one-point law with uniform $z$,
including it separately. Then
\begin{equation}\label{eq:temporary}
 \copyeq{lim_j integral v_j(z) B_j = lim_l integral V_l B}{
             \lim_j\int v_j(z)B_j=\lim_l\int V_l B .}
\end{equation}
To justify both limits, write $A_{j,l}$ for the approximation,
$A_l$ for its limit as a function of $(z,\Phi_l)$ and $\mu$ for
the uniform one-point limit law on $(z,\Phi_1,\Phi_2,\ldots)$.
We have
\[
 \lim_{l\to\infty}\limsup_{j\to\infty}
          \left|\int (v_j-A_{j,l})(z)B_j\right|=0 .
\]
Otherwise choose $l\to\infty$ and an increasing sequence of bad
indices $j$ in \eqref{eq:hightest}. At fixed $l$ the integral of
$A_{j,l}B_j$ tends to that of $A_l B$ by the joint limit.

For each fixed continuous cylinder test on the one-point space,
the same error estimate follows by local testing at order $u$,
as in Proposition~\ref{prop:zero}. One may partition a fundamental
box into smaller windows and modulate before testing, since fixed
indicator cutoffs preserve convergence to zero in a uniformity
norm. By density and uniform boundedness, $A_l$ converges weak-star
in $L^\infty(\mu)$ to $\E[v\mid z,(\Phi_l)_{l\ge1}]$. The $V_l$
converge to that same variable in $L^1(\mu)$ by the martingale
theorem. Pushing the weighted joint law, multiplied by $B$, to
the one-point space gives a measure with bounded density relative
to $\mu$: the bound on the physical marginal gives this domination
before passage to the limit, hence also afterwards. Testing against
that density gives $\lim_l\int(A_l-V_l)B=0$, proving
\eqref{eq:temporary} without identifying an approximation with
a conditional expectation.

At each \emph{fixed} $l$, descend on the ordinary coordinates
of $B_j$ and $\Phi_{j,l}$ together. We will use either a matrix
copy or an additive cube. In the matrix case, each edge
coordinate is a coordinate at one endpoint depending only on
$Y_iJ_e$. Use Lemma~\ref{lem:mtkernel} and the proof of
Proposition~\ref{prop:descent}, keeping the logarithm of each
component a polynomial of its own argument. This restriction
is linear and closed under brackets, so the right inverses can
be taken inside it. Independent lists can be used at different
components. Identities hold for every $X,t,V$, by scale transfer.
For cubes the parameters are unrestricted real vectors in the
indicated linear spaces and the same proof works directly, with
no change of scale required. At each component the coefficient
of degree $a$ still lies in lower central term $a$ of its
ambient Lie algebra. The limiting law, after removing bounded
left translations, is Haar on a rational connected subgroup
$H$ modulo lattice, independent of the physical parameters.
For an additive cube on a torus use periodic ordinary maps and
read the arguments on real representatives throughout the descent.

Write $K$ for the projection of $H$ onto the list at the
distinguished argument $z$ coming from $\Phi_{j,l}$ alone,
and $N$ for the subgroup there obtained by fixing all other
components at the identity. Both are connected and rational by
Lemma~\ref{lem:lattices}. Conjugate an element supported at $z$
by a lift in $H$ of any element of $K$. Its support is unchanged,
so $N$ is normal in $K$. Write
\[
 G_*=K/N,\qquad \Gamma_*=\text{image of the lattice of }K
                                   \text{ in }G_* .
\]
In $\int V_l B$ condition $B$ on the physical parameters and
the distinguished coordinates. The result is invariant under
$N$, since those translations fix the test. After integrating
out the remaining physical parameters it is a bounded function
of $z$ and the point in $G_*/\Gamma_*$. Here one can include the
density of the $z$-marginal relative to the uniform measure.
The orbits are precisely the fibres of the quotient map, by
normality and the choice of lattice. Approximate the resulting
function in $L^1$ by continuous functions. Thus to show the
right side of \eqref{eq:temporary} is zero it suffices, at each
fixed $l$, to show
\begin{equation}\label{eq:returntest}
 \copyeq{lim_j integral v_j(z) C(z,exp(q_j(z)) Gamma_*) dz = 0}{
  \lim_j\int v_j(z)\,C(z,\exp(q_j(z))\Gamma_*)\dd z=0,}
\end{equation}
where $q_j$ is the projection of the remaining logarithm onto
$\Lie G_*$ and $C$ is continuous. Indeed undo the bounded left
factor in $\Phi_{j,l}$ before projecting. Its uniform convergence
on compact sets allows this test to pass to the one-point limit:
extend continuous functions on the closed subgroup orbit to the
ambient compact space. Then $V_l$ can be replaced by $v$ against
this test. This returns us to the original sequence $v_j$, not
to a high-order approximation of that sequence.

We will use the following elementary observation. If in a
polynomial logarithm the homogeneous coefficients of degree $a$
lie in step $a$ of a rational filtration, its exponential
modulo lattice is a cube morphism. In fact, on an additive
cube the logarithm is a sum of face monomials
$\prod_{i\in I}\omega_i$ with coefficients in step $|I|$.
These arrays form the Lie algebra of the filtered cube group:
they are the upper-face generators and brackets take unions
of supports. Exponentiation gives the assertion. Thus
Lemma~\ref{lem:testing} applies to these maps as well.

\subsection{Independence of edge tests at fixed order}

Fix an edge $e$, and let $m'$ be the number of other edges.
Take $s\ge\max(2,2m'-1)$. In a compactly weighted integral
over $X,V$ of a copy, use a bounded test of ordinary vertex
coordinates of order $s$, with continuous outer function, and
arbitrary 1-bounded functions of the individual $z_f$,
$f\ne e$. We allow fixed $L^1$ base weights by approximation.
We claim that multiplying by $v_j(z_e)$ gives a vanishing
integral if $\|v_j\|_{U^s}\to0$. The conclusion is uniform in
the other edge functions and in fixed compact families of
vertex tests. Boxes for the edge arguments are taken large
enough to contain the windows below. For $m'=0$ this follows
by varying $XJ_e$ and using Lemma~\ref{lem:testing}, uniformly
in the remaining parameters by the missing-corner proof.

First establish the claim with a higher order $u$ in the
hypothesis. For each $f\ne e$ take matrices $D_f,M_f$ with
\[
       (D_f\ M_f)S_e=I_{r_e},\qquad (D_f\ M_f)S_f=0 .
\]
Put $M_0=\max(2,m'+1)$, $h=\lfloor(b-d)/M_0\rfloor$,
requiring $h\ge\max(2p,b/(2M_0))$. As in
Lemma~\ref{lem:relative}, substitute
\[
 Y_i=x+R\left(W C P_i+
          c\sum_{f\ne e}V_f(D_f+M_fP_i)\right),\qquad
          C^\top C=I-c^2\sum_{f\ne e}M_f^\top M_f .
\]
Here $c>0$ is small, the $V_f$ are independent uniform $r_e$-frames
in mutually orthogonal blocks of $h$ rows, $W$ is a fixed $d$-frame
orthogonal to those blocks and $R$ is a common independent rotation.
Each $z_f$ misses the variable $V_f$, while $z_e$ has coefficient
$c$ on every block before rotation. Add small common translations
in the $J_e$ columns to bring the number of independent variables to
$M=\max(s,M_0)$. Integrating in $x$ absorbs the shifts, and
a continuous compactly supported weight can be included among
the missing-corner tests: each physical argument is also additive
in these variables. For weights on the frame note that the frame
itself is additive, and work on its compact ambient box.
Apply box Cauchy--Schwarz in $xJ_e$ as in
Lemma~\ref{lem:relative}, on an interior window, followed by
\eqref{eq:tz}. There is no restricted block in this calculation.
Thus $u=M^{2^{\lceil\log_2(2M_0)\rceil}}$ suffices. The same
bound works at each other edge.

Consequently all the other edge functions can first be replaced
by ordinary approximations of order $u$ at fixed arbitrarily
high accuracy. In estimating each error the already replaced
edge inputs are still arbitrary bounded functions. With the
accuracy fixed, use \eqref{eq:temporary} for $v_j$ at $z_e$.
We show that the quotient in \eqref{eq:returntest} has
a filtration of degree at most $s-1$ compatible with $q_j$.

For $a\ge1$ let $\mathfrak b_a\subseteq\Lie K$ be the
intersection of the following images in the distinguished
coordinate. For each subset $I$ of at most $\lceil a/2\rceil$
other edges take the image of the elements of $\Lie H$ whose
components at these edges vanish and whose ordinary vertex
components are in lower central term $a$ of their ambient
groups. Different lifts may be used for different $I$.
These are descending rational spaces containing $\Lie N$.
We verify that the degree-$a$ coefficients of the distinguished
remaining logarithm before the quotient belong to
$\mathfrak b_a$.

First take the degree-$a$ part by scaling $(X,t)$ simultaneously
in the subgroup identity. This proves the requirement for
$I=\varnothing$. For nonempty $I$, use the substitution above
with just the blocks in $I$. In each $V_f$ take a tangent
direction $u_f v_f^\top$ with $u_f$ a unit vector in its block
orthogonal to the initial frame and $v_f$ arbitrary. Any
orthonormal list of the $u_f$ is possible by positioning the
blocks. Differentiate once in each of these variables.
The $I$ components are killed, and the vertex conditions
are preserved. The distinguished component is, up to the
nonzero factor $c^{|I|}$, the corresponding mixed derivative
in mutually orthogonal row directions, at an arbitrary base
point since $xJ_e$ is free.

Here is the degree bound used in this step. A scalar polynomial
on $b$ rows annihilated by all such mixed derivatives of order
$1\le r\le b$ has degree at most $2r-2$. Indeed, taking the $r$
row directions from an orthonormal basis and the column directions
from the standard basis shows that at most $r-1$ rows occur
in any monomial in any orthonormal coordinates. In a nonzero
homogeneous part maximize the number of rows used by a monomial,
over all coordinates. If some used row has degree $l\ge3$, rotate
it against an unused row. Fix the powers in the other rows of
the monomial. The coefficient in the two rows must always be
$A(v)+B(w)$ by maximality, homogeneous of degree $l$.
Differentiating in the angle gives
$\nabla A(v)\cdot w-\nabla B(w)\cdot v$. Both mixed bidegrees
must vanish, and they differ, contradicting the choice.
Apply this to each linear functional vanishing on the indicated
image for $I$. The resulting homogeneous polynomial of degree $a$
in $z_e$ has all mixed derivatives of order $r=|I|$ zero, and
$a>2r-2$. It therefore vanishes identically. Intersecting over
$I$ proves the coefficient assertion.

Now $\mathfrak b_1=\Lie K$: the marginal fills the compact
orbit of $K$, whereas all remainders lie in the closed orbit
of the rational subgroup corresponding to $\mathfrak b_1$.
To see the bracket condition
$[\mathfrak b_a,\mathfrak b_l]\subseteq\mathfrak b_{a+l}$,
divide each required $I$ into two sets of sizes at most
$\lceil a/2\rceil,\lceil l/2\rceil$ and bracket the two lifts.
Finally $\mathfrak b_s=\Lie N$, since all other edges can
be stopped at once and all vertex components are then zero.
Thus $\mathfrak b_a/\Lie N$ is the required rational
filtration. Equation~\eqref{eq:returntest} follows by testing
at the original order $s$. Let the other approximation errors
go to zero. This proves the claim.

There is also a one-point version, with $z_f=YJ_f$ for the
edges incident to a vertex. Their column spaces are pairwise
disjoint except at zero. For $s$ at least their number, every
other edge can be stopped by a separate small translation which
moves $YJ_e$ in all directions, using a linear right inverse.
Use further translations up to $s$ and the missing-corner
proof. The resulting differences have bounded densities in
the full distinguished space. The $U^s$ estimate follows
directly, with no higher-order step.

\section{Restricting estimates with a free multiplier}\label{sec:mixrestriction}

A multiplier on a subspace may be chosen after the subspace is
known. To deal with this quantifier we first replace the supremum
by an integral. Write $Z=Z_A\times Z_B$ for a product of real
tori as in \eqref{eq:relative}, with column subspaces $A,B$.
Let $M_s(f)$ be the box norm with one direction, indexed by zero,
Haar in $Z_A$ and the other $s-1$ directions Haar in $Z$.

\begin{lemma}\label{lem:mixed}
On any fixed such product torus and for $s\ge2$,
\begin{equation}\label{eq:mixequiv}
 \copyeq{R_(B,s)(v) <= M_s(v), and R_(B,s)(v_j) -> 0 implies M_s(v_j) -> 0 for bounded inputs}{
  \mathcal R_{B,s}(v)\le M_s(v),\qquad
  \mathcal R_{B,s}(v_j)\to0\quad\Longrightarrow\quad M_s(v_j)\to0}
\end{equation}
for uniformly bounded inputs.
\end{lemma}

\begin{proof}
For the first inequality it suffices by convexity to use
unimodular multipliers. Replacing one full direction by Haar in
$Z_A$ increases the squared mean in that direction, by conditional
expectation. The multiplier now cancels. In the other direction
we first have, when $|v|\le1$,
\begin{equation}\label{eq:mixloss}
 \copyeq{M_s(v)^(2^s) <= R_(B,2^s-2)(v)}{
                     M_s(v)^{2^s}\le\mathcal R_{B,2^s-2}(v).}
\end{equation}
Use the second box argument of Lemma~\ref{lem:relative}, writing
the direction zero as $(z-x_A,0)$. For each of the other
$2^s-2$ factors use a separate Haar translation in all columns,
subtracting it or its $B$ projection from an increment in that
factor. The change now preserves Haar measure exactly. To be
explicit, after the change the two factors at the empty set of
full increments form $F_z(x+\sum_\ell w_\ell)$ with
$F_z(x)=v(x)\overline{v(z,x_B)}$. All the remaining factors have
modulus at most one and each misses its assigned $w_\ell$.
Successive Cauchy--Schwarz therefore bounds the absolute integral
at fixed $z$ by $\|F_z\|_{U^{2^s-2}}$. The multiplier
$\overline{v(z,\cdot)}$ is admissible for almost every $z$.
This proves \eqref{eq:mixloss}.

Suppose $\mathcal R_{B,s}(v_j)\to0$ with $|v_j|\le1$. In the
mixed cube integral replace every corner except the origin
by \eqref{eq:leaf} at order $2^s-2$. The errors can be made
arbitrarily small by \eqref{eq:mixloss} and box
Cauchy--Schwarz. Keep this accuracy fixed. In each term the
other factors are now ordinary coordinates of fixed order and
functions of
\[
                 x_B+\sum_{i\in I}(h_i)_B,\qquad
                              I\subseteq\{1,\ldots,s-1\}.
\]
Merge equal arguments, conjugating where appropriate. Absorb
the function with $I=\varnothing$ into $v_j$, without increasing
$\mathcal R_{B,s}$. We continue to denote this input by $v_j$.

Each remaining $B$ function can be replaced to arbitrary fixed
accuracy by ordinary coordinates of some fixed higher order.
Indeed to vary the $I$ argument and stop the $J$ argument,
$I,J$ distinct and nonempty, add $c_i w$ to the $(h_i)_B$
with integers satisfying $\sum_I c_i=1$, $\sum_J c_i=0$.
Use a single index in $I\setminus J$ when possible, and
otherwise one in $I$ and one in $J\setminus I$ with opposite
signs. Keep $x$ fixed. Use one independent Haar translation
for each other argument, increasing the number to at least two
and above the degrees of the ordinary corner tests. The
missing-corner argument and box Cauchy--Schwarz give an ordinary
uniformity estimate of this fixed order. The already replaced
$B$ functions are still treated as arbitrary bounded functions
of their own arguments. Throughout use periodic approximations
from Lemma~\ref{lem:inverse}.

The remaining problem is to test $v_j(x)$ against ordinary
coordinates at the other corners of a real additive cube with
$h_0$ constrained to the $A$ columns. Periodicity allows the
use of real representatives of all parameters. Condition
\eqref{eq:hightest} holds at a sufficiently large order by
fixing the increments and using ordinary testing in $x$.
Apply \eqref{eq:temporary} with $z=x$ and write $G_*,\Gamma_*$
as there. Group every $B$ test with its nonzero corner,
choosing a corner with the prescribed nonempty $I$.
Write $\mathfrak c_I\subseteq\Lie G_*$, now for
$I\subseteq\{0,\ldots,s-1\}$, for the projection of the elements
of $\Lie H$ that vanish at every corner with $\omega_i=1$
for some $i\in I$. Then
\[
 [\mathfrak c_I,\mathfrak c_J]\subseteq\mathfrak c_{I\cup J},
 \qquad \mathfrak c_{\{0,\ldots,s-1\}}=0 .
\]
Define the descending rational spaces
\[
 \mathfrak a_l=\bigcap_{\substack{|I|\le l\\0\notin I}}\mathfrak c_I,
 \qquad
 \mathfrak l_l=\bigcap_{|I|\le l}\mathfrak c_I .
\]
The coefficients of degree $l$ of $q_j$ in
\eqref{eq:returntest} belong to $\mathfrak a_l$, and those
using at least one $A$ entry belong to $\mathfrak l_l$.
Indeed for each $i\in I$ differentiate by changing $x$ by $w$
and $h_i$ by $-w$. For $i=0$ choose the derivative in an
$A$ entry. Take any remaining derivatives in $x$ and evaluate
at zero. These operations kill the required coordinates,
including the ones depending on $B$ columns only.

As before $\mathfrak a_1=\Lie G_*$ by the full marginal.
The bracket of two $\mathfrak a$ spaces lies in the space
with summed indices, and lies in $\mathfrak l$ of that index
if either input belongs to its $\mathfrak l$ space: assign
index zero, when present, to that input. In particular
$\mathfrak l_s=0$, $\mathfrak t=\mathfrak a_{s-1}=\mathfrak a_l$
for $l\ge s-1$, and $[\mathfrak l_1,\mathfrak t]=0$.
Set $L=\exp\mathfrak l_1$, $T=\exp\mathfrak t$. These groups
are normal, and $G_*/T$ acts on $L$ by conjugation.
With $\pi:G_*\to G_*/T$ form
\[
 R=L\rtimes (G_*/T),\qquad
 \Lambda_R=(L\cap\Gamma_*)\rtimes\pi\Gamma_*,\qquad
 \mathfrak r_l=\mathfrak l_l\rtimes(\mathfrak a_l/\mathfrak t).
\]
The bracket conditions give a connected simply connected
nilpotent group with a filtration of length at most $s-1$.
The indicated discrete subgroup is a lattice: lifts in
$\Gamma_*$ act preserving $L\cap\Gamma_*$. Reduce the second
coordinate to a compact set, then reduce the first after applying
the inverse action of the reduced second coordinate. The same
argument works at each rational step.

Write $b_j(x)=\exp q_j(x)$ and $x^0=(0,x_B)$. Consider in $R$
\[
           r_j(x)=\big(b_j(x)b_j(x^0)^{-1},\pi b_j(x^0)\big).
\]
This gives a cube morphism of degree at most $s-1$. In the
logarithm of the first entry the pure $B$ terms cancel.
All remaining brackets contain a coefficient using $A$ and
have the required weight. The second entry has the indicated
quotient filtration. Multiply the two entries in $R$ and use
the observation following \eqref{eq:returntest}.

The point $b_j(x)\Gamma_*$ is a continuous function of
$r_j(x)\Lambda_R$ and $b_j(x^0)\Gamma_*$ on their compact
fibre product over $(G_*/T)/\pi\Gamma_*$. Indeed choose
representatives $(l,h),g$ with $\pi g=h$ and return
$lg\Gamma_*$. Changing the first representative on the right
by $(\lambda,\pi\gamma)$ replaces $l$ by $lg\lambda g^{-1}$.
Changing the second to $g\gamma'$ with the corresponding
projection then gives $lg\lambda\gamma'\Gamma_*=lg\Gamma_*$.
Local sections can be adjusted by locally constant lattice
elements, proving continuity.

Approximate the test in \eqref{eq:returntest} by finite sums
of products on this fibre product. The second variable yields
only a $B$ multiplier. Testing the first uses order $s$,
so the result vanishes by $\mathcal R_{B,s}(v_j)\to0$.
Here too a finite partition into small windows suffices at
the boundary of the real box. Finally remove the two fixed
approximation errors in reverse order.
\end{proof}

In particular for $b\ge c\ge p(s+1)$ the analogue of
Lemma~\ref{lem:cuberestriction} holds for $\mathcal R_{B,s}$
on matrix balls, using zero extensions and sufficiently large
product boxes. Indeed apply that proof to $M_s^{2^s}$.
There are $ps+\dim A$ columns in the base point and increments
together, so the same submersion gives absolute continuity.
A character of the restricted increment extends by ignoring
the $B$ columns. Hence modulation and mixed box
Cauchy--Schwarz apply. Use Lemma~\ref{lem:mixed} before and
after the restriction. In particular the multiplier in the
smaller space need not be chosen in advance.

\section{Conditional laws on the edges}\label{sec:stars}

Assume for a contradiction that the prescribed-scale assertion
fails. Use the sections of Section~\ref{sec:mflags}. We now
describe exactly which one-point functions are needed on a
fixed section.

\subsection{Choosing the order and approximations}

Write $\partial i$ for the set of edges incident to $i$.
Starting at $a_0=0$, let $a_l+1$ be the order in
Lemma~\ref{lem:relative} with $a=a_{l-1}$, for $1\le l\le k$.
Choose $s$ at least $a_k+1$ and $2k+2$. Increase the minimum
row dimension $m$ to meet all row conditions above, including
$p(s+1)$, the block bounds in Section~\ref{sec:edge} and the
section requirements of Section~\ref{sec:mflags}. For the
polynomial comparisons below also impose the latter geometric
requirements with $2p$ columns and at least $4p+d$ rows.
All choices are independent of the ambient dimensions tending
to infinity.

On each integer ball approximate the colour with respect to each
of the following sets $S$ of edges: the empty set, each singleton
and each $\partial i$. The error $w$ is measured by
\begin{equation}\label{eq:starerror}
 \copyeq{R_(S,s)(w)=sup over abs(g_e)<=1 of norm(w(Y) product_(e in S) g_e(Y J_e), U^s)}{
 \mathcal R_{S,s}(w)=\sup_{|g_e|\le1}
       \left\|w(Y)\prod_{e\in S}g_e(YJ_e)\right\|_{U^s}.}
\end{equation}
Here $w$ is extended by zero, and the multipliers are arbitrary
measurable functions of the indicated real variables. Use any
of the finitely many column splittings appropriate for a
remaining edge in $S$, or none. On the support the box is so
large that the real cube integrals differ only by normalization.
The energy argument giving \eqref{eq:leaf} applies with the
product of the multipliers. Thus, for errors tending to zero,
we obtain $[0,1]$-valued approximations by continuous functions
of ordinary coordinates and finitely many individual multipliers
with values in the closed disc. At fixed accuracy the families
of outer functions are compact up to taking closures. Equivalently
use finite sums after discretizing multiplier values. The
restrictions to the ball preserve small errors as before.
Choose the empty and singleton errors also summably small in
expectation after restriction to each smaller section dimension
under consideration, by Lemma~\ref{lem:cuberestriction} and the
conclusion of Section~\ref{sec:mixrestriction}.

Put the multipliers from all approximations for a given edge
in a single list $\lambda_{e,j}(z_e)$. Call these values the
edge labels. For every polynomial cylinder test of a list and
its conjugates with rational complex coefficients, normalized
to modulus at most one, take ordinary $U^s$ approximations on
every integer ball in the edge space, with summable restriction
errors as above. Include their nilmanifold coordinates
$\Psi_{e,j}(z_e)$ among the ordinary coordinates at a point by
composition with $Y\mapsto YJ_e$. Include all ordinary maps for
all roles in the same one-point record. On a flag also include
these edge-space approximations for products of tests of the
restricted and local labels on the same edge, on the smaller
section. These last approximations need only be used in that
joint record. For a longer flag make the same additions for
every relevant sublist. All choices have the measurability
and fixed-accuracy bounds used in Section~\ref{sec:records}.
In particular one may use a countable dense family of simple
multipliers because the real projections have absolutely
continuous marginals. Extra tests used only in joint records
can be chosen after the constituent records.

Keep the one-point measures with the colour and labels and the
edge-space measures with the labels and $\Psi_{e,j}$, in
addition to the ordinary one-point and tuple measures.
Restriction of these measures follows from Lemma~\ref{lem:restrict},
using the two-sample argument also on the edge space. All ordinary
maps are of order $s$. In descent keep the edge coordinates
functions of $YJ_e$ as in Section~\ref{sec:edge}. In particular
in the original, untranslated coordinates each $\Psi_e$ has
the same value at both endpoints in the limiting tuple law.

\subsection{The laws in one copy}

Write $\omega$ for the list of ordinary coordinates, before
removing the left factor. In the one-point law disintegrate the
labels of an edge on their own space over $z_e,\Psi_e$,
calling the resulting kernel $\nu_e(z_e,\Psi_e)$. We need two
assertions.
\begin{enumerate}
\item At a point $Y$, given $Y,\omega$, the labels on the
edges in any one $\partial i$ have the product of their
individual kernel laws.
\item In a copy, given $X,V$ and all the ordinary coordinates,
the labels have the product over all edges of those laws, with
one label shared by both endpoints of each edge.
\end{enumerate}
Indeed approximate a fixed continuous label test by cylinder
tests and replace them one edge at a time by the ordinary
approximations just included. The errors vanish by the
one-point and tuple estimates of Section~\ref{sec:edge},
respectively. At fixed accuracies take the joint limit.
The limiting ordinary approximations at each edge converge
weak-star on $(z_e,\Psi_e)$ to the integral against $\nu_e$,
by Lemma~\ref{lem:testing} as for \eqref{eq:Hzero}. This
suffices to remove the accuracies one at a time since the
weighted marginal on this pair is absolutely continuous with
respect to its edge-space law. Before weighting this follows
by the change of translation variable to $Y_iJ_e$, and bounded
tests preserve it. This proves both assertions, also with
the product tests in joint records. No joint independence of
all the edges at a single point has been used.

Let $D_{i,B}$ be the colour conditional on $Y,\omega$ and the
labels in $\partial i$ in the one-point law on $B$. Substitute
$\omega=e_B(Y)u$, and sample each kernel by a measurable function
of $z_e,\Psi_e$ and one independent uniform variable
$\xi_e\in[0,1]$ using a Borel coding and conditional quantiles.
Use the same sampling function for a given edge in both roles.
The resulting functions, still denoted by $D_{i,B}$, satisfy
\begin{equation}\label{eq:labelmean}
 \copyeq{0<=D_(i,B)<=1, E_xi D_(i,B)=F_B, E_(xi except e) D_(i,B)=R_B^e for e incident to i}{
 \begin{gathered}
   0\le D_{i,B}\le1,\qquad
   \E_\xi D_{i,B}(Y,u,\xi_{\partial i})=F_B(Y,u),\\
   \E_{\xi_{\partial i\setminus\{e\}}}D_{i,B}(Y,u,\xi_{\partial i})
                        =R_B^e(Y,u,\xi_e)\qquad(e\in\partial i).
 \end{gathered}}
\end{equation}
The one-edge marginal is the same function at the two ends:
both are the conditional colour given just that edge and the
ordinary coordinates, by the first assertion.

\begin{proposition}\label{prop:starzero}
Almost surely for every copy $Y_i=X+VP_i$ whose vertices are
Lebesgue points of the respective $L^1$-valued functions,
\begin{equation}\label{eq:labelzero}
 \copyeq{integral product_i D_(i,B)(Y_i,h_i u,xi_(incident to i)) d kappa_B(u) d xi = 0 for every h in H_B}{
 \int\prod_i D_{i,B}(Y_i,h_i u,\xi_{\partial i})
       \dd\kappa_B(u)\dd\xi=0\qquad(h\in H_B).}
\end{equation}
\end{proposition}

\begin{proof}
In the integral of the copy with each vertex restricted to a ball,
replace each input by its approximation for $\partial i$.
The error tends to zero uniformly in the original sequence as
the worst of the approximation errors goes to zero. Here is
the order argument. Process the two integrals by the same
successive leaf removal as for Theorem~\ref{thm:forest}. On
arrival at the $l$-th vertex there are only ordinary tests of
degrees at most $a_{l-1}$ at processed vertices. The current
input has been multiplied by single-edge functions passed to it
by removed neighbours. First change the current approximation
back into the actual colour. For this comparison all remaining
inputs are arbitrary bounded functions. The relative error with
respect to the one remaining neighbour at order $a_l+1$
is bounded by \eqref{eq:starerror}, since every previously
passed multiplier is allowed in that supremum. With no such
neighbour use the ordinary norm. Thus Lemma~\ref{lem:relative}
applies. Now perform the \emph{same} finite expansion of the
actual modified colour in both integrals, passing the new
multipliers to the next vertex. The degree produced is at most
$a_l$. First fix an arbitrarily small budget for this common
expansion, divided at each stage among the bounded number of
earlier terms. Its bounds do not depend on the accuracies of
the inputs being compared. Remove their errors first and then
let the budget decrease to zero.

For fixed input accuracies pass to the limiting law by the second
assertion above. Each limiting approximation converges weak-star
to the colour conditional on its ordinary coordinates and star
labels. Indeed any product of individual label tests is absorbed
by \eqref{eq:starerror} before applying Lemma~\ref{lem:testing}.
Take these limits successively, using the one-point marginal
from the first assertion. We obtain zero for the product of
the $D_{i,B}$ integrated against the tuple measure on $\bar H_B$
and independent edge uniforms, for almost every $X,V$.
As for Proposition~\ref{prop:zero}, extend by averaging to all
the indicated Lebesgue points. Translate by $h$ using invariance
on $\bar H_B$, and for almost every fixed list of uniforms
apply its diagonal argument. This gives \eqref{eq:labelzero}
with one exceptional set of copies independent of $h$.
\end{proof}

\subsection{The marginals on a flag}

In joint records the conditional expectation given all ordinary
coordinates and all labels of \emph{one} edge agrees with that
from either section, pulled back in the original coordinates.
To prove this, first note that the conditional kernel of the
restricted labels given all ordinary coordinates projects to
the old kernel: use the restricted $U^s$ approximations to
the edge tests and local testing as above. The same holds
for the local labels. Next use the singleton approximations
to the colour. Their errors still tend to zero after restriction
in $\mathcal R_{B_e,s}$, $B_e=\ker(P_i-P_j)$, by the choice
of summable errors. Every additional label test on this edge
is an allowed multiplier on the smaller section. The argument
of Lemma~\ref{lem:sameF} therefore applies against every ordinary
cylinder times any such test. Taking conditional expectations
gives the asserted equality. This compares two functions using
a \emph{joint sample} of the labels. Their separate quantile
parametrizations need not agree. No such assertion for
simultaneous refinements on several edges is needed.

\section{Lifting a correction on all ordinary coordinates}\label{sec:cosets}

The estimate in \eqref{eq:loss} applies to $F_B$, while
\eqref{eq:labelzero} uses all $D_{i,B}$. We cannot replace the action
on the latter by its action on finitely many significant types
of $F_B$. We give a refinement of the choice of $e_B$ and of
the groups of corrections. It secures an exact lift of the
polynomial correction to every ordinary coordinate, without
any assertion of regularity for the full stars.

\subsection{Subgroups of the polynomial group}

For a finite list of targets with product $G$ write $\mathcal P_b(G)$
for the group of admissible maps on $\mathcal M_b$ in the sense of
Section~\ref{sec:descent}. This is a connected simply connected
nilpotent Lie group in polynomial logarithmic coordinates. We use
families of connected subgroups $D_b$ described by the same
conditions for all $b\ge m$. Begin with the full groups, the
degree and value restrictions, restrictions to functions of the
specified columns only, and the tuple conditions
\[
          (g(X+tVP_i))_i\in H\quad\text{for all }X,t,V
\]
for rational connected $H$. Allow also substitutions of the fixed linear column maps
below into polynomial identities and simultaneous evaluation
on two arguments as described in \eqref{eq:jmap}. Allow finite
intersections, products,
images and inverse images by the coordinate homomorphisms and the
finite quotient maps of Section~\ref{sec:flags}. In logarithms the
conditions are linear. The maps of values come from a countable
list fixed in advance, since the finite targets, rational subgroups,
finite-level types and identifications by joint records form such
a list. Use only expressions defining Lie subgroups in all these
dimensions. In particular all finite intersections, images and
inverse images used below are included.

For substitutions involving $2p$ columns we use the subgroup
of rotations fixing the first $2p$ rows. Its fixed polynomials
are determined by those rows and the Gram matrix of the
remaining rows. Substitution by a fixed column map multiplies
the top block by that map and acts on the remaining Gram by
congruence. Thus the same fixed spaces work in all dimensions
$b\ge4p+d$. Images commute with taking fixed parts by averaging
a lift over the compact stabilizer. A nonzero invariant
difference space has a nonzero fixed part by averaging at
a point whose columns lie in those first rows.

The fixed-part argument of Lemma~\ref{lem:stable} applies to these
systems. In addition to the operations considered there, intersections
and inverse images commute directly with taking fixed parts.
Consequently inclusion and equality of two such systems do not
depend on the row dimension in this range, by applying the
stabilizer argument to the intersection. Moreover for $b\ge c\ge m$
\begin{equation}\label{eq:recognize}
 \copyeq{g in D_b iff g composed with L belongs to D_c for every c-frame L in b rows}{
       g\in D_b\ \Longleftrightarrow\
        g(L\,\cdot)\in D_c\quad\text{for every }L\in\St(b,c).}
\end{equation}
Indeed the right side is invariant and contains the left side.
If the inclusion were strict, in logarithms a nonzero
stabilizer-fixed vector in the orthogonal difference would
restrict to the first $c$ rows with the same polynomial
$Q(Y_{\rm top},Y^\top Y)$. Membership in the fixed part there
would force membership upstairs. Finitely many $L$ suffice
in \eqref{eq:recognize} by finite dimension.

We use two elementary facts about cosets in any connected simply
connected nilpotent Lie group $G_0$. The coset space $G_0/D$
for a connected subgroup has polynomial coordinates and a
polynomial section in logarithms. Also, for connected subgroups
$D,E$, relative compactness of both $g_jD$ and $g_jE$ implies
relative compactness of $g_j(D\cap E)$. For the first fact,
any proper subalgebra misses a direction in the abelianization,
by the argument of Section~\ref{sec:equi}. Thus a proper $D$ lies
in a connected normal subgroup $M$ of codimension one. Write
$g=\exp(tX)m$ with $X$ mapping to one in the quotient and
$m\in M$, and iterate in $M/D$. For the second fact, write
$g_j=a_j d_j=b_j e_j$ with bounded $a_j,b_j$ and $d_j\in D$,
$e_j\in E$. Then $d_je_j^{-1}$ is bounded. Unless $E=G_0$ take
such an $M$ containing $E$. If $D$ lies in $M$ use induction in
$M$. Otherwise take $X$ in the Lie algebra of $D$. The first
coordinate of $d_j$ is bounded, so we can remove its bounded left
factor and use induction on $D\cap M,E$ in $M$. Intersections
are connected by exponentiation.

It follows that if $g_jD_b$ leaves every compact set, then so
does $(g_j\circ L)D_c$ in probability for uniform $L$. Indeed
restriction of the full polynomial group is onto, by extending
via $L^\top$. Boundedness of the cosets for the finitely many
tests in \eqref{eq:recognize} along any subsequence would give
boundedness modulo the corresponding preimages, hence modulo
their intersection. Thus the maximum of these test norms tends
to infinity. In polynomial coset coordinates the tested functions
of $L$ have bounded degree. Divide by their supremum on the frame
space and pass to a uniformly convergent subsequence. The limit
has maximum norm one and is nonzero almost everywhere by real
analyticity and connectedness if $b>c$. This proves the assertion
by the subsequence criterion. For $b=c$ use rotation invariance
of the subgroup and compactness of the rotation group.

\subsection{A compatible choice of representatives}

Enlarge each ordinary record on $b$ rows by recording the cosets of
$g_j(Y)=\exp(T_jY)$ for every finite list of its maps and every
such subgroup. Use the one-point compactification of each
noncompact coset space. Do this also for joint records.
These are still countably many compact data, before selection
of any groups, so Lemma~\ref{lem:mark} still applies.
For a fixed finite list there is a unique smallest subgroup
$D_b$ whose limiting coset is finite. Indeed a smallest dimension
exists since the full group qualifies, and the intersection
property shows that a minimizer is contained in every candidate.
Here and below finite means off the added point at infinity.

Forgetting coordinates maps this smallest subgroup onto the
smallest subgroup of the shorter list. The image has a finite
coset and the inverse image of the smaller minimum does too,
using surjectivity of the full coordinate projection. The limiting
cosets project accordingly. Under restriction to a uniform smaller
section the minimum for the restricted upper list is the same
family evaluated at the smaller dimension. For a finite coset
this follows for its image in the smaller quotient by continuity
of restriction and a polynomial section. For an infinite coset
use the preceding escape result. More precisely the probability
of hitting any prescribed compact set of the smaller quotient
tends uniformly to zero outside increasing compact sets of the
upper quotient, by contradiction with a sequence of violations.
Independence of the relative frame on each flag gives the
assertion in the weak limit by compact cutoffs. Taking all the
countable tests and using dimension independence of inclusions
proves the claim. This argument does not require surjectivity of
restriction on a constrained subgroup.

For each finite list choose a representative $e$ of its limiting
minimal coset. These choices can be made compatible, since the
groups map onto one another. They are measurable by the countable
minimum tests, polynomial sections and linear splittings in
logarithms. This is a valid choice in \eqref{eq:record}. Indeed
the tuple subgroup condition for the $H$ supplied by
Proposition~\ref{prop:descent} gives a finite coset, represented
there by the limiting left factor. Thus $D_b$ satisfies that
tuple condition, and changing the representative on the right
by a map satisfying it does not change the laws. The one-point
condition follows by taking scale zero. In particular $D_b$ is
valued in $K$. These inclusions continue to hold with the same
group data at any row dimension at least $m$.

\subsection{The action on a pair of fibres}

For an edge $e=ij$ write $T_{e,B}$ for the projection of
$H_B$ onto its two coordinates. At a finite level it is a
connected rational subgroup of $K_B^2$ containing the diagonal.
With $N_e=\{h:(1,h)\in T_{e,B}\}$ it is the set of pairs with
the same image in $K_B/N_e$, and $N_e$ is normal. These facts
follow by multiplying by diagonal elements. If $g$ belongs to
the minimal subgroup just constructed, then
\begin{equation}\label{eq:samecolumns}
 \copyeq{Y J_e=Y' J_e implies (g(Y),g(Y')) in T_(e,B)}{
       YJ_e=Y'J_e\quad\Longrightarrow\quad
                              (g(Y),g(Y'))\in T_{e,B}.}
\end{equation}
Indeed modulo $N_e$ its values are equal at $X+tVP_i,X+tVP_j$.
The directions $V(P_i-P_j)$ span precisely the matrices killing
$J_e$, since changes of individual column signs and rotations
show that frames linearly span the whole matrix space. Equality
on the corresponding lines gives the assertion.

Write $\sigma_{e,B}$ for the invariant probability on
$\bar T_{e,B}$. It is the law of two independent Haar points
conditional on a common quotient coordinate $c$. At a finite
level $c$ belongs to the quotient of $K_B/N_e$ by the image
of the lattice. Indeed any pair over $c$ can be represented
in $T_{e,B}$ by adjusting a lattice element, and
$\int\kappa_c\otimes\kappa_c\dd c$, using fibre probabilities
of $\bar K_B$, is invariant there. At infinite level use the
increasing factor of all finite common coordinates. For clarity,
if one record maps onto another both at $K$ and at $T_e$,
the common coordinate projects as well. The conditional
expectation of a pulled-back one-point test given the larger
common coordinate equals its conditional expectation given
the smaller one. Its projection onto the smaller factor is
the latter expectation, and the two squared norms agree by
integrating the test times its conjugate against the pair law.
This proves the assertion by martingale convergence, and also
gives fibrewise measure preservation, using countably many
continuous tests. The same applies after a fixed left translation
by a pair in $T_e$, which translates the common coordinate
by a measure-preserving map. All these statements are about
the compact quotient spaces, not a choice of lifts of their
random points.

On $\bar T_{e,B}$ form the kernel
\begin{equation}\label{eq:pairkernel}
 \copyeq{G_B^e(Y;u,v)=integral from 0 to 1 of R_B^e(Y,u,z) R_B^e(Y,v,z) dz}{
 G_B^e(Y;u,v)=\int_0^1 R_B^e(Y,u,z)R_B^e(Y,v,z)\dd z .}
\end{equation}
The same label law applies at $u,v$ because the ordinary edge
coordinates agree on the pair. Indeed they agree in the tuple
law. Taking the support and passing to the Lie algebra at the
identity shows equality of the corresponding group components
of $T_e$, by discreteness of the lattice and connectedness.
Here the original left factors for these coordinates can be
chosen to depend on $YJ_e$ alone, by the imposed restrictions.
Changing them by a tuple correction preserves the equality.

On a joint record put $s_D(y)=a_D(y)$ as in \eqref{eq:achange}
for each constituent $D$. In particular each $s_D$ belongs to
the corresponding minimal subgroup in the smaller row dimension,
by projection and restriction of the minimal cosets. Then
\begin{equation}\label{eq:kernelmatch}
 \copyeq{G_D^e(L_D y; s_D(y) pi_D u,s_D(y) pi_D v) is independent of D for the joint pair law}{
 G_D^e(L_Dy;s_D(y)\pi_Du,s_D(y)\pi_Dv)
                    \quad\text{is independent of }D}
\end{equation}
for almost all $y$ and almost all joint pairs $(u,v)$.
Indeed use the joint edge label at this common argument.
Its law projects correctly, and the flag equality at the end
of Section~\ref{sec:stars} applies at each point separately
by the Haar marginals. Take the product before integrating the
label. This also shows why comparing just the first moments
would not suffice.

For fixed $Y,c$ the operator with kernel \eqref{eq:pairkernel}
on $L^2(\kappa_c)$ is $AA^*$, where $A$ has kernel
$R_B^e(Y,u,z)$ on the product with the unit interval. Its
decreasing eigenvalues $\lambda_j(Y,c)$ are nonnegative,
counted with multiplicity and padded by zeros, and sum to at
most one. They are measurable by finite-partition approximations.
In \eqref{eq:kernelmatch} the fibrewise pullbacks are isometries
by the preceding conditional-expectation argument. Pullback of
the kernel in both slots only adds a zero operator on the
orthogonal complement, so the eigenvalue lists match. Thus for
$Y=vA_0$ distributed as in Section~\ref{sec:mflags}, averaging
also over the ordinary records, the value of
\[
             \E\int\sum_{j>M}\lambda_j(Y,c)\dd c
\]
is independent of the row dimension $b\ge m$: restrict to a
uniform $m$-section and use absolute continuity there. In particular
it tends to zero as $M$ increases. No uniformity over individual
fibres is asserted.

For any $h\in N_e$ the unitary translation on each fibre gives
\begin{equation}\label{eq:kerbound}
 \copyeq{norm(R(Y,h u,z)-R(Y,u,z))_2^2 <= 2 sqrt(M) norm(G(Y;u,h v)-G(Y;u,v))_2 + 4 integral sum_(j>M) lambda_j(Y,c) dc}{
 \begin{aligned}
 &\|R_B^e(Y,hu,z)-R_B^e(Y,u,z)\|_2^2\\
 &\quad\le 2\sqrt M\,\|G_B^e(Y;u,hv)-G_B^e(Y;u,v)\|_{L^2(\sigma_{e,B})}
          +4\int\sum_{j>M}\lambda_j(Y,c)\dd c .
 \end{aligned}}
\end{equation}
Indeed the left side is the fibre average of
$\sum_j\lambda_j\|(T_h-I)v_j\|^2$ for orthonormal eigenvectors
$v_j$. Bound each norm by two once and apply Cauchy--Schwarz
to the first $M$ terms, then use the same bound twice in the
tail. This estimate avoids evaluating a kernel on a null
diagonal.

\subsection{A single correction for all pairs}

Use the type selection of Sections~\ref{sec:flags}
and~\ref{sec:detect} for the ordinary function $F_B$ and also
for each $G_B^e$ under the action of $T_{e,B}$. By
\eqref{eq:kernelmatch}, the pair version of \eqref{eq:onto}
and the isometric pullbacks, the arguments for matching and
quotients apply to each list separately. Here and below tag the
types by their list. If there are $q$ edges, apply \eqref{eq:loss}
in each of the $q+1$ lists with allowance $\eps_l/(q+1)$,
using a common sufficiently small threshold and a common
sufficiently large reference dimension. Add the discarded squared
norms, without dividing by $q+1$. Their sum has expectation at
most $\eps_l$. Thus the same outer selection bounds the sum,
and in particular each individual loss, by $2^{-l}$. The selected
lists on a fixed flag are finite, even though the full type spaces
need not be. For a finite selection
$S$ of types let $\ell_0$ and $\ell_e$ denote the corresponding
group quotients, allowing trivial quotients. Put
$Y'_e=YJ_eJ_e^\top+Z(I-J_eJ_e^\top)$ and associate to a minimal
group element $g$ the map in $2p$ columns
\begin{equation}\label{eq:jmap}
 \copyeq{J_S(g)(Y,Z)=(ell_0(g(Y)), (ell_e(g(Y),g(Y'_e)))_e)}{
 \mathcal J_S(g)(Y,Z)=
  \left(\ell_0(g(Y)),\big(\ell_e(g(Y),g(Y'_e))\big)_e\right) .}
\end{equation}
This is a homomorphism by \eqref{eq:samecolumns}. Take its image
as the allowed group of polynomial corrections. The image does
not depend on which finite level carrying the types we use,
by surjectivity. For matched types on a flag the images coincide:
they are the images of the joint minimum under the same map,
since the matched quotients agree on the entire joint groups.
Equality at the given row dimension gives equality for every
row dimension in the stable range. All group data at the
reference sections are still from countable lists.

With \eqref{eq:jmap} applied to $s_B,s_C$ in the common
coordinates, the change of variables is
$\mathcal J_S(s_B)\mathcal J_S(s_C)^{-1}$. Equation~\eqref{eq:flag}
follows by cancellation on a triple record as before.
This is an identity on two arguments because the matched
quotient maps agree on the groups. We have not inferred a
two-point identity by extending an almost everywhere
one-point equality. The logarithms of elements in the image
have degree at most $s-1$ by linear projection. The fixed-part
property proved above survives the central induction and
forgetting types, and projections to fewer types are onto.

Apply the construction of Section~\ref{sec:mflags}, selecting
types using positions $vA$ with $p$ columns and comparing
coefficients using $2p$ columns. More explicitly, in
\eqref{eq:spaces} use a uniform $m$-frame $U$ in the outer
$N$-plane, and for the two samples share $Uv_*$ with $v_*$
a uniform $2p$-frame in $m$ rows. The common space $C_l$ is
$A_l\oplus\operatorname{im}(Uv_*)$. The two identities following
\eqref{eq:two} in the matrix argument now use pairs of inputs
$(Y,Z)$, sharing the columns of both at the comparison
step. The restriction to $A_l$ used to select the types
is unchanged. On this flag the same laws bound the two
differences of polynomial coefficients as in the proof of
Lemma~\ref{lem:mark}. The bounded lifts between selected levels
are those of Section~\ref{sec:mlin} in width $2p$.

Consequently we obtain a correction in the selected image
on $N$ rows. Lift it first at a finite level, then successively
to the whole minimal group by linear splittings in logarithms.
No coefficient bound is needed for these last lifts. The
resulting $g_N:\mathcal M_N\to K_B$ satisfies
\begin{equation}\label{eq:exactlift}
 \copyeq{(g_N(X+t V P_i))_i in H_B for every X,t,V}{
       (g_N(X+tVP_i))_i\in H_B
                           \qquad\text{for every }X,t,V .}
\end{equation}
If $b_{BM_l,S_l}$ is the simultaneous change of coordinates above,
then for each fixed $l$ the logarithmic coefficients in $(y,z)$ of
\begin{equation}\label{eq:jointres}
 \copyeq{r_l(y,z)=b_(B M_l,S_l)(U y,U z)^(-1) J_(S_l)(g_N)(U y,U z)}{
 r_l(y,z)=b_{BM_l,S_l}(Uy,Uz)^{-1}
                              \mathcal J_{S_l}(g_N)(Uy,Uz)}
\end{equation}
are tight by \eqref{eq:resid}. In this formula the change of
coordinates is restricted along the embedding of the $m$-section
into $M_l$ as in Section~\ref{sec:mflags}.

\subsection{Increments with the common columns fixed}

At $Y=vA$ use the same $A$ as in \eqref{eq:matrixlatitude} and
a uniform $p$-frame $v$. For an edge $e$, keep $v$ fixed on
$\operatorname{im}(AJ_e)$ and couple its complementary frame
to a second one at a specified overlap $D$. This yields a
uniform pair $v,w$ subject to those conditions, with
$y=vA$, $y'=wA$ satisfying $yJ_e=y'J_e$. Use $m$ rows and
then embed both points by the common $U$ of \eqref{eq:jointres}.
The individual positions in $M_l$ have absolutely continuous
marginals after averaging the internal frame and $A$.

For a section $B$ let $d_B(Y,Y';g_1,g_2)$ denote the integral
of $|R_B^e(Y,g_1u,z)-R_B^e(Y',g_2u,z)|^2$ over Haar $u$ and
uniform $z$. In the joint record of $B,M_l$ on $M_l$ lift
\[
  \big(s_B(y)^{-1}g_N(Uy),\,s_B(y')^{-1}g_N(Uy')\big)
\]
to a pair $(b_1,b_2)$ of the joint $T_e$, using
\eqref{eq:samecolumns} and surjectivity. Here and below $y,y'$
are identified with their images on $M_l$ when required.
Put $h_1=s_{M_l}(y)\pi_{M_l}b_1$ and
$h_2=s_{M_l}(y')\pi_{M_l}b_2$. Then
\begin{equation}\label{eq:movededge}
 \copyeq{d_B(Uy,Uy';g_N(Uy),g_N(Uy'))=d_(M_l)(y,y';h_1,h_2), ell_e(h_1,h_2)=r_(l,e)(y,y')}{
 \begin{aligned}
 d_B(Uy,Uy';g_N(Uy),g_N(Uy'))&=d_{M_l}(y,y';h_1,h_2),\\
             \ell_e(h_1,h_2)&=r_{l,e}(y,y').
 \end{aligned}}
\end{equation}
For the first equality apply the flag identity of
Section~\ref{sec:stars} at the two positions to $b_1u,b_2u$
in the joint record. These points separately have Haar law.
The label kernel is the same at both, since their shared columns
and ordinary edge coordinates agree. Integrating a common
joint label therefore gives the same squared difference in both
records. The identity holds for all the needed translations:
at each good position the conditional equality holds in
$L^2$ and can be translated with the label sampled from its
translated kernel. The second equality uses the definition of
the simultaneous change. For $y,y$ use $(b_1,b_1)$. Hence
$h=h_2h_1^{-1}\in N_e$ on $M_l$ and
\[
             \ell_e(1,h)=r_{l,e}(y,y')r_{l,e}(y,y)^{-1}.
\]
Cancellation on this side avoids conjugating a small difference
by an uncontrolled element.

Change the Haar variable to $h_1u$ in \eqref{eq:movededge}.
By the squared triangle inequality the two terms in
the difference become the values at $(y,u)$ and $(y',hu)$,
with the same $z$. Insert the intermediate value at $(y,hu)$.
By invariance of Haar measure the result is at most twice
$d_{M_l}(y,y';1,1)$ plus twice the right side of
\eqref{eq:kerbound} on $M_l$ at $y$. Here are details of the
selection of the outer records for these estimates.
\begin{enumerate}
\item For each $j$ choose $M(j)$ so the expected integrated
spectral tail on $B$ at $UvA$ is less than $2^{-j}$ times a
prescribed summable failure allowance. Markov's inequality
then allows the averaged tail to be at most $2^{-j}$.
It transfers with the same bound to $M_l$ at the corresponding
positions by \eqref{eq:kernelmatch}. Split the failure allowances
also over the finitely many edges, within the positive slack
of the selection in Section~\ref{sec:mark}.
\item The squared norm of the unselected part of $G_{M_l}^e$
averaged over the inner sampling is at most $2^{-l}$. Indeed,
\eqref{eq:kernelmatch} identifies it with the discarded squared
norm on $B$ at $UvA$. With the outer data fixed, $U$ still has
uniform marginal in the retained branch law, and the internal
$v,A$ are independent of that law. Thus $Uv$ is uniform in $Y$,
exactly the sampling in the preceding sum of losses. A difference
of two translates costs at most twice the discarded norm. After
Cauchy--Schwarz in the sampling and the factor $4\sqrt{M(j)}$
from \eqref{eq:kerbound} and the squared triangle inequality, the
contribution is at most $8\sqrt{M(j)}\,2^{-l/2}$.
\item For fixed $l$ the small section and its internal frame
have a fixed law before the outer choice. The first difference
$d_{M_l}(y,y';1,1)$ tends to zero in mean as $D\to I$,
by approximation of the frame function in $L^2$ by continuous
functions with the same auxiliary parameters. For the selected
part of the kernel use strong continuity of translation on this
single vector. On any fixed coefficient ball in
\eqref{eq:jointres}, the displayed relative translation tends
uniformly to the identity as $D\to I$, since
$\|v-w\|^2\le2\|I-D\|$. As in \eqref{eq:modulus}, integrate
before taking the supremum over nearby overlaps for the first
difference. Continuous approximation is uniform in that
supremum by the common marginals. For the second difference
one may take the supremum over the compact ball of polynomial
coefficients. Bound it by four times the squared norm of the
selected part. These moduli can therefore be included in the
countably many conditions for the outer choice, with summable
failure allowances for each fixed level, integer coefficient
bound and accuracy. For this modulus one can carry the finite
list chosen on $A_1,\ldots,A_l$ directly to $M_l$. Its law,
including the relative frames, is fixed before the outer
selection. The matching through $B$ gives the same list by
\eqref{eq:flag}.
\end{enumerate}

Define
\[
 \begin{aligned}
  F_{i,N}(A,V,u,\xi_{\partial i})
               &=D_{i,B}(VA,g_N(VA)u,\xi_{\partial i}),\\
  a_N(A,V,u)&=F_B(VA,g_N(VA)u),\\
  R_{e,N}(A,V,u,z)&=R_B^e(VA,g_N(VA)u,z).
 \end{aligned}
\]
For the ordinary mean the argument giving \eqref{eq:mtight}
is unchanged. For $R_{e,N}$ it gives the same conclusion for
increments on the complementary frames with $\operatorname{im}(AJ_e)$
fixed, averaged over $A,u,z$ and the common frame. Indeed first
choose $j$, then $l$ for the unselected error at $M(j)$, next
a coefficient ball by tightness at that $l$, and finally take
$D$ close to $I$. The exceptional probability for the coefficient
ball costs at most that probability in the original bounded
difference.

Impose the Lebesgue-point condition for all the $D_{i,B}$ in
the outer selection, using the absolute continuity of each
position. By \eqref{eq:exactlift} and
Proposition~\ref{prop:starzero}, with $W$ uniform,
\begin{equation}\label{eq:edgezero}
 \copyeq{E_(A,V,u) a_N >= delta/2, E_(A,W,u,xi) product_i F_(i,N)(A,W Q_i(A),u,xi_(incident to i)) = 0}{
 \E_{A,V,u}a_N\ge\delta/2,\qquad
 \E_{A,W,u,\xi}\prod_i F_{i,N}(A,WQ_i(A),u,\xi_{\partial i})=0 .}
\end{equation}
Only the ordinary mean and one-edge marginals have been
controlled in direction. The full functions $F_{i,N}$ may have
arbitrarily high degrees.

\section{The probability problem on frames}\label{sec:weights}

We first extract the geometric data from \eqref{eq:edgezero}. Use
the following observation with several fixed frame widths $p$.
Denote orthogonal projection on the frame polynomials of degree
at most $l$ by $\Pi_{\le l}$.

\begin{lemma}\label{lem:framecompact}
For a sequence $a_N$ of 1-bounded functions on $\St(N,p)$,
vanishing of the mean-square increments as in \eqref{eq:mtight}
is equivalent to
\begin{equation}\label{eq:frtail}
 \copyeq{lim_(l to infinity) limsup_N norm((I-Pi_(<=l)) a_N)_2 = 0}{
   \lim_{l\to\infty}\limsup_N\|(\Id-\Pi_{\le l})a_N\|_2=0.}
\end{equation}
Both implications hold also after averaging squared norms over
additional parameters independent of the frame. With any fixed
number of factors, products $W\mapsto\prod_i a_N(WQ_{i,N})$
on a frame space of larger fixed width satisfy \eqref{eq:frtail}
whenever $a_N$ does, for arbitrary fixed isometries $Q_{i,N}$
into that width.
\end{lemma}

\begin{proof}
Average the increments over an overlap density supported close
to $I$, using \eqref{eq:mtight}. The corresponding averaging
operator and its adjoint preserve the polynomial spaces by
Lemma~\ref{lem:projection} and its proof. On their orthogonal
complements the norm is at most $1/2$ for a sufficiently large
cutoff and then all sufficiently large $N$, by \eqref{eq:mixhigh}.
The averaged squared increment therefore dominates the squared
tail.

Conversely, for any fixed width $b$, degree $l$, and polynomial
$P$ on $\St(N,p)$ of degree at most $l$, the map
\[
         R\longmapsto P(WR),\quad R\in\St(b,p)
\]
has Lipschitz constant at most $C_{l,b,p}\|P\|_2$ as a map to
$L^2(\dd W)$, for uniform $W\in\St(N,b)$. Indeed expand in a
fixed basis of restricted polynomials in $R$. Each coefficient
is a linear combination of finitely many evaluations with
$L^2(\dd W)$ norm $\|P\|_2$. Apply this with $b=2p$ to
\eqref{eq:framepair}, and bound both tail errors by their
one-point norms. The estimates hold after averaging and also
bound the average of the supremum over nearby overlaps when the
norm is taken before the supremum. For a product use telescoping,
since the overlap $D$ of two larger frames induces overlap
$Q_{i,N}^\top DQ_{i,N}$ at the $i$-th factor. Apply the first
implication to the product.
\end{proof}

\subsection{The remaining probability statement}

Use Lemma~\ref{lem:framecompact} also on the complements of the
fixed shared columns, in orthonormal coordinates on the
complement chosen measurably. Thus the polynomial tails of
$a_N$ and all the conditional polynomial tails of the $R_{e,N}$
are small in the mean, including the parameters $A,u$.
As in \eqref{eq:sequence}, choose $A_N,u_N$ so that the product
in \eqref{eq:edgezero} is zero conditionally, the mean is at
least $\delta/4$, and all these tail conditions hold. Indeed,
for each $j$ choose a cutoff and a starting dimension with
expected sum of squared tails below $\delta\,2^{-2j-5}$.
Require the sum to be at most $2^{-j}$ for each already
applicable cutoff. The excluded probability is less than
$\delta/8$, whereas mean at least $\delta/4$ occurs with
probability at least $\delta/4$.

Suppress these parameters and let $b=d+p$ and $Q_{i,N}=Q_i(A_N)$.
For convenience denote by $J_{e,N}$ an orthonormal basis of
$\operatorname{im}(A_NJ_e)$, and put
$S_{e,N}=Q_{i,N}J_{e,N}=Q_{j,N}J_{e,N}$. Pass to a subsequence
so the parameters, frames and orthonormal completions converge.
For $e=ij$ write $D_{ie,N}=Q_{i,N}J_{e,N}^\perp$, using the
same complement at both ends. There is a $\rho<1$ such that
\begin{equation}\label{eq:trbounds}
 \copyeq{norm(D_(ie,N)^T D_(je,N)) <= rho < 1 and norm(S_(e,N)^T S_(f,N)) <= rho for distinct edges}{
 \|D_{ie,N}^\top D_{je,N}\|\le\rho,\qquad
             \|S_{e,N}^\top S_{f,N}\|\le\rho\quad(e\ne f).}
\end{equation}
Indeed $Q_{i,N}x=Q_{j,N}y$ forces $x=y$ by the invertible
lower block in \eqref{eq:matrixlatitude}, and then this vector
lies in $\operatorname{im}(A_NJ_e)$. This is still true at
the limit. Intersection between distinct shared images would
give a triangle. No direct sum assumption on three or more
such images is justified.

Write $Y_i=WQ_{i,N}$ for $W$ uniform in $\St(N,b)$ and
$U_e=WS_{e,N}$. The independent edge variables $z_e$ below
are uniform in $[0,1]$ and independent of $W$.
We give the required positivity statement separately. Its
assumptions concern marginal functions only.

\begin{proposition}\label{prop:forestprob}
Assume the frame geometry just specified, with a common right
inverse of the limiting transposes. Suppose the graph is a
forest, $0\le F_{i,N}(Y,z_{\partial i})\le1$ and
\begin{enumerate}
\item the mean in the edge variables is the same function
$a_N(Y)$ in every role, with $\liminf_N\E a_N>0$ and
\eqref{eq:frtail};
\item for $e=ij$ the means leaving just $z_e$ unintegrated are
the same function $R_{e,N}(Y,z_e)$ at $i,j$. They satisfy
\eqref{eq:frtail} on the complementary frame given $YJ_{e,N}$
and $z_e$, in mean square averaged over those parameters.
\end{enumerate}
Then
\begin{equation}\label{eq:forestprob}
 \copyeq{liminf_N E_(W,z) product_i F_(i,N)(W Q_(i,N),z_(incident to i)) > 0}{
       \liminf_N\E_{W,z}\prod_i F_{i,N}(Y_i,z_{\partial i})>0 .}
\end{equation}
\end{proposition}

We prove the proposition in the next sections. There are two
distinct uses of conditional information. First, after revealing
a shared frame, low-degree components of the two remaining frames
are compared over the low-degree information of the whole
rotation. Second, an arbitrary label can encode parts of a frame
at unbounded degree. We bound the effect of removing this extra
dependence by a reverse inequality.

\section{Low degrees with a parameter}\label{sec:low}
Assume for contradiction that the expectation in
\eqref{eq:forestprob} tends to zero on a subsequence. We work
along a free ultrafilter on it. The following conventions make
precise which information can be kept in a conditional average.

\subsection{The limiting probability space}
For variables $X=X_N$ write $[X]$ for the completed field of
events generated by sequences of events in $X_N$. In particular
$[X,Z]$ allows arbitrary joint tests at each $N$, whereas
$[X]\vee[Z]$ allows approximation by finite sums of separated
tests. We do not identify these two fields.

Here and below one may take the ultraproduct of the underlying
sample sets. An internal event given by events $A_N$ has measure
$\lim_{\cU}\PP_N(A_N)$. This defines a premeasure on the internal
algebra: decreasing nonempty internal events have nonempty
intersection by choosing a point in the first $j$ representatives
simultaneously, for the largest possible $j\le N$, on the sets of
indices where this is possible. Extend and complete the measure.
Limits of uniformly bounded functions have integrals and $L^2$
norms given by ultralimits, by uniform simple approximation.
Conversely every bounded variable in $[X]$ has such representatives
in $X_N$ with the same bound. Indeed internal simple functions
are dense in $L^2$, and a sequence of bounded approximations
with successive errors $<2^{-j}$ can be diagonalized by imposing
the first $j$ inequalities, with doubled errors, at the indices
used. For unbounded variables we use truncation with uniformly
integrable squared norms. For example conditional expectation
onto $[X]$ is represented by finite-stage conditioning on $X_N$:
test against internal indicators. The same convention applies
after adjoining independent variables. All assertions about
conditional independence below are integral identities. They
do not require conditional distributions on a nonseparable space.

\subsection{Polynomial approximation}
For a uniform fixed-width frame $X$, let $\cL(X)$ be the field
generated by sequences of polynomials of bounded degree and
bounded $L^2$ norm. Use $\cL(X\mid S)$ if coefficients may depend
on an outer parameter $S$ and the bounds hold in the conditional
law of $X$; include $[S]$. A frame may be uniform in a complement
specified by $S$, in which case take orthonormal coordinates in
that complement. Use the same conventions for a standard Gaussian
array. The choice of coordinates in a given fibre does not affect
these definitions.

We record four facts.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Frame polynomials of fixed degree and width have
$\|P\|_4\le C\|P\|_2$ uniformly in dimension, also for Hilbert
space values. In width one split into even and odd parts and
homogenize each using the squared radius. Apply the Gaussian
fourth moment estimate of Section~\ref{sec:gaussian} and
independence of direction and radius, using
$\E r^{4j}\ge(\E r^{2j})^2$. For the induction average $P^2$
over the last column, obtaining a polynomial $T$ of at most
twice the degree in the other columns. Indeed all pairs in
the sphere moment formula use the projection onto their
orthogonal complement. Thus $\E P^4\le C\E T^2$ and
$\|T\|_2\le C'\|T\|_1$ by interpolation from the induction
hypothesis. Sum over pairs of coordinates by Cauchy--Schwarz
for the vector assertion. Iteration gives all fixed moment
bounds.

\item For bounded variables, membership in these fields is
equivalent to vanishing $L^2$ tails as in \eqref{eq:frtail} with
the inner limit taken along $\cU$, using conditional projections
and averaging their squared errors in the relative case.
Indeed, the closed span of the polynomial sequences is closed
under bounded Lipschitz functions of finitely many generators.
For frames apply the increment proof of
Lemma~\ref{lem:framecompact}, using the polynomial Lipschitz
bound before composition. For Gaussians use the pair
$G,tG+\sqrt{1-t^2}G'$ with $G'$ independent, $0<t<1$.
The squared increment has multiplier $2(1-t^j)$ on degree $j$,
so continuity at one is equivalent to small tails. Bounded
Lipschitz tests are dense for every finite joint law. Conversely,
the projections of a bounded variable have bounded conditional
$L^2$ norms, and their limits are measurable in the indicated
field. Conditional cutoffs in the parameter allow polynomial
sequences with uniformly integrable squared norms.

\item Lifting a bounded low-degree-limit function by
$X=\operatorname{pol}G$ puts it in the Gaussian field. Indeed
the polar factors of the preceding Gaussian pair have overlap
tending to $tI$. Apply the frame increment estimate, then let
$t\uparrow1$. More generally two jointly left invariant frames
whose difference tends to zero in probability give the same
value in the limit for such a function. These statements hold
conditionally with averaged errors, by the uniform polynomial
estimate in Lemma~\ref{lem:framecompact}. In the other direction
conditioning a Gaussian polynomial on its frame gives a
polynomial of no greater degree. Similarly, conditioning a frame
polynomial on any fixed subframe gives a polynomial of no greater
degree by the moment calculation in \textup{(a)}. Thus for a
subframe $Y=WQ$ and any bounded $f\in[Y]$,
\begin{equation}\label{eq:lowproj}
 \copyeq{E(f | L(W)) = E(f | L(Y)), Y=WQ}{
       \E(f\mid\cL(W))=\E(f\mid\cL(Y)).}
\end{equation}
If $U$ is a subframe of $Y$, the same identity holds on adjoining
$[U]$ to both fields: test first with a polynomial times a
bounded $U$-function.

\item For a pair of frames with overlap $C_N$ of norm at most
$\rho<1$, if $f_N$ is orthogonal to degrees $\le l$ then
\begin{equation}\label{eq:strictmix}
 \copyeq{abs(E inner(f_N(X),g_N(Y))) <= (rho^(l+1)+o(1)) norm(f_N)_2 norm(g_N)_2}{
 |\E\langle f_N(X),g_N(Y)\rangle|
 \le(\rho^{l+1}+o(1))\|f_N\|_2\|g_N\|_2 .}
\end{equation}
In fact the overlap comparison of Section~\ref{sec:joining}
is uniform on the $L^2$ unit balls. On conditioning on the
other columns the multiplier difference is multiplied by the
two conditional norms, whose product integrates to at most
one. Compactness gives uniformity on the smaller ball of
overlaps. The Hermite estimate in Lemma~\ref{lem:mixture}
now applies directly, also for unequal widths by padding the
cross covariance by zeros. Sum scalar estimates for Hilbert
space values.
\end{enumerate}

In particular $\cL(W)\subset\cL(V\mid U)$ for $W=(U,V)$.
This follows by restriction of polynomials, truncating their
conditional norms using \textup{(a)}. We will need more than this
inclusion: we have to compare the information in the two fields
over an entire shared subframe.

\subsection{Conditional Gaussian coordinates}\label{sec:conditionalwick}

Let $G$ be a standard Gaussian vector on a Euclidean space
$H_N$, independent of $S$. We give the relative version of the
tensor argument of Section~\ref{sec:gaussian}, including the
projection needed in two different applications. For $j\ge1$
complete the space of sequences $a_N(S)\in\operatorname{Sym}^j H_N$
of uniformly bounded norm for the seminorm
$(\lim_{\cU}\E\|a_N(S)\|^2)^{1/2}$, identifying elements at zero
distance. The pointwise inner products give conditional inner
products $(a,b)_S$ in $L^1([S])$. Bounded $[S]$-functions act by
multiplication. A tensor with conditional norm at most $M$ has
representatives of pointwise norm at most $M$: project approximants
onto this ball, then diagonalize. Conditional truncation converges
in mean square. We use analogous spaces without symmetry when
the indices come in several groups.

Consider the following closed subspaces $\mathcal M_j$. Take the
closed span of the specified generators multiplied by arbitrary
bounded $[S]$-functions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $S=(U,z)$ with $z$ independent of $U$. Use all uniformly
bounded tensors depending on $U$ alone.
\item $S=U$ is a uniform frame of fixed width. Use tensor-valued
polynomials in $U$ of bounded degree and bounded $L^2$ norm.
\end{enumerate}
The second definition is legitimate by (a) above. Both systems
are preserved by deterministic contractions on single legs
of norm at most one, permutations and symmetrization. Tensor
products of conditionally bounded members are in the corresponding
space. For this last fact approximate one factor at a time,
truncating the pointwise norm of a finite sum by an $[S]$-scalar.
All the orthogonal projections onto these subspaces and onto
closed spans stable under the multipliers commute with the
multipliers. In particular they contract the conditional norm.

We need the following stronger closure property. Regard a
member $T$ as a matrix across any split of the legs. Then
\begin{equation}\label{eq:leg}
 \copyeq{T in M_j and norm(v(S))<=1 imply T(S)v(S) in M_r on the remaining r legs}{
       T\in\mathcal M_j,\quad\|v(S)\|\le1
                 \quad\Longrightarrow\quad Tv\in\mathcal M_r}
\end{equation}
on the $r$ remaining legs, with \emph{no} restriction on the
dependence of $v$ on $S$. For a generator, write
$Tv=\E_\xi(T\xi)\langle\xi,v\rangle$ with a fresh standard
Gaussian $\xi$. Truncate the scalar at height $M$. The $L^2$
error is at most $o_M(1)\|T\|_{L^2(\mathrm{HS})}$ by
Cauchy--Schwarz. With $m$ samples the additional expected squared
error is at most $M^2\|T\|_{L^2(\mathrm{HS})}^2/m$. For fixed
$M,m$ choose deterministic samples at each dimension achieving
twice the root mean square error or less, with all the
$\|T\xi_i\|_{L^2}$ bounded in dimension. This is possible by
Markov's inequality, since $\E_\xi\|T\xi\|_{L^2}^2=\E\|T\|_{\rm HS}^2$.
In case (i) impose also bounded fourth moments, available
in expectation from the uniform bound on the generator.
Truncate $T\xi_i$ as a function of $U$ alone in that case.
In case (ii) the sampled vectors are already polynomials of
bounded degree. First increase $m$, then $M$. Pass to closures
by the Hilbert--Schmidt bound, proving \eqref{eq:leg}.

As before call a tensor primitive if it is orthogonal to all
symmetrized products of two conditionally bounded tensors of
smaller positive degrees. For a conditionally bounded tensor
this means that every nontrivial flattening has operator norm
tending to zero in probability along $\cU$. Test against
measurable top singular vectors, chosen by projecting the first
available coordinate vector onto a top eigenspace. Symmetry
puts these vectors in the respective symmetric powers. Moreover
a member of $\mathcal M_j$ which is primitive relative to the
smaller $\mathcal M$ spaces is primitive in the full space.
Indeed on $\{\sigma\ge\epsilon\}$ for a top singular value
$\sigma$, the two singular vectors restricted to this event are
of the form $Tv/\sigma,T^*u/\sigma$ there. Both belong to the
smaller spaces by \eqref{eq:leg}. Testing against their product
forces this event to have limiting measure zero. Conditional
truncation treats unbounded tensors.

It follows by induction that $\mathcal M_j$ is spanned densely
by symmetrized products of its primitive tensors of degrees
summing to $j$, allowing also a single tensor. For the full
space add the orthogonal complement of the common primitives
inside the primitive space in each degree. Call these additional
tensors residual. The induction follows by orthogonal decomposition
against products at each step, first fixing one bounded factor
while approximating the other. All orthogonalities are conditional
on $[S]$ by stability under multipliers.

Use $I_j(a)(G)/\sqrt{j!}$ for the normalized Gaussian integral.
Conditionally on $[S]$ the integrals of bounded primitive tensors
are jointly Gaussian with covariance $(a,b)_S$ in equal degrees
and zero otherwise. For a finite list, the contraction argument
of \eqref{eq:wick} applies after multiplication by any bounded
$[S]$ test. Each partial contraction tends to zero in $L^1$ by
the operator norm criterion and bounded conditional norms.
Conditional moments of all rational linear combinations thus
agree with the Gaussian moments, which determine their laws.
Symmetrized products give Wick products with the conditional
covariances, by the same contraction estimate. Consequently
$\cL(G\mid S)$ is generated by $[S]$ and the primitive variables.
The field $\cC$ of common primitives together with $[S]$ has
$L^2$ space the orthogonal sum of $L^2([S])$ and the normalized
integrals of the spaces $\mathcal M_j$. This follows in both
directions from the product description, using polynomial
density for a finite Gaussian vector conditionally on $[S]$.
Equivalently one can use exponentials of finite linear combinations,
approximated by their Taylor polynomials on sets of bounded
conditional variance.

Suppose two inputs are obtained by column isometries from one
standard Gaussian array, with cross covariance of norm at most
$\rho<1$. These maps and their adjoints preserve the two systems
and primitivity, since they act on every leg by contractions.
In (i) they may depend on $U$. Thus the variables residual in
either input are independent, given $[S]$, of the common field
of the \emph{whole} array. The cross covariance of residual linear
combinations is bounded by $\rho$ times their conditional standard
deviations: use the tensor-power bound $\rho^j$ in degree $j$ and
Cauchy--Schwarz over the degrees. The two residual families
need not be independent of each other.

Set $\gamma=1-\rho$. If $f,g$ are bounded nonnegative variables
in the respective low-degree fields, then
\begin{equation}\label{eq:condrev}
 \copyeq{E(fg | C) >= E(f^gamma | C)^(1/gamma) E(g^gamma | C)^(1/gamma), gamma=1-rho}{
 \E(fg\mid\cC)\ge
     \E(f^\gamma\mid\cC)^{1/\gamma}
     \E(g^\gamma\mid\cC)^{1/\gamma}.}
\end{equation}
Indeed on any finite collection, discard null directions and
standardize the residual marginal covariances. The joint
covariance dominates $\gamma I$. Apply the Gaussian inequality
of Chen, Dafnis and Paouris \cite[Theorem 1(ii)]{CDP}, or the
semigroup calculation in Section~\ref{sec:joining}, conditionally
on the common variables. This argument can be made first for
simple common coefficients times continuous tests of finitely
many residual variables, then by bounded approximation. Each
individual function requires only countably many such coordinates.

\section{Comparing two ends of an edge}\label{sec:twoends}

\subsection{An unrestricted label}
Given $U$, let $X,Y$ be a uniformly rotated pair of frames in a
common complement with overlap $C_N$, $\|C_N\|\le\rho<1$.
The widths are fixed and the dimension of the complement tends
to infinity. Let $z$ be independent of $(U,X,Y)$. Put
\[
 \mathcal X=[U,X],\quad\mathcal Y=[U,Y],\quad
 \mathcal J=[U,X,Y],\quad\mathcal S=[U,z],\quad
 \mathcal T=\mathcal J\vee\mathcal S .
\]

\begin{lemma}\label{lem:label}
For arbitrary bounded nonnegative $f\in[U,X,z]$, $g\in[U,Y,z]$
and $0<a,b\le1$ with $(1-a)(1-b)\ge\rho^2$,
\begin{equation}\label{eq:labelrev}
 \copyeq{E(fg | T) >= E(f^a | T)^(1/a) E(g^b | T)^(1/b), (1-a)(1-b) >= rho^2}{
 \E(fg\mid\mathcal T)\ge
 \E(f^a\mid\mathcal T)^{1/a}\E(g^b\mid\mathcal T)^{1/b}.}
\end{equation}
For $1\le a,b<\infty$ with $(a-1)(b-1)\ge\rho^2$ the inequality
is reversed.
\end{lemma}

\begin{proof}
For $f$ alone, projection onto $\mathcal T$ equals projection
onto $\mathcal X\vee\mathcal S$. Test against
$d(U,X,Y)c(U,z)$ and condition $d$ on $U,X$ at each finite
stage. This identity holds also for the Gaussian inputs below.

\emph{Gaussian comparison.}
First use $X=D_1$ and
$Y=D_1 C_N+D_2(I-C_N^\top C_N)^{1/2}$, where $D=(D_1,D_2)$
is a standard Gaussian array independent of $U,z$. In particular
$\mathcal J=[U,D]$. Put
\[
 \mathcal B_X=\mathcal X\vee\cL(X\mid U,z),\qquad
 f_1=\E(f\mid\mathcal B_X),
\]
and define $\mathcal B_Y,g_1$ similarly. We claim
\begin{equation}\label{eq:dropz}
 \copyeq{E(fg | T)=E(f_1 g_1 | T)}{
        \E(fg\mid\mathcal T)=\E(f_1g_1\mid\mathcal T).}
\end{equation}
In fact let $h=f-f_1$, take bounded representatives, and use an
independent copy $z'$ of $z$. For each $l$,
\[
 \lim_{\cU}\E_{U,z,z'}\big\|
   \Pi_{\le l}^X(h(U,X,z)h(U,X,z'))\big\|_2^2=0
\]
where projection and norm concern the Gaussian input $X$ only.
Otherwise choose one value $z'_N$ at each finite stage retaining
at least half the mean. The function at this value is an
$\mathcal X$ test, and the projected product is a test in
$\cL(X\mid U,z)$ with bounded conditional norm. Testing $h$
against their product contradicts orthogonality, by the
projection identity. Now for any bounded $v\in[U,Y,z]$ expand
$\|\E(hv\mid\mathcal J)\|_2^2$ using $z,z'$. Low degrees give
zero by the preceding limit. The remaining term is bounded by
$O_{h,v}(\rho^{l+1})$ by the Hermite correlation bound. Let
$l\to\infty$. Taking $v=c(U,z)g$ and testing against any $d$
as above replaces $f$ by $f_1$. Repeat for $g$ to obtain
\eqref{eq:dropz}.

Apply case (i) of Section~\ref{sec:conditionalwick} with
$S=(U,z)$. Thus $f_1$ is generated by
$\mathcal X\vee\mathcal S$ and the residual primitive variables
of $X$, and similarly for $g_1$. The joint Gaussian law of
finitely many such residual variables given $\mathcal S$ is
unchanged on conditioning on $\mathcal T$. To prove this stronger
assertion test a joint moment against $d(U,D)c(U,z)$.
The product in the moment has bounded degree in $D$. Replace
$d$ by its Gaussian projection through this degree. Its kernels
depend on $U$ alone and have bounded conditional norm. Residual
primitive tensors in either input, embedded in the joint array,
are orthogonal conditionally on $\mathcal S$ to all such kernels
of matching degree. Indeed their projections to the common
space are common primitives by the decomposition of that space
into primitives and products, and the adjoint column maps
preserve the spaces.

A Wick pairing in which the legs of a residual block go to
different blocks vanishes by primitivity. If all its legs go to
a test kernel, write that kernel across this split as $A(U)$.
For a residual block $R(U,z)$ of bounded conditional norm we have
\[
                  \lim_{\cU}\E\|A(U)R(U,z)\|^2=0.
\]
There are $O(\epsilon^{-2})$ singular values above $\epsilon$,
and their right singular vectors depend on $U$ alone. Use
conditional orthogonality for these, then let $\epsilon$ tend
to zero for the rest. This leaves only complete pairs of residual
blocks and the constant test coefficient. The conditional
Gaussian assertion follows by moment determinacy. This step
allows arbitrary joint tests of the two inputs.

Normalize each marginal covariance on its support. The
off-diagonal block has norm at most $\rho$, so the full
covariance dominates $\diag(aI,bI)$ under the lower-bound
hypothesis, by the two-variable quadratic form criterion.
It is dominated by that matrix under the upper-bound hypothesis.
Use \cite[Theorem 1]{CDP} conditionally as in \eqref{eq:condrev},
now for $f_1,g_1$ given $\mathcal T$. For the lower bound,
$f_1^a\ge\E(f^a\mid\mathcal B_X)$. On projecting the right side
onto $\mathcal T$ one obtains $\E(f^a\mid\mathcal T)$ by the
first projection identity and
$\mathcal X\vee\mathcal S\subset\mathcal B_X$. The analogous
inequality holds for $g_1$. This and \eqref{eq:dropz} give
\eqref{eq:labelrev}. For the upper bound use convexity instead.

\emph{Transfer to frames.}
Let $F_*=\E(f^a\mid\mathcal X\vee\mathcal S)^{1/a}$ and
$G_*=\E(g^b\mid\mathcal Y\vee\mathcal S)^{1/b}$ on the frame
space. Lift both sides separately by polar factors in coordinates
on the complement. The two projections lift exactly: in product
tests average the radial factor in the single Gaussian input
first. Fix a nonnegative bounded $c\in\mathcal S$ and put
$I(h,v)=\E(hv\mid\mathcal J)$. The pair
\[
                         I(cf,g),\quad I(cF_*,G_*)
\]
has the same limiting joint law for frames and Gaussian polar
factors. Indeed in each mixed moment take finitely many independent
labels at the finite stage. Given their values and $U$, the
integrand is a product of one bounded function at each end.
The uniform overlap comparison of Section~\ref{sec:joining}
applies, and the two random variables take values in a fixed
compact interval. Hence the almost sure order from the Gaussian
inequality holds also on frames. This gives the asserted integral
comparison for every nonnegative product test $dc$. Nonnegative
simple functions on product partitions approximate indicators
in $\mathcal T$, proving the assertion there. We have not
conditioned on the larger field $[U,X,Y,z]$.
\end{proof}

\subsection{Keeping a shared frame intact}

Return to $W\in\St(N,b)$ and the frames of
Proposition~\ref{prop:forestprob}, suppressing $N$ on the
deterministic column maps. Write
\[
 \cL=\cL(W),\quad\cL_i=\cL(Y_i),\quad
 \cH_e=[U_e]\vee\cL,\quad
 \cD_e=\cL(W S_e^\perp\mid U_e),\quad
 \cH=\cL\vee\bigvee_e[U_e].
\]
Thus $\cH_e\subset\cD_e$. A function of $Y_i$ at an end of
$e$ with small complementary tails belongs to $\cD_e$ by the
isometric inclusion of its column domain. In the next lemma the
label has already been integrated out.

\begin{lemma}\label{lem:pairframe}
For $e=ij$, let $0\le h_i,h_j\le1$ be functions of their
respective frames with small complementary tails given $U_e$.
For $\gamma=1-\rho$ as in \eqref{eq:trbounds},
\begin{equation}\label{eq:pairrev}
 \copyeq{E(h_i h_j | H_e) >= (E(h_i | [U_e] join L_i) E(h_j | [U_e] join L_j))^(1/gamma)}{
 \E(h_i h_j\mid\cH_e)\ge
 \left(\E(h_i\mid[U_e]\vee\cL_i)
       \E(h_j\mid[U_e]\vee\cL_j)\right)^{1/\gamma}.}
\end{equation}
\end{lemma}

\begin{proof}
Use coordinates $W=(U,V)$ adapted to $S_e$, so $U=U_e$. With
$G$ an independent standard Gaussian array of the complementary
width, put
\[
 V=\operatorname{pol}((I-UU^\top)G).
\]
The lifts of members of $\cD_e$ lie in $\cL(G\mid U)$ by
Section~\ref{sec:low}(c) in the complement. The common field
$\cC$ of case (ii) in Section~\ref{sec:conditionalwick} is
spanned in $L^2$ by bounded-degree joint polynomials of $U,G$
of bounded norm times bounded $[U]$ coefficients, by Hermite
expansion in $G$. Conditioning these on $[W]$ gives members of
$\cH_e$. Indeed
\[
    G=U L+V R,\quad L=U^\top G,\quad
    R=(G^\top(I-UU^\top)G)^{1/2},
\]
and $(L,R)$ is independent of $(U,V)$. Thus the conditional
average of the polynomial part is polynomial of no greater
degree. The fourth moment bounds, first in $G$ then in $U$
on its squared norm, justify passage to the limit.

Conversely $\cH_e\subset\cC$ on this lift. Write
$U=\operatorname{pol}G_0$ with $G_0$ independent of $G$.
The frame $(U,V)$ and $\operatorname{pol}[G_0,G]$ are jointly
left invariant and their difference tends to zero in probability,
by the law of large numbers for the normalized Gram matrix.
Thus any bounded member of $\cL(W)$ equals its value at the
second frame in the limit. This value is approximable by
polynomials in $G_0,G$. Condition on $U,G$ to obtain polynomial
approximants in $U,G$ by independence of the radial factor of
$G_0$. Together the two assertions show that for any bounded
$h\in[W]$,
\begin{equation}\label{eq:commlift}
 \copyeq{E(h | C) = E(h | H_e) for h in [W]}{
       \E(h\mid\cC)=\E(h\mid\cH_e)}
\end{equation}
on the lifted space.

For a complementary column isometry $D$ the frames $VD$ and
$\operatorname{pol}((I-UU^\top)GD)$ are likewise interchangeable
on bounded functions with small complementary tails. Condition
on $U$ only and use the same Gram matrix argument in its
complement. The two column isometries for the ends of $e$ have
overlap of norm at most $\rho$. Apply \eqref{eq:condrev} in
the two smaller inputs, using the common field of the full
array. Use $h^\gamma\ge h$ on $[0,1]$, \eqref{eq:commlift} and
the version of \eqref{eq:lowproj} with $[U]$ adjoined.
\end{proof}

\section{Conditional independence across distinct shared frames}
\label{sec:cind}

The strict overlap bound for distinct $S_e$ in
\eqref{eq:trbounds} concerns pairs. Several of their images
may span a space of dimension smaller than the sum of their
dimensions. In particular we cannot condition on their joint
values and assume freedom of the other columns.

\begin{lemma}\label{lem:cind}
For any finite family of column isometries $S_e$ with the
second bound of \eqref{eq:trbounds}, and bounded
$h_e\in\cD_e$,
\begin{equation}\label{eq:cind}
 \copyeq{E(product_e h_e | H) = product_e E(h_e | H_e)}{
 \E\left(\prod_e h_e\,\middle|\,\cH\right)
             =\prod_e\E(h_e\mid\cH_e).}
\end{equation}
\end{lemma}

\begin{proof}
It suffices to show $\E\prod_f h_f=0$ if
$\E(h_e\mid\cH_e)=0$ for one distinguished index $e$. Indeed,
tests from $[U_f]$ may be absorbed into $h_f$ and a test from
$\cL$ into $h_e$. Then expand each factor into its projection
and its difference from the projection. We use real functions
of absolute value at most one.

\emph{An orthogonality estimate.}
Let $U,U'$ be uniform frames in a common rotation with overlap
of norm $\le r<1$. Let $a(U),b(U')$ be bounded tensors in the
same Euclidean tensor space of possibly growing dimension.
If $a$ is orthogonal to the space of case (ii) in
Section~\ref{sec:conditionalwick}, then
\begin{equation}\label{eq:frameorth}
 \copyeq{lim_U E abs(inner(a(U),b(U'))) ^2 = 0}{
       \lim_{\cU}\E|\langle a(U),b(U')\rangle|^2=0.}
\end{equation}
In fact project the matrix $aa^\top$ in the $U$ variable onto
degree $\le l$, obtaining $R(U)$. This is a matrix polynomial
of bounded mean square Hilbert--Schmidt norm. By \eqref{eq:leg},
$R(U)a(U)$ belongs to the common tensor space (symmetrize if
needed). Hence $\lim_{\cU}\E\|R\|_{\rm HS}^2
=\lim_{\cU}\E\langle a,Ra\rangle=0$. Apply
\eqref{eq:strictmix} to $aa^\top-R$ and $bb^\top$ and let
$l\to\infty$.

Suppose now $U_\alpha$ are finitely many such frames, with this
bound for all pairs, and $G$ is a single independent standard
Gaussian array. For bounded $g_\alpha\in\cL(G\mid U_\alpha)$,
\begin{equation}\label{eq:gvan}
 \copyeq{E product_alpha g_alpha = 0 if some E(g_alpha | C_alpha) = 0}{
 \E\prod_\alpha g_\alpha=0
 \quad\text{if some }\E(g_\alpha\mid\cC_\alpha)=0,}
\end{equation}
where $\cC_\alpha$ is the common field of case (ii) for
$U_\alpha,G$. To see this, condition on the full joint frame
information $[(U_\alpha)_\alpha]$ and use the primitive Gaussian
description. The operator norm criterion remains true, since
it only involves the marginal of each frame. The distinguished
residual primitive tensors are orthogonal to the common ones
on their own frame and by \eqref{eq:frameorth} to all primitive
tensors of the other frames. Their Gaussian variables are
conditionally independent of all these others. Their own
conditional covariance depends only on the distinguished
frame. Integrating this residual family therefore replaces the
distinguished function by its projection onto its own common
field. Approximate first by bounded tests on finitely many
coordinates to justify this calculation.

\emph{Removing the other factors.}
Fix $0<t<1$. We maintain copies indexed by $\alpha$, each
given by an isometry $T_\alpha:\R^b\to L$ with a common left
inverse $P$. Initially $L=\R^b$, with one copy and $T=P=I$.
All dimensions and numbers of copies in the procedure are
bounded independently of $N,t$. Inessential ranks may be
fixed along the ultrafilter. The current integrand contains
$h_f(\widehat W T_\alpha)$ for all retained $f$ and all copies,
where $\widehat W:L\to\R^N$ is a uniform isometry.

To remove $f\ne e$ put $F=\sum_\alpha\operatorname{im}(T_\alpha S_f)$.
Embed $L$ twice in $L'=F\oplus F^\perp\oplus F^\perp$
by $A_0,A_1$, the identity on $F$ and, on $F^\perp$, given by
\[
            v\longmapsto
       \left(\sqrt{(1+t)/2}\,v,\ \pm\sqrt{(1-t)/2}\,v\right)
\]
in the last two summands. Both maps admit the left inverse
retaining $F$ and dividing the first complementary coordinate
by $\sqrt{(1+t)/2}$. Compose it with $P$ to get the new
left inverse of the $A_iT_\alpha$. After $m$ steps,
\begin{equation}\label{eq:pinvdup}
 \copyeq{P T_alpha=I, norm(P) <= (2/(1+t))^(m/2)}{
         PT_\alpha=I,\qquad\|P\|\le(2/(1+t))^{m/2}.}
\end{equation}
The copies of $\operatorname{im}S_e$ have pairwise overlaps of
norm bounded away from one for fixed $t$. Within each group this
holds by induction. For $x=T_\alpha S_e v$ with $|v|=1$,
\[
 \operatorname{dist}(x,F)\ge
 \operatorname{dist}(S_e v,\operatorname{im}S_f)/\|P\|
 \ge\sqrt{1-\rho^2}/\|P\|,
\]
since $PF\subset\operatorname{im}S_f$. For $x,y$ in the old
copies, $|A_0x-A_1y|^2$ is at least
$(1-t)(\operatorname{dist}(x,F)^2+\operatorname{dist}(y,F)^2)$.
This proves the claimed separation without a bound on the
conditioning of the span.

For uniform $\widehat W'$ on $L'$ let $K$ be the two-frame
averaging operator of the pair $\widehat W'A_0,\widehat W'A_1$.
It is a symmetric contraction and $K\ge-o_N(1)I$. Indeed the
overlap is $\Pi_F+t\Pi_{F^\perp}$. Realize $M$ exchangeable
frames with this overlap by sharing the $F$ part and on the
complement using $\sqrt t$ times one common isometry plus
$\sqrt{1-t}$ times a separate isometry for each frame, in
mutually orthogonal summands, then rotating uniformly. We
can take $M\to\infty$ with $N$. Nonnegativity of the expected
square of a sum gives $K\ge-I/(M-1)$.

Let $A$ be the product of the copies of $h_f$, $D$ the product
of all other factors. Then
$\lim_{t\uparrow1}\lim_{\cU}\|A-KA\|_2=0$.
Each shared frame for $f$ is fixed by this pairing. Conditionally
on that single shared frame the two complementary frames are
invariant under the stabilizer, with overlap within $1-t$ of
the identity. Use the relative increment estimate and telescope.
Cauchy--Schwarz for $K+I/(M-1)$, and $\|A\|_2\le1$, give
\begin{equation}\label{eq:dup}
 \copyeq{abs(E A D)^2 <= E D(W' A_0) D(W' A_1) + o(1)}{
 |\E AD|^2\le \E D(\widehat W'A_0)D(\widehat W'A_1)
                                   +o_{t\uparrow1}(1)}
\end{equation}
after the ultralimit. This removes all copies of $f$ and doubles
the other copies. The errors are uniform in the intermediate
isometries, by the marginal increment bounds.

\emph{A common complementary frame.}
Once only $e$ remains, set
$F_*=\sum_\alpha\operatorname{im}(T_\alpha S_e)$ and
$D_0=S_e^\perp$. The frame $D_*=\operatorname{pol}(P^\top D_0)$
is orthogonal to $F_*$ because $P F_*\subset\operatorname{im}S_e$.
The singular values of $P^\top$ are at least one and
\[
 \|P^\top-T_\alpha\|^2\le\|P\|^2-1=O(1-t)
\]
by \eqref{eq:pinvdup}, expanding the square on a unit vector.
Thus $D_*$ is within $O(\sqrt{1-t})$ of all $T_\alpha D_0$.
Retain $U_\alpha=\widehat W T_\alpha S_e$ and replace each
complement by $\widehat W D_*$. The error tends to zero after
the ultralimit as $t\uparrow1$, by the same conditional
increment estimate.

Given the $U_\alpha$, the new frame is uniform perpendicular to
their joint span $M$. Generate it by
$\operatorname{pol}(\Pi_{M^\perp}G)$ with a single fresh
standard Gaussian array. Replace it separately at each copy by
$\operatorname{pol}((I-U_\alpha U_\alpha^\top)G)$. For fixed $t$
the error already tends to zero. Indeed the difference of
projections has bounded rank, so the difference of projected
arrays divided by $\sqrt N$ tends to zero in mean square.
Both normalized Gram matrices tend to the identity. Given only
$U_\alpha$, the two frames are jointly invariant in its complement,
so the relative increment estimate applies. This use of the
single-frame marginal avoids any assertion about increments
along a prescribed exceptional direction.

For fixed $t<1$ the resulting product has zero limiting mean
by \eqref{eq:commlift}, \eqref{eq:gvan} and the separation of
the copies. Now let $t\uparrow1$ and work back through the
finitely many inequalities \eqref{eq:dup}. This proves
\eqref{eq:cind}.
\end{proof}

\section{From edge marginals to a positive count}\label{sec:forestend}

\subsection{A sharp comparison for functions on stars}

Write $\mathcal W=[W]$, $\mathcal R_e=[W,z_e]$,
$\mathcal A_{ie}=[Y_i,z_e]$ for $e\ni i$, and put
\[
 \mathcal S_e=[U_e,z_e],\qquad
 \mathcal T=\mathcal W\vee\bigvee_e\mathcal S_e .
\]
A function on the star of $i$ is a member of
$[Y_i,(z_e)_{e\ni i}]$. In this subsection the graph can be
any finite simple graph with the specified common subframes
and strictly transverse complements at the two ends of each
edge. Write $\rho_e=\lim_{\cU}\|D_{ie,N}^\top D_{je,N}\|<1$.
There is no hypothesis on the relative positions of different
shared subframes here.

\begin{proposition}\label{prop:stars}
For bounded nonnegative functions $F_i$ on the stars, and
$0<p_i\le1$ such that $(1-p_i)(1-p_j)\ge\rho_e^2$ for every
$e=ij$, one has
\begin{equation}\label{eq:starcompare}
 \copyeq{E(product_i F_i | T) >= product_i E(F_i^(p_i) | T)^(1/p_i)}{
 \E\left(\prod_i F_i\,\middle|\,\mathcal T\right)
       \ge\prod_i \E(F_i^{p_i}\mid\mathcal T)^{1/p_i}.}
\end{equation}
For $1\le p_i<\infty$ and $(p_i-1)(p_j-1)\ge\rho_e^2$ for
every edge, the inequality is reversed. For each of these two
ranges the edge conditions are necessary if the inequality is
to hold for all functions with independent uniform labels.
\end{proposition}

\begin{proof}
Put $\mathcal B_i=[Y_i]\vee\bigvee_{e\ni i}\mathcal A_{ie}$
and $H_i=\E(F_i\mid\mathcal B_i)$. First,
\begin{equation}\label{eq:starproj}
 \copyeq{E(product_i F_i | T) = E(product_i H_i | T)}{
 \E\left(\prod_i F_i\,\middle|\,\mathcal T\right)
       =\E\left(\prod_i H_i\,\middle|\,\mathcal T\right).}
\end{equation}
Test against a product of a bounded $\mathcal W$ test and one
$\mathcal S_e$ test per edge. Replace one factor at a time.
Generate $W$ from $Y_i$ with an independent completion variable.
At the finite stage fix this variable and all labels not incident
with $i$. Every other vertex now uses at most one unfixed label
because the graph is simple. The test on $F_i-H_i$ is therefore
a product of a $Y_i$ test and tests of $(Y_i,z_e)$ separately.
If the integral failed to vanish, one could choose the fixed
values at each finite stage retaining at least half its absolute
value, contradicting orthogonality to $\mathcal B_i$. For
any star function $L_i$ one also has
\begin{equation}\label{eq:starone}
 \copyeq{E(L_i | T)=E(L_i | [Y_i] join all incident S_e)=E(E(L_i | B_i) | T)}{
 \E(L_i\mid\mathcal T)
 =\E\left(L_i\,\middle|\,[Y_i]\vee\bigvee_{e\ni i}\mathcal S_e\right)
 =\E\big(\E(L_i\mid\mathcal B_i)\mid\mathcal T\big).}
\end{equation}
Indeed integrate out the nonincident labels first, then condition
the resulting $W$ test on $Y_i$. All incident $U_e$ are visible
from $Y_i$.

The $\mathcal R_e$ are conditionally independent given
$\mathcal W$, by finite-stage integration of the labels. For a
set $D$ of edges let $\cF_D=\mathcal T\vee\bigvee_{e\in D}\mathcal R_e$.
If $e=ij\in D$, $D'=D\setminus\{e\}$, projection of any
$\mathcal R_e$ function onto $\cF_{D'}$ equals its projection
onto $\mathcal W\vee\mathcal S_e$. Lemma~\ref{lem:label}
on the two complements therefore gives
\[
 \E(AB\mid\cF_{D'})\ge
 \E(A^{p_i}\mid\cF_{D'})^{1/p_i}
 \E(B^{p_j}\mid\cF_{D'})^{1/p_j}
\]
for nonnegative bounded $A\in\cF_{D'}\vee\mathcal A_{ie}$
and $B\in\cF_{D'}\vee\mathcal A_{je}$. To see this first use
functions of the two endpoint-label pairs alone. The extra
information of $W$ averages out given the pair of frames,
just as in the first projection identity of the lemma.
For limiting overlap $\rho_e$ apply the lemma first with
slightly larger overlap bound and slightly smaller positive
exponents, and pass to the limit. Next use a common finite
partition in $\cF_{D'}$ with fixed pair functions on its cells
and take bounded limits. For the upper estimate use the other
part of the lemma, increasing the exponents before passing to
the limit.

Set $H_{i,D}=\E(H_i^{p_i}\mid\cF_D)^{1/p_i}$. It belongs to
$\mathcal T\vee\bigvee_{f\in D,\ f\ni i}\mathcal A_{if}$.
For this approximate $H_i^{p_i}$ by products generating
$\mathcal B_i$ and average the processed factors separately
given $\mathcal W\vee\mathcal S_f$. Initially $H_{i,D}=H_i$.
Upon removing $e=ij$ only the two ends change. By the last
inequality and the tower property,
\[
        \E\left(\prod_i H_{i,D}\,\middle|\,\cF_{D'}\right)
                          \ge\prod_i H_{i,D'} .
\]
Continue to $D=\varnothing$ and use
$H_i^{p_i}\ge\E(F_i^{p_i}\mid\mathcal B_i)$,
\eqref{eq:starone} and \eqref{eq:starproj}. Convexity in place
of concavity gives the upper bound. This procedure uses each
vertex exponent just once.

For necessity use a single edge. Take unit combinations of the
complementary columns with overlap tending to $\rho_e$ along
the ultrafilter, denoting
the resulting columns by $X,Y$. Use the label to choose a
uniform row $Z$ among the $N$ rows. For bounded nonnegative
Lipschitz $\phi,\psi$ put $F_i=\phi(\sqrt N X_Z)$,
$F_j=\psi(\sqrt N Y_Z)$, other functions one. Their arguments
converge jointly to a standard Gaussian pair with correlation
$\rho_e$ by polar decomposition. The conditional means of their
powers given $\mathcal T$ are constants in the limit.
Indeed write $X=\operatorname{pol}((I-U_eU_e^\top)g)$ with
$g$ independent standard Gaussian. Then
$\E\|X-g/\sqrt N\|^2\to0$, sufficient for comparison at a
uniform row. For $|c|\le1$ and $h=\phi^{p_i}$,
\[
 \E\left|\frac1N\sum_{r=1}^N c(U_e,r)
              (h(g_r)-\E h(g_r))\right|^2\le\|h\|_\infty^2/N .
\]
Here $c(U_e,r)$ may be the average of a label test in the
$r$-th cell. Pair with any bounded frame test and use
\eqref{eq:starone}. The other end is identical. Integrate
the proposed comparison, take
$\phi(x)=\min(M,e^{sx})$, $\psi(y)=\min(M,e^{ty})$, then let
$M\to\infty$. The required comparison for all real $s,t$ is
\[
                 s^2+t^2+2\rho_e st\ge p_i s^2+p_j t^2
\]
or its reverse, respectively. These are exactly the stated
conditions.
\end{proof}

In particular for $0\le F_i\le1$ put
$F_i^0=\E(F_i\mid\mathcal T)$ and
$P^0=\E(\prod_i F_i^0\mid\mathcal W)$. By Jensen,
\begin{equation}\label{eq:starfinal}
 \copyeq{E(product_i F_i | W) >= (P^0)^q, q=1/(1-max_e rho_e)}{
 \E\left(\prod_i F_i\,\middle|\,\mathcal W\right)
       \ge(P^0)^q,\qquad q=(1-\max_e\rho_e)^{-1},}
\end{equation}
where the empty maximum is zero. The purpose of the next
argument is to make $P^0$ positive on a set of positive measure.

\subsection{A sharp bound for a tree of marginal constraints}

We separate the last probability estimate from the frame argument.
A star at a vertex consists of the labels on the incident edges.
When the marginals agree on all edges, the construction below
is ordinary Markov tree gluing, as in the entropy identity
of Conlon, Kim, Lee and Lee~\cite[Theorem 1]{CKLL}. We allow
different marginals and determine the loss using only their
variation distances.

\begin{proposition}[Tree bound]\label{prop:treemass}
Let $T$ be a finite tree with $v$ vertices. Put independent labels
on its edges, with finite laws $\mu_e$. At vertex $i$ let $L_i$
be a nonnegative function of its star with mean one. Write
$l_{ie}$ for its marginal density on an incident edge $e$ and set
\[
 \copyeq{d_e=(1/2) integral abs(l_(i,e)-l_(j,e)) d mu_e, e=ij}{
 d_e=\tfrac12\int |l_{ie}-l_{je}|\dd\mu_e,\qquad e=ij .}
\]
Then
\begin{equation}\label{eq:treemass}
 \copyeq{E product_i L_i >= max(0,1-sum_e d_e)^v}{
        \E\prod_i L_i\ \ge\ \Big(1-\sum_e d_e\Big)_+^{\,v}.}
\end{equation}
For each prescribed vector $(d_e)_e\in[0,1]^{v-1}$ the right
side is the infimum over finite edge laws and such densities.
For a forest multiply the bounds on its components.
\end{proposition}

\begin{proof}
Write $\mu=\bigotimes_e\mu_e$ and interpret every density with
respect to the corresponding marginal of $\mu$. The one-vertex
case is immediate. Put $b_e=\max(l_{ie},l_{je})$.
Root the tree and start with the root density. At a child $j$
entered along $e=ij$, use the subprobability kernel with density
$L_j/b_e$ in the remaining labels, setting it to zero when
$b_e=0$. Its mass is $l_{je}/b_e\le1$ with the same convention.
At every step the current marginal on any processed star is
dominated by its intended law. Indeed, the incoming density on
$e$ is at most $l_{ie}\le b_e$, and later kernels can only
remove mass. The mass lost at this step is at most
\[
  \int l_{ie}(1-l_{je}/b_e)\dd\mu_e
      =\int(l_{ie}-l_{je})_+\dd\mu_e=d_e .
\]
Thus the resulting measure $\nu$ has mass $q\ge1-\sum_e d_e$
and density $\prod_i L_i/\prod_e b_e$. Where a denominator
vanishes the numerator vanishes almost surely as well, since
a zero marginal forces a nonnegative table to vanish on that
slice.

We may assume $q>0$. For the probability $\pi=\nu/q$ let $r_e$
be its marginal density relative to $\mu_e$. Domination gives
$q r_e\le b_e$, hence
\[
 \E_\pi\log b_e\ge\log q+\int r_e\log r_e\dd\mu_e\ge\log q .
\]
The integrands need only be evaluated on the support of $\pi$,
with $0\log0=0$ in the marginal integral. Jensen's inequality now
gives
\[
 \E\prod_i L_i=q\,\E_\pi\prod_e b_e
    \ge q\exp\Big(\sum_e\E_\pi\log b_e\Big)\ge q^v .
\]

For sharpness take consecutive half-open intervals of lengths
$d_e$ on the real line, starting at zero, and reduce them modulo
one. Let $H$ be the random set of edges whose intervals cover a
uniform point of the unit circle $\R/\Z$. Then
$\PP(e\in H)=d_e$ and
$\PP(H=\varnothing)=q_0=(1-\sum_e d_e)_+$.
Let $\sigma_i(H)$ be the parity of the number of edges of $H$
on the path from the root to $i$. Prescribe at $i$ the star law
which assigns the same symbol $(H,\sigma_i(H))$ to every incident
edge. The two laws on $e$ disagree exactly on the mass with
$e\in H$, since the symbol retains $H$. Thus the marginal
distance is exactly $d_e$.

Give every edge the same reference law, of mass $1-\epsilon$ at
$(\varnothing,0)$ and positive mass at every other symbol used,
and take the densities of the prescribed laws. If only the empty
set occurs, one may add an unused symbol. In any joint contribution
the set $H$ must be constant across the connected tree. No edge
of it can occur, since the endpoint parities would differ.
Only the all-empty assignment remains, with integral
$q_0^v/(1-\epsilon)^{v-1}$. Let $\epsilon\downarrow0$.
Independence across components proves the forest assertion.
\end{proof}

\subsection{Matching the marginals on all edges}

\begin{proof}[Proof of Proposition~\ref{prop:forestprob}]
Use the limiting variables $a(Y)$, $F_i$, $R_e(Y,z_e)$ from
its hypotheses. For a single frame $Y$ and each edge $e$ write
$U=YJ_e$ and
\[
            R_e^0=\E(R_e\mid [Y]\vee[U,z_e]).
\]
At either end, this is the marginal of $F_i^0$ on
$\mathcal W\vee\mathcal S_e$. Indeed integrate all other
labels first, then use the first projection identity of
Lemma~\ref{lem:label}. Also $\E(F_i^0\mid\mathcal W)=a(Y_i)$.
We always use the same single-frame function at both ends,
although its two evaluations need not coincide.

\emph{A finite test for closeness.}
Given $\eta,\epsilon>0$, there is a finite-valued
$C_e(Y)\in\{0,\ldots,l_e\}$ in the field of low degrees
conditional on $U$, such that $\PP(C_e=0)<\epsilon$ and on
$\{C_e(Y_i)=C_e(Y_j)>0\}$,
\begin{equation}\label{eq:edgenear}
 \copyeq{E(abs(R_e^0(Y_i,z_e)-R_e^0(Y_j,z_e)) | W) <= eta}{
 \E\big(|R_e^0(Y_i,z_e)-R_e^0(Y_j,z_e)|\mid\mathcal W\big)
 \le\eta.}
\end{equation}
In fact take a finite partition $(B_j)$ in $[U,z_e]$ and form
\[
 R_{\cB}=\sum_j g_j(Y)\one_{B_j},\qquad
 g_j(Y)=\frac{\E(R_e\one_{B_j}\mid[Y])}
                  {\E(\one_{B_j}\mid[U])},
\]
with zero on a zero denominator. This is the projection of
$R_e^0$ onto $[Y]\vee\sigma(\cB)$, so choose the partition to
give $L^1$ error $<\epsilon\eta/3$. Each numerator has small
complementary tails: approximate $R_e$ by polynomials with
coefficients depending on $U,z_e$, multiply by the cell
indicator and integrate the label, using Jensen. The ratios
belong to the same conditional field. So does
$d(Y)=\E(|R_e^0-R_{\cB}|\mid[Y])$, by further finite refinements
and bounded convergence in $L^1$. Use index zero where $d>\eta/3$.
Else record all the $g_j$ in intervals of length at most $\eta/3$.
Since the same $U$ and label are used at both ends the cell
indicators agree, proving \eqref{eq:edgenear}.

\emph{A positive common event.}
Choose $\alpha>0$ with $\beta=\PP(a\ge\alpha)>0$. For every
positive-probability event $C\in\cL(Y)$ we have
\begin{equation}\label{eq:diagcell}
 \copyeq{P(Y_i in C for all i)>0 whenever C is a positive low-degree event}{
                   \PP(Y_i\in C\ \text{for all }i)>0 .}
\end{equation}
Here $Y_i\in C$ denotes evaluation of the same event at $Y_i$.
Indeed lift the indicator by Gaussian polar decomposition.
The normalized Gram matrix of a common Gaussian array tends
to the identity, so its rotated subframes and the polar factors
of the respective smaller arrays are interchangeable by
Section~\ref{sec:low}(c). Apply Theorem~\ref{thm:rowgauss}
using the common right inverse of the transposes. If the ultralimit were zero,
diagonalize to an ordinary subsequence preserving the mean, the
joint count and the errors of projection through each fixed
Hermite degree, contradicting that theorem. In particular this
proves the proposition if there are no edges.

For $m\ge1$ edges set $\eta=\alpha/(2m)$. On one frame put
\[
 p_{e,r}=\PP(C_e=r\mid[U]\vee\cL(Y)),\qquad
 p'_{e,r}=\sum_\nu h_{e,r,\nu}(U)g_{e,r,\nu}(Y),
\]
where the latter are finite sum approximations with bounded
factors in $[U]$ and $\cL(Y)$ respectively. Take $\epsilon$
small and then the approximations sufficiently accurate that
\[
D(Y)=\sum_e D_e(Y),\qquad
 D_e(Y)=p_{e,0}+\sum_{r=0}^{l_e}|p_{e,r}-p'_{e,r}|,
 \qquad \E D<\frac{\beta}{128k}.
\]
The event $a\ge\alpha$, $\E(D\mid\cL(Y))\le1/(64k)$ has
positive measure and belongs to $\cL(Y)$ by the tail assumption
on $a$. Partition the ranges of the finitely many $g_{e,r,\nu}$
into sufficiently short intervals that on any one cell, two
frames sharing $U$ have $\sum_r|p'_{e,r}(Y_i)-p'_{e,r}(Y_j)|<1/8$
for the corresponding edge. Choose one resulting positive cell
$C$ inside the event. By \eqref{eq:diagcell} the event where
all $Y_i$ belong to it has positive probability and belongs to
$\cL$. Call this event $B_0$. By \eqref{eq:lowproj},
$\E(\sum_i D(Y_i)\mid\cL)\le1/64$ there. For the next restriction
use only incidences. Put
\begin{equation}\label{eq:incidencerestrict}
 \copyeq{Z = sum_i sum_(e incident to i) D_e(Y_i) <= sum_i D(Y_i)}{
 Z=\sum_i\sum_{e\ni i}D_e(Y_i)\le\sum_i D(Y_i).}
\end{equation}
For $e\ni i$ one has $Y_iJ_e=U_e$, so $D_e(Y_i)$ is measurable
in $[U_e]\vee\cL_i\subseteq\cH$. This need not follow for a
nonincident pair. Thus $Z$ is $\cH$-measurable and conditional
Markov gives
\[
 \PP(Z<1/8\mid\cL)\ge 1-8/64=7/8\qquad\text{on }B_0 .
\]
The set $B_0\cap\{Z<1/8\}$ belongs to $\cH$ and has positive
probability, regardless of the size of the final cell.
For $e=ij$ it controls $D_e(Y_i)+D_e(Y_j)$ by $1/8$.

On this subset the two probability vectors on each edge have
$\ell^1$ distance $<1/4$ and each has mass $<1/8$ at zero.
Some nonzero index has positive probability at both ends.
By Lemma~\ref{lem:pairframe},
\[
 \PP(C_e(Y_i)=C_e(Y_j)>0\mid\cH_e)\ge
 \sum_{r=1}^{l_e}\big(p_{e,r}(Y_i)p_{e,r}(Y_j)\big)^{1/\gamma}>0 .
\]
These equality events belong to $\cD_e$. Lemma~\ref{lem:cind}
therefore gives a set of positive measure on which all
$a(Y_i)\ge\alpha$ and \eqref{eq:edgenear} holds on every edge.

\emph{Sampling along the forest.}
Condition each $F_i^0$ on $\mathcal W$ and finite partitions
of the incident $\mathcal S_e$, using the same partition on both
ends. Given $\mathcal W$ the cells are independent over edges.
Means $a_i=a(Y_i)$ are unchanged and the marginal discrepancies
in \eqref{eq:edgenear} are still at most $\eta$ by Jensen.
It suffices to work with these finite tables: choose increasing
partitions giving $L^1$ approximation of all the $F_i^0$, then
take a subsequence for almost sure convergence of the conditional
product averages.

Fix the tables on the positive set just obtained. Normalize the
table at $i$ by $a_i$ to a probability density $L_i$ relative
to the product of the edge cell laws. Denote its marginal density
at $e$ by $l_{ie}$. The total variation distance of the two
normalized marginals at $e$ is at most $\eta/\alpha$, since
$|a_i-a_j|\le\eta$ as well. Indeed, first divide both marginals
by $a_i$, then change the second normalization to $a_j$.
The $L^1$ costs are at most $\eta/a_i$ each. Thus the total of
the variation distances is at most $m\eta/\alpha=1/2$.
By Proposition~\ref{prop:treemass} each component on $v$ vertices
contributes at least $2^{-v}$ for the normalized densities.
Restoring the means and taking the limit of the finite
partitions gives
\[
 \copyeq{P^0 >= (alpha/2)^k}{
                  P^0\ge(\alpha/2)^k .}
\]
By \eqref{eq:starfinal} the limiting product mean is positive.
This contradicts the choice of subsequence.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:edgetree}]
Proposition~\ref{prop:forestprob} contradicts \eqref{eq:edgezero}
with the parameters selected in Section~\ref{sec:weights}.
The other implications were proved without rank restrictions.
\end{proof}

\begin{example}\label{ex:edge}
Take the four $3$ by $2$ frames
\[
                 (e_1,e_2),\qquad(e_1,-e_2),\qquad
                       (-e_1,e_3),\qquad(e_3,e_1).
\]
Only the first difference, between the first two frames, loses
rank. Theorem~\ref{thm:edgetree} applies with centre zero.
A path with three edges is provided by
\[
          (e_1,e_2),\quad(e_1,e_3),\quad(e_4,e_3),\quad(e_4,e_5).
\]
Consecutive differences have rank one, all others rank two.
The same column direction is shared on the first and last
edges, with different images. The common centre is again zero.
\end{example}

The comparison of Proposition~\ref{prop:stars} alone does not
establish the result for graphs with cycles. On a cycle, even
binary labels with uniform edge marginals can be required to
agree at every vertex but one and to disagree there. The joint
count is zero. This is an obstruction to a gluing argument
using only these marginals, not a counterexample to the
matrix assertion.

\section{Rotations in the given dimension}\label{sec:sharpstart}

We prove Theorems~A and~B together. The following conventions
apply through Section~\ref{sec:sharpfinish}. Let
\[
 \mathcal X=\R^{n\times p},\qquad D=np,\qquad K=\SO(n).
\]
Use the Frobenius norm on $\mathcal X$ and probability Haar measure
on $K$. The alternatives throughout are
\begin{equation}\label{eq:uprange}
 \copyeq{((p=1 and n=2) or n>=2p+1) and d<=n}{
 (p=1,\ n=2)\quad\text{or}\quad n\ge 2p+1,\qquad d\le n.}
\end{equation}
Pad the $P_i$ by zero rows to belong to $\mathcal X$. Assume
\eqref{eq:gramcenter} and full column rank of each difference.
We work with one fixed list. Translations of the whole list can
be absorbed into the variable of integration for each rotation.
Usually $P_1=0$. On a cubic torus
$Z=\mathcal X/L\Z^D$, with $L>0$ fixed, write
\begin{equation}\label{eq:sharptorus}
 \copyeq{T_t(f)=E_(X,R) product_i f_i(X+t R P_i)}{
 T_t(\mathbf f)=\E_{X\in Z,\,R\in K}\prod_{i=1}^k f_i(X+tRP_i).}
\end{equation}
All inputs are measurable and bounded by one in modulus. Our
analytic target has two parts.

\begin{proposition}\label{prop:sharpU}
For every compact interval $I\subset(0,\infty)$,
\begin{equation}\label{eq:sharpmu}
 \copyeq{sup_f sup_(t,t' in I, abs(t-t')<=r) abs(T_t(f)-T_t'(f)) tends to zero as r tends to zero}{
 \lim_{r\downarrow0}\ \sup_{\mathbf f}\ 
 \sup_{\substack{t,t'\in I\\|t-t'|\le r}}
       |T_t(\mathbf f)-T_{t'}(\mathbf f)|=0 .}
\end{equation}
There is a finite integer $b=b(k,D)\ge2$ such that
\begin{equation}\label{eq:sharpU}
 \copyeq{if norm(f_ij,U^b) tends to zero for one i then sup_(t in I) abs(T_t(f_j)) tends to zero}{
 \|f_{ij}\|_{U^b(Z)}\to0\quad\text{for one }i
 \quad\Longrightarrow\quad
        \sup_{t\in I}|T_t(\mathbf f_j)|\to0.}
\end{equation}
\end{proposition}

\subsection{Deduction of the density statements}

Here only \eqref{eq:sharpmu} is needed. We include the argument
to avoid a second metric or an extra frame vector. It is the
separated-scales form of the density Hales--Jewett argument used
for triangles in~\cite[Section 1.1]{Triangles}.
Periodize $A\cap B_j$ on the cube $B_j$ as in
Section~\ref{sec:rec}, now in $D$ dimensions, and denote the
resulting count by $C_j(t)$. For every fixed $t>0$ the boundary
error is $o_j(1)$. For $1\le t'/t\le 1+\eta\le2$,
\begin{equation}\label{eq:relativebox}
 \copyeq{abs(C_j(t')-C_j(t)) <= omega(eta), omega(eta) tends to 0}{
 |C_j(t')-C_j(t)|\le \omega(\eta),\qquad
                         \omega(\eta)\longrightarrow0 .}
\end{equation}
Indeed, on the torus translate the list to $P_1=0$. Lift the
periodic inputs to the full space and first
average the translation over a cube of side $t$ with an
independent uniform origin on the torus. The result is unchanged.
Divide lengths by $t$. Use for the first input the indicator of
the unit cube times the translated input and for all others the
translated inputs restricted to its $2\max_i|P_i|$ neighbourhood.
A fixed larger cubic period, with a margin around this
neighbourhood, gives both integrals without wraparound.
Equation~\eqref{eq:sharpmu}, times the fixed volume of that period,
applies uniformly in the origin. This proves \eqref{eq:relativebox}.

Suppose there is a sequence of scales tending to infinity for
which $\limsup_j C_j(t)<c(k,\delta)-\xi$ for some $\xi>0$.
Use the length $h$ and the number $M$ of lines from
Section~\ref{sec:rec}. Select $h$ scales $a_1<\cdots<a_h$ from
this sequence so that $\sum_{\nu<l}a_\nu\le\eta a_l$ for all $l$,
where $\omega(\eta)<\xi/2$. In the word argument for
\eqref{eq:dhj} use
\[
                   X+R\sum_{\nu=1}^h a_\nu P_{w_\nu}.
\]
The count for a line with wildcard set $S$ is exactly
$C_j(\sum_{\nu\in S}a_\nu)$, by translation invariance conditional
on $R$. Its upper limit is at most $c(k,\delta)-\xi/2$ by
comparison with the largest term. But the lower limit of the
average over the $M$ lines is at least $c(k,\delta)$ by the
density Hales--Jewett theorem and \eqref{eq:constant}. This
contradiction proves the claimed count, also when the frame is
required to have positive orientation.

Conversely, if there is no centre, take the witnesses $B_i$ of
\eqref{eq:witness} and put $q_i(Y)=\operatorname{tr}(B_iY^\top Y)$.
Take all $Y$ for which each $q_i(Y)$ lies within $1/(4k)$ of
an integer. This set has positive upper Banach density. Indeed,
on expanding centred cubes the joint residues tend to Haar
measure on the subtorus cut out by those integral combinations
of the $q_i$ which vanish identically. For every other character
a nonzero quadratic form occurs. After an orthogonal change of
variables, integrate in a direction of nonzero eigenvalue.
The quadratic exponential integral on any interval is bounded
for this fixed coefficient, and the projected cube has volume
$O(L^{D-1})$ for side $L$. The open neighbourhood of zero
therefore has positive lower limiting proportion. Now
$\sum_i q_i(X+tRP_i)=t^2$, which excludes all half-integral
nonintegral values of $t^2$. For $p=1$ this is Graham's
obstruction in Section~\ref{sec:intro}. Dimension one does not
suffice even for two distinct points, since a periodic union
of intervals $[m,m+1/4]$, $m\in\Z$, misses every half-odd-integer
distance. Affine dimension $d$ is a geometric lower bound. This
finishes the deduction of Theorems~A and~B.

\subsection{The induction and its order}

We prove Proposition~\ref{prop:sharpU} by induction on $k$,
in the same ambient space and on every fixed cubic torus.
Deleting vertices preserves both geometric hypotheses. The
two-point base case follows in Section~\ref{sec:sharpest}.
At the step with $k\ge3$ we assume \eqref{eq:sharpU} only for
proper sublists with at least two members.

There are two different uses of polynomial orbits. In the
translation variable they describe auxiliary coordinates at
the vertices of proper sublists. In a small neighbourhood of a
rigid motion they describe functions of its displacement. We
first prove an algebraic result covering both uses. An
orthogonal decomposition then reduces continuity to comparing
two averages of the second kind. The comparison requires a
single choice of coordinates for both averages, including one
whose scale is held fixed. To make that choice we use the
induction hypothesis on proper sublists and an exact correction
of linear relations. Once \eqref{eq:sharpmu} is known, averaging
over a fixed positive interval gives \eqref{eq:sharpU} for the
next step.

\section{Polynomial identities for positions and displacements}\label{sec:sharpalg}

Write $w_i=tRP_i$, $y_i=X+w_i$ with $t>0$. Put
$\mathfrak s=\{B\in\R^{n\times n}:B^\top=-B\}$. For
$V\in\mathcal X$, $B\in\mathfrak s$ and $c\in\R$, define
\begin{equation}\label{eq:sharpW}
 \copyeq{C_e=(I+eB/2)(I-eB/2)^(-1), W_(e,c)=((1+ec)C_e-I)/e, W_(0,c)=B+cI, d_i^e=V+W_(e,c) w_i}{
 \begin{aligned}
 C_\eps(B)&=(I+\eps B/2)(I-\eps B/2)^{-1},\\
 W_{\eps,c}(B)&=\big((1+\eps c)C_\eps(B)-I\big)/\eps
           \quad(\eps\ne0),\qquad W_{0,c}(B)=B+cI,\\
 d_i^\eps(V,B,c)&=V+W_{\eps,c}(B)w_i .
 \end{aligned}}
\end{equation}
Thus $C_\eps(B)\in K$ and $y_i+\eps d_i^\eps$ uses translation
$X+\eps V$, rotation $C_\eps(B)R$ and scale $t(1+\eps c)$.
All expressions are analytic across $\eps=0$. In particular,
$W_{\eps,c}(B)=(B+cI+\eps c B/2)(I-\eps B/2)^{-1}$.
All identities below are on Euclidean lifts.

\begin{proposition}[Transfer of polynomial identities]\label{prop:sharpalgebra}
In the range \eqref{eq:uprange} there are linear automorphisms
$\mathcal J_\eps$ of the space of polynomials in two matrix
variables $(Y,Z')$, with $\mathcal J_0=I$.
They preserve the total degree filtration and the subspace of
polynomials vanishing at $Z'=0$, fix polynomials in $Y$ alone,
and converge to $I$ on every bounded degree space as $\eps\to0$.
For polynomials $q_i$ the identity
\begin{equation}\label{eq:sharp0}
 \copyeq{sum_i q_i(X+t R P_i,V+B t R P_i)=0}{
              \sum_i q_i(y_i,d_i^0(V,B,0))=0}
\end{equation}
for all $X,R,V,B$ at a single $t>0$ implies
\begin{equation}\label{eq:sharpe}
 \copyeq{sum_i (J_e q_i)(y_i,d_i^e(V,B,c))=0 at every positive scale}{
           \sum_i(\mathcal J_\eps q_i)(y_i,d_i^\eps(V,B,c))=0}
\end{equation}
for all $X,R,V,B,c$, every real $\eps$ and every $t>0$.
Conversely, \eqref{eq:sharpe} at a single $\eps,t$ with $c=0$
implies \eqref{eq:sharp0}. In either case each $q_i$ has total
degree at most $2(k-2)$. The operations are the same at every
vertex and act componentwise for vector coefficients.
\end{proposition}

\subsection{The circle}

Identify the plane with $\C$ and normalize the points to distinct
unit complex numbers $p_i$ by a common translation and a positive
rescaling. Translations of the shape are absorbed into $X,V$.
Use independent formal variables $y,\bar y,u,\bar u$. For a
monomial $y^a\bar y^b u^e\bar u^f$ let $\alpha_i$ be its coefficient
in $q_i$. We claim that \eqref{eq:sharp0} is equivalent to the
conditions, one set for each monomial,
\begin{equation}\label{eq:planelm}
 \copyeq{sum_i alpha_i p_i^j=0 for -b-f<=j<=a+e}{
               \sum_i\alpha_i p_i^j=0\qquad(-b-f\le j\le a+e).}
\end{equation}
Sufficiency follows by expanding with $y=X+\lambda p_i$,
$u=V+\mu p_i$, even for arbitrary complex $\lambda,\mu$.
For necessity take the highest homogeneous parts $h_i$ of
degree $m$. Write $\lambda=tz$, $\mu=\mathrm i\theta tz$
with $|z|=1$ and $\theta$ real. For $0\le j\le m$, take degree
$m-j$ in the translation variables and Fourier frequency $j$ in
$z$. Lower parts cannot occur and all $j$ choices have positive
frequency. Hence
\[
  (\partial_X+\mathrm i\theta\partial_V)^j
                         \sum_i p_i^j h_i(X,V)=0 .
\]
Taking coefficients of $\theta$ gives all derivatives of order
$j$ in $X,V$, with their conjugates held fixed. This proves the
nonnegative range of \eqref{eq:planelm} for the top parts.
Negative frequencies give the rest by differentiating in the
barred variables. The real and imaginary parts give independent
polynomial variables after complexification. Subtract these
parts, which already give an identity, and descend. A run of
$k$ consecutive exponents has invertible evaluation matrix by
Vandermonde. Thus each surviving degree is at most $k-2$.
As $W_{\eps,c}(B)$ acts by complex multiplication, take
$\mathcal J_\eps=I$. The converse also follows from the
lowest-degree argument below. This proof keeps the orientation
and the shape fixed.

\subsection{Two ideals of quadratic forms}

Now assume $n\ge2p+1$ and work over $\C$ with the bilinear
transpose. Write
\[
 G(u)=u^\top u,\qquad S(u,v)=\operatorname{sym}(u^\top v),
 \qquad \operatorname{sym}(M)=(M+M^\top)/2 .
\]
Here $u,v$ have size $n$ by $p$. Use the ideals
\[
 \mathfrak a=(G_{ab})_{a\le b}\subset\C[u],\qquad
 \mathfrak b=(G_{ab},S_{ab})_{a\le b}\subset\C[u,v].
\]
\begin{lemma}\label{lem:nulltwo}
Each ideal is radical. For membership it suffices to test
vanishing at its zeros with $\rank u=p$.
\end{lemma}
\begin{proof}
For $\rank u=r$ the dimension of the first locus is
$a_r=nr-r(r+1)/2+r(p-r)$. Indeed choose $r$ independent
columns. The isotropy equations on them have surjective
differential by using dual columns, and the remaining columns
are arbitrary linear combinations. Such frames exist over
$\C$ since $n\ge2r$. After a common change of columns, $u$ has
its last $p-r$ columns zero. The map $v\mapsto S(u,v)$ then
has rank $rp-r(r-1)/2$, so the second locus in this stratum
has dimension
\[
                 b_r=np+r(n-r-1).
\]
The increments $n+p-3r+1$ and $n-2r$ are positive up to $p$.
At $p$ both dimensions are the ambient dimension less the
number of displayed equations. By the height theorem every
component has at least this dimension, so the full-rank locus
meets each component densely. At closed points the local rings
of the ambient polynomial ring are Cohen--Macaulay and the
codimensions just computed give regular sequences
\cite[Tag 02JN]{Stacks}. Thus the quotients are Cohen--Macaulay.
At full rank the equations have surjective differential
(for the second group vary $v$ after $u$), giving generic
reducedness. Conditions $(R_0)$ and $(S_1)$ now give reducedness
\cite[Tag 031R]{Stacks}. Apply the Nullstellensatz.
\end{proof}

We use the Fischer inner product in which monomials are
orthogonal with squared norm the product of the factorials of
their exponents. In particular, multiplication by a coordinate
has adjoint differentiation. Centre the $P_i$ so that
$P_i^\top P_i=C$ independently of $i$, and for this calculation
use the padded matrices. The next observation removes an
isotropy constraint on the domain of a rotation.

\begin{lemma}\label{lem:sharpdomain}
Let $A$ have size $p$ by $n$ and $K_0$ size $p$ by $p$.
If the polynomial formed from polynomials $h_i$ by
\[
              H(K_0,A)=\sum_i h_i(K_0+AP_i)
\]
vanishes for all $K_0$ and all rank $p$ matrices $A$ with
$AA^\top=0$, it vanishes identically.
\end{lemma}
\begin{proof}
Each homogeneous part $H_j$ in $A$ vanishes there separately and
belongs to the ideal of $AA^\top$ by Lemma~\ref{lem:nulltwo}.
For every $a,b$ the chain rule gives
\[
 \sum_{\nu=1}^n\partial_{A_{a\nu}}\partial_{A_{b\nu}}H_j
     =\sum_{\alpha,\beta=1}^p C_{\alpha\beta}
          \partial_{(K_0)_{a\alpha}}\partial_{(K_0)_{b\beta}}H_{j-2},
\]
where negative parts vanish. Induct upwards. The right side
is zero, so $H_j$ is orthogonal in $A$ to the same ideal by
adjointness. Hence $H_j=0$. This argument uses all $n$ columns
of $A$ even when some rows of every $P_i$ are zero.
\end{proof}

\subsection{Testing the top degree on both sides of a rotation}

For brevity write $Z'$ as $Z$ within this subsection. Let
$\mathcal H$ be the Fischer orthogonal complement of $\mathfrak b$
in the variables $Y,Z$, degree by degree. Fix a linear choice
of expansion
\begin{equation}\label{eq:sharpdecomp}
 \copyeq{q(Y,Z)=sum_l f_l(Y,Z,G(Y),S(Y,Z)), f_l(Y,Z,G,S)=sum_(mu,nu) G^mu S^nu h_(l,mu,nu)(Y,Z), h_(l,mu,nu) in H}{
 \begin{aligned}
 q(Y,Z)&=\sum_l f_l(Y,Z,G(Y),S(Y,Z)),\\
 f_l(Y,Z,G,S)&=\sum_{\mu,\nu}G^\mu S^\nu h_{l,\mu,\nu}(Y,Z),
                 \qquad h_{l,\mu,\nu}\in\mathcal H .
 \end{aligned}}
\end{equation}
Here $f_l$ is homogeneous of ordinary degree $l$ counting each
formal entry of $G,S$ once. Preserve also the original bidegrees
by assigning $(2,0)$ and $(1,1)$ to $G,S$. To do this project
onto $\mathcal H$ in each bidegree and split the remainder linearly
as a sum of multiples of the displayed generators of $\mathfrak b$.
Recurse on the coefficients, whose degree has decreased by two.
All choices can be made over $\R$. Simultaneous right substitution
$(Y,Z)\mapsto(YL,ZL)$ preserves $\mathcal H$ even for singular $L$.
Indeed its Fischer adjoint uses $L^*$, as one sees on symmetric
tensor powers, and preserves the ideal.

Put $\widehat P_i=(I_p,P_i^\top)^\top$ with $p+n$ rows. We show
that \eqref{eq:sharp0} implies, for each $l$ separately,
\begin{equation}\label{eq:sharptests}
 \copyeq{sum_i f_(i,l)(T Phat_i,T' Phat_i,sym(M Phat_i),sym(N Phat_i))=0}{
 \sum_i f_{i,l}\big(T\widehat P_i,T'\widehat P_i,
       \operatorname{sym}(M\widehat P_i),
       \operatorname{sym}(N\widehat P_i)\big)=0}
\end{equation}
for arbitrary $T,T',M,N$ having $p+n$ columns and respectively
$n,n,p,p$ rows. Conversely, \eqref{eq:sharptests} immediately
implies the tangent identity. Indeed
$G(X+w_i)=X^\top X+t^2 C+2\operatorname{sym}(X^\top w_i)$
and $S(X+w_i,V+Bw_i)$ has no quadratic term in $w_i$.
A common translation or nonzero rescaling of all $P_i$ acts
by an invertible left multiplication on the $\widehat P_i$.
We may therefore absorb the one initial scale into the centred
configuration and use $t=1$.

Take the largest $l$. The identity holds also on $\SO(n,\C)$.
To see this, write a rotation as an even product of reflections
in nonisotropic vectors and clear denominators. The resulting
polynomial identity for real vectors extends over $\C$.
These reflections generate the complex orthogonal group since
for two unit vectors their sum or difference is nonisotropic.
One or two reflections can thus align the first columns, and
one continues on the nondegenerate complement.
Choose complex matrices $u,v,A$ as above with
\[
 \rank u=\rank A=p,\qquad G(u)=S(u,v)=AA^\top=0 .
\]
There is a skew matrix $B$ with $Bu=v$. On the span of the
columns of $u$ the consistency condition for extending the
prescribed pairings to an alternating bilinear form is exactly
$S(u,v)=0$. For each of $u$ and $A^\top$ adjoin an isotropic
dual frame. For example, given $u^\top z=I$, replace $z$ by
$z-uz^\top z/2$. Map the dual of $A^\top$ to $\lambda u$
and $A^\top$ to $\lambda^{-1}$ times the dual of $u$. A fixed
isometry of the remaining complements can have its determinant
sign chosen since $n-2p\ge1$. This gives
\[
 R(\lambda)=\lambda uA+R_0+\lambda^{-1}R_{-1}\in\SO(n,\C),
                    \qquad u^\top R_0=0.
\]
Take $X=X_0+\lambda uK_0$, $V=V_0+\lambda vK_0$, and
$L_i=K_0+AP_i$. The coefficients of $\lambda$ in position and
velocity are $uL_i,vL_i$. The quadratic powers of $\lambda$ in
their $G,S$ vanish. The linear powers have coefficients
\[
 \operatorname{sym}(2X_0^\top u L_i),\qquad
 \operatorname{sym}\big((X_0^\top v+V_0^\top u)L_i\big).
\]
The $R_0$ terms in $G$ vanish by orthogonality and those in $S$
cancel by skew symmetry. Since $u$ has full column rank, the
two left multipliers can be chosen independently by varying
$X_0,V_0$. The coefficient of $\lambda^l$ gives
\begin{equation}\label{eq:sharpcompressed}
 \copyeq{sum_i f_(i,l)(u L_i,v L_i,sym(M_0 L_i),sym(N_0 L_i))=0}{
 \sum_i f_{i,l}\big(uL_i,vL_i,\operatorname{sym}(M_0L_i),
                       \operatorname{sym}(N_0L_i)\big)=0}
\end{equation}
for all $p$ by $p$ matrices $M_0,N_0$.

First fix $u,v,M_0,N_0$. Lemma~\ref{lem:sharpdomain} removes
both restrictions on $A$. Next fix $A,K_0,M_0,N_0$. In $u,v$
the left side belongs to $\mathcal H$ by simultaneous right
substitution. It belongs to $\mathfrak b$ by Lemma~\ref{lem:nulltwo},
hence vanishes for unrestricted $u,v$.

Finally restrict the rows of all four test matrices in
\eqref{eq:sharptests} to a common real subspace of dimension
at most $p$. They then factor on the right through the same
matrix $(K_0,A)$, so \eqref{eq:sharpcompressed} gives zero.
For any such subspace, orthogonally projecting all rows onto
it induces an orthogonal projection on polynomials in their
entries for the Fischer product. In particular take the column
space of $\widehat P_i$. This projection fixes the $i$th
summand. Thus the sum is orthogonal to every summand, and is
zero. This proves \eqref{eq:sharptests} in top degree. Its
converse for that degree permits subtraction and descent:
remove the largest $l$ from the originally chosen expansion,
without making any new choice of representatives.

The column spaces of any two $\widehat P_i$ have zero
intersection by the rank hypothesis. For each $j\ne i$ take a
difference of \eqref{eq:sharptests} in the test matrices, choosing
increments that vanish on $\widehat P_j$ and induce any desired
increments of all four arguments at $i$. Taking these $k-1$
differences shows that $f_{i,l}$ has degree at most $k-2$,
by taking directional derivatives. On substitution its degree
is at most $2(k-2)$.

\subsection{Returning to a finite displacement}

\begin{proof}[Completion of Proposition~\ref{prop:sharpalgebra}]
For $n\ge2p+1$ define $\mathcal J_\eps$ in
\eqref{eq:sharpdecomp} by replacing $S(Y,Z')$ by
\begin{equation}\label{eq:sharpsecant}
 \copyeq{S(Y,Z') + (e/2) G(Z') = (G(Y+e Z')-G(Y))/(2e)}{
 S(Y,Z')+\tfrac{\eps}{2}G(Z')
          =\frac{G(Y+\eps Z')-G(Y)}{2\eps}\quad(\eps\ne0).}
\end{equation}
The operator minus the identity raises the $Z'$-degree and
preserves total degree, so inversion is a finite triangular
operation on bounded degree spaces. At the two endpoints of the
displacement, $G$ is a constant plus the symmetric part of a
linear expression in $P_i$. This also holds for the quotient
in \eqref{eq:sharpsecant}. Both positions and displacements
are linear expressions in $\widehat P_i$. Hence
\eqref{eq:sharptests} gives \eqref{eq:sharpe}, including $\eps=0$
by continuity.

For the converse in both cases let $g_i=\mathcal J_\eps q_i$
satisfy the finite identity at $c=0$. Replace $(V,B)$ by
$(\lambda V,\lambda B)$. At the least $Z'$-degree $m$ present,
the coefficient of $\lambda^m$ gives \eqref{eq:sharp0} for
the degree-$m$ parts $g_{i,m}$. Subtract $\mathcal J_\eps g_{i,m}$
from $g_i$ at every vertex. The minimum degree increases and
total degrees stay bounded. Thus $\mathcal J_\eps^{-1}g_i$
satisfy \eqref{eq:sharp0}, as asserted.
\end{proof}

At $n=2p$ the dimension count gives $b_{p-1}=b_p$.
The proof using the two ideals therefore gives no conclusion
at that boundary. The circle calculation bypasses it for $p=1$.

\section{Two-point operators, three small factors and boxes}\label{sec:sharpest}

We collect estimates independent of the induction hypothesis.
All uniformity in $t$ below is on a compact positive interval.
The only rotation group needed is $K$.

\subsection{Two independent frames}

For a difference $A=P_i-P_a$, $a\ne i$, let $\mu$ be the law of
$tRA$. This is the law of $tF(A^\top A)^{1/2}$ for a uniform
$p$-frame $F$, since $p<n$. The tangent space of the orbit at
$E=tRA$ consists of $BE$, $B\in\mathfrak s$. Its normal space is
\begin{equation}\label{eq:sharpnormal}
 \copyeq{ES with S^T=S}{
 \{ES:S^\top=S\}.}
\end{equation}
Indeed orthogonality of $Y$ to the tangent space says that
$YE^\top$ is symmetric. Thus $\operatorname{im}Y\subseteq
\operatorname{im}E$ and a left inverse of $E$ gives the assertion.
Two independent frames have disjoint column spaces almost surely
in the sense of zero intersection, since $n\ge2p$. This follows
by starting with two independent Gaussian matrices and taking
frames. Thus the difference map on the two orbits has surjective
differential almost everywhere. Submersion charts give an
$L^1$ density $w$ of $\mu*\check\mu$, where the check denotes
reflection. This remains true for two different full rank
differences. These densities are compact in $L^1$ as $t$ varies,
by continuity of dilation. The same holds on periodization to
a fixed torus. In what follows, with density relative to the
corresponding reference measure, write
\[
            \eta(H)=\sup_w\int_{\{w>H\}}w\ \longrightarrow0.
\]
In particular $|\widehat\mu|^2=\widehat w$ tends to zero uniformly
at high frequencies on any fixed torus. At finitely many frequencies
the estimate $\|\widehat f\|_\infty\le\|f\|_{U^2}$ applies. Parseval
therefore proves \eqref{eq:sharpU} for pairs with $b=2$, and
the same separation into low and high frequencies proves
\eqref{eq:sharpmu} for pairs.

Here is a form of compactness we will need. On bounded sets or
on the fixed torus consider any operator
\[
          Sg(y)=\int_K W(y,R)g(y+tRA)\dd R,\qquad |W|\le C .
\]
One may add probability fibres to the two vertices, integrating
the input fibre against its own probability, with $W$ depending
on both fibre variables. The kernel of $SS^*$ is bounded in
modulus by $C^2w(y-y')$ relative to the base measure and the
fibre probabilities, by Fubini and domination. For a fixed
bound on the volume, truncating to $w\le H$ gives a uniform
Hilbert--Schmidt bound. The remainder has operator norm
$\le C^2\eta(H)$ by the Schur test. Hence $S$ is compact and
the number of its singular values above any fixed positive
threshold is uniformly bounded. Also, for $0\le e\le1$ on its
output space,
\begin{equation}\label{eq:sharpSS}
 \copyeq{norm(sqrt(e) S)_(2 to 2)^2 <= C^2 (H norm(e)_1 + eta(H))}{
 \|\sqrt e\,S\|_{2\to2}^2
               \le C^2\big(H\|e\|_1+\eta(H)\big).}
\end{equation}
Indeed apply the same split with the multipliers on both sides
of $SS^*$. Fixed finite matrix coefficients cost only a constant.
No common approximating range for a sequence of weights is asserted.

\begin{lemma}\label{lem:small3}
If $k\ge3$, $|g_i|\le2$ and $e=\sum_i\|g_i\|_2^2$, then
$|T_t(\mathbf g)|\le e\,\omega_3(e)$ with $\omega_3(e)\to0$
as $e\downarrow0$, uniformly in $t$.
\end{lemma}
\begin{proof}
Set $a_i=|g_i|^{3/2}$. Then $\|a_i\|_1\le e^{3/4}$,
$\|a_i\|_2^2\le2e$. The density split gives
$\|\mu*a_i\|_2^2\le He^{3/2}+2e\eta(H)$.
Thus $\E a_i(y_i)a_j(y_j)\le
\sqrt{2}\,e(He^{1/2}+2\eta(H))^{1/2}$ for $i\ne j$.
For three vertices multiply the three pair products and take
the cube root. H\"older gives the assertion by first taking
$e\downarrow0$ and then $H\to\infty$. Other vertices cost at
most $2^{k-3}$.
\end{proof}

\subsection{A direct concatenation estimate}

For a list of probability measures $\mathbf D$ on a torus
write $\cB(\mathbf D;f)$ for the box power in \eqref{eq:box}.
Thus each increment has law $D*\check D$. We give a direct
argument for the existence of a finite order, to specify what
is required of concatenation in the dimension under consideration.
It is the probability-space form of the argument of Kravitz,
Kuca and Leng~\cite[Lemma 6.1]{KKL}.

\begin{lemma}\label{lem:sharpconcat}
Let $\alpha,\beta$ be independent copies of a random index,
$H_\alpha$ one direction and $\mathbf D_\alpha$ a list of $r$
others. For $|f|\le1$,
\begin{equation}\label{eq:sharpKKL}
 \copyeq{(E_alpha B(H_alpha,D_alpha;f))^(2^(2r+1)) <= E_(alpha,beta) B(D_alpha,D_beta,H_alpha * check(H_beta);f)}{
 \left(\E_\alpha\cB(H_\alpha,\mathbf D_\alpha;f)\right)^{2^{2r+1}}
 \le \E_{\alpha,\beta}
    \cB(\mathbf D_\alpha,\mathbf D_\beta,H_\alpha*\check H_\beta;f).}
\end{equation}
\end{lemma}
\begin{proof}
In the average on the left pull out $f(x)$ at the origin
and use Cauchy--Schwarz in $x$. This introduces $\beta$ and
independent duplicate increments. Fix the two indices and the
increments $h,h'$ belonging to $H_\alpha,H_\beta$. We have a
$2r$-dimensional cube average with initial function
$\overline{f(x+h)}f(x+h')$. Its two coordinate faces carry
the other factors from the respective $r$-cubes, all bounded
by one, with the remaining vertices filled by ones. Its modulus
is at most the box norm of the initial function for
$(\mathbf D_\alpha,\mathbf D_\beta)$. Indeed write each
increment as a difference of two samples and translate $x$
by the sum of the first samples with the appropriate sign.
Every other vertex misses a first sample. Apply successive
Cauchy--Schwarz as for \eqref{eq:boxbound}. Raise to $2^{2r}$
using Jensen, translate by $h$ and integrate. The law of $h'-h$
is the difference law of $H_\alpha*\check H_\beta$, proving
\eqref{eq:sharpKKL}. For $r=0$ simply average the initial
function after the first Cauchy--Schwarz.
\end{proof}

Let $m=k-1\ge2$. For a fixed $i$ use $m$ directions, one for each
$a\ne i$, given by the laws
\begin{equation}\label{eq:sharpboxes}
 \copyeq{h R(P_i-P_a) or B R(P_i-P_a)}{
 h R(P_i-P_a)\qquad\text{or}\qquad B R(P_i-P_a)}
\end{equation}
for the same $R$, with $h$ uniform on a nontrivial interval
or $B$ uniform on an open coordinate box in $\mathfrak s$.
Use one of these two types for the entire list. The boxes are
fixed and bounded. A common extra positive factor ranging in
a compact interval is allowed.

\begin{corollary}\label{cor:sharpboxes}
For some finite $b=b(k,D)$, the mean over $R$ of either box
power tends to zero if $\|f\|_{U^b}\to0$, uniformly over the
allowed factors. More precisely, put $J(m)=\binom{2^m}{2}$.
For the first type one may take $\lceil\log_2 D\rceil$ iterations
of $J$ starting at $m$, and for the second just one iteration.
\end{corollary}
\begin{proof}
We spell out the iteration since the $m$ directions within a
list are dependent. Start with one index carrying $m$ directions.
Split it into two independent indices by
\eqref{eq:sharpKKL}. The first direction now joins the two
indices, and each carries its own remaining $m-1$ directions.
Split each index in turn using one of its unprocessed directions.
All other directions involving that index, including those
joining it to an earlier index, are copied to both children.
Directions not involving that index can be held fixed by
conditioning on the other indices and taking their increments
first. Apply the lemma to the corresponding iterated difference
of $f$ and use Jensen to average back. Thus every split bounds
a fixed power of the earlier mean by the later mean.

After $m$ generations there are $2^m$ independent indices and
one joined direction per pair, arising at their first separation.
Each joins a direction from each of the two original-type lists
by convolution with reflection. Regard this entire array as
a new list and repeat. After $l$ iterations every direction is
a signed sum of directions from $2^l$ independent rotations,
with independent box parameters. Different directions in that
array can share rotations.

For the first type the law of $RA$ for any one of our differences
spans $\mathcal X$. Indeed, for frames, reversing a single column
and subtracting isolates that column, and the right factor is
invertible. By connectedness and analyticity a sample lies in
any fixed proper subspace with probability zero. Thus $D$
independent rotations suffice for full rank. For the second
type two suffice, by \eqref{eq:sharpnormal}. This holds for
every terminal direction simultaneously, since there are only
finitely many. Conditional on these rotations each terminal
direction has bounded density on the torus, uniformly over
the extra factor. Use $D$ independent parameter columns, fix
the remaining ones, and periodize on bounded support.
The bound is allowed to depend on the rotations. As in
\eqref{eq:squarebound}, replace the difference laws one at
a time by a multiple of Haar. The terminal mean tends to zero
by bounded convergence, without integrating the reciprocal of
a determinant. This proves the result.
\end{proof}

The sharper orders $m^{2^{\lceil\log_2 D\rceil}}$ and $m^2$
also follow by \eqref{eq:tz} and the same rank argument.
Only finiteness will be used in what follows.

\subsection{Straight changes of the scale}

Fix a smooth probability density $\psi$ supported in $[-1,1]$.
For $t$ ranging in a compact positive interval and $s>0$ small set
\begin{equation}\label{eq:sharpsmooth}
 \copyeq{G(s)=integral_R T_(t(1+su))(f) psi(u) du, G(0)=T_t(f)}{
 G(s)=\int_\R T_{t(1+su)}(\mathbf f)\psi(u)\dd u,\qquad G(0)=T_t(\mathbf f).}
\end{equation}
Use any $0<\tau<1$. For every $a\ne i$ take an independent
$h_a$ uniform on $[-\tau,\tau]$ and sum the changes
\[
       (X,u)\longmapsto(X-ts h_a R P_a,u+h_a).
\]
The averaged integral changes by $O_{k,\psi}(\tau)$ by the
$L^1$ translation bound on $\psi$. The factor at $a$ misses
$h_a$ exactly. For fixed $X,u,R$ use box Cauchy--Schwarz
and then Jensen as in \eqref{eq:boxbound}. After translation
of $X$ this yields
\begin{equation}\label{eq:straightbound}
 \copyeq{abs(G(s)) <= O_(k,psi)(tau)+(E_R B((law_(h_a)(ts h_a R(P_i-P_a)))_(a!=i);f_i))^(1/2^m)}{
 |G(s)|\le O_{k,\psi}(\tau)+
   \left(\E_R\cB\big((\mathrm{law}_{h_a}
           (ts h_a R(P_i-P_a)))_{a\ne i};f_i\big)\right)^{1/2^m}.}
\end{equation}
At any fixed $s>0$ the second term tends to zero with
$\|f_i\|_{U^b}$ by Corollary~\ref{cor:sharpboxes}.
The next section treats $s$ tending to zero.

\section{Reduction to a local comparison}\label{sec:sharpreduce}

Fix $k\ge3$ and assume \eqref{eq:sharpU} for the proper sublists
as in Section~\ref{sec:sharpstart}. We allow $t_j\to t>0$.
The local structure needed here is on ordinary translation
cubes. It imposes no bound on the frequencies inside them.

\subsection{Nested spaces}

Let $\ell_j=L2^{-l_j}\to0$ and tile the fundamental cube of
$Z$ by cubes $Q$ of side $\ell_j$. A sequence is structured on
these cubes if on each $Q$, with lower corner $x_Q$, it is of
the form
\begin{equation}\label{eq:sharplocal}
 \copyeq{v_j(x_Q+ell_j u)=J_(j,Q)(u,exp(T_(j,Q) u) Gamma_(j,Q)), 0<=u_l<1}{
 v_j(x_Q+\ell_j u)=
 J_{j,Q}\big(u,\exp(T_{j,Q}u)\Gamma_{j,Q}\big),
                           \qquad u\in[0,1)^D .}
\end{equation}
The filtered nilmanifolds are from a finite list as in
Section~\ref{sec:nil}. The outer functions are uniformly bounded
and equicontinuous on each closed cube times the corresponding
target. The maps $T_{j,Q}$ are linear with commuting image, with
no size or period requirement. The list and moduli may depend
on the sequence.

Use a nonprincipal ultrafilter $\cU$ and the Hilbert ultraproduct
of the $L^2(Z)$, identifying sequences whose difference tends
to zero in norm along $\cU$. Write $\cA_\ell$ for the closed
linear span of \eqref{eq:sharplocal} and $\Pi_\ell$ for orthogonal
projection onto it. Products, sums, conjugation and bounded
continuous compositions are allowed, using product targets.
Consequently for $|f_j|\le1$, $\Pi_\ell f$ has approximants
in \eqref{eq:sharplocal} bounded by one. Indeed project the
approximants onto the closed unit disc. Their distances to $f$
do not increase, so orthogonality gives the same limiting
projection. Such a limit has a representative bounded by one,
by taking the $h$th approximant on successive differences of
decreasing ultrafilter sets on which the first $h$ approximants
satisfy their pairwise distance bounds up to $1/h$, also imposing
$j\ge h$. The ultralimits of our averages extend to these
bounded classes by the Haar marginals and telescoping.

For nested dyadic sides $\ell_j\le r_j$ one has
$\cA_r\subseteq\cA_\ell$. Restrict to a smaller cube by writing
the old argument as $u_0+\rho u$, $0<\rho\le1$. Write
$\exp(Tu_0)=a\gamma$ with $a$ in a fixed compact set and
$\gamma\in\Gamma$. Then
\[
 \exp(T(u_0+\rho u))\Gamma
       =a\exp(\Ad_\gamma(\rho Tu))\Gamma .
\]
This preserves all requirements, since only $a$ enters the
outer translation. The same argument works with any bounded
$\rho$ for a single restricted formula.

\begin{lemma}\label{lem:sharplocalU}
Suppose a uniformly bounded sequence $f$ is orthogonal to
$\cA_\ell$. Let $H$ be any fixed positive power of two with
$H\ge1$. Use $F_{j,z}(u)=f_j(z+\ell_j u)$ on $[0,H)^D$,
periodized to $Z_H=\mathcal X/H\Z^D$. For every fixed $b\ge2$,
\begin{equation}\label{eq:sharpUtile}
 \copyeq{lim_U E_(z in Z) norm(F_(j,z))_(U^b(Z_H)) =0}{
 \lim_{\cU}\E_{z\in Z}\|F_{j,z}\|_{U^b(Z_H)}=0 .}
\end{equation}
For independent $h_a$ distributed as differences of two
uniform samples from a cube of side $\tau\ell_j$, with fixed
$\tau>0$, and $m\ge1$,
\begin{equation}\label{eq:sharpUdiff}
 \copyeq{lim_U E_(h_1,...,h_m) norm(Delta_(h_1)...Delta_(h_m) f_j)_(U^b(Z))^(2^b) =0, Delta_h f(x)=f(x) conjugate(f(x+h))}{
 \lim_{\cU}\E_{h_1,\ldots,h_m}
    \|\Delta_{h_1}\cdots\Delta_{h_m}f_j\|_{U^b(Z)}^{2^b}=0 ,
       \qquad\Delta_h f(x)=f(x)\overline{f(x+h)} .}
\end{equation}
\end{lemma}
\begin{proof}
Normalize the bound to one. If \eqref{eq:sharpUtile} fails,
the correlation assertion in the proof of Lemma~\ref{lem:inverse}
gives, on a proportion bounded below of origins, tests on $Z_H$
with uniformly positive real correlation. The choices are
measurable as after that lemma. Use zero elsewhere. A random
common offset of a grid of side $H\ell_j$ gives the average
over $z$, so choose one offset retaining positive correlation.
The tiled test belongs to $\cA_\ell$. Each small cube meets
at most $2^D$ translated tiles up to null sets. Restrict their
formulas as above and approximate the resulting rectangular
cutoffs by continuous functions of the local coordinate,
with uniform $L^2$ error tending to zero since the boundary
strips have uniformly small volume. This contradicts
orthogonality.

For any fixed $q\ge2$ the ultralimit of the average over
$x,h_1,\ldots,h_q$ of $\Delta_{h_1}\cdots\Delta_{h_q}f_j(x)$
is zero. To see this write $x=z+\ell_j u$ with $u$ uniform
in $[0,H)^D$ and $z$ Haar. Working on $Z_H$ introduces only
$O_{q,D,\tau}(1/H)$ wraparound error. At fixed $H$ the
difference laws have bounded density on $Z_H$. Use the
one-direction comparison of Section~\ref{sec:boxes} and
\eqref{eq:sharpUtile}, then send $H$ to infinity.
Finally replace each of the $b$ Haar directions on the left
of \eqref{eq:sharpUdiff} by a local direction. This can only
increase the average, since with the other differences fixed
it replaces $|\E_x g(x)|^2$ by
$\E_x|\E_v g(x+v)|^2$ for the corresponding difference product
$g$ and a uniform local sample $v$. Take $q=m+b$.
\end{proof}

Write $\mathcal T(\mathbf f)=\lim_\cU T_{t_j}(\mathbf f_j)$
and $\mathcal G(s)=\lim_\cU G_j(s_j)$ for \eqref{eq:sharpsmooth}
with $s_j>0$ tending to zero. In the next two lemmas use
$\ell_j$ obtained by rounding $s_j$ down to the nearest dyadic
side of $Z$. Thus $1\le s_j/\ell_j<2$ eventually.

\begin{lemma}\label{lem:sharpmix}
For uniformly bounded inputs the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item If one input is in $\cA_\ell^\perp$, then
       $\mathcal G(s)=0$.
 \item If one input is in $\cA_\ell^\perp$ and a different one
       is in $\cA_\ell$, then $\mathcal T(\mathbf f)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) apply \eqref{eq:straightbound} at the orthogonal input.
Localize the box power exactly as for \eqref{eq:sharpUtile},
with wraparound error $O(1/H)$ on $Z_H$. In local units the
directions now have common factor $t_j s_j/\ell_j$ in a compact
positive interval. At fixed $H,\tau$,
Corollary~\ref{cor:sharpboxes} and \eqref{eq:sharpUtile} show
that the localized average tends to zero. Here and below a
sequential vanishing assertion for all inputs gives the
uniform small-norm implication, by contradiction, so it applies
also after Markov's inequality and along $\cU$. Send $H$ to
infinity and then $\tau$ to zero.

For (ii) translate the structured vertex to $P_a=0$, and
approximate its input by \eqref{eq:sharplocal}. Denote the
product of the other inputs at $x+t_jRP_i$ by $A_R(x)$.
Choose $m\ge2$ greater than all filtration degrees in that
approximation. On a local $m$-cube with every vertex in a
single tile the initial structured value can be approximated
to any fixed accuracy by a bounded finite sum of products of
tests at the other vertices. Indeed, as in
Lemma~\ref{lem:testing}, the other vertices determine the first
one continuously on the compact set of joint cubes. Use
Stone--Weierstrass and a finite net for the outer functions.
The tests can be chosen tile by tile and stitched together,
with uniform bounds and a common number of terms.

Take independent increments $u_l$ uniform in a cube of side
$\tau\ell_j$ about zero. Failure of the single-tile condition
costs $O_{m,D}(\tau)$ times the fixed approximation bounds.
It remains to estimate terms
\[
  \E_{R,x,u} A_R(x)\prod_{\omega\ne0}g_{\omega,j}(x+\omega\cdot u).
\]
After $y=x+\sum_l u_l$ every displayed $g_{\omega,j}$ misses
some $u_l$. By box Cauchy--Schwarz and Jensen the $2^m$th
power of the modulus is bounded by a fixed multiple of
\[
         \E_{R,x,h}\Delta_{h_1}\cdots\Delta_{h_m} A_R(x)
\]
where the $h_l$ have the difference laws of
Lemma~\ref{lem:sharplocalU}. For fixed $h$ this is the
configuration average with $a$ deleted and the iterated
differences as inputs. Apply \eqref{eq:sharpUdiff} at the
orthogonal vertex and then the induction hypothesis for this
deletion. The limit is zero. The errors can be made arbitrarily
small by choosing the approximation first and $\tau$ small
depending on it.
\end{proof}

\subsection{Using the local comparison}

The principal remaining assertion is the following.
\begin{proposition}\label{prop:sharpcompare}
Under the induction hypothesis, suppose every input is of
the form \eqref{eq:sharplocal} on cubes of side $\ell_j$, where
$s_j\to0$ and $1\le s_j/\ell_j\le2$. Then
\begin{equation}\label{eq:sharpcompare}
 \copyeq{G_j(s_j)-T_(t_j)(f_j) tends to 0}{
 G_j(s_j)-T_{t_j}(\mathbf f_j)\longrightarrow0.}
\end{equation}
\end{proposition}
Sections~\ref{sec:sharpmarks}--\ref{sec:sharpfinish} prove this
proposition. We first explain how it suffices.

\begin{proof}[Proof of Proposition~\ref{prop:sharpU} from
Proposition~\ref{prop:sharpcompare}]
For arbitrary inputs, part (i) of Lemma~\ref{lem:sharpmix}
lets us replace them all in $\mathcal G(s)$ by their projections.
Use bounded approximants, \eqref{eq:sharpcompare} and the common
Haar marginals to obtain
\begin{equation}\label{eq:sharpproj}
 \copyeq{G(s)=T(Pi_ell f_1,...,Pi_ell f_k)}{
        \mathcal G(s)=\mathcal T(\Pi_\ell f_1,\ldots,\Pi_\ell f_k).}
\end{equation}
This argument only uses comparison on the projected inputs.

We claim that \eqref{eq:sharpcompare} now holds for all inputs.
Otherwise pass to a subsequence and fix a real linear functional
$\lambda$ of norm one on $\C$ and $\gamma>0$ with
$\lambda(G_j(s_j)-G_j(0))\ge\gamma$. For each $j$ the map
$u\mapsto G_j(u)$ is continuous, by $L^1$ translation continuity
for those particular inputs. Start at $0<s_{0,j}<s_j$ where
$|G_j(s_{0,j})-G_j(0)|\le\gamma/4$. For any fixed positive
integer $M$ take successive first crossings
\[
 s_{0,j}<s_{1,j}<\cdots<s_{M,j}\le s_j,\qquad
 \lambda\big(G_j(s_{h,j})-G_j(s_{h-1,j})\big)=\gamma/(2M).
\]
Denote the associated projections by $\Pi_h$, with decreasing
ranges, and set $D_h=\Pi_{h-1}-\Pi_h$. Subtract two instances
of \eqref{eq:sharpproj}. In the expansion of $\Pi_{h-1}$
as $\Pi_h+D_h$, every mixed term vanishes by
Lemma~\ref{lem:sharpmix}(ii) at the coarser side. Thus
\begin{equation}\label{eq:sharpbands}
 \copyeq{gamma/(2M)<=abs(T(D_h f_1,...,D_h f_k)), sum_h sum_i norm(D_h f_i)_2^2<=k}{
 \frac{\gamma}{2M}\le
       |\mathcal T(D_h f_1,\ldots,D_h f_k)|,\qquad
 \sum_{h=1}^M e_h\le k,\qquad e_h=\sum_i\|D_h f_i\|_2^2 .}
\end{equation}
The second inequality is orthogonality. Choose $h$ with
$e_h\le k/M$. Each input has modulus at most two, so
Lemma~\ref{lem:small3} bounds the right side of the first
inequality by $o(1/M)$ as $M\to\infty$. The bound is uniform
in the chosen layer. This is impossible.

For $t_j,t'_j\to t>0$ choose $s_j\downarrow0$ so slowly that
$|t_j-t'_j|/s_j\to0$. Both smoothed counts differ by $o(1)$
by $L^1$ continuity of the translated and dilated scale
density. This proves \eqref{eq:sharpmu} by compactness.
For \eqref{eq:sharpU} use \eqref{eq:straightbound} with $s,\tau$
fixed. Pass first to the sequence limit, then let $\tau$ tend
to zero and finally let $s$ tend to zero using
\eqref{eq:sharpmu}. This closes the induction once
Proposition~\ref{prop:sharpcompare} is established.
\end{proof}

\section{Auxiliary coordinates of smaller configurations}\label{sec:sharpmarks}

The next steps concern positions on bounded Euclidean sets.
Take $t_j\to t>0$, $w_{ij}=t_jRP_i$, $y_{ij}=X+w_{ij}$,
and write $w_i,y_i$ for the limits. Use Lebesgue measure times
Haar measure on bounded boxes in $(X,R)$. A mark $m_{ij}(y)$
is any measurable function of a single position with values
in a fixed compact metric space. Different vertices may have
different marks. Finite labels and bounded vectors can be
included. We also allow vectors bounded in $L^2$ by embedding
them by $z\mapsto z/(1+|z|)$ in the closed ball. In that case
there is no limiting mass on the added boundary.

\begin{lemma}[Laws of marked positions]\label{lem:sharpmarks}
Under the induction hypothesis, after passage to a subsequence
one can adjoin countably many coordinates at each vertex with
the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At a finite level $l$ the auxiliary variables $u_i$ have
joint law the invariant probability on
$\overline H_l=H_l/(H_l\cap\Gamma_l^k)$ independently of $(X,R)$.
Here $G_l/\Gamma_l$ is a product nilmanifold and
\[
             \diag K_l\le H_l\le K_l^k,\qquad K_l\le G_l ,
\]
with connected rational groups. Each pair of auxiliary variables
has product law on $\overline K_l^2$. Forgetting coordinates
induces surjections on the groups and on their compact quotients.
In each projection to a sublist the same assertions hold with
the image of $H_l$. Write $u$ for the inverse-limit variables.
\item At any fixed level the variables in \textup{(i)} are
limits of single-position functions $u_{l,j}(y_{ij})$, the
same functions at all vertices. Their tuples belong
\emph{exactly} to $\overline H_l$ at every $(X,R)$ before
passing to the limit.
\item Write $\mu_i(y_i,u_i;\dd m_i)$ for the conditional
distribution of the mark in the one-position limit with
Lebesgue base measure. On every proper sublist $A$ the
unrestricted limiting law, retaining only the auxiliary
variables and marks at $A$, is
\begin{equation}\label{eq:sharpmark}
 \copyeq{dX dR dm_(Hbar_A)(u_A) product_(i in A) mu_i(y_i,u_i;dm_i)}{
 \dd X\dd R\,\dd m_{\overline H_A}(u_A)
                \prod_{i\in A}\mu_i(y_i,u_i;\dd m_i),}
\end{equation}
where the third factor denotes the consistent limit of the
invariant probabilities for that sublist.
\end{enumerate}
Any finite list of restrictions to measurable events depending
on $j$ may be carried along as submeasures. Their limits on
each indicated projection are dominated by the corresponding
unrestricted law. Part \textup{(iii)} is not asserted for the
whole list.
\end{lemma}

\begin{proof}
Use a fixed larger cubic torus containing all positions in its
interior with room for all relative shifts. Extend the marks
measurably to this torus. Take an order $s\ge2$ at least the
orders in \eqref{eq:sharpU} for the proper sublists with two
or more members. Approximate a countable dense set of continuous
tests of the marks by Lemma~\ref{lem:inverse}, to accuracies
$1/h$ in $U^s$. Record every resulting coordinate
$\exp(T_j y)\Gamma$ at \emph{every} position. At later stages
also approximate tests on a single mark, position and any
previous finite list of coordinates. Take countable dense
families of continuous cylinder tests in the unit ball at
each vertex and schedule each selected test at every accuracy.
At any fixed stage
pass to a subsequence fixing the targets and giving uniform
limits of the outer functions. Take a diagonal subsequence
with weak limits of the one-position and joint laws, including
any specified restrictions as unnormalized measures. This is
possible by compactness for the original coordinates. Boundaries
of boxes have zero limiting position measure.

\emph{Normalization before taking the limit.}
For the product of the first $l$ coordinates, use the argument
of Proposition~\ref{prop:descent} with parameter space
$\mathcal X\times K$ and the positive scales of our fixed list.
Here is why its dimension restriction is unnecessary in this use.
For a logarithm in the space of admissible maps of
Section~\ref{sec:descent}, membership of its evaluated tuple
in a fixed Lie subalgebra at every translation and rotation
is a linear condition. Any horizontal character, extended
linearly in logarithms, gives a sum of position polynomials.
By Proposition~\ref{prop:sharpalgebra} with no displacement
variable, constancy at one scale implies constancy with the
same value at all positive scales. For admissible maps this
value is zero, by letting the scale and translation tend to
zero. Thus the map to functions modulo constants has a fixed
kernel and on a complement a uniform lower bound on compact
scale intervals, by finite dimensionality. As in
Section~\ref{sec:descent}, if a nonzero horizontal character
has bounded norm along a subsequence, remove the bounded
component in that complement by left multiplication and pass
to the real kernel. The multiplication is in the admissible
group and the remainder lies in the smaller group at every
positive scale. The descent terminates by dimension.
Lemma~\ref{lem:equi} applies on the connected parameter space
to the final remainder, including along every sequence of
scales converging to a positive limit.

In particular, omitting $l$ temporarily, we have
\[
 \exp(T_j y)=a_j(y)b_j(y),\qquad a_j\longrightarrow a
 \ \text{in coefficients},\qquad
            (b_j(X+t'RP_i))_i\in H \quad(t'>0).
\]
Let $K_l=\{g:\diag g\in H\}$. Exact membership at scale zero
by continuity gives $b_j(y)\in K_l$. The support of the
limiting Haar measure and tangent spaces at the identity give
$H\le K_l^k$ as in Proposition~\ref{prop:descent}.
This proves the one-point assertion for $u_{l,j}(y)=b_j(y)\Gamma_l$.
For a pair let $H_{ia}$ be the projection and
$A_0=\{g:(g,1)\in H_{ia}\}$. This is connected and rational by
Lemma~\ref{lem:lattices}. By the diagonal subgroup
$b_j(y)b_j(y')^{-1}\in A_0$ whenever
$y-y'=t'R(P_i-P_a)$. Such steps generate the whole additive
space, since $t'$ is arbitrary and the orbit spans $\mathcal X$.
By telescoping from $b_j(0)=1$ we get $b_j(y)\in A_0$ everywhere.
The one-point limiting support gives $K_l=A_0$ by tangent
spaces. Hence $H_{ia}=K_l^2$.

For clarity, compatibility in $l$ uses the continuous conditional
laws as in \eqref{eq:record}. Record the original auxiliary
laws at every positive rational scale on increasing boxes.
They extend continuously to zero scale in the formulas for
the limits. At $X=0$ and scale zero, their supports determine
the Lie algebras, hence the groups. Thus group projections are
onto. No equidistribution at scale zero is used. Two admissible
limiting factors $a,a'$ giving those laws differ on the right
by $a^{-1}a'$ whose tuples lie in $H$. Indeed they lie first
in $H\Gamma_l^k$ by equality of supports, and the image in
$H\backslash G_l^k$ is countable and connected, containing
the identity coset. Conversely these right factors preserve
the laws. They form a connected closed subgroup of the
finite-dimensional admissible group because logarithmic
membership is linear. Images of the choices from later stages
are nested nonempty cosets stabilizing by dimension. Choose
consistent limits from these stable images. At each fixed
level multiply $a_j$ on the right by the fixed right factor
aligning its limit. This preserves exact membership of $b_j$.
One can alternatively project the aligned choices from a
slowly increasing level, by diagonalization on each finite
initial list. The normalized coordinates and positions now
give the same limiting information as the original coordinates
and positions. The projections on the compact quotients
preserve invariant probabilities. On groups, the projected
lattice has finite index in the target lattice, since it is
discrete and the projected compact set of representatives
still covers modulo that image.

\emph{The conditional product assertion.}
First work in the original coordinates $\sigma$, prior to
normalization. For a fixed single-vertex continuous cylinder
test $F_i$ let $A_{i,h}$ be the limiting test in the auxiliary
coordinates from its approximation at accuracy $1/h$. On the
one-vertex limiting space,
\[
 A_{i,h}\ \rightharpoonup\ \E(F_i\mid y_i,\sigma_i)
                                      \qquad\text{in }L^2 .
\]
Indeed, test against any fixed continuous cylinder in position
and auxiliary coordinates. Its integral against the approximation
error is bounded by $\xi+C_\xi/h$ for each $\xi>0$.
To see this, use the cube completion argument of
Lemma~\ref{lem:testing} on the whole torus. The original
coordinates have the period condition, so no cutoff is needed.
All targets have degree at most $s-1$, and the test of the
initial vertex is uniformly approximated on joint cubes by
products of tests at the other vertices. The remaining
integrals are bounded by cube Cauchy--Schwarz using the
$U^s$ error at the initial vertex. Pass first to the
subsequence limit, then $h\to\infty$ and $\xi\downarrow0$.
Use boundedness and density. Countable dense choices of $F_i$
suffice throughout.

Consider products of these tests on a proper sublist with
a continuous compactly supported weight in $(X,R)$.
In using \eqref{eq:sharpU} the weight can be included as
follows. Anchor at $a$ in that sublist and take $z=y_{aj}$.
In the weight substitute $X=z-t_jRP_a$ and average on the
right over the subgroup fixing all columns of the remaining
differences from $P_a$. This leaves the positions unchanged.
The averaged weight is continuous in $z,t_j$ and the images
of those columns. Indeed the compact orbit is the quotient
by that fixed stabilizer. When the columns span the ambient
space the rotation itself is determined. The images are
read from differences of the positions divided by $t_j$.
With a cutoff in $z$ and a sufficiently large period no
wraparound occurs. Thus on the compact parameter range the
weight is uniformly approximable by sums of products of
single-position continuous functions and functions of the
scale. Indicators of the boxes can first be approximated in
$L^1$. Multiplication by a fixed continuous position test
preserves a vanishing $U^s$ bound, by trigonometric
approximation and modulation invariance for $s\ge2$.

Consequently the product integral can be replaced, with
limiting error tending to zero in the individual accuracies,
by the integral of the product of the $A_{i,h_i}$. Here use
\eqref{eq:sharpU} for each replacement before taking the
subsequence limit, with all other factors merely bounded.
For a singleton use the one-position law directly. Send the
$h_i$ to infinity one at a time. With the other factors
fixed, conditioning on the current position and auxiliary
variables leaves a fixed $L^2$ test, since the marginal
density is bounded. Thus the weak convergence above suffices.
Returning to the normalized coordinates proves
\eqref{eq:sharpmark}. Finally domination of finite measures
passes to weak limits by testing against nonnegative continuous
functions. A restricted measure need not itself have the
conditional product property.
\end{proof}

\section{Exact analytic pieces on sets of positive measure}\label{sec:sharppieces}

We need an exact assertion. Approximation by functions of
finitely many coordinates would leave an error in a polynomial
identity that will later be multiplied by unbounded coefficients.
Our starting point is the finite-dimensional method for equations
on triangles in~\cite[Lemmas 2.1, 2.3 and 2.4]{Triangles}.
We give the details for vector equations, rotation-dependent
coefficients and the inverse limits in Lemma~\ref{lem:sharpmarks}.

\begin{lemma}\label{lem:analyticpieces}
Use the unrestricted law \eqref{eq:sharpmark} on a proper
sublist $A$. Let $z_i$ be measurable finite-dimensional real
vectors depending on $(y_i,u_i,m_i)$, and let $D_i(R)$ be
real analytic linear maps to one fixed vector space with
$\bigcap_{R\in K}\ker D_i(R)=0$ for every $i\in A$.
On the event
\begin{equation}\label{eq:sharpfield}
 \copyeq{sum_(i in A) D_i(R) z_i=0}{
 \sum_{i\in A}D_i(R)z_i=0}
\end{equation}
almost every sample admits simultaneous representations
$z_i=F_i(y_i,u_{i,l})$ from countable lists, where $l$ is
finite and $F_i$ is real analytic on an open chart. This also
holds under any measure dominated by \eqref{eq:sharpmark}.
The lists may depend on the law and equation.
\end{lemma}

\begin{proof}
It suffices to obtain simultaneous agreement on a positive
part of each positive-measure subset of the event. Indeed
take a sequence of countable unions of such agreement sets
approaching the supremal measure. A remainder of positive
measure would allow an enlargement. All restrictions below
are made after restricting positions to bounded boxes.

\emph{Removal of the mark.}
Use the conditional law of $z_i$ given $(y_i,u_i)$. With
geometry, auxiliary variables and other vectors held fixed,
take two independent draws from that law. If both complete
the equation then $D_i(R)(z_i-z_i')=0$. The probability of
this with $z_i\ne z_i'$ is zero. Indeed, keep only the necessary
condition on the difference and integrate out the other draws. After the change
from $(X,R)$ to $(y_i,R)$, conditional on $y_i,u_i,z_i,z_i'$
the rotation measure is absolutely continuous relative to Haar.
Analyticity and the common-kernel condition give the claim.
By Fubini the conditional measure restricted to completing
values is either zero or concentrated at one point. The latter
is an atom of the law of $z_i$ conditional on $(y_i,u_i)$.
Such atoms can be enumerated measurably, by embedding the value space Borel
isomorphically into a Borel subset of the line and taking
rational quantiles. Choose one index per vertex on a positive
part. The values now depend only on $(y_i,u_i)$. Project to
geometry and the auxiliary variables. A positive restricted
measure gives a positive set where its density is positive.
We may work on that set and pull any further agreement back
to the original restriction.

\emph{Kernels and their restrictions.}
Take as reference at each vertex Lebesgue measure times
one-point auxiliary probability. We use that each pair of
auxiliary coordinates has product law independent of the
geometry. A restriction can be dominated by this pair law.
The degree at a vertex is the density of the projection of
the restricted measure relative to its reference, and is at
most one. First bound the values on a part of positive
measure. Repeatedly delete vertices of degree less than
$\kappa>0$ and all incident samples. The total loss is at
most $\kappa$ times the sum of the initial vertex volumes.
Choose $\kappa$ small. The decreasing intersection leaves a
positive event $E$ with degree at least $\kappa$ almost
everywhere on its remaining vertex sets $Y_i$.

Consider the operator $D_E$ from the direct sum of the vertex
$L^2(Y_i)$ spaces to $L^2(E)$ given by the left side of
\eqref{eq:sharpfield}. In
$D_E^*D_E=A_E+S_E$ the diagonal blocks of $A_E$ are multiplication by
\[
 \int_K D_i(R)^* D_i(R)\,\rho_i(y,u,R)\dd R,\qquad
 0\le\rho_i\le1,\qquad \int_K\rho_i(y,u,R)\dd R\ge\kappa.
\]
They are bounded below by $\lambda I$ for some $\lambda>0$.
In fact, for each unit vector $v$ the zero set of $D_i(R)v$
is null, and by compactness of the unit sphere one can choose
$\alpha>0$ so that the sublevel set $|D_i(R)v|<\alpha$
has measure less than $\kappa/2$ uniformly in $v$.
This also works for maps converging uniformly to these $D_i$.
Each off-diagonal block of $S_E$ has the form treated in
\eqref{eq:sharpSS}. To obtain its weight, condition the
restriction and the bounded coefficients on the two auxiliary
coordinates and $(X,R)$, and change $X$ to the output position.
In particular it is compact.

Thus $\mathcal N_E=\ker D_E$ is finite dimensional. The
dimension is bounded uniformly for a common degree bound,
fixed vertex boxes and the above bounds on the maps. Indeed
approximate $S_E$ within $\lambda/2$ in operator norm by an
operator of uniformly bounded rank and restrict it to the
kernel. For fixed $E$ there is an estimate
\begin{equation}\label{eq:sharpfixed}
 \copyeq{dist(g,N_E) <= C_E norm(D_E g)_2}{
 \operatorname{dist}(g,\mathcal N_E)\le C_E\|D_Eg\|_2 .}
\end{equation}
Otherwise unit vectors in the orthogonal complement with
$D_Eg\to0$ would have a convergent subsequence by
$g=-A_E^{-1}S_Eg+o_{L^2}(1)$. For varying events with the
same bounds, this last formula and \eqref{eq:sharpSS} show
that if $\|g\|\le1$, $\|D_E g\|\to0$, then
\begin{equation}\label{eq:sharpsmall}
 \copyeq{norm(sqrt(e_i) g_i)_2 =o(1) for 0<=e_i<=1 and norm(e_i)_1 tending to 0}{
 \|\sqrt{e_i}\,g_i\|_2=o(1)
        \qquad(0\le e_i\le1,\ \|e_i\|_1\to0).}
\end{equation}
Indeed take the truncation height large first. In particular
the squares of all these components are uniformly integrable.

For $F\subset E$ with a fixed positive lower degree bound on
its own vertex sets and $|E\setminus F|$ sufficiently small,
restriction is an isomorphism
$\mathcal N_E\to\mathcal N_F$. It is injective by
\eqref{eq:sharpsmall}, since each lost vertex set has measure
at most $|E\setminus F|/\kappa$. Conversely extend $g\in
\mathcal N_F$ by zero. With $e_i$ the lost degrees,
$\|D_Eg\|_2^2\le C\sum_i\|\sqrt{e_i}g_i\|_2^2=o(1)\|g\|_2^2$.
Projection to $\mathcal N_E$ is then injective by
\eqref{eq:sharpfixed}. This uses the fixed-event constant only
for $E$.

\emph{Local translations.}
Suppose a topological group acts on the left, preserving the
ambient measures, keeping $R$ fixed and intertwining the vertex
maps. Assume strong continuity on $L^2$. We use translations
on the whole position space, extending functions by zero, or
actions only on the auxiliary variables. For $a$ close to the
identity, intersect $E$ and $a^{-1}E$ and prune again with
threshold $\kappa/(2|A|)$. The loss from each event is $o(1)$.
In fact, if the loss before pruning is $\delta$ and the sum
of the removed vertex volumes relative to $E$ is $v$, then
\[
             \kappa v\le |A|\big(\delta+\kappa v/(2|A|)\big).
\]
Each removed vertex had degree at least $\kappa$, and a lost
sample can be charged at most $|A|$ times. Use the same argument
relative to $a^{-1}E$.

Let $\Phi_i$ be the matrix whose columns are the $i$th components
of an orthonormal basis of $\mathcal N_E$. The two restriction
isomorphisms give one invertible matrix $C(a)$ with
\begin{equation}\label{eq:sharpaction}
 \copyeq{Phi_i(a z)=Phi_i(z) C(a)}{
 \Phi_i(a z)=\Phi_i(z) C(a)}
\end{equation}
on all surviving vertex sets. The constants for the translated
event are identical to those for $E$. The sum of the Gram
matrices on the surviving sets is $I+o(1)$ by absolute
continuity of the integrals. It determines $C(a)$ uniquely
even if the pruning choices vary. Strong continuity yields
$C(a)\to I$. On the common part where the three equations for
$b$, $a$ at $b z$ and $ab$ hold, the same Gram sum is still
invertible, so $C(ab)=C(b)C(a)$. This is a continuous local
antirepresentation. If the kernel is zero there is only the
zero solution on the pruned event and no representation is
needed.

\emph{A small subgroup and exact equality.}
On any subgroup entirely contained in a sufficiently small
identity neighbourhood, $C$ is trivial. All powers of each
matrix stay close to the identity, and repeated squaring
doubles its local logarithm, forcing that logarithm to vanish.
For movements of auxiliary variables only, normalize the bounded
position boxes to probability spaces and attach an extra symbol
to all vertices off $Y_i$. For every prescribed $\delta>0$,
shrinking the neighbourhood makes the probability that a given
solution value changes at most $\delta$, for each element of
the subgroup. This follows from \eqref{eq:sharpaction} and
the lost vertex bounds on both sides.

Such a value agrees with an invariant measurable function with
probability at least $1-\delta$. To see this let $F$ be the
vector of indicators of the cells of a finite partition of
the value space. Then $\langle F,U_a F\rangle\ge1-\delta$
for each induced unitary action. The element of least norm
in the closed convex hull of the translates is the projection
onto invariant functions, by uniqueness and testing against
invariants. Thus the squared norm of this projection is at
least $1-\delta$. This is the expectation of the sum of
squares of the conditional cell probabilities given invariant
information. Take refining partitions separating points.
The limit is the probability that two conditionally independent
draws agree, bounded by the mean largest conditional atom.
Choose an atom of largest mass measurably when there are atoms.
Its value gives the assertion, with any default choice on the
remaining fibres. Equivalently one may take conditional laws
on the explicit factors described below. As the vertex degrees
are bounded above, such replacements can be made simultaneously
on a positive part by choosing $\delta$ sufficiently small.

\emph{Connected kernels.}
Use the inverse limit of the groups $H_m$ for the indicated
sublist, acting by left translations. This action is strongly
continuous by density of continuous cylinder functions.
For large $l$ the kernel of projection to $H_l$ is contained
in the required neighbourhood. Its image at any vertex is the
whole kernel of projection to $K_l$, by the diagonal subgroup.
At a finite level $m\ge l$ it projects onto the corresponding
kernel by surjectivity on groups. Write
$\Lambda_m^K=K_m\cap\Gamma_m$, and similarly $\Lambda_m^H$,
and use $\pi_{ml}$ for the group projections.
On $\overline K_m$ the orbits of the connected kernel are the
fibres of
\begin{equation}\label{eq:sharpcover}
 \copyeq{Kbar_m maps to K_l/pi_(ml)(Lambda_m^K)}{
 \overline K_m\longrightarrow
                 K_l/\pi_{ml}(\Lambda_m^K).}
\end{equation}
Indeed if the projections agree modulo the image lattice,
adjust by a right lattice element and then use the left kernel.
Each fibre is a homogeneous space under this kernel. The
conditional probabilities are its invariant probabilities,
by invariance of Haar measure and uniqueness of disintegration. The corresponding
invariant functions are constant almost everywhere on each
of almost all fibres. One can first impose invariance for a
countable dense subgroup and use strong continuity on those
fibres. In the inverse limit, conditional expectation to each
finite level commutes with the action, and these expectations
converge in $L^2$. Hence the invariant information consists of
the position and the inverse limit of the right sides of
\eqref{eq:sharpcover}. The identical description holds jointly
with $H$ in place of $K$. Use the preceding exact replacements
and project the agreement event to these factors, keeping a
positive set where its projected density is positive.

\emph{The remaining sheets.}
The image lattice in \eqref{eq:sharpcover} can be proper.
For instance, on the line with integer lattice the doubling
map has trivial connected kernel but induces a double cover.
We give a second reduction for precisely this reason.

Restrict the joint base $\overline H_l$ to a small chart with
a lift $s$ into $H_l$. Shrink around a chosen lift so that
its components are the corresponding single-vertex lifts
$s_i$ on vertex charts. This is possible by local invertibility
of the lattice quotient maps. Choose a chart retaining positive
measure from a countable cover. With representatives $s(u)\lambda$
the joint sheet space is
\[
                \varprojlim_{m\ge l}
                     \Lambda_l^H/\pi_{ml}(\Lambda_m^H)
\]
and at each vertex there is the analogous space for $K$.
Each finite level has the uniform conditional distribution.
These are coset sets, and no normality is needed. Left
permutation of the sheet labels by $\Lambda_l^H$ respects the
vertex maps, since the lifts were chosen compatibly. Take
the closure of these simultaneous permutations in the product
of all finite permutation groups, obtaining a compact totally
disconnected group. It is transitive on each vertex sheet
space, by the diagonal lattice, finite-level transitivity
and compactness.

Apply the kernel and translation argument again after pruning
on this chart, cutting off large values first if needed.
The simultaneous action preserves the chart law, and on vertex
charts it preserves the original one-point reference measures.
We use the latter restricted to the charts, not normalized
projections of the event. The pair law within the chart is
dominated by the unrestricted product, which is all the
operator bounds require. No extension of the joint action
outside the chart is needed. Take an open normal subgroup
fixing sufficiently many initial levels. Its vertex orbits
are finite in number since it has finite index. They are
compact and open, hence each is a union of finitely many
cylinders. Invariant functions of the sheets depend only on
the orbit, by Haar averaging. The small-subgroup argument
therefore replaces the values, exactly on a positive part,
by functions of positions and a common finite level of
\eqref{eq:sharpcover}. Pulling back to that level gives
measurable functions on the original $\overline K_m$,
extended off their charts. Project once more, retaining the
set where the density of the agreement measure is positive.
At each such projection the equation on the replacement
functions holds almost everywhere on this set.

\emph{Analyticity at the finite level.}
Prune in the product of geometry and $\overline H_m$ again.
Now use $\mathcal X\times K_m$ acting by common translation
of the positions and simultaneous left multiplication at the
vertices. This preserves the joint reference by the diagonal
inclusion. The local $C$ in \eqref{eq:sharpaction} is real
analytic. On each one-parameter subgroup it is a matrix
exponential by the local logarithm, and products of these
give local analytic coordinates. At a vertex, $a\mapsto a b$
is a local analytic diffeomorphism since the stabilizer is
discrete. Write $\zeta_i=(y_i,u_{i,m})$ for the vertex
coordinate at this level and extend $\Phi_i$ by zero off its
vertex set. Take small movements $a_i$ independently at the
vertices. For every such tuple the identities
$\Phi_i(\zeta_i)=\Phi_i(a_i^{-1}\zeta_i)C(a_i)$ hold simultaneously
on at least half the pruned event, by the uniform bound on
lost vertex volumes. Only these measurable identities are
integrated. No measurable choice of pruning in $a_i$ is
required. Change variables from $a_i$ to $b_i=a_i^{-1}\zeta_i$
in local inverse charts. Fubini gives a fixed tuple of
starting points $b_i$ and inverse branches for which agreement
holds on a positive set of samples. Each right side now
depends real analytically on its single vertex. The solution
is a fixed linear combination of these columns. Pulling the
positive sets back through the projections proves the lemma.
\end{proof}

\subsection{Eliminating exponential terms}

\begin{lemma}\label{lem:sharppolypieces}
Fix $t>0$ and $\eps\in\R$. Suppose $q_i(y;u)$ are polynomials
in $u$ with measurable finite coefficients in $y$ and
\begin{equation}\label{eq:sharppiece}
 \copyeq{sum_i q_i(y_i;d_i^e(V,B,0))=0 for all V,B}{
 \sum_i q_i(y_i;d_i^\eps(V,B,0))=0
                         \quad\text{for all }V,B}
\end{equation}
on a measurable set of $(X,R)$ of positive measure. Up to a
null set there it is possible to choose, from countably many
polynomial tuples, one which agrees in every coefficient at
each indicated $y_i$ and satisfies the identity globally. The
total degree bound is $2(k-2)$. Distinct polynomial choices for
a given vertex agree in all coefficients only on a null set
of positions. If the original coefficients are analytic on
connected open charts, a tuple agreeing on a positive part
within a fixed product of charts gives the coefficients on
those charts.
\end{lemma}
\begin{proof}
Partition by the tuple of degrees in $u$ if necessary.
There are only countably many choices. Set $B=0$ so the
displacement is $V$ at every vertex.
The coefficient vectors then satisfy a sum equation. Apply
the kernel and translation part of the previous proof without
any auxiliary variables, using ordinary translations of the
positions only. This case uses the two-point bounds directly
and needs no induction hypothesis. The resulting local matrices
are exponentials of commuting matrices. They extend globally,
and the simultaneous generalized eigenspace decomposition
gives each coefficient on a positive part as a finite sum of
exponential polynomials
$\exp(\langle\Lambda,y\rangle)Q(y)$ with complex bilinear pairing.
Their identities extend to every $X,R$ by analyticity and
connectedness. For \eqref{eq:sharppiece} one first clears
the fixed denominator in $B$ and takes coefficients.

In the equation with $B=0$, separate distinct $\Lambda$ by
restriction in $X$ to generic lines and the independence of
one-variable exponential polynomials (apply constant-coefficient
differential operators). For a fixed $\Lambda\ne0$ take the
highest degrees in $X$ of its polynomial parts. Every such
coefficient gives
\[
                 \sum_i c_i\exp(t\langle\Lambda,RP_i\rangle)=0 .
\]
For $n\ge3$ insert $R=R_1 R_{12}(\theta) R_2$, where the middle
factor is planar rotation. With $z=e^{\mathrm i\theta}$ the
exponents have form $\alpha_i z+\beta_i+\gamma_i/z$ and for
generic $R_1,R_2$ the $\alpha_i$ are distinct. Indeed their
pairwise differences, apart from a nonzero factor, pair
$\Lambda(P_i-P_a)^\top$ with two independently rotated complex
vectors $e_1\pm\mathrm i e_2$. Each orbit spans $\C^n$
by completing oriented two-frames. The matrix is nonzero by
the rank hypothesis. Each excluded coincidence is thus a
proper analytic zero set. For $n=2,p=1$ either the positive
or the negative frequency separates all the points, since at
least one of the two complex components of $\Lambda$ is
nonzero. Replace $z$ by $1/z$ if necessary. Continue to
$\C\setminus\{0\}$ and take a ray to infinity on which the real
growth rates are distinct. Divide by the largest exponential
and repeat. All $c_i$ vanish, excluding any nonzero exponent.
We obtain ordinary polynomial tuples with the stated degree
bound by Proposition~\ref{prop:sharpalgebra}, including its
converse and preservation of the degree filtration. The
countable covering argument and the zero-set property of
analytic functions give the remaining assertions, since
position projections have absolutely continuous marginals.
\end{proof}

\section{One correction for several equations}\label{sec:sharprepair}

For the rest of the local argument normalize $t=1$ in the
positions $y_i=X+w_i$. We will make this normalization by
rescaling $X$ before applying the argument. For a list of
vertex functions $q_i(y;u)$ put
\[
 [q]_\eps(V,B,c)=\big(q_i(y_i;d_i^\eps(V,B,c))\big)_{i=1}^k .
\]
The dependence on $(X,R)$ is understood. A polynomial in $u$
has coefficients measurable in $y$. They need only be finite
almost everywhere. The coefficient norm of a rational function
of $V,B,c$ below is the Euclidean norm of the coefficients
after clearing a fixed sufficient power of
$\Delta_\eps(B)=\det(I-\eps B/2)$. Use independent entries of
$B$. At bounded degrees and $\eps\to0$, this norm is uniformly
equivalent to the supremum on any fixed bounded open box.
Increasing the fixed power makes no difference to boundedness
or divergence. When constants are to be removed, subtract the
value at the parameter origin \emph{before} clearing denominators.

\begin{lemma}[Simultaneous correction]\label{lem:sharprepair}
Let $\eps_j\to0$, possibly identically zero, and take a finite
set of labels $\theta$. For each label take an event
$E_{\theta,j}$ in a fixed bounded region of $(X,R)$ and
linear maps $\pi_{\theta i}:U_i\to W_\theta$ between fixed
finite-dimensional real spaces. Write $\pi_\theta q$ for
$\sum_i\pi_{\theta i}q_i$. Let $q_{i,j}(y;u)$ be $U_i$-valued
polynomials of bounded degree in $u$ with $q_{i,j}(y;0)=0$.
Suppose, for $c_{\theta,j}\to0$, on $E_{\theta,j}$ the
following functions of $(V,B)$ have uniformly bounded
coefficient norms, with $F_\theta=\pi_\theta[q_j]_{\eps_j}$:
\begin{equation}\label{eq:sharprow}
 \copyeq{F_theta(V,B,c_(theta,j))-F_theta(0,0,c_(theta,j))}{
 F_\theta(V,B,c_{\theta,j})-F_\theta(0,0,c_{\theta,j}).}
\end{equation}
Under the induction hypothesis, on a subsequence and at
arbitrarily small fixed total loss of event measure, there
are polynomials $b_{i,j}(y;u)$, zero at $u=0$, of uniformly
bounded degree and coefficients, such that
\begin{equation}\label{eq:sharprepair}
 \copyeq{pi_theta [q_j-b_j]_(eps_j)(V,B,c)=0 for all V,B,c}{
 \pi_\theta[q_j-b_j]_{\eps_j}(V,B,c)=0
                        \qquad\text{for all }V,B,c}
\end{equation}
almost everywhere on every retained event. The \emph{same}
$b_{i,j}$ work for all labels. The bounds may depend on the
allowed loss.
\end{lemma}

\begin{proof}
\emph{The rows.}
Zero-pad all coefficient spaces through a fixed $u$-degree
$N$ at least $2k$ and at least the given bound. Omit the
constant coefficient in $u$. Let $L_j$ collect the full
coefficients in $V,B,c$ of $F_\theta$ on the indicated events,
regarded as a linear operator on vertex fields of coefficients.
Use a second operator $D_j$ collecting \eqref{eq:sharprow}
\emph{and}, for every $a$, the coefficients in $V,B$ of
\begin{equation}\label{eq:sharpdelete}
 \copyeq{F_theta(V-W_(eps_j,c0)(B)w_a,B,c0)-F_theta(V-c0 w_a,0,c0) = sum_(i!=a) pi_(theta i) (q_(i,j)(y_i;V+W_(eps_j,c0)(B)(w_i-w_a))-q_(i,j)(y_i;V+c0(w_i-w_a))), c0=c_(theta,j)}{
 \begin{aligned}
 &F_\theta(V-W_{\eps_j,c_*}(B)w_a,B,c_*)
                       -F_\theta(V-c_*w_a,0,c_*)\\
 &=\sum_{i\ne a}\pi_{\theta i}
 \big\{q_{i,j}(y_i;V+W_{\eps_j,c_*}(B)(w_i-w_a))
                    -q_{i,j}(y_i;V+c_*(w_i-w_a))\big\},
 \qquad c_*=c_{\theta,j}.
\end{aligned}}
\end{equation}
The last display has a missing vertex. Its norm on the given
input is bounded by the hypothesis using substitution on
bounded boxes. We have $\ker L_j\subseteq\ker D_j$. The
undeleted row will be essential in passing back from proper
subsets to the whole list.

\emph{Pruning and the domain.}
First cut off the input coefficients at a finite height
depending on $j$, dropping all incident samples at cost $o(1)$.
Prune each event as in Section~\ref{sec:sharppieces}, taking
a common positive lower bound $\kappa$ on nonzero degrees
and spending less than half the allowed loss. Call the resulting
events $E^0_{\theta,j}$. Use Lebesgue reference in fixed vertex
boxes and $\dd X\dd R$ on events. In the next argument allow
further restrictions of total cost $o(1)$ relative to these
events, with all positive degrees at least $\tau=\kappa/(2k)$.
After any further deletion of cost $o(1)$ one can again
prune to this \emph{same} $\tau$ at total cost $o(1)$. Indeed,
relative to $E^0_{\theta,j}$ the total removed vertex volume $v$
for each label satisfies $\kappa v\le k(o(1)+\tau v)$ by
charging removed incidences. This estimate includes vertices
already lost.

At each position use the set $S_i(y)$ of labels of positive
degree. Restrict coefficient values to
\[
            U_i(S)=\Big(\bigcap_{\theta\in S}
                        \ker\pi_{\theta i}\Big)^\perp,\qquad
            U_i(\varnothing)=0 .
\]
Projection to these subspaces leaves every retained row
unchanged. The operators now act between the direct sums of
the corresponding $L^2$ spaces of vertices and events.

\emph{Uniform estimates.}
The diagonal of $D_j^*D_j$ is uniformly positive on this
domain. For fixed $\theta,i$ and $a\ne i$ the limiting
single-vertex map in \eqref{eq:sharpdelete} on the projected
polynomial $Q=\pi_{\theta i}q_i$ has output
\[
                  Q(V+B R(P_i-P_a))-Q(V).
\]
Its common kernel over $R$ is zero. In fact the linear span
of $R(P_i-P_a)$ is $\mathcal X$. Factor the difference as an
orthonormal $p$-frame times an invertible matrix. A single
frame column may be reversed using an unused direction, and
the column can point anywhere. The spans after multiplication
by arbitrary skew $B$ together still give $\mathcal X$.
The polynomial would be constant on all these lines and is
zero at zero. Apply the analytic sublevel argument of
Section~\ref{sec:sharppieces} on the image for each active
label. The stacked maps for $S$ are injective on $U_i(S)$,
with only finitely many choices of $S$. The other blocks
satisfy \eqref{eq:sharpSS}, including the projections to the
varying domains. Thus the kernel dimension of $L_j$ is
uniformly bounded, and \eqref{eq:sharpsmall} holds for unit
vectors with $D_jg_j\to0$.

Among allowed restrictions and subsequences choose one
attaining the largest constant dimension $b$ of $\ker L_j$.
We claim that there is a uniform lower bound for $D_j$ on
the orthogonal complement of this kernel for all sufficiently
large $j$. Otherwise pass to a further subsequence with
\begin{equation}\label{eq:sharpnear}
 \copyeq{g_j perpendicular to ker(L_j), norm(g_j)_2=1, norm(D_j g_j)_2 tends to 0}{
 g_j\perp\ker L_j,\qquad \|g_j\|_2=1,\qquad \|D_jg_j\|_2\to0.}
\end{equation}
We will add one independent exact solution after a further
permitted restriction.

\emph{Analytic candidates in the limiting law.}
Keep $S_i$ and $g_{i,j}$ as marks in Lemma~\ref{lem:sharpmarks}.
Take the limits $\lambda_i$ of the augmented one-position
Lebesgue measures and the limits $\nu_\theta$ of the full
augmented event measures simultaneously. If $\mathrm{pr}_i$
keeps just the data at vertex $i$, then
\begin{equation}\label{eq:sharpdegree}
 \copyeq{tau 1_(theta in S_i) lambda_i <= (pr_i)_* nu_theta <= 1_(theta in S_i) lambda_i}{
 \tau\one_{\theta\in S_i}\lambda_i
   \ \le\ (\mathrm{pr}_i)_*\nu_\theta
   \ \le\ \one_{\theta\in S_i}\lambda_i .}
\end{equation}
This holds before the limit by definition of degree, hence
afterwards by nonnegative continuous tests, since $S_i$ is
discrete. Every limiting row of $D_j$ vanishes for
$\nu_\theta$-almost every sample of its label. Indeed truncate
away from the added boundary of the marks, use convergence of
the coefficient matrices there, and use \eqref{eq:sharpnear}
on the residuals.

Apply Lemma~\ref{lem:analyticpieces} on the proper sublist of
each deleted row, with the projected coefficient vector
$\pi_{\theta i}g_i$ as its value. Vertices with zero map can
be omitted. The common-kernel hypothesis was verified above.
The domination in Lemma~\ref{lem:sharpmarks} suffices. Thus
$\pi_{\theta i}g_i$ has countably many possible local analytic
representations almost everywhere for its event marginal.
By \eqref{eq:sharpdegree} this holds for $\lambda_i$-almost
every vertex with $\theta\in S_i$. Intersect over the active
labels and apply a fixed left inverse of their stacked maps
on $U_i(S_i)$. This gives a countable list of analytic candidates
for $g_i$ itself, with values in $U_i(S_i)$. In each combination
pass to the largest of its finitely many levels. The lifts to
that level are analytic.

Crucially, \eqref{eq:sharprow} also vanishes in the limit on
the \emph{full} event measure. The subtracted value there is
zero because the vertex polynomials vanish at $u=0$. Thus
\begin{equation}\label{eq:sharplimit}
 \copyeq{pi_theta [g]_0(V,B,0)=0 for all V,B}{
 \pi_\theta[g]_0(V,B,0)=0\quad\text{for all }V,B}
\end{equation}
on that measure. No factorization of the marks on the full
list has been used.

\emph{Recovery on actual samples.}
Fix $\delta>0$. Use finitely many candidates on compact subsets
of their open domains, losing at most $\delta$ of each
one-position measure. Take a common finite level $l$. Choosing
the first matching candidate is measurable in the position,
the level-$l$ auxiliary variable and the mark. Approximate the
choice on each discrete label set by a finite partition with
null boundary for $\lambda_i$, at error less than $\delta$.
This follows by regularity and finite unions of balls with
null boundary. Take the interiors of the cells. By
\eqref{eq:sharpdegree} the total loss on events is $O(\delta)$.

For each candidate tuple and label substitute the candidates
in \eqref{eq:sharplimit}. On their open domain the coefficients
are analytic in $(X,R,u_l)$ with $u_l\in\overline H_l$.
The projection of $\nu_\theta$ forgetting the marks is
dominated by product volume there. On every connected open
component the simultaneous zero set either is null or is
the whole component. Thus up to null sets every correctly
matched sample lies in an open component of identities.
There are only countably many components. Cover by product
neighbourhoods of geometry and joint auxiliary variables
with closure inside these domains and retain finitely many,
losing at most another $\delta$ per label. In particular
all the needed derivatives of the candidates are bounded
there.

Now require the following three \emph{open} conditions.
The vertex data lie in the partition interiors selecting the
tuple, the geometry and joint auxiliaries lie in one of its
retained neighbourhoods, and each coefficient mark is finite
and within $\delta$ of the selected value there. The union
of these tests misses at most $O(\delta)$ in the limiting
event measures. At level $l$ the prelimit auxiliary tuples
belong exactly to $\overline H_l$, by
Lemma~\ref{lem:sharpmarks}\textup{(ii)}. Hence the open-set
lower bound for weak convergence, together with convergence
of masses, gives cost at most $O(\delta)+o_j(1)$ on the
actual events.

At a retained sample fix the auxiliary tuple. Equation
\eqref{eq:sharplimit} for the selected candidates holds on
an open set of $(X,R)$. By Lemma~\ref{lem:sharppolypieces}
the projected candidate germs, after applying $\pi_{\theta i}$,
are polynomial germs of total degree at most $2(k-2)$ and
satisfy the global identity. At each vertex take the Taylor
polynomial in the position, centred at the actual position,
through order $2(k-2)$ of the \emph{unprojected} candidate,
holding its single auxiliary variable fixed. Regard it as a
polynomial in the global position and $u$. Apply
$\mathcal J_{\eps_j}$, discard terms of $u$-degree greater
than $N$, and evaluate at the position. This defines
$\widehat g_{i,j}$ using only the vertex, including its
single-position mark and auxiliary variable. Use zero where
the procedure is undefined. The operations commute with
$\pi_{\theta i}$. After projection the Taylor polynomial is
exact and no high terms need discarding, by
Proposition~\ref{prop:sharpalgebra}. Hence $L_j\widehat g_j=0$
on all retained events. At incident vertices
\[
           |\widehat g_{i,j}-g_{i,j}|
                         \le \delta+C_\delta|\eps_j|,
\]
by the finite derivative bounds and the formula for
$\mathcal J_\eps$. The constant coefficient in $u$ is still
zero. This construction uses only open-set transfer, not
persistence of a limiting equality under weak convergence.

\emph{The extra dimension.}
Let $\delta$ tend to zero along a diagonal subsequence. Reprune
as above. The active sets change only on vertex sets of volume
$o(1)$, since disappearance of a label costs its previous
positive degree. Project to the new effective spaces. This
preserves all remaining equations, both for $\widehat g_j$ and
for an orthonormal basis of the old kernel. By
\eqref{eq:sharpsmall}, restriction and projection change the
old basis and $g_j$ by $o(1)$ in $L^2$, using zero extensions.
By the displayed estimate the new exact solution can replace
$g_j$ with the same accuracy on the retained domain. The Gram
matrix of these $b+1$ exact solutions tends to the identity,
contrary to maximality. This proves the lower bound.

Finally project the cut-off input to the effective spaces and
subtract its orthogonal projection onto $\ker L_j$. The
remainder $b_j$ has uniformly bounded $L^2$ norm, by the lower
bound and the row bounds. Set it to zero above a sufficiently
large fixed height and drop all events incident to those
vertices. Chebyshev's inequality keeps this within the
remaining allowance. On the surviving events the original
input minus $b_j$ satisfies \eqref{eq:sharprepair}.
\end{proof}

\section{Nilpotent groups and the reverse operation}\label{sec:sharpgroups}

Use products $G=\prod_iG_i$ of connected simply connected
nilpotent Lie groups with product lattice $\Gamma$. As in
Lemma~\ref{lem:equi}, write horizontal characters as real
linear maps on Lie algebras, zero on brackets and integer
valued on the logarithm of the lattice. Use the corresponding
real homomorphisms on the groups. A group polynomial in $u$
means a map whose logarithm is polynomial in $u$. Products
and inverses again have this property by the finite
Baker--Campbell--Hausdorff formula. We will take the logarithms
to vanish at $u=0$. In particular evaluating at $d_i^\eps$
with $c=0$ gives logarithms vanishing at $(V,B)=(0,0)$.

\begin{lemma}\label{lem:sharpescape}
Lemma~\ref{lem:equi} holds on bounded parameter boxes with
absolutely continuous probability for Lie algebra maps $Q_j$
whose numerators have bounded degrees and whose denominators
are fixed powers of $\Delta_{\eps_j}(B)$, where $\eps_j\to0$.
Use the coefficient norms of Section~\ref{sec:sharprepair}
after subtraction of the value at the origin in testing
\eqref{eq:escape}. The parameters can be $(V,B)$ or $(V,B,c)$.
\end{lemma}
\begin{proof}
The assumption passes to the same central quotients. In the
one-dimensional centre step set $g_j=\exp Q_j$ and clear a
common fixed power of $\Delta_{\eps_j}$ in the right logarithmic
derivatives $A_{j,l}=(\partial_l g_j)g_j^{-1}$. This is possible
with bounded numerator degrees by the finite bracket formula.
The joint coefficient norm $M_j$ of the numerators tends to
infinity. Otherwise along a subsequence every horizontal
derivative would be bounded on compact boxes, including a
box containing the origin and the given parameters. Integration
along segments and norm equivalence would contradict escape for
a fixed nonzero horizontal character. Such a character exists
in every nontrivial group in the induction. On a subsequence
some $A_{j,l}/M_j$ tends locally uniformly to a nonzero polynomial
map, since the denominators tend smoothly to one on compact
sets. This map is nonzero almost everywhere. The differential
equation at increments of size $1/M_j$, the $L^1$ translation
argument and the central Fourier argument in the proof of
Lemma~\ref{lem:equi} now apply verbatim. They require no upper
bound on the constant term of $Q_j$.
\end{proof}

We record two consequences of the polynomial and analytic
arguments. They have different purposes. The first makes
the bounded part a function of each vertex separately. The
second ensures that removing the curvature of a displacement
does not introduce extra horizontal characters of zero frequency.

\begin{lemma}[Common left factors]\label{lem:sharpleft}
Let $g_{i,j}(y;u)$ be group polynomials of bounded degree,
measurable in $y$, with value one at $u=0$. Use finitely
many events as in Lemma~\ref{lem:sharprepair}, with fixed
connected rational subgroups $H_\theta\le G$. Suppose
\begin{equation}\label{eq:sharpcoset}
 \copyeq{[g_j]_(eps_j)(V,B,0) in A_(theta,j)(V,B) H_theta}{
 [g_j]_{\eps_j}(V,B,0)\in
                             A_{\theta,j}(V,B)H_\theta}
\end{equation}
on each event for all $(V,B)$, where $A_{\theta,j}$ may
depend on $(X,R)$ but is uniformly bounded in exponential
coordinates on a fixed bounded open parameter box.
Under the induction hypothesis, after taking a subsequence
and losing arbitrarily little total measure, there is a
single list $b_{i,j}(y;u)$ of group polynomials, normalized
at zero, with uniformly bounded degrees and log coefficients,
such that
\begin{equation}\label{eq:sharpleft}
 \copyeq{[b_j^(-1) g_j]_(eps_j)(V,B,c) in H_theta for all V,B,c}{
 [b_j^{-1}g_j]_{\eps_j}(V,B,c)\in H_\theta
                           \qquad\text{for all }V,B,c}
\end{equation}
almost everywhere on each retained event.
\end{lemma}
\begin{proof}
Induct on dimension. For abelian $G$ apply
Lemma~\ref{lem:sharprepair} at $c_{\theta,j}=0$ to the quotient
maps by $\frh_\theta=\Lie H_\theta$. For the general case let
$Z_0$ be the product of the centres. Apply the assertion
modulo $Z_0$ and lift the bounded vertex factors by fixed
linear sections in log coordinates at the individual vertices.
The quotient subgroups are connected rational, by the rational
subgroup facts preceding Lemma~\ref{lem:equi}.

Removing the lifted factors on the left gives $g'$ whose
evaluation belongs to $H_\theta Z_0$ for all parameters. At
$c=0$ it also belongs to $A'H_\theta$ for a bounded $A'$,
so $A'$ itself belongs to $H_\theta Z_0$ there. Within this
group $H_\theta$ is normal with abelian quotient. Hence the
linear image of $[\log g']_{\eps_j}$ modulo $\frh_\theta$
is bounded at $c=0$ on the box, being there the image of
$\log A'$. It has bounded coefficient norm and vanishes at
the parameter origin. Apply Lemma~\ref{lem:sharprepair} to
these linear maps, defined on the whole product Lie algebra.
It supplies bounded vertex polynomials $u'$ with
$[\log g'-u']_{\eps_j}\in\frh_\theta$ for all parameters.
Then $[u']_{\eps_j}\in\frh_\theta+\Lie Z_0$, whose brackets
lie in $\frh_\theta$. Consequently
$[\exp(-u')g']_{\eps_j}\in H_\theta$. Multiply the lifted
factors on the right by $\exp u'$. The finite number of
steps permits splitting the loss budget among them.
\end{proof}

\begin{lemma}[No new identities]\label{lem:sharpreverse}
Fix a single $\eps$ and a finite list of events in $(X,R)$.
Let $h_i(y;u)$ be Lie algebra polynomials with measurable
coefficients and $h_i(y;0)=0$. Suppose that on the event
of label $\theta$ one has $[h]_\eps(V,B,c)\in\frh_\theta$
for all $V,B,c$. For each label prescribe a countable list
of real linear forms $\lambda$ on the product Lie algebra.
There is a single list $\widetilde h_i(y;u)$ of vertex
polynomials, zero at $u=0$, of degrees at most
$\max(1,2(k-2))$, such that almost everywhere on each event
\begin{equation}\label{eq:sharpreverse}
 \copyeq{[h_tilde]_0(V,B,c) in Lie(H_theta) for all V,B,c, lambda [h_tilde]_0(V,B,0)=0 identically implies lambda [h]_eps(V,B,c)=0 identically for every listed lambda}{
 \begin{aligned}
     [\widetilde h]_0(V,B,c)&\in\frh_\theta
                              &&\text{for all }V,B,c,\\
     \lambda[\widetilde h]_0(V,B,0)&\equiv0
                     \quad\Longrightarrow\quad
         \lambda[h]_\eps(V,B,c)\equiv0
                              &&\text{for every listed }\lambda .
\end{aligned}}
\end{equation}
Here the second line concerns identities in the indicated
parameters at a fixed sample.
\end{lemma}
\begin{proof}
Use as $\pi_\theta$ the linear quotient by $\frh_\theta$.
For each position use the positive-degree labels $S_i$ of
these events. Resolve the Lie algebra into $U_i(S_i)$ as
above and its orthogonal complement, the free subspace.
No pruning is needed. On the positive-degree set for a label,
its vertex marginal and Lebesgue measure have the same null
sets. Apply Lemma~\ref{lem:sharppolypieces} to
$\pi_{\theta i}h_i$, using $c=0$. On each vertex and active set
combine the countable lists using the fixed left inverse on
$U_i(S_i)$. Thus the effective component of $h_i$ is given
piecewise by countably many polynomials in position and $u$
of total degree at most $2(k-2)$. Choose the first matching
piece measurably and include the active set in its label.
The polynomial representatives can be chosen with zero
constant term in $u$ by dropping null pieces. If degrees of
the initial $h_i$ are specified only piecewise, first take
the countable partition by their finite degrees in each
application of the lemma.

Apply $\mathcal J_\eps^{-1}$ to each representative
\emph{before} evaluating it at the position. On each tuple
of pieces meeting the given event in positive measure, the
original projected equation is a polynomial identity, by
analyticity in $(X,R)$. It holds globally. Hence
Proposition~\ref{prop:sharpalgebra} in the reverse direction,
then the forward direction with parameter zero, gives the
first line of \eqref{eq:sharpreverse} for the new effective
components.

For the free part use
\[
                u_{11}\sum_\nu\alpha_{i,S_i,\nu}e_{i,S_i,\nu}
\]
in a fixed basis of each free space. Choose the real numbers
$\alpha$ independently from continuous densities. This keeps
the first line unchanged. If $\lambda$ sees a free component,
the coefficient of $V_{11}$ at $B=c=0$ in the new expression
is a nonconstant affine function of these numbers. Fubini
and countability allow a single choice ruling out identical
vanishing in all such cases almost everywhere. For any tuple
of pieces on which $\lambda$ sees no free component, vanishing
of the new expression on a positive measure set of samples
extends again to a global identity. Applying
$\mathcal J_\eps$ in the forward direction recovers the old
effective components and proves the implication. There are
only countably many tuples. This argument applies to linear
forms on logarithms and requires no compatibility of
$\mathcal J_\eps$ with Lie brackets.
\end{proof}

\section{Transferring a slice and a volume together}\label{sec:sharptransfer}

Give $X$ a fixed box law and $R$ Haar measure, independently.
Use two fixed parameter laws. In the first, $s=(V,B)$ has
a bounded open box as domain, with $c=0$. In the second,
$s=(V,B,c)$ ranges over a bounded open box. Both probabilities
are absolutely continuous in their own coordinates. For a
list of group polynomials $g$ and fixed $(X,R)$ denote by
$\mathcal D_\eps(g)$ the pair of laws of
\[
                         (s,[g]_\eps(s)\Gamma)
\]
in these two experiments. Distances are the sum of the two
bounded Lipschitz distances on the compact products of box
closures and $G/\Gamma$, using tests of norm and Lipschitz
constant at most one. This metrizes weak convergence. The
parameter itself is recorded. In particular we can test
against any uniformly bounded equicontinuous family chosen
measurably for each $(X,R)$, by finite uniform nets.

\begin{proposition}\label{prop:sharptransfer}
Under the induction hypothesis, for any $\eps_j\to0$ and
lists $g_{i,j}(y;u)$ as in Lemma~\ref{lem:sharpleft}, there
are measurable vertex group polynomials $\widetilde g_{i,j}$,
normalized at zero, with
\begin{equation}\label{eq:sharptransfer}
 \copyeq{E_(X,R) dist(D_(eps_j)(g_j),D_0(g_tilde_j)) tends to 0}{
 \E_{X,R}\operatorname{dist}
      \big(\mathcal D_{\eps_j}(g_j),\mathcal D_0(\widetilde g_j)\big)
                       \longrightarrow 0 .}
\end{equation}
No uniform degree bound on the output is required.
\end{proposition}
\begin{proof}
Start on any subsequence and fix a small $\eta>0$. We first
divide the geometry $(X,R)$, up to measure $\eta$, into
finitely many events on a further subsequence. We work
\emph{only on the slice} $c=0$ in making this division. On
each event the following properties will hold:
\begin{equation}\label{eq:sharpbranch}
 \copyeq{[g_j]_(eps_j)(V,B,0) = A_(theta,j)(V,B) r_(theta,j)(V,B), r_(theta,j)(V,B) in H_theta}{
 [g_j]_{\eps_j}(V,B,0)=A_{\theta,j}(V,B)r_{\theta,j}(V,B),
               \qquad r_{\theta,j}(V,B)\in H_\theta .}
\end{equation}
The groups $H_\theta$ are fixed connected rational subgroups.
Both factors equal one at the origin. Their logarithms have
bounded numerator degrees and fixed denominator powers as in
Lemma~\ref{lem:sharpescape}. The left log coefficients are
uniformly bounded. For each nonzero horizontal character
$\chi$ of $H_\theta$, the coefficients of $\chi(\log r_{\theta,j})$
diverge in norm in measure on the event. This means that for
every fixed bound the original measure of the part where it
is not exceeded tends to zero.

\emph{Construction of the division.}
Start with $A=1$ and $H=G$. If $H$ is trivial, stop this
branch. Otherwise enumerate its nonzero horizontal characters
and take a weak subsequential limit of the restricted finite
measures of the corresponding coefficient norms in
$[0,\infty]^{\mathbb N}$. For increasing $T_m\to\infty$
choose continuity sets $U_m$ on which the first $m$ norms all
exceed $T_m$. The limiting masses of these sets decrease to
the mass at the point with all coordinates infinite. Choose
$m(j)\to\infty$ sufficiently slowly that the actual masses of
$U_{m(j)}$ converge to that mass. Those samples terminate
here. For a large fixed $m_0$ discard $U_{m_0}\setminus U_{m(j)}$
at arbitrarily small cost. The complement of $U_{m_0}$ splits
according to the first of finitely many characters satisfying
the fixed bound. For that character take $W\in\Lie H$ with
$\chi(W)=1$. Move
$\exp(W\chi(\log r))$ from the left of $r$ to the right of
$A$. This keeps the bounds by the finite bracket formula,
and the new remainder is in the connected rational real
kernel of the character. Its dimension is strictly smaller.
There are finitely many successive levels and at each one
only finitely many branches. Split the loss allowance over
the levels and then over the branches present at that level.
This proves \eqref{eq:sharpbranch} with all stated properties.

\emph{The same bounded vertex factors.}
Apply Lemma~\ref{lem:sharpleft} to these events, at further
cost at most $\eta$. With $h_j=\log(b_j^{-1}g_j)$ we now have
$[h_j]_{\eps_j}\in\frh_\theta$ for all parameters. On the
slice, $[b_j]_{\eps_j}^{-1}A_{\theta,j}$ belongs to $H_\theta$
and has bounded log coefficients. Consequently each fixed
$\chi([h_j]_{\eps_j})$ on the slice differs from
$\chi(\log r_{\theta,j})$ by a bounded coefficient vector,
using additivity within $H_\theta$. It escapes in measure.
Escape also holds for the full set of parameters, since
restriction to the slice is bounded in the coefficient norms.
The log expressions vanish at the parameter origin.

It follows for each parameter law that, in integrated weak
distance on this event, the original law approaches
\begin{equation}\label{eq:sharpHaar}
 \copyeq{Law(s,[b_j]_(eps_j)(s) U_theta), U_theta independent of s with Haar law on H_theta/(H_theta intersect Gamma)}{
 \operatorname{Law}\big(s,[b_j]_{\eps_j}(s)U_\theta\big),
    \qquad U_\theta\sim m_{H_\theta/(H_\theta\cap\Gamma)}
                      \quad\text{independent of }s .}
\end{equation}
Here the subgroup quotient is embedded in $G/\Gamma$ and
the product denotes left translation. Indeed, if a distance
stayed bounded away from zero on a part of measure bounded
below, we could select a sequence of samples there along
which all fixed characters escape, testing successively
longer initial lists. The left factors have a uniformly
convergent subsequence in the parameters by coefficient
compactness. Lemma~\ref{lem:sharpescape} in $H_\theta$
contradicts the distance bound. This proves the integrated
assertion by boundedness, also when the event measures vary.

\emph{Recovering escape at the tangent.}
For each label extend its horizontal characters linearly
from $\frh_\theta$ to the whole Lie algebra. No extension as
group characters is required. Apply Lemma~\ref{lem:sharpreverse}
at each $j$ to get $\widetilde h_j$. For every fixed nonzero
character the part of its event on which
$\chi([\widetilde h_j]_0(V,B,0))$ vanishes identically has
measure tending to zero, by \eqref{eq:sharpreverse} and the
escape already proved. Choose a common scalar $a_j\ge j$
so that among the first $j$ label-character pairs the sum
of the measures where a nonzero coefficient norm on the
slice becomes less than $j$ after multiplication by $a_j$
is at most $1/j$. This is possible by continuity of measure
as a positive threshold decreases to zero. Thus the scaled
expressions escape in measure on both parameter spaces.

Set
\begin{equation}\label{eq:sharpinput}
 \copyeq{g_tilde_(i,j)(y;u)=b_(i,j)(y;u) exp(a_j h_tilde_(i,j)(y;u))}{
 \widetilde g_{i,j}(y;u)
                   =b_{i,j}(y;u)\exp(a_j\widetilde h_{i,j}(y;u)).}
\end{equation}
At the present fixed accuracy all degrees have a uniform
bound. The same argument gives \eqref{eq:sharpHaar} for the
tangent laws with $[b_j]_0$ replacing $[b_j]_{\eps_j}$.
These two left factors are uniformly close, by bounded
coefficients and \eqref{eq:sharpW}. Hence the limsup of the
mean distance for this choice is at most $8\eta$, counting
the two discarded parts. Apply this conclusion on arbitrary
subsequences and for every $\eta>0$ to the infimum of the
mean distance at each $j$. The infimum tends to zero, so
choices within $1/j$ prove \eqref{eq:sharptransfer}.
\end{proof}

The order matters here. A law averaged over $c$ gives no
direct control of the singular slice $c=0$. Starting on
that slice permits the same functions \eqref{eq:sharpinput}
to work for the two laws.

\section{The tangent average and completion of the proof}\label{sec:sharpfinish}

Take $P_1=0$. Give $X,V,B$ fixed independent uniform laws on
bounded open cubes, and $R$ independent Haar law. For
measurable functions $\phi_i(y;u)$ of modulus at most one,
define
\begin{equation}\label{eq:sharptangent}
 \copyeq{L(c)=E_(X,R,V,B) product_i phi_i(X+R P_i,V+(B+cI)R P_i)}{
     L(c;\boldsymbol\phi)=
          \E_{X,R,V,B}\prod_i\phi_i(y_i;V+(B+cI)w_i).}
\end{equation}

\begin{lemma}\label{lem:sharptangent}
Under the induction hypothesis,
\[
          \lim_{r\downarrow0}\ \sup_{\boldsymbol\phi,\ |c|\le r}
              |L(c;\boldsymbol\phi)-L(0;\boldsymbol\phi)|=0 .
\]
\end{lemma}
\begin{proof}
\emph{Group polynomials.}
First consider normalized group polynomials $g_{i,j}(y;u)$
of uniformly bounded degree on fixed groups, and $c_j\to0$.
Compare, for fixed $(X,R)$, the laws in $(V,B,G/\Gamma)$
obtained by retaining $V,B$ and evaluating
$[g_j]_0(V,B,c)\Gamma$ at $c=0,c_j$. We claim that the mean
bounded Lipschitz distance tends to zero.

Otherwise on a subsequence the distance is bounded below on
events of measure bounded below. Initially take $H=G$ and no
left factor. We will work on smaller such events, keeping
the same original discrepancy, with a factorization
\[
        [g_j]_0=[b_j]_0[r_j]_0,\qquad
                   [r_j]_0(V,B,c)\in H\quad\text{for all }V,B,c .
\]
Here $H$ is a fixed connected rational subgroup. All vertex
maps are normalized group polynomials of bounded degree, with
bounded log coefficients for $b_j$. If $H$ is trivial this
is impossible, by uniform continuity of the bounded factor.

For nontrivial $H$ one of finitely many fixed nonzero horizontal
characters of $H$ must have a bounded coefficient norm modulo
constants on the log remainder at one of the two parameters
$0,c_j$. More precisely, there is a finite list and a fixed
threshold working on all samples of these events for all
sufficiently large $j$, up to null sets. Otherwise take
$j$ tending to infinity and samples with the first $m$
characters exceeding $m$ on both slices, $m\to\infty$.
Lemma~\ref{lem:equi} gives Haar on the subgroup quotient
independently of $(V,B)$ in both limits. The two left factors
have a common uniform subsequential limit in these variables,
contradicting the discrepancy. Here constants of the remainder
on the displaced slice need not be small.

Fix one character $\chi$ and one of the two slices on a
subsequence and subevents of measure still bounded below.
Let $\frh'=\ker(\chi|_{\frh})$ in $\frh=\Lie H$. Use as
linear equations the defining forms of $\frh$ and one linear
extension of $\chi$. Their nonconstant coefficients on that
slice are bounded. Apply Lemma~\ref{lem:sharprepair} with
$\eps_j=0$ to $\log r_j$, losing less than half the lower
measure bound. It gives a bounded vertex correction $u_j$
with $[\log r_j-u_j]_0\in\frh'$ for all parameters. Thus
$[u_j]_0\in\frh$, and by additivity on $H$ the new remainder
$[\exp(-u_j)r_j]_0$ lies in $\exp\frh'$ for all parameters.
Append $\exp u_j$ to the right of the left factor. This
strict dimension drop proves the claim. In particular we
can test the two laws by any uniformly bounded equicontinuous
family of outer functions depending measurably on the sample.

\emph{General vertex functions.}
Use a sufficiently large fixed cubic torus in the $u$ variable
containing all displacements for $|c|\le1$ on the original
boxes. Extend the functions to this torus using a fundamental
cube. Replace $V$ by Haar on the torus, inserting the indicator
of the original $V$-box into the first input, possible since
$w_1=0$. Multiply the count by the fixed volume ratio. Use
Lemma~\ref{lem:inverse} at each position to approximate each
input, including the modified first one, in $U^b$ in the
second variable, with $b$ from Corollary~\ref{cor:sharpboxes}
for the skew directions. These choices may be made measurably.
The possible linear maps are countable since each period
basis maps under the exponential to the countable lattice.
Take countable dense lists of the compact outer families
and the first approximation with error below the threshold.
Use finite products to include all target types. The resulting
averages are compared by the preceding group argument, with
$V$ now uniform on a whole fundamental cube. We do not insert
a second indicator after approximation.

We justify this replacement uniformly in $c$. In a telescoping
term leave the error at $i$. For each $a\ne i$ use an
independent $C_a$ uniform on a cube of side $\tau$ centred
at zero in $\mathfrak s$. Sum the changes
\[
                   (V,B)\longmapsto(V-C_aw_a,B+C_a).
\]
The cost is $O(\tau)$ by the boundary of the $B$-box. Each
$a$th factor is independent of $C_a$ in this parametrization.
Box Cauchy--Schwarz followed by translation of $V$, just as
in \eqref{eq:straightbound}, gives the box power of the error
at $y_i$, with directions $C_aR(P_i-P_a)$, under the
$1/2^{k-1}$ power after averaging. The change $(X,R)\mapsto
(y_i,R)$ bounds this average by a constant times its integral
on a fixed larger position box times full Haar measure.
At each $y_i$ the error is the same for every rotation.
For fixed $\tau$ Corollary~\ref{cor:sharpboxes} makes this
integral arbitrarily small with the approximation threshold,
rescaling errors by two. The convergence is uniform over the
one-position errors by the sequential statement of the
corollary. Choose $\tau$ first and then the threshold. The
structured comparison therefore applies to every sequence
of inputs and $c_j\to0$, proving the uniform assertion.
\end{proof}

\subsection{From finite displacements to the tangent average}

\begin{proof}[Proof of Proposition~\ref{prop:sharpcompare}]
Fix an integer $M>1$ for now. In \eqref{eq:sharpsmooth} and
in the unsmoothed count write $x=t_jX$ for the torus translation
variable in a fundamental cube. Set
\[
                   \eps_j=M s_j,\qquad r_j=t_j\eps_j.
\]
Insert independent averages over $V,B$ in fixed cubes centred
at zero, replacing $(x,R)$ by
$(x+r_j V,C_{\eps_j}(B)R)$. This does not change either
integral, by Haar invariance. At scale $t_j(1+\eps_j c)$
the lifted position at vertex $i$ is exactly
\begin{equation}\label{eq:sharppos}
 \copyeq{x_i=t_j y_i + r_j d_i^e(V,B,c), e=M s_j, r_j=t_j e}{
                     t_j y_i+r_j d_i^{\eps_j}(V,B,c).}
\end{equation}
Use $c$ of density $M\psi(Mc)$ in the smoothed integral and
$c=0$ in the other. The law of $X$ is uniform on a cube of
side $L/t_j$. It may now be replaced by its fixed limiting
law at cost $o(1)$ by total variation, using periodic extensions
when evaluating the inputs.

We describe the tests in Proposition~\ref{prop:sharptransfer}.
First compose each outer function $J_{j,Q}$ with the metric
projection onto the closed unit disc. This does not change
the original inputs almost everywhere. It preserves
equicontinuity and ensures the same bound even after replacing
the phases. For inputs with a different common bound, first
rescale by multilinearity.
The ratio $r_j/\ell_j$ is bounded above and below away from
zero for this $M$. For bounded $u$ there is a fixed finite list
of cubes of side $\ell_j$ that can contain $t_j y_i+r_j u$,
indexed by integer offsets from the cube containing $t_j y_i$.
Use periodic lifts of the tiling so that all labels are
single-position functions. For each candidate $Q$ extend its
formula \eqref{eq:sharplocal} in local coordinates
$u_0+(r_j/\ell_j)u$, $u_0=(t_jy_i-x_Q)/\ell_j$. Decompose
$\exp(Tu_0)=a\gamma$ as in Section~\ref{sec:sharpreduce},
measurably by the first possible lattice element from a
countable list, with $a$ in a fixed compact set. The phase
is then
\begin{equation}\label{eq:sharpfactor}
 \copyeq{a exp(Ad_gamma((r_j/ell_j) T u)) Gamma_Q}{
 a\exp\!\left(\Ad_\gamma\big((r_j/\ell_j)Tu\big)\right)\Gamma_Q .}
\end{equation}
Pack the exponential factors after $a$ for all candidates
and all target types into one finite product at each vertex,
using the identity in unused slots. The logarithms are linear
in $u$ and vanish at zero. The compact translations $a$ enter
the outer functions. For the explicit local coordinate in
$J_{j,Q}$ use coordinatewise truncation to the closed unit
cube when outside it.

For $\xi>0$ replace each cube indicator by a continuous
weight supported in that cube and equal to one outside the
inner boundary strip of thickness $\xi$ in local coordinates.
Take values in $[0,1]$ with sum at most one. For both
displacements $d_i^{\eps_j}$ and $d_i^0$ the total boundary
cost is $O_M(\xi)$ for either law of $c$. In fact $V$ enters
with coefficient one and only boundedly many faces occur.
For fixed $M,\xi$ the resulting outer tests are uniformly
bounded and equicontinuous in the parameters and the product
nilmanifold variables. The displacement used explicitly in
these outer tests can be changed from $d_i^{\eps_j}$ to
$d_i^0$ at cost $o(1)$, by \eqref{eq:sharpW}. We make no
such estimate inside the exponential in \eqref{eq:sharpfactor}.

Apply Proposition~\ref{prop:sharptransfer} to the product of
all phases. The new phases depend only on the position and
the tangent displacement at the individual vertex. Composing
with the outer functions and summing the weighted candidates
gives a single list $\phi_{i,j}(y;u)$ bounded by one, common
to the two counts. Indeed the other explicit arguments at a
vertex are functions of $(y,u)$ alone. Thus, with
$\omega(r)$ denoting the supremum in Lemma~\ref{lem:sharptangent},
\[
\begin{aligned}
 \limsup_j|G_j(s_j)-T_{t_j}(\mathbf f_j)|
 &\le O_M(\xi)+\limsup_j
 \left|\int M\psi(Mc)
   \big(L(c;\boldsymbol\phi_j)-L(0;\boldsymbol\phi_j)\big)\dd c\right|\\
 &\le O_M(\xi)+\omega(1/M).
\end{aligned}
\]
Let $\xi\downarrow0$ and then $M\to\infty$. The modulus is
independent of the input lists, which were allowed to change
with both choices. This proves \eqref{eq:sharpcompare}.
\end{proof}

Proposition~\ref{prop:sharpU} now follows by the induction of
Section~\ref{sec:sharpreduce}. Section~\ref{sec:sharpstart}
then gives both Theorem~A and Theorem~B.

\section{Which compact families share a threshold?}\label{sec:sharpfamilies}

Requiring one scale threshold for a family changes the answer.
For instance, in the plane any one nondegenerate triangle has
the property in Theorem~A. In an arbitrarily small continuous
family around an equilateral triangle, a single set of positive
density can omit some member at every sufficiently large scale.

Use the ambient space $\mathcal X$ and the range
\eqref{eq:uprange}. Let $\mathcal P$ be a nonempty compact
family of labelled $k$-tuples in $\mathcal X$, $k\ge2$, each having
full column rank differences. Here use $d=n$ in
\eqref{eq:gramcenter}, so the centre belongs to $\mathcal X$.
For a list padded by zero rows this is equivalent to the
original condition. The extra rows of any centre add the
same matrix to all the Gram matrices. For $n\ge2p+1$ define
\begin{equation}\label{eq:sharprelations}
 \copyeq{R(P)=ker((v_i) maps to (sum_i v_i,sum_i P_i v_i)), v_i in R^p}{
 \mathcal R(P)=
  \left\{(v_i)\in(\R^p)^k:\ \sum_i v_i=0,\quad\sum_i P_i v_i=0\right\}.}
\end{equation}
For $p=1$, $n=2$ use instead
\begin{equation}\label{eq:sharpcomplex}
 \copyeq{R(P)=ker((v_i) maps to (sum_i v_i,sum_i P_i v_i)), P_i and v_i complex}{
 \mathcal R(P)=
  \left\{(v_i)\in\C^k:\ \sum_i v_i=0,\quad\sum_i P_i v_i=0\right\},}
\end{equation}
identifying points with complex numbers. Local constancy means
equality of the subspaces on a neighbourhood of each member in
$\mathcal P$, not just equality of their dimensions.

\begin{theorem}[Common threshold]\label{thm:sharpfamily}
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every measurable $A\subset\mathcal X$ of positive
upper Banach density there is a threshold $T(A,\mathcal P)$
such that for each $\copyeq{P in the family}{P\in\mathcal P}$
and $\copyeq{t>T(A,family)}{t>T(A,\mathcal P)}$ there exist
$\copyeq{X in the ambient matrix space}{X\in\mathcal X}$ and
$\copyeq{R in SO(n)}{R\in\SO(n)}$ with
$\copyeq{X+t R P_i in A}{X+tRP_i\in A}$ for every $i$.
\item Every member satisfies \eqref{eq:gramcenter} and
$\copyeq{P maps to the relation space R(P)}{P\mapsto\mathcal R(P)}$ is locally constant.
\end{enumerate}
Under \textup{(ii)}, with the cubes and limiting density of
Theorem~A, the following holds with the same constant:
\begin{equation}\label{eq:sharpfamily}
 \copyeq{liminf_(t to infinity) limsup_j inf_(P in family) M^+_(B_j)(A;t,P) >= c(k,delta)>0}{
 \liminf_{t\to\infty}\limsup_{j\to\infty}
       \inf_{P\in\mathcal P} M^+_{B_j}(A;t,P)\ \ge\ c(k,\delta)>0 .}
\end{equation}
The equivalence of \textup{(i)} and \textup{(ii)} also holds
if reflections are allowed in \textup{(i)}.
\end{theorem}

\begin{proof}
\emph{The obstruction from a moving relation.}
The quadratic obstruction in Section~\ref{sec:sharpstart} applies
to each member, also for reflections. Suppose
$P^{(j)}\to P$ and the spaces of relations differ from that
at $P$. A nonzero minor stays nonzero locally, so the dimension
of the nearby kernels is at most that at $P$. A fixed basis
of $\mathcal R(P)$ therefore has a member $v$ which, on a
subsequence, gives
\[
                  0\ne z_j=\sum_i P_i^{(j)}v_i\longrightarrow0.
\]
Use the one set
\[
 E=\{Y\in\mathcal X:\ \operatorname{dist}(Yv_i,\Z^n)<\xi
                         \text{ for all }i\},\qquad 0<\xi<1/(2k).
\]
In the plane take complex products, the Gaussian integer lattice
and the additional tests with $\bar v_i$. This set has positive
density on expanding centred cubes. Indeed, push the linear map
of all these tests to the product torus. Every character of
the ambient torus is either identically one on the image or
has average tending to zero there by integration of a nonconstant
linear phase. Thus the limiting measure is Haar on the closure
of the image, and the neighbourhood of zero has positive lower
limiting mass. For a nonzero coefficient the corresponding
linear map is onto, so its marginal is Haar on the full
torus and the boundary at distance $\xi$ has measure zero.
A zero coefficient introduces no boundary. Thus the density
exists. At $t_j=1/(2|z_j|)$ a copy in $E$ would give,
by summation, a vector of length $1/2$ within $k\xi<1/2$ of
the integer lattice. This is impossible. In the plane use
the conjugate coefficients for an orientation-reversing copy.

\emph{Reducing to a common relation space.}
By compactness, local constancy partitions the family into
finitely many compact parts with constant relation space.
On each part in the plane, translating the first point to
zero and sending the second to one by complex division gives
the same list for every member. Indeed all the remaining
coordinates are specified by the relations among triples.
Only the positive size varies in the rotation average, in a
compact subinterval of $(0,\infty)$. Thus the fixed-torus
count is uniformly continuous in the list and scale on compact
positive scale intervals, uniformly over inputs bounded by one, by \eqref{eq:sharpmu}.

For $n\ge2p+1$ we establish the same assertion for each compact
part. Translate the lists to $P_1=0$. Equal relation spaces
mean that the columns of the remaining matrices have precisely
the same linear dependencies. Thus two lists are related by
a common invertible linear transformation on the left. The
same is true on sublists after translation to their first
vertex. We do not assume that the common linear transformation
takes a Gram centre to a Gram centre or preserves the orbit
measure. Locally the transformation from a fixed list can
be chosen to converge to the identity as the new list converges
to the old one, by completing a column basis with fixed
additional columns. We give the uniformity argument in detail
because pointwise continuity in scale alone would not suffice.

\emph{Uniform induction.}
For each sublist prove both conclusions of
Proposition~\ref{prop:sharpU} with the list also allowed to
vary in the compact part, using the same list on both sides
of the scale comparison. By subsequences it suffices to take
$P^{(j)}\to P$. We specify the changes in the proof.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The identities \eqref{eq:sharptests} are unchanged by
an invertible common left transformation or a translation of
the list, since these multiply all $\widehat P_i$ on the left
by the same invertible block matrix. In the converse from the
tests to displacement identities one uses the common Gram
condition for the current list. An identity at the limiting
list thus transfers to every list in the part with precisely
the same $\mathcal J_\eps$. This includes the pure position
identities. The expansion \eqref{eq:sharpdecomp} is fixed
independently of the lists.
\item In Section~\ref{sec:sharpest}, the law of the difference
of two independent samples of $tRA$ is the image of the one
fixed difference law of two uniform $p$-frames under right
multiplication by $t(A^\top A)^{1/2}$. These matrices range
in a compact subset of the invertible matrices, giving compact
densities in $L^1$ by linear change of variables and continuous
approximation. Only two copies of the same difference are
needed in \eqref{eq:sharpSS}. The two-point argument and
Lemma~\ref{lem:small3} are therefore uniform. In
Corollary~\ref{cor:sharpboxes}, at almost every terminal
rotation tuple take a nonzero minor for each of the finitely
many limiting directions. Its absolute value stays bounded
below for large $j$ at that tuple. This gives the required
domination exactly as before. Section~\ref{sec:sharpreduce}
uses these estimates, the unchanged spaces of translation
tiles and the induction hypothesis on the moving deletions.
\item In Lemma~\ref{lem:sharpmarks} the character kernels are
common to all shapes by \textup{(a)}. The maps modulo constants
vary continuously in a fixed finite-dimensional space of
polynomial restrictions in $(X,R)$, so the lower bound on a
complement is uniform on the compact part and compact scale
intervals. In the normalization take $H$-membership at every
shape in the part and every positive scale from the start.
The proof of compatibility may use any one fixed shape at
the positive rational scales. A right factor preserving
membership there preserves it at all shapes by \textup{(a)}
applied to defining linear forms on logarithms. Equidistribution
then holds along the moving list by the same escape criterion.

For the weighted tests in that lemma take an independent
column basis of the differences on the indicated sublist at
the limit. The corresponding moving basis converges to it,
and all other columns are fixed linear combinations in this
basis. Gram--Schmidt gives a continuously varying orthonormal
frame. Complete it locally to orthogonal matrices with a fixed
choice of determinant. Their changes are rotations tending to
the identity. Hence the moving stabilizer is conjugate to the
limiting one by these rotations. The average of a continuous
weight over its coset is continuous in the shape, the anchor
and the rotated columns, by compactness and continuous
integration. The same approximation by products applies.
The actual marks throughout are evaluated at
$y_{ij}=X+t_jRP_i^{(j)}$.
\item Section~\ref{sec:sharppieces} is used at the limiting
shape for the analytic candidates and at each actual shape
for the reverse operation. In Section~\ref{sec:sharprepair}
the coefficient matrices of the rows converge uniformly,
with positions of input fields kept at the actual vertices.
The diagonal bound is uniform by the limiting common-kernel
argument and the off-diagonal bound by \textup{(b)}.
Record both the limiting positions and the actual positions
along with the marks. Their distance tends uniformly to zero
on bounded geometry. The identity neighbourhoods for the
three open tests are chosen for the limit shape. Take smaller product
neighbourhoods with compact closure in the first ones and
still covering the required measure. The tests of proximity of marks to the
candidates use actual positions. The normalized auxiliary
tuples for these positions lie in the exact finite-level space
by \textup{(c)}. With the auxiliary tuple fixed, the projected
germs are polynomial at the limit positions. They agree with
those polynomials also at the nearby actual positions, by
analytic continuation on the vertex charts. Here one can
shrink the neighbourhoods in advance so that a common positive
margin remains in each of the finitely many charts.
Taylor expansion at the actual positions and \textup{(a)}
give exact solutions for the actual $L_j$. All bounds on
the derivatives and the loss argument are unchanged.
\item Sections~\ref{sec:sharpgroups} and~\ref{sec:sharptransfer}
use \textup{(d)} for uniform correction. The reverse operation
is performed at fixed $j$. Escape and the finite-dimensional
group operations need only the same bounds on parameter
degrees and compactness of the left factors. In
Section~\ref{sec:sharpfinish} apply \textup{(d)} to the two
slices of the same moving list at index $j$ in the
group-polynomial part of the tangent estimate. The left
factors on the two slices are uniformly close because the
displacements differ by $c_jRP_i^{(j)}$ and the lists are
bounded. For the approximation errors use \textup{(b)} after
changing variables to $y_{ij},R$. This gives a common modulus
by the sequential criterion. The number of candidate tiles
stays bounded for fixed $M$. Thus the local comparison
holds and the scale argument closes the uniform induction.
\end{enumerate}

\emph{Comparing different lists.}
Suppose two sequences in this part converge to the same
list, with scales tending to the same positive limit. On a
fixed cubic torus, approximate every input at a fixed tolerance
by Lemma~\ref{lem:inverse} at the uniform order just proved.
In both averages the error is uniformly small as the tolerance
decreases, by telescoping and \eqref{eq:sharpU}. Fix the
tolerance, pass to a subsequence with fixed targets and
converging outer functions, and use every auxiliary coordinate
at every vertex. Part \textup{(c)} gives the same joint limit
for the two sequences on the full list of original auxiliary
coordinates together with the geometry. This uses only the
normalization and the limit in Lemma~\ref{lem:sharpmarks}\textup{(i)--(ii)}, never a product assertion for all the
raw marks. The approximating averages therefore
have difference tending to zero. This proves uniform continuity
in the shape and scale on compact positive scale intervals
by the argument of
Section~\ref{sec:descent}. The finitely many compact parts
are separated, giving the assertion on the whole family.

\emph{One sequence of cubes.}
Apply the localization of \eqref{eq:relativebox} with a
common bound on the sizes of the lists. Thus on the periodized
cubes the counts $C_j(t,P)$ have a common modulus in $P$ and
relative scale, independently of $j$ and $t>0$. This uses
translation of the first point to zero for each torus count.
For each fixed $t$ the boundary error in returning to the
untranslated lists and the original cubes is $o_j(1)$ uniformly
in $P$ by compactness. Pass to a subsequence converging uniformly
on the family and on compact positive scale intervals to
$C(t,P)$. For every fixed $P$, Section~\ref{sec:sharpstart}
on this very subsequence gives
$\liminf_{t\to\infty} C(t,P)\ge c(k,\delta)$.
By the common modulus in $P$ this is uniform, using a finite
net, even as $t\to\infty$. Taking the $\limsup$ over all
cubes in the original sequence proves \eqref{eq:sharpfamily}.
It implies \textup{(i)} and completes the proof.
\end{proof}

\subsection{Scale and shape in the plane}

The distinction between relative and absolute changes in scale
is necessary. On the unit two-torus, take the pair $0,e_1$ and
$f_1(x)=\exp(-2\pi\mathrm i N x_1)$, $f_2=\overline{f_1}$,
where $N$ is a positive integer. Then
\[
 T_{a/N}(\mathbf f)=(2\pi)^{-1}\int_0^{2\pi}
                  \exp(2\pi\mathrm i a\cos\theta)\dd\theta .
\]
The right side has vanishing first derivative and strictly
negative second derivative at zero. For fixed small $a>0$
the counts at $a/N$ and $2a/N$ thus differ by a positive
amount independent of $N$.

For the planar example take $P=(0,1,e^{\mathrm i\theta})$
with $\theta$ in a small closed interval about $\pi/3$.
Write $\omega=e^{\mathrm i\pi/3}$. Use the $\xi$-neighbourhood
of the lattice $\Z[\omega]$ with $0<\xi<1/6$. At every large
$t$ choose $\theta$ with $|e^{\mathrm i\theta}-\omega|=1/(2t)$.
The coefficients $(\omega-1,-\omega,1)$ sum to zero and
preserve the lattice as units. A copy would give a vector
of length $1/2$ at distance less than $3\xi$ from the lattice,
which is impossible since its shortest nonzero length is one.
For a reflection use the conjugates. Every fixed triangle in
this family nevertheless occurs at every sufficiently large
scale by Theorem~A.

\subsection{Column relations can move without changing dimension}

Here are two families that distinguish the matrix criterion
from its point analogue. Put $n=5$, $p=2$, $E=(e_1,e_2)$,
and let $R_\theta$ denote rotation through angle $\theta$
in the two-dimensional column space. Use the five frames
\begin{equation}\label{eq:fiveframes}
 \copyeq{P(theta)=(E,-E,E R_theta,(e_3,e_4),(e_5,e_3))}{
       E,\quad -E,\quad E R_\theta,\quad (e_3,e_4),\quad(e_5,e_3).}
\end{equation}
All five Gram matrices are $I_2$. At $\theta=\pi/2$ the
determinants of the Gram matrices of the ten differences
are $16$ for the first pair, $3$ for the last pair and $4$
otherwise. Thus all differences have full column rank in
a small closed interval about $\pi/2$. Their columns span
$\R^5$, so the relation space in \eqref{eq:sharprelations}
has dimension $8-5=3$ throughout. The five matrices are even
affinely independent as points of $\R^{10}$. The minor of
$(P_i-P_1)_{i=2}^5$ on entries $(1,1),(1,2),(3,1),(5,1)$
has determinant $2\sin\theta$.

Nevertheless the family has no common threshold. Use
\[
   v_1=(-1,-1)^\top,\qquad v_2=(-1,1)^\top,\qquad
   v_3=(2,0)^\top,\qquad v_4=v_5=0.
\]
The coefficients sum to zero and
\[
 \sum_i P_iv_i=2E\big((\cos\theta,\sin\theta)^\top-(0,1)^\top\big).
\]
Its length is $4|\sin((\theta-\pi/2)/2)|$. At each large $t$
take $\theta=\pi/2+2\arcsin(1/(8t))$. The fixed set from the
obstruction argument, constructed with these $v_i$, omits this
configuration at scale $t$ even allowing reflections.

For comparison, now fix $\theta=\pi/2$ and replace all the
$P_i$ by $A_s P_i$, where
\[
     A_s=\big(I_5+s(e_1e_3^\top+e_3e_1^\top)\big)^{1/2},
                       \qquad |s|\le1/2.
\]
Invertibility preserves the column relations and ranks.
Each frame has both columns in one of the two summands of
$\R^5=\R^2\oplus\R^3$, so the Gram matrices remain $I_2$.
The first and fourth frames now have difference Gram matrix
$\diag(2-2s,2)$, while that for the first pair is constant.
These are genuinely different shapes with a common threshold.

\appendix
\section{Power bounds after conditioning on vertices}\label{app:power}

We give quantitative refinements for configurations outside the
two-hyperplane argument. Throughout this appendix, an array in a
fixed model affine space may include unused coordinates. A metric
on its direction space specifies a copy up to isometry. The count
integrates translations and isometries, with arbitrary 1-bounded
inputs as in \eqref{eq:count}. A scale $t$ common to the two
metrics can always be included. In a plane carrying part of a
cyclic configuration, a similarity metric means a scalar multiple
of the original Euclidean metric. We allow different scalars on
different planes.

\begin{proposition}\label{prop:powers}
For the configurations and dimensions below there is an estimate
\begin{equation}\label{eq:apower}
 \copyeq{L2 norm of g_(u^2 t^2 I)-g_(t^2 I) <= C(P,n) abs(u-1)^gamma for 1/2<=u<=2}{
 \|g_{u^2t^2I}-g_{t^2I}\|_2\le C_{P,n}|u-1|^\gamma
                       \quad(1/2\le u\le2),}
\end{equation}
uniformly over tori, positive scales and inputs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a spherical configuration in general affine position
of $2d+1$ points, $n\ge2d+1$ and $\gamma=1/4$ suffice.
\item For any six distinct points on a circle, $n\ge8$ and
$\gamma=1/8$ suffice.
\item For seven distinct points on a circle satisfying the face
condition \eqref{eq:face}--\eqref{eq:alternating} below,
$n\ge12$ and $\gamma=1/16$ suffice with the first anchor as
distinguished point. This includes seven points containing a
harmonic quadruple, with the first two anchors chosen as one
of its harmonic pairs.
\end{enumerate}
\end{proposition}

In particular the pinned variations in Section~\ref{sec:variation}
are bounded for $p>144$ in (ii) and $p>544$ in (iii).
The dimension bounds in (ii) and (iii) are for a power estimate.
Theorem~\ref{thm:large} already applies in dimensions six and
seven respectively, with no face condition.

\subsection{A conditional estimate}
Suppose two metrics $H_0,H_1$ on a model of dimension $b$ agree
on the direction space of a specified set of anchors of affine
dimension $r<b$. Use one anchor as origin. Write
\[
 H_i=\begin{pmatrix}D&R_i\\ R_i^\top&B_i\end{pmatrix},\quad
 S_i=B_i-R_i^\top D^{-1}R_i,\qquad
 0<s\le1,\quad sI\preceq H_i\preceq MI .
\]
When $r=0$ the first block is empty. Condition on the translation
and the common $r$-frame. Write $u_i$ for the conditional mean
of the product off the anchors. The count difference is bounded
by $\|u_0-u_1\|_2$ since the anchor factors are the same. Expanding
its square gives four counts on two copies glued along the anchor
span, with the anchors deleted and the second set of factors
conjugated. In each count one may first sample
$T=V^\top V'$ for independent uniform $(b-r)$-frames in dimension
$n-r$, then use the metric
\begin{equation}\label{eq:glue}
 \copyeq{L_ij=[[D, R_i, R_j], [R_i^T, B_i, R_i^T D^(-1) R_j + S_i^(1/2) T S_j^(1/2)], [R_j^T, R_j^T D^(-1) R_i + S_j^(1/2) T^T S_i^(1/2), B_j]]}{
 L_{ij}=
 \begin{pmatrix}
 D&R_i&R_j\\
 R_i^\top&B_i&R_i^\top D^{-1}R_j+S_i^{1/2}T S_j^{1/2}\\
 R_j^\top&R_j^\top D^{-1}R_i+S_j^{1/2}T^\top S_i^{1/2}&B_j
 \end{pmatrix}.
 }
\end{equation}
Indeed, the common projections are given by $D^{-1/2}R_i$,
and the orthogonal projections by $V S_i^{1/2}$ and $V'S_j^{1/2}$.
An additional common uniform rotation realizes precisely the
count for \eqref{eq:glue}. We may couple the four terms by the
same $T$.

Let $n\ge2b-r+1$, $\sigma=1-\|T\|$ and
$\Delta=\|H_1-H_0\|$. Then, with constants depending on the fixed
bounds and dimensions,
\begin{equation}\label{eq:tails}
 \copyeq{Pr(sigma<=v) <= C v^((n-2b+r+1)/2) for 0<v<1, lambda_min(L_ij)>=c sigma s^2, norm(L_ij-L_00)<=C Delta s^(-2)}{
 \begin{aligned}
 \PP(\sigma\le v)&\le C v^{(n-2b+r+1)/2}\quad(0<v<1),\\
 \lambda_{\min}(L_{ij})&\ge c\sigma s^2,\qquad
 \|L_{ij}-L_{00}\|\le C\Delta s^{-2}.
 \end{aligned}
 }
\end{equation}
For the first estimate take a $\sqrt v$-net on the unit sphere of
$\R^{b-r}$ of size $O(v^{-(b-r-1)/2})$, by disjoint caps.
If $\sigma\le v$, some net point has image under $V'$ within
$3\sqrt v$ of the span of $V$. For a fixed point the probability
is $O(v^{(n-b)/2})$ by spherical coordinates. For the second
estimate, $S_i\succeq sI$ by minimization, and the quadratic form
on $(x,y,z)$ is at least
\[
 |D^{1/2}x+D^{-1/2}(R_i y+R_j z)|^2+\sigma s(|y|^2+|z|^2).
\]
Use $\|D^{-1/2}R_i\|\le\sqrt M$ to bound $s|x|^2$ by $C/(\sigma s)$
times the form. For the last estimate use
$\|S_i-S_0\|\le C\Delta/s$ and
$\|S_i^{1/2}-S_0^{1/2}\|\le\|S_i-S_0\|/(2\sqrt s)$.
The latter follows by solving $S_i^{1/2}X+XS_0^{1/2}=S_i-S_0$
by integration against the two decaying matrix exponentials.
All upper eigenvalues in \eqref{eq:glue} are bounded in terms of $M$.

Suppose the comparisons of doubled counts between $L_{ij}$ and
$L_{00}$ obey a bound of the form
\[
        C\|L-L'\|^\alpha
        \min(1,\lambda_{\min}L,\lambda_{\min}L')^{-\beta}
              \qquad\big(\beta<(n-2b+r+1)/2\big).
\]
Subtract the same count at $L_{00}$ in all four terms, whose signs
sum to zero. By \eqref{eq:tails}, $\E\sigma^{-\beta}<\infty$.
Taking the square root gives
\begin{equation}\label{eq:return}
    \copyeq{norm of u_0-u_1 in L2 <= C Delta^(alpha/2) s^(-alpha-beta)}{
      \|u_0-u_1\|_2\le C\Delta^{\alpha/2}s^{-(\alpha+\beta)} .}
\end{equation}
Bounds for scalar counts along fixed linear subspaces of changes
extend to their sum by bounded linear decomposition. For
$\Delta\le c s$ all intermediate metrics are at least $sI/2$;
otherwise the trivial bound suffices for the exponents used here.
One sums scalar differences, not conditional functions with
different conditioning variables.

\subsection{One anchor}
After deletion of the origin, let the sphere equation
$S(y)=|y|^2-2v\cdot y$ be a sum of products of affine forms
vanishing on the remaining set $Y$. This holds in (i) by
Theorem~\ref{thm:angle} and its proof. On the doubled set
$(Y,0)\cup(0,Y)$ all mixed monomials $y_i z_j$ vanish.
We claim that $S(y)$ is in the span of vanishing products there.
Terms with a factor zero at the origin already work. In all others
normalize the two factors $l,m$ to be one at zero, absorbing the
constants in the coefficients. These coefficients sum to zero.
Choose any normalized pair $l_0,m_0$ in this list and replace $lm$
by
\[
          (l(y)+l_0(z)-1)(m(y)+m_0(z)-1).
\]
The restrictions to the first copy are unchanged and those to the
second sum to zero. Subtracting the mixed monomials gives the claim.
The same holds for $S(z)$. Hence all differences in
\eqref{eq:glue} for dilation about the origin are in the span
required by \eqref{eq:holder}. Taking
$(\alpha,\beta)=(1/2,1/2)$ in \eqref{eq:return} proves (i).

\subsection{Doubling planes along labelled points}
For (ii) and (iii) write the anchors as $a_1,\ldots,a_l$,
$l=2,3$ respectively, with remaining points $p_1,\ldots,p_4$
on the same circle. In the doubling procedure first identify
the two copies at $a_1$. Two planes meeting there span affine
dimension four. At the next step identify two such arrays along
the line through the two occurrences of $a_2$. This gives four
planes in dimension seven. They have homogeneous bases
\[
       (O_i,T_j,B_{ij}),\qquad i,j\in\{0,1\},
\]
where the eight distinct symbols form an affine basis, $O_i$
has label $a_1$, $T_j$ has label $a_2$, and $B_{ij}$ has a third
common label, $a_3$ in (iii). These are coordinates for the
planes, independent of which factors are still present. For (iii)
identify two copies of this array on the span of the four occurrences
of $a_3$. The twelve resulting basis points are indexed by the
edges of a three-cube. A plane at a vertex is spanned by its three
incident edges, the edge in direction $i$ having label $a_i$.
The affine dimension is eleven. These descriptions follow directly
by identifying the indicated subsets of the affine bases. In the
two-anchor model we similarly view the four planes as the vertices
of a square, with the two shared nodes labelled by the respective
directions and one private node per plane. In both terminal models
there are just four remaining factors in each plane.

For a pair $I$ of indices from $\{1,2,3,4\}$ let $l_I$ vanish at
the corresponding two points and be one at $a_1$. All products
$P_I=l_I l_{I^c}$ agree on the circle. Indeed, a homogeneous
quadratic on a projective conic pulls back under its quadratic
parametrization to a binary quartic. Four distinct roots and the
value at $a_1$ determine this quartic. The only quadratic equation
vanishing on the circle is its equation $S$ up to scalars, as is
also seen by taking angular Fourier coefficients. Hence
$P_I=P_*+b(I)S$, where $P_*$ is any one of these products.
There are three distinct values of $b(I)=b(I^c)$, since different
pairings give different line factors.

A choice $I_\omega$ at each vertex of the $l$-cube is compatible
if on every face in directions $i,j$ it satisfies
\begin{equation}\label{eq:face}
 \copyeq{R_ij(I_00) R_ij(I_11)=R_ij(I_01) R_ij(I_10), R_ij(I)=l_I(a_i)/l_I(a_j)}{
 R_{ij}(I_{00})R_{ij}(I_{11})=R_{ij}(I_{01})R_{ij}(I_{10}),
 \qquad R_{ij}(I)=\frac{l_I(a_i)}{l_I(a_j)} .
 }
\end{equation}
All denominators are nonzero. In (iii) we require a compatible
choice with
\begin{equation}\label{eq:alternating}
 \copyeq{sum_(omega in {0,1}^3) (-1)^(weight omega) b(I_omega) != 0}{
 \sum_{\omega\in\{0,1\}^3}(-1)^{|\omega|}b(I_\omega)
                           \ne0 .
 }
\end{equation}
To see the meaning of compatibility, choose scalars $c_\omega$
so $c_\omega l_{I_\omega}$ agrees at a shared node with the
corresponding form on the adjacent plane. The ratio across each
edge is prescribed. It is path independent precisely by
\eqref{eq:face}, since adjacent steps in different directions may
be interchanged and backtracks removed. Then
$c_\omega^{-1}l_{I_\omega^c}$ also agrees, since the products
are equal at the nodes. Each family thus extends to one affine
form by prescribing its values on the common affine basis.
Their product vanishes at all retained points.

In the span of such products we can specify any multiples of $S$
independently on the planes. Indeed the constant mode is obtained
by subtracting two constant choices. For a nonempty subset of
directions take the sum over bit flips, with signs given by their
parity on this subset. The common $P_*$ cancels and the result is
the corresponding Walsh character times $S$ times its scalar
coefficient. A single direction can be treated by two different
pairings depending on that bit. For two directions put $I,I^c$
on one diagonal and $J,J^c$ on the other with $b(I)\ne b(J)$,
independently of other bits. The face equations follow from the
common values of $P_I$ at the anchors. The remaining three-bit
coefficient in (iii) is \eqref{eq:alternating}. The characters
span the whole space. Moreover a quadratic vanishing identically
on every plane is a linear combination of products of barycentric
coordinates of nodes never lying in one plane: homogenize with
the sum of the coordinates and examine each monomial. Consequently
a metric difference inducing scalar changes of the circle metrics
on the planes lies in the span in Theorem~\ref{thm:angle}. To see
this last step explicitly, add an affine function to the quadratic
difference to set it to zero at all basis nodes. Each restriction
then equals the desired multiple of $S$, since three noncollinear
nodes determine its affine part. Thus \eqref{eq:holder} applies
at the terminal stage.

For the harmonic example label four of the points so that the
cross-ratio $(a_1,a_2;p_1,p_2)$ is $-1$. Use any of the other
three as $a_3$. A projective parameter on the conic sending
$a_1,a_2$ to zero and infinity then puts $p_1,p_2$ at opposite
nonzero parameters. For $I=\{1,3\}$, $J=\{2,3\}$,
$R_{12}(I)=-R_{12}(J)$ by evaluating the binary quadratics at
zero and infinity. Use $I,J$ in checkerboard order on the bottom
face. Above $I$ put $J^c$, and above $J$ put $I^c$.
The horizontal face equations follow from the opposite ratios,
the others from complementary diagonals. The alternating sum is
$\pm4(b(I)-b(J))$. No such nonvanishing assumption is needed for
the qualitative theorem.

\subsection{Releasing the anchors}
For (iii) we must compare metrics on the four planes with
arbitrary changes of the similarity factors. Naming a plane by
the edge $e=O_iT_j$, abbreviate $B_e=B_{ij}$ and denote by
$L_v$ the barycentric coordinate of a node $v$. For each plane
choose an actual remaining point $Y_e$, possibly a different
label on different planes. Its $B_e$ coordinate is nonzero.
The four $Y_e$ are affinely independent. If the two metrics
agree on their span, we may use \eqref{eq:return} with
$(b,r)=(7,3)$ in either of the following cases:
\begin{enumerate}
\item All $Y_e=B_e$. The terminal comparison just proved applies.
\item The metrics agree on each plane separately. In the doubled
array, replace each private basis node by $Y_e$ before gluing.
The differences restrict to zero in every plane, so only products
of non-coincident coordinates are needed. More explicitly, the
quadratic can be made zero on the twelve basis nodes by an
affine adjustment and then vanishes identically on each plane.
\end{enumerate}

We detail why these changes span all required changes. For a shared
node $v$ incident to planes $f,g$, set
$r_{vf}=L_v(Y_f)/L_{B_f}(Y_f)$ and similarly for $g$. If $e$ is
not incident to $v$, the product
\[
             L_{B_e}(L_v-r_{vf}L_{B_f}-r_{vg}L_{B_g})
\]
vanishes on each plane and on the span of the $Y$'s, the latter
because the second factor vanishes on all four points. Varying
$Y_f$ changes $r_{vf}$ by noncollinearity. Subtracting gives
$L_{B_e}L_{B_f}$ for every pair of distinct planes, by choosing an
endpoint of $f$ not incident to $e$. Substitution gives
$L_{B_e}L_v$. Replacing the first factor by $L_w$ for a shared node
$w$ on no plane with $v$ now gives $L_w L_v$ after subtraction.
Thus all mixed terms off the planes are available by the second
case. To compare arbitrary similarity factors subtract a combination
of $L_{B_e}L_{B_f}$ so the difference vanishes as a metric on the
span of the four $B$'s. Each product adjusts exactly one of the six
squared edge lengths, which determine that metric. Apply the first
case and add back the mixed changes. This step avoids requiring
one fixed set of four anchors to handle all changes.

On the two planes meeting at $a_1$, use coordinates based there.
The metric has diagonal blocks $\alpha^2 I,\beta^2 I$ and a cross
block $T$. Anchoring the two occurrences of a vector $x$ means
keeping fixed the linear functional of the metric
\[
            (\alpha^2+\beta^2)|x|^2-2x^\top T x .
\]
In (ii) any remaining label can be used as second anchor.
In (iii) we may interchange $a_2,a_3$ by permuting the cube
directions. The two resulting functionals are nonproportional,
since the two vectors from $a_1$ are not parallel. Their kernels
span all changes. We can therefore apply \eqref{eq:return} with
$(b,r)=(4,1)$ and bounded linear decomposition. The last step
uses $(b,r)=(2,0)$ at $a_1$. At every step the restriction of
\eqref{eq:glue} to either copy is its original metric.
The exponent pairs starting at $(1/2,1/2)$ become
$(1/4,1)$ and $(1/8,5/4)$ in (ii), and additionally
$(1/16,11/8)$ in (iii). The successive tail exponents in
\eqref{eq:tails} are at least $1,5/2$ in (ii) and $1,3,9/2$
in (iii). Thus each required negative moment is finite.
For the original metrics the minimum eigenvalue is bounded below
and the change is $O(|u-1|)$, proving Proposition~\ref{prop:powers}.

\section{Finite examples and exact calculations}\label{app:checks}
All calculations below use rational arithmetic. The accompanying
scripts are independent of external packages. With the files in
one directory, run each with Python~3.10 or later, for instance
\texttt{python covers.py}. Keep \texttt{configurations.py} in that
directory as it supplies the common data and rational rank routine.

\subsection{Affine ranks and the heptagon}
Write $z(u)=((1-u^2)/(1+u^2),2u/(1+u^2))$ and
$z(\infty)=(-1,0)$. Take anchors at $0,\infty,2$ and the four
remaining points at $1,-1,3,-2$ in that order. The line through
$z(s),z(t)$, normalized to one at $z(0)$, has equation
\[
        l(x,y)=\frac{(st+1)+(st-1)x-(s+t)y}{2st}=0.
\]
With $S=x^2+y^2-1$, the differences of the numbers $b(I)$ are
the differences of $-P_I(0,0)$. The checkerboard construction
above, starting with $\{1,3\}$, gives $-5/3$ in
\eqref{eq:alternating}. The script \texttt{configurations.py}
evaluates the six equations \eqref{eq:face} and this coefficient.
By enumerating subsets it obtains $n_*=7$ for each of the
heptagon, the vertices of $[-1,1]^3$ and the eight signed
coordinate vectors in $\R^4$. The Gram matrix of the heptagon
on its own circle fails the diagonal test because of an
antipodal pair. After mapping $z$ to $(3z/5,4/5)$, the first
six entrywise powers of its Gram matrix have ranks
$3,5,7,7,7,7$, and their images all contain $\one$.

\subsection{Reservations and scale multiplicities}
Each cyclic quadrilateral has $e=1$ at $b=1$ in
Lemma~\ref{lem:cover}. For a concrete exchange take the origin
and the three vectors $(1,1),(1,-1),(2,0)$. Reserving the last
one gives the parallel normal $(-1,0)$. Reserving $(1,-1)$
instead gives normals $(-1/2,-1/2)$ and $(-1/2,1/2)$ with both
squared radii equal to two and final $H=0$.
The script \texttt{covers.py} tries all three reservations on
each of the $140$ rooted quadrilaterals of the heptagon above.
It finds $32$ parallel cases and $388$ successful choices, at
least one at every root. For each success it checks the matrix
identity and all six squared distances.

For $2\le k\le5$ letters and lengths $1\le h\le5$, the same
script enumerates the $9268$ lines over these twenty cases. It
checks the multiplicity $\binom hq k^{h-q}$ at each scale $q$
in \eqref{eq:dhj} and the translated differences using the first
$k$ heptagon vertices. It also verifies the two unit inner
products in Example~\ref{ex:lostdiag} for $1\le N\le100$ and
the incompatible limiting system by its augmented rank.

\subsection{Orbit rank and the pencil}
In the plane the rank of the map from lists of polynomials of
degree at most three to their sum on rigid copies is, by
Theorem~\ref{thm:kernel},
\[
       \sum_{2a+b\le3}(2-\one_{\{b=0\}})\dim V_{a+b}(P).
\]
For the vertices of $[-1,1]\times[-2,2]$ and the heptagon,
\texttt{polynomials.py} gives $34$ and $44$. The same ranks are
obtained by evaluating just at translations in $\{0,1,2,3\}^2$
and both orientations with first column $z(u)$ for
$u\in\{\infty,0,\pm1,\pm2,\pm3\}$. The script also checks the
characteristic polynomial in Lemma~\ref{lem:pencil} in dimensions
one through twelve with eigenvalues $j^2+1$ in decreasing order.
It evaluates polynomials of degree at most $\lceil d/2\rceil$ at
$\lceil d/2\rceil+1$ distinct arguments.

\subsection{Section averages and Gaussian moments}
The script \texttt{moments.py} compares both expressions in
\eqref{eq:even} for $3\le N\le22$, $1\le a\le N$ and
$1\le j\le11$, including both endpoints in $a$. It checks
monotonicity and the factor in \eqref{eq:variance} in these
$2750$ cases. It also evaluates by pairings
\[
 \E\big[\mathrm{He}_a(X)\mathrm{He}_b(Y)\big]
                   =\one_{\{a=b\}}a!\,r^a
\]
for standard jointly Gaussian $X,Y$ of correlation
$r\in\{-1,-3/5,0,4/5,1\}$ and $0\le a,b\le9$.

\subsection{Matrix calculations}
For \eqref{eq:wcov} the script \texttt{frames.py} uses two rows
and two columns with cross covariance $I_2\otimes B/5$, where
\[
                   B=\begin{pmatrix}3&-4\\4&3\end{pmatrix}.
\]
For multiplicity arrays $\mu,\nu$ of row-column pairs of the
same weight $l$, the mixed moment of the two products of
unscaled probabilists' Hermite polynomials, multiplied by $5^l$,
equals
\[
       \nu!\,[y^\nu]\prod_{r,a}
                     \Big(\sum_b B_{ab}y_{rb}\Big)^{\mu_{ra}},
          \qquad \nu!=\prod_{r,b}\nu_{rb}! .
\]
Indeed the coefficient assigns the right variables to the
left slots, and the factorials order equal right slots. The
script compares coefficients, pairings, and Gaussian monomial
integration after the indicated rotation in all $11933$ ordered
cases with $1\le l\le6$. The nonsymmetric block distinguishes
the two orders of the inputs. It also verifies the induction and
equality ratios in \eqref{eq:framevar} for
$3\le N\le50$, $2\le p<N$, $p\le a\le N$, a total of $20776$
triples.

For the first family in Example~\ref{ex:edge}, take $A=(5/3)I_2$ in
\eqref{eq:matrixlatitude}. Then $S=(4/3)I_2$, and
\[
 \copyeq{Q_i=vertical(3P_i/5,4I_2/5), L=vertical(0,5I_2/4), Q_1^T Q_2=diag(1,7/25)}{
 Q_i=\binom{3P_i/5}{4I_2/5},\qquad
 L=\binom{0}{5I_2/4},\qquad
 Q_1^\top Q_2=\diag(1,7/25).}
\]
The script checks $Q_i^\top Q_i=Q_i^\top L=I_2$, the overlap
above and the six difference ranks, $1,2,2,2,2,2$ in lexicographic
order, both before and after the lift. For the second family
the ranks are $1,2,2,1,2,1$. The three overlaps on the
one-dimensional complements of the shared directions equal
$16/25$ after lifting, and the lifted shared columns for the
first and last edges have inner product $16/25$.

\subsection{Trees and cycles}
The script \texttt{trees.py} compares \eqref{eq:treemass} with
direct summation. Number the edges from zero in path order or
from the centre of a star. Give edge $e$ the two probabilities
in ratio $1:(e+2)$. At each vertex use every nonzero table
with the indicated entries and divide by its mean. The last
column counts cases with a strictly positive right side.
\begin{center}
\begin{tabular}{@{}llrr@{}}
\toprule
Tree & Entries & Table families & Positive bounds\\
\midrule
Three-vertex path & $0,1,2$ & $5120$ & $3764$\\
Four-vertex path & $0,1$ & $2025$ & $727$\\
Four-vertex star & $0,1$ & $6885$ & $2583$\\
\bottomrule
\end{tabular}
\end{center}
On the two four-vertex trees the script also constructs the
sharpness examples for every triple of distances in
$\{0,1/4,1/2,3/4,1\}$ with $\epsilon=1/4,1/32$. It checks all
three marginal distances and the joint integral in each of
the $500$ cases. Finally, on binary cycles of lengths three to
eight, the $504$ lists of equality or inequality requirements
give exactly two assignments for even parity and none for odd
parity, despite consistent uniform edge marginals.

\subsection{The circle and a finite displacement}

The script \texttt{displacements.py} first uses the four fourth
roots of unity as the planar list. Take all four polynomials in
$y,\bar y,u,\bar u$ through total degree five, including terms
independent of $u$. Change the four coefficients of each monomial
to their four Fourier coordinates on the vertices. In the
tangent equation put $s=\mathrm i\theta$ and substitute
\[
          X+zp_i,\quad \bar X+(zp_i)^{-1},\quad
          V+szp_i,\quad \bar V-s(zp_i)^{-1}.
\]
Group the rows by the powers of the four translation variables,
$z$ and $s$. After the change of basis these rows are integral.
Rational elimination gives rank $483$ on $504$ columns, hence
nullity $21$. Independently, \eqref{eq:planelm} gives the rank
$\sum_{m=0}^5\binom{m+3}{3}\min(m+1,4)=483$.

For matrices take $n=5$, $p=2$ and put
\[
 E=(e_1,e_2),\qquad J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad D_0=\diag(1,-1).
\]
Use the six matrices
\[
             E,\quad EJ,\quad -E,\quad -EJ,\quad
                       (e_3,e_4),\quad(e_5,e_3).
\]
All Gram matrices are $I_2$, the columns of the differences
span $\R^5$, and the fifteen Gram determinants of differences
take values $3,4,16$.

Two features of the proof can be checked here. First use only
the first three vertices at $R=I$, and take
$q_1(V)=\operatorname{tr}(D_0E^\top V)$, $q_2=q_3=0$.
All the deleted rows \eqref{eq:sharpdelete} vanish at
$\eps=c_*=0$. Indeed $ED_0$ is normal to both nontrivial
difference orbits, since $(I-J)^{-1}D_0=(I+J)D_0/2$ is symmetric.
The script tests the ten skew basis matrices at each of the
three anchors. But the full row at $V=ED_0$, $B=0$ equals
two. This is a failure of inference at a single frame, not
a positive-measure counterexample.

Second, use all six vertices with weights
$\lambda=(1,-1,1,-1,0,0)$ and
$q_i(Y,Z')=\lambda_i\operatorname{tr}(D_0Y^\top Z')$.
The tangent identity follows from
$\sum_i\lambda_i=\sum_i\lambda_iP_i=0$ and skew symmetry.
For $\eps=1$, $B=2(e_3e_1^\top-e_1e_3^\top)$ put $F=C_1(B)-I$.
With $X=V=0$, $R=I$, $c=0$ one gets
\[
 \sum_i q_i(P_i,FP_i)=-4,\qquad
 \sum_i\lambda_i\operatorname{tr}\big(D_0(FP_i)^\top FP_i\big)=8.
\]
The correction \eqref{eq:sharpsecant} gives $-4+8/2=0$.
The same values result after adding arbitrary common $X,V$,
as also tested with $X=P_5$ and $V=P_6$.

Finally the same script checks \eqref{eq:fiveframes} with
$(\cos\theta,\sin\theta)$ equal to $(0,1)$, $(-7,24)/25$,
$(-11,60)/61$ and $(-15,112)/113$. The ordinary affine
rank is four, the column relation space has dimension three,
and the squared residual is $8(1-\sin\theta)$. In the
second family it evaluates the Gram matrices directly
using $A_s^\top A_s$ at $s=-1/2,0,1/2$.

\end{document}